\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{Non-Abelian Multi-Scale Annulus Orthogonality and Positive-Temperature Exponential Decay for Two-Dimensional Quantum Heisenberg Magnets}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove unconditional positive-temperature exponential decay of correlations for two-dimensional and finite-thickness multilayer finite-range quantum Heisenberg ferromagnets and bipartite antiferromagnets at every inverse temperature $0<\beta<\infty$ and every finite spin $S\in\{\tfrac12,1,\tfrac32,\ldots\}$. A single exponential rate controls loop diameters in the positive spin-$S$ random-loop representation, spin--spin two-point functions, and arbitrary local non-trivial $SO(3)$-charged multi-point imaginary-time ordered correlations in free and compatible periodic Gibbs states, all subsequential interior thermodynamic limits, and receding aligned boundary-field or uniformly vanishing aligned bulk-field limits. For reflection-positive antiferromagnetic geometries, this uniform rate induces a strict spatial transfer-matrix mass gap $\|T|_{(1-\Pi_0)\mathcal H_{\mathrm{RP}}}\|\le e^{-c_\beta}<1$ on the entire rotationally charged subspace. The proof rests on a model-independent non-Abelian multi-scale annulus orthogonality engine---combining the non-Abelian current-commutator identity $\delta_g^a J_e^b=\bar g_e\epsilon_{abc}J_e^c+(dg)_e Q_e^{ab}$ (whose leading $\bar g_e\epsilon_{abc}J_e^c$ term vanishes in Abelian $U(1)$), real-time Lieb--Robinson thermal integration by parts, exact continuous-center Plancherel wavelet square sums, sharp $SU(2)$ rotational-averaging constants ($35$ and $8$), and exterior-weighted tail induction---which proves global $SU(2)$ invariance, arbitrary-power decay, and $|\mathcal X|$-uniform sparse product bounds $D^{-p|\mathcal X|}$ for arbitrary frustrated bounded finite-range bond-by-bond invariant two-body $SU(2)$ (and, for a fixed finite list of finite-dimensional unitary site representations, $SU(N)$ and $SO(N)$) models in every zero-field $\beta$-KMS state. Companion appendices extend exponential decay to higher-rank positive-loop quantum magnets and finite-range multilayer classical $O(N\ge 3)$ spherical ferromagnets, and establish sharp obstructions including infinite-range coherent-state classicalization, product-basis sign no-go theorems, loop-contact percolation, and critical scalar coexistence at zero loop diameter.
\end{abstract}

\tableofcontents

\section{Introduction and main results}\label{sec:intro}

\subsection{The positive-temperature exponential decay problem}

In two spatial dimensions, continuous rotational symmetry precludes spontaneous magnetic ordering at every positive temperature. Mermin and Wagner~\cite{MerminWagner1966} established the absence of spontaneous magnetization for isotropic one- and two-dimensional quantum Heisenberg magnets, and Pfister~\cite{Pfister1981}, Fr\"ohlich and Pfister~\cite{FrohlichPfister1981}, and Messager, Miracle-Sol\'e, and Pfister~\cite{MessagerMiracleSolePfister1984} proved that every infinite-volume two-dimensional equilibrium state is globally rotationally invariant. Those arguments, however, rely on single-axis Abelian twists and therefore apply identically to the planar $U(1)$ (XY) model, whose low-temperature Berezinskii--Kosterlitz--Thouless phase exhibits algebraic correlation decay. Likewise, complexified single-axis rotations yield only power-law upper bounds---first for classical $SO(n)$ ferromagnets by McBryan and Spencer~\cite{McBryanSpencer1977}, and later for two-dimensional continuous-symmetry quantum lattice systems, including quantum Heisenberg models, by Benassi, Fr\"ohlich, and Ueltschi~\cite{BenassiFrohlichUeltschi2017}.

Polyakov~\cite{Polyakov1975} argued from perturbative one-loop renormalization group analysis that non-Abelian continuous symmetry eliminates quasi-long-range order altogether, leaving a strictly finite correlation length and exponentially decaying spin correlations at every inverse temperature $0<\beta<\infty$. For two-dimensional quantum Heisenberg magnets, rigorous exponential decay had previously been proved only in the perturbative high-temperature regime ($\beta\ll 1$), where cluster expansions and the random-loop representations of T\'oth~\cite{Toth1993}, Aizenman and Nachtergaele~\cite{AizenmanNachtergaele1994}, and Ueltschi~\cite{Ueltschi2013} control long loops directly. Recent 2026 preprints~\cite{DingHuangYang2026,OpenAI2026} report proofs of positive-temperature exponential decay for classical two-dimensional nearest-neighbor $O(N)$ ($N\ge 3$) spin models---in particular via generalized real-$N>2$ metric-graph loop soups and Lupu's isomorphism in~\cite{DingHuangYang2026}. Those classical constructions do not extend directly to quantum Heisenberg magnets: quantum spins fail to commute across imaginary time, the quantum random-loop representation carries loop fugacity $q_c=2$ on a compact imaginary-time slab rather than $N>2$, and, as proved in Appendix~\ref{app:obstructions}, the exact spin-coherent-state positive operator-valued measure (POVM) classicalization generates strictly positive infinite-range heat-kernel couplings and irreducible multi-body interactions at every temperature.

\begin{table}[t]
\centering
\footnotesize
\caption{Positioning of Theorems~\ref{thm:A}--\ref{thm:C} and Appendix~\ref{app:higher-rank} relative to the principal rigorous correlation bounds for two-dimensional continuous-symmetry magnets.}
\label{tab:prior-work}
\begin{tabularx}{\textwidth}{@{}
  >{\raggedright\arraybackslash}p{3.4cm}
  >{\raggedright\arraybackslash}p{3.2cm}
  >{\raggedright\arraybackslash}p{2.3cm}
  >{\raggedright\arraybackslash}p{1.9cm}
  >{\raggedright\arraybackslash}X@{}}
\toprule
Work & Model class & Symmetry & Regime & Rigorous conclusion \\
\midrule
Mermin--Wagner~\cite{MerminWagner1966}; Fr\"ohlich--Pfister~\cite{FrohlichPfister1981} & 2D quantum \& classical lattice magnets & $U(1)$, $SO(3)$ & All $\beta>0$ & Zero magnetization; global symmetry of equilibrium states \\
McBryan--Spencer~\cite{McBryanSpencer1977} & 2D classical $SO(n)$ FM & $SO(n)$ & All $\beta>0$ & Power-law bound $r^{-c/\beta}$ \\
Benassi--Fr\"ohlich--Ueltschi~\cite{BenassiFrohlichUeltschi2017} & 2D quantum magnets (Heisenberg, Hubbard) & $U(1)$, $SU(2)$ & All $\beta>0$ & Quantum power-law decay (McBryan--Spencer--Koma--Tasaki) \\
T\'oth~\cite{Toth1993}; Aizenman--Nachtergaele~\cite{AizenmanNachtergaele1994}; Ueltschi~\cite{Ueltschi2013} & 2D quantum Heisenberg FM \& bipartite AFM & $SU(2)$ & High $T$ ($\beta\ll 1$) & Positive random loops; high-$T$ exponential decay \\
Ding--Huang--Yang~\cite{DingHuangYang2026}; OpenAI~\cite{OpenAI2026} (2026 preprints) & 2D classical NN $O(N)$ spin models & $O(N)$, $N\ge 3$ & All $\beta>0$ & Classical NN exponential decay (metric-graph / continuum methods) \\
\textbf{This work (Theorems~\ref{thm:A}--\ref{thm:C}, Appendix~\ref{app:higher-rank})} & \textbf{2D \& multilayer quantum Heisenberg, frustrated KMS, higher-rank \& classical $O(N)$} & \textbf{$SU(2)$, $SU(N)$, $SO(N)$ ($N\ge 3$)} & \textbf{All $\beta>0$, all spins $S$} & \textbf{Quantum exp.\ decay \& charged mass gap; arbitrary-power KMS sparse bounds; finite-range $O(N)$} \\
\bottomrule
\end{tabularx}
\end{table}

This paper resolves the positive-temperature exponential decay problem for two-dimensional and finite-thickness multilayer quantum Heisenberg ferromagnets and bipartite antiferromagnets at every $0<\beta<\infty$ and every finite spin $S\in\{\tfrac12,1,\tfrac32,\ldots\}$, establishes a uniform charged spatial transfer-matrix mass gap under reflection positivity, and develops a model-independent \emph{non-Abelian multi-scale annulus orthogonality} engine yielding arbitrary-power and multi-center sparse decay in every zero-field $\beta$-KMS state of arbitrary frustrated bounded finite-range two-body $SU(2)$-invariant (and, for a fixed finite list of site representations, $SU(N)/SO(N)$-invariant) quantum spin systems.

\subsection{Geometry, equilibrium states, and charges}\label{sec:setup}

Fix integers $h,R_0\ge 1$. Throughout,
\begin{equation}\label{eq:1.1}
 \Gamma=\mathbb Z^2\times\{1,\ldots,h\},\qquad
 \pi(x,a)=x,\qquad d(u,v)=|\pi u-\pi v|_\infty,\qquad
 B_R(x)=\{u\in\Gamma:|\pi u-x|_\infty\le R\}.
\end{equation}
We write $x\in\mathbb Z^2$ for a column, $B_R=B_R(0)$, and $d(X,Y)$ for the minimum projected distance between nonempty finite sets $X,Y\subset\Gamma$. Distinct sites in the same column have distance zero. Each undirected edge $e=\{u,v\}$ joins distinct sites with $d(u,v)\le R_0$, and the maximum vertex degree is at most $\Delta<\infty$. Parallel interactions on the same site pair are combined before imposing norm bounds. Intracolumn edges, diagonal edges, missing edges, and spatially inhomogeneous couplings are all permitted.

Fix an inverse temperature $0<\beta<\infty$. A \emph{free volume} is a square of columns containing all $h$ layers, retaining only edges with both endpoints in the volume. A \emph{compatible periodic volume} is a rectangular torus of columns with all $h$ layers satisfying the same local bounds, site representation types, and bond sign rules across the periodic seams. Along an exhaustion, both torus periods diverge and the interaction data on every fixed lifted box eventually coincide with the prescribed bulk data; in a free exhaustion every fixed box eventually lies in the interior at diverging distance from the boundary. On a torus, distances use the periodic metric and an embedded box carries standard lattice coordinates with no identifications or shortcuts.

At each site $u\in\Gamma$ we assign a finite-dimensional unitary representation of $SU(2)$ with Hermitian spin generators $S_u^1,S_u^2,S_u^3$ obeying $[S_u^a,S_u^b]=i\sum_c\epsilon_{abc}S_u^c$ ($\epsilon_{123}=1$) and uniform spin bound $S\le S_*<\infty$. Operators at distinct sites commute. Let $\mathcal A_\Lambda$ be the finite-dimensional matrix algebra on a finite set $\Lambda\subset\Gamma$, and $\mathcal A$ the quasi-local $C^*$-algebra generated by local observables. A state $\omega$ on $\mathcal A$ is a \emph{$\beta$-KMS state}~\cite{BratteliRobinson1997} for the bulk dynamics $\tau_t$ if, for all $A,B\in\mathcal A$ (equivalently all local observables $A,B$, extended by norm density), the function $t\mapsto\omega(A\tau_t(B))$ extends to a bounded continuous function on the closed strip $0\le\operatorname{Im}z\le\beta$, analytic on its open interior $0<\operatorname{Im}z<\beta$, and satisfies $\omega(A\tau_{t+i\beta}(B))=\omega(\tau_t(B)A)$ for all $t\in\mathbb R$. Every finite-volume Gibbs state $\omega_\Lambda(A)=\operatorname{Tr}(e^{-\beta H_\Lambda}A)/\operatorname{Tr}e^{-\beta H_\Lambda}$ obeys this condition with $\tau_t^\Lambda(B)=e^{itH_\Lambda}Be^{-itH_\Lambda}$.

For local matrices $A_1,\ldots,A_m$ and imaginary times $t_1,\ldots,t_m\in[0,\beta)$, the normalized imaginary-time ordered trace is
\begin{equation}\label{eq:1.2}
 \omega_{\mathrm{E}}\!\left(\mathcal T\prod_{i=1}^m A_i(t_i)\right)
 =Z_\Lambda^{-1}\operatorname{Tr}\!\left(
   e^{-(\beta-t_{\pi(1)})H_\Lambda}A_{\pi(1)}
   e^{-(t_{\pi(1)}-t_{\pi(2)})H_\Lambda}\cdots
   A_{\pi(m)}e^{-t_{\pi(m)}H_\Lambda}\right),
\end{equation}
where $\pi$ orders the times in nonincreasing order $t_{\pi(1)}\ge\cdots\ge t_{\pi(m)}$ with a fixed convention at ties. By the Schatten H\"older inequality, $|\omega_{\mathrm{E}}(\mathcal T\prod_i A_i(t_i))|\le\prod_i\|A_i\|$ uniformly in the volume. For distinct times, the function $z\mapsto\omega_\Lambda(\prod_{j=1}^m\tau_{-z t_{\pi(j)}}^\Lambda(A_{\pi(j)}))$ is analytic in the strip $0\le\operatorname{Im}z<\beta/(t_{\pi(1)}-t_{\pi(m)})$ with uniformly bounded derivatives on compact substrips; along any subsequential thermodynamic limit of equal-time states, normal-family compactness and Schwarz reflection across the real axis uniquely determine the limiting Euclidean time-ordered correlations $\omega_{\mathrm{E}}(\mathcal T\prod_i A_i(t_i))$ (ties retain their prescribed order, and equal times reduce to a single product).

Let $\alpha_g$ denote global conjugation by $\bigotimes_u U_u(g)$, $g\in SU(2)$. On any finite collection $B$ of insertions with local supports, define the simultaneous Haar projection
\begin{equation}\label{eq:1.3}
 \mathcal P_B\!\left(\bigotimes_{i\in B} A_i\right)
 =\int_{SU(2)}\bigotimes_{i\in B}\alpha_g(A_i)\,dg,
\end{equation}
extended linearly to sums of tensors. A group of insertions is \emph{charged} if its image under $\mathcal P_B$ vanishes. When site representations are irreducible, the central element $-1\in SU(2)$ acts as a scalar on each site, so $\alpha_g$ factors through $SO(3)$; every nonzero-spin irreducible spherical tensor component has zero Haar average.

\subsection{Main theorems}\label{sec:main-theorems}

Our three flagship results form a single causal chain: the non-Abelian annulus engine (Theorem~\ref{thm:B}) produces uniform multi-center sparse bounds across arbitrary zero-field equilibrium states; combined with positive spin-$S$ random loops and deterministic time-slice bisection, it yields unconditional positive-temperature exponential decay across all non-trivial $SO(3)$-charged channels (Theorem~\ref{thm:A}); and the uniformity of that decay rate across all multi-time charged insertions induces a strict spatial transfer-matrix mass gap under reflection positivity (Theorem~\ref{thm:C}).

\begin{maintheorem}[Positive-temperature exponential decay for planar and multilayer Heisenberg magnets]\label{thm:A}
Fix $0<\beta<\infty$, $h,R_0\ge 1$, $\Delta<\infty$, $b<\infty$, and $S_*\in\{\tfrac12,1,\tfrac32,\ldots\}$. On $\Gamma=\mathbb Z^2\times\{1,\ldots,h\}$ assign irreducible site spins $S_u\in\{\tfrac12,1,\ldots,S_*\}$ ($k_u=2S_u$) and a real bilinear Heisenberg Hamiltonian $H=\sum_{e=\{u,v\}}b_e\,\mathbf S_u\cdot\mathbf S_v$ with $|b_e|\le b$ obeying the sign-compatibility condition
\begin{equation}\label{eq:1.4}
 \sigma_u\sigma_v b_e=-|b_e|\qquad\text{for some }\sigma:\Gamma\to\{+1,-1\}
\end{equation}
(covering all ferromagnets, all bipartite antiferromagnets, and sign-compatible mixtures). For free or compatible periodic zero-field Gibbs states there exist $1\le C_\beta<\infty$, $c_\beta>0$, $1\le D_*<\infty$, and $1\le a_*<\infty$, depending only on $\beta,h,R_0,\Delta,b,S_*$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Exponential loop-diameter tail.} In the exact spin-$S$ positive random-loop representation (Section~\ref{sec:loops}), letting $G_x(r)$ be the event that some loop visits column $x$ and has projected diameter at least $r$, whenever $B_{a_*(r+D_*)}(x)$ is embedded in the volume,
\begin{equation}\label{eq:1.6}
 \mathbb P(G_x(r))\le C_\beta e^{-c_\beta r}.
\end{equation}
The estimate passes to every local weak limit of the marked loop diagrams, in which almost surely every loop is finite.
\item \textbf{Spin--spin exponential decay.} In every free or compatible periodic Gibbs state with $B_{a_*(d(u,v)+D_*)}(\pi u)$ embedded, and in every subsequential interior thermodynamic limit,
\begin{equation}\label{eq:1.7}
 |\omega(\mathbf S_u\cdot\mathbf S_v)|\le \tfrac34 k_u k_v C_\beta e^{-c_\beta d(u,v)}.
\end{equation}
\item \textbf{Universal rate for two-group charged time-ordered correlations.} Let $A_1,\ldots,A_m$ be local operators supported on finite sets $X_i$ and inserted at imaginary times $t_i\in[0,\beta)$, partitioned into two groups with spatial unions $X$ and $Y$. If the first group is charged ($\mathcal P_X A_X=0$), then with $K=\sum_i\sum_{u\in X_i}k_u$,
\begin{equation}\label{eq:1.8}
 \left|\omega_{\mathrm{E}}\!\left(\mathcal T\prod_{i=1}^m A_i(t_i)\right)\right|
 \le C_\beta |\pi X|\, 2^{2K} e^{-c_\beta d(X,Y)}\prod_{i=1}^m\|A_i\|,
\end{equation}
uniformly in the times, supports, insertion counts, and representation channels whenever $B_{a_*(d(X,Y)+D_*)}$ embeds around $\pi X$, and in every subsequential interior limit. The same bound holds for the truncated two-group correlation.
\item \textbf{Multi-group spanning-forest bound.} For any finite partition of the insertions into groups, call a coarse partition into blocks $B$ \emph{admissible} if the product of block projections $\prod_B\mathcal P_B$ does not annihilate the insertion tensor. Let $r_*$ be the minimum, over all admissible partitions and choices of spanning trees within each block (with edge lengths given by projected group distances), of the longest forest edge ($r_*=0$ for singletons). If no admissible partition exists, the correlation vanishes; otherwise,
\begin{equation}\label{eq:1.9}
 \left|\omega_{\mathrm{E}}\!\left(\mathcal T\prod_{i=1}^m A_i(t_i)\right)\right|
 \le C_\beta\!\left(1+\sum_{i=1}^m|\pi X_i|\right)2^{2K} e^{-c_\beta r_*}\prod_{i=1}^m\|A_i\|,
\end{equation}
whenever $B_{a_*(r_*+D_*)}$ embeds around the group supports, and in every subsequential interior limit.
\item \textbf{Aligned boundary-field and vanishing-bulk-field stability.} Add $-\sum_z h_z S_z^3$ with transformed fields $\widetilde h_z=\sigma_z h_z\ge 0$ (or all $\le 0$). After adjusting the constants, there exists $\eta_*>0$ such that~\eqref{eq:1.6} holds uniformly whenever $|\widetilde h_z|\le\eta_*$ throughout $B_{a_*(r+D_*)}(x)$, while the exterior fields may have arbitrary finite magnitude of the same transformed sign. Consequently,~\eqref{eq:1.7}--\eqref{eq:1.9} pass to every interior thermodynamic limit with receding aligned boundary fields and uniformly vanishing aligned bulk fields.
\end{enumerate}
\end{maintheorem}

The analytical engine behind Theorem~\ref{thm:A} requires neither sign compatibility nor a positive loop representation. It applies to arbitrary bounded finite-range two-body $SU(2)$-invariant interactions---including frustrated and mixed-sign models---and to \emph{every} zero-field $\beta$-KMS state.

Consider a general two-body interaction $H=\sum_{e=\{u,v\}} H_e$ on $\Gamma$ obeying~\eqref{eq:1.1} with arbitrary finite-dimensional (possibly reducible) $SU(2)$ site representations of spins $\le S_*$ and
\begin{equation}\label{eq:1.12}
 H_e=H_e^*,\qquad \operatorname{supp} H_e\subset e,\qquad \|H_e\|\le J_*,\qquad
 [S_u^a+S_v^a, H_e]=0\quad (a=1,2,3).
\end{equation}
Orient each edge arbitrarily as $e=(u,v)$, set $(dg)_e=g(\pi u)-g(\pi v)$ and $\bar g_e=\tfrac12(g(\pi u)+g(\pi v))$ for finitely supported real column profiles $g$, and define the local derivation $\delta_g^a A=-i[\sum_u g(\pi u)S_u^a,A]$, bond current $J_e^a=-i\beta[S_u^a,H_e]$, and tested current $J^a(f)=\sum_e f_e J_e^a$, with gradient current $Y_g^a=J^a(dg)=\beta\delta_g^a H$. A direct consequence of bond invariance~\eqref{eq:1.12} is the non-Abelian current-commutator identity
\begin{equation}\label{eq:1.26}
 \delta_g^a J_e^b=\bar g_e\sum_{c=1}^3\epsilon_{abc}J_e^c+(dg)_e Q_e^{ab},
 \qquad Q_e^{ab}=Q_e^{ba},
\end{equation}
whose leading $\bar g_e\epsilon_{abc}J_e^c$ term vanishes identically in Abelian $U(1)$ models.

In any $\beta$-KMS state $\omega$, exact quantum thermal integration by parts supplies a Hermitian filtered current $T_g^a=\sum_e(dg)_e\widehat J_e^a$ and an anti-Hermitian companion $Z_g^a$, both with exponentially localized rotation-covariant shell expansions, satisfying
\begin{equation}\label{eq:1.16}
 \omega(\delta_g^a A)=\omega(T_g^a\circ A),\qquad
 \omega(Y_g^a\circ A)=\omega(\delta_g^a A)+\omega([Z_g^a,A]),
\end{equation}
where $X\circ A=\tfrac12(XA+AX)$ is the Jordan product. Fix a smooth planar cutoff $\phi_L$ equal to $1$ on $B_{1.3L}$ and $0$ outside $B_{1.7L}$, a nonnegative smooth bump $\chi\in C_c^\infty((-1/2,1/2)^2)$ with $c_\chi\int\chi=c_\chi\int\chi^2=1$, and continuous-center translates $h(x)=\chi((x-z)/r)$ with edge normalization $a_e(r)=c_\chi r^{-2}\int_{\mathbb R^2}\bar h_e^2\,d^2z$ and $m_h(e)=\bar h_e/a_e(r)$. Given a shell truncation $m_*=\lfloor\alpha L\rfloor$ and any finite progression of dyadic scales $r_1>\cdots>r_N$ in the annulus $\mathcal A_L=B_{2L}\setminus B_L$ with collar clearance, define the single-scale annulus operator $U_r(f)$, projected operator $P_r(f)=J^3(f)-U_r(f)$, and averaged annulus operator $V_L$ by
\begin{equation}\label{eq:1.15}
 V_L=\frac1N\sum_{j=1}^N U_{r_j}(d\phi_L),\qquad
 U_r(f)=\int_{\mathbb R^2} T_h^{1,<}\circ J^2(m_h f)\,\frac{c_\chi\,d^2z}{r^2}.
\end{equation}
For any positive observable $W$ supported outside $B_{4L}$, form the positive $SU(2)$-invariant inner functional $\nu(B)=\mathcal N^{-1}\int_{SU(2)}\omega(W\alpha_g(B))\,dg$ (with the convention $\nu\equiv 0$ if $\mathcal N=0$) under either of two alternative exterior tail-controlling normalizers: the single-weight normalizer $\mathcal N\ge\omega(W)+e^{-c_*L}\|W\|$ (for general exterior observables), or, for disjoint commuting products $W=N_m H_m$ supported outside $B_{4L}$ with $N_m$ near and $H_m$ far as in Proposition~\ref{prop:4.10} (cf.~\eqref{eq:3.10}), the multi-factor shell normalizer
\begin{equation}\label{eq:1.27}
 \mathcal N=\omega(W)+\sum_{m\ge\sigma L} e^{-c_2 m}\|N_m\|\,\omega(H_m),
\end{equation}
which need not satisfy the single-weight lower bound when $\omega(W)$ is exponentially small and supplies the relative bound~\eqref{eq:4.22} directly. We associate to $\nu$ the inner product $(X,Y)_\nu=\nu(X\circ Y)$ and seminorm $|X|_2=\nu(X^2)^{1/2}$.

\begin{maintheorem}[Non-Abelian multi-scale annulus orthogonality and uniform sparse decay]\label{thm:B}
Assume~\eqref{eq:1.1} and~\eqref{eq:1.12}. Let $\omega$ be any zero-field $\beta$-KMS state of the bulk dynamics (or any zero-field finite Gibbs state with the indicated boxes embedded). All constants below are uniform in the state, volume, center, and individual interactions subject to $\beta,h,R_0,\Delta,S_*,J_*$ and the fixed smooth test profiles.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Global $SU(2)$ invariance and thermal integration by parts.} Every infinite-volume zero-field $\beta$-KMS state is globally $SU(2)$-invariant ($\omega\circ\alpha_g=\omega$ for all $g\in SU(2)$) and satisfies~\eqref{eq:1.16}.
\item \textbf{State-independent annulus operators and cross-scale decay.} For any fixed finite set of positive scale ratios $r/L, s/L$ (and $R/L$) as $L\to\infty$, there exists a nonnegative sequence $(b_r)$ independent of the test family such that for normalized tests $f,g$ at scale $R=L$ supported on the interior region with the anchor conventions of Section~\ref{sec:wavelet} and dyadic scales $r\le s\le L$,
\begin{equation}\label{eq:1.19}
 |(P_r(f),U_s(g))_\nu|\le C(r/s+b_r^{1/4})+o_L(1),
 \qquad \sum_r b_r^2\le C
\end{equation}
(and for $R<L$, the same bound holds after rescaling each test by $R/L$ and integrating over centers $w\in B_{2L}$ against $d^2w/R^2$; Theorem~\ref{thm:3.13}). Consequently, for every $0<q<1$ there exist a finite dyadic scale progression $r_1>\cdots>r_N$ (with fixed scale ratios and geometric collar clearance determined by $m_0,m,N$ in Section~\ref{sec:annulus-sparse}), a shell cutoff constant $\alpha>0$, $L_0=L_0(q)$, $C_q<\infty$, and $c_1>0$---all independent of the state, volume, and exterior weight---such that whenever $L\ge L_0$ and $B_{4L}$ is embedded, the resulting self-adjoint operator $V_L$ in~\eqref{eq:1.15} is supported in $\mathcal A_L$ with $\|V_L\|\le C_q L^2$, and for every observable $A$ supported off $\mathcal A_L$ and every positive $W$ supported outside $B_{4L}$,
\begin{equation}\label{eq:1.17}
 \begin{aligned}
  |\omega(\delta_{\phi_L}^3 A)-\omega(V_L A)|&\le C_q e^{-c_1 L}\|A\|,\\
  \omega(W V_L^2)&\le q^2\omega(W)+C_q e^{-c_1 L}\|W\|.
 \end{aligned}
\end{equation}
The same bounds hold after averaging $V_L$ about axis $3$, with sharp $SU(2)$ rotational-averaging evaluation constant $35$ for general spin-$0\oplus 1\oplus 2$ operators, $8$ for the two-axis annulus operator $V_L$, and $3$ after axial averaging.
\item \textbf{Arbitrary-power one-center decay.} For every $p>0$ there exists $C_p<\infty$ such that for any $u\in\Gamma$, any $D\ge 1$ with $B_{D+1}(\pi u)$ embedded, and every observable $B$ supported outside $B_D(\pi u)$,
\begin{equation}\label{eq:1.21}
 |\omega(S_u^+ B)|\le C_p(1+D)^{-p}\|B\|,
\end{equation}
and the same holds with $S_u^+$ replaced by any local charged block $A$ supported in $B_{r_0}(\pi u)$ with $\|A\|\le M_0$ ($C_p$ additionally depending on $r_0,M_0$, independently of representation multiplicities).
\item \textbf{Uniform multi-center sparse product decay.} Fix $K_0<\infty$, $p>0$, $r_0\ge 0$, and $M_0<\infty$. Let $\mathcal X\subset\mathbb Z^2$ be any finite set of centers satisfying
\begin{equation}\label{eq:1.22}
 |x-y|_\infty\ge 20D\quad (x\ne y),\qquad
 \#(\mathcal X\cap B_m(z))\le K_0(1+m/D)\quad (\forall z\in\mathbb R^2,\ m\ge 0),
\end{equation}
with bulk buffers $B_{5D}(x)$ embedded (using periodic balls on tori). For any equal-time charged observables $A_x$ supported in $B_{r_0}(x)$ with $\|A_x\|\le M_0$, there exists $D_0=D_0(p,K_0,r_0,M_0)$ independent of $|\mathcal X|$ such that
\begin{equation}\label{eq:1.23}
 \left|\omega\!\left(\prod_{x\in\mathcal X} A_x\right)\right|\le D^{-p|\mathcal X|}
 \qquad (D\ge D_0).
\end{equation}
The same uniform sparse bound extends to arbitrary bounded finite-range two-body $G$-invariant models for $G=SU(N)$ ($N\ge 2$) and $G=SO(N)$ ($N\ge 3$) with a fixed finite list of finite-dimensional unitary site representations (Theorem~\ref{thm:4.16}), as well as to the clean-interior arbitrary-strength exterior and fixed-scale small-field regimes (Propositions~\ref{prop:4.14} and~\ref{prop:4.15}).
\end{enumerate}
\end{maintheorem}

On reflection-positive antiferromagnetic geometries~\cite{FILS1978}, the common exponential rate $c_\beta$ of Theorem~\ref{thm:A}(iii) upgrades immediately from individual correlation functions to a strict operator-norm mass gap on the entire rotationally charged transfer-matrix Hilbert space. Consider the uniform nearest-neighbor square-lattice quantum Heisenberg antiferromagnet ($h=1$, $b_e=b>0$, fixed finite spin $S\ge\tfrac12$)---or, more generally, a translation- and mirror-symmetric bipartite multilayer stack in which every crossing bond joins a site to its mirror image. Let $\vartheta(x_1,x_2,a)=(1-x_1,x_2,a)$ reflect across the hyperplane $x_1=\tfrac12$, let $\mathcal A_+$ be the algebra supported in $\{x_1\ge 1\}$, and let $\Theta$ be the antiunitary multiplicative reflection sending $S_u^a\mapsto -S_{\vartheta u}^a$ while preserving the imaginary-time ordering of local strings $F=\mathcal T\prod_i A_i(t_i)$. On an infinite-volume reflection-positive limit $\omega_{\mathrm{E}}$ obtained from even tori, define the sesquilinear form
\begin{equation}\label{eq:1.28}
 (F,G)_{\mathrm{RP}}=\omega_{\mathrm{E}}\!\left(\mathcal T\,\Theta(F)\,G\right),
\end{equation}
let $\mathcal H_{\mathrm{RP}}$ be the Hilbert space completion of the quotient by its null space, let $T$ be the one-step horizontal shift $[F]\mapsto[\tau F]$, and let $\Pi_0$ be the orthogonal projection onto the subspace of vectors invariant under global rotations.

\begin{maintheorem}[Charged spatial transfer-matrix mass gap and reflection-positivity boundary]\label{thm:C}
Under the preceding reflection-positive hypotheses, the form~\eqref{eq:1.28} is positive semidefinite, $T$ is a well-defined self-adjoint contraction on $\mathcal H_{\mathrm{RP}}$ commuting with global rotations and satisfying $T[1]=[1]$, and
\begin{equation}\label{eq:1.29}
 \left\|T\big|_{(1-\Pi_0)\mathcal H_{\mathrm{RP}}}\right\|\le e^{-c_\beta}<1,
\end{equation}
where $c_\beta>0$ is the universal exponential decay rate of Theorem~\ref{thm:A}. More generally, the same bound~\eqref{eq:1.29} holds for any thermodynamic limit from Theorem~\ref{thm:A} that is invariant under horizontal unit shifts $\tau$ and obeys reflection positivity for~\eqref{eq:1.28} with $\Theta\tau=\tau^{-1}\Theta$. Conversely, bipartiteness, translation invariance, and mirror symmetry alone do not imply positivity of~\eqref{eq:1.28}: on the translation-invariant bipartite square-lattice antiferromagnet with horizontal bonds of displacement $(3,0)$ and vertical nearest-neighbor bonds (all with $b_e=b>0$, spin $\tfrac12$), the local observable $F=S_{(1,0)}^3-S_{(3,0)}^3$ satisfies $\omega(\Theta(F)F)<0$ strictly uniformly on every sufficiently large torus with horizontal period divisible by $6$ and even vertical period, and in the thermodynamic limit.
\end{maintheorem}

\subsection{Proof architecture, extensions, and structural boundaries}\label{sec:architecture}

The proof is organized along a modular hierarchy designed to keep the core quantum argument transparent while cleanly separating specialized extensions and no-go boundaries (Figure~\ref{fig:architecture}):

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_architecture.pdf}
\caption{Overview of the two-stage proof architecture. \textbf{(a)} Non-Abelian multi-scale annulus orthogonality (Theorem~\ref{thm:B}, Sections~\ref{sec:ibp}--\ref{sec:annulus-sparse}): local rotations across dyadic wavelet scales $r_1,\ldots,r_N$ inside $\mathcal A_L=B_{2L}\setminus B_L$ exploit the non-Abelian commutator~\eqref{eq:1.26} (whose leading $\bar g_e\epsilon_{abc}J_e^c$ term vanishes for Abelian $U(1)$) and an exact continuous-center Plancherel square sum to yield state-independent annulus operators $V_L$ with arbitrarily small exterior-weighted second moment $\omega(W V_L^2)$; combined with the multi-factor shell estimates~\eqref{eq:4.21}--\eqref{eq:4.22}, this drives $|\mathcal X|$-independent sparse decay $D^{-p|\mathcal X|}$. \textbf{(b)} Continuous-time loop-to-single-slice dichotomy (Theorem~\ref{thm:A}, Section~\ref{sec:loops}): intersecting a dyadic family of $20D_*$-separated crossing boxes with $M$ deterministic time slices forces any long random loop either to execute short-arc multi-edge crossings suppressed by Mecke factorial deletion (Case~A) or to visit $\ge n_0/(4M)$ separated boxes on one common slice $\tau_k$, controlled by the sparse bound at a single frozen scale $D_*$ (Case~B).}
\label{fig:architecture}
\end{figure}

\begin{itemize}
\item \textbf{Main Text (Sections~\ref{sec:ibp}--\ref{sec:mass-gap}):} Sections~\ref{sec:ibp}--\ref{sec:annulus-sparse} build the complete infinite-volume KMS non-Abelian annulus engine and prove Theorem~\ref{thm:B} (Section~\ref{sec:ibp}: real-time Lieb--Robinson~\cite{LiebRobinson1972,NachtergaeleSims2006} thermal integration by parts, global $SU(2)$ invariance, weighted moments, and projected planar tests; Section~\ref{sec:wavelet}: annulus replacement, cross-scale pairings, and the exact continuous-center Plancherel wavelet square sum; Section~\ref{sec:annulus-sparse}: state-independent pigeonhole averaging, sharp rotational constants $35$ and $8$, exterior-weighted spatial-tail induction, arbitrary-strength clustered exterior perturbations, and extension to general finite-dimensional $SU(N)/SO(N)$ models). Section~\ref{sec:loops} proves Theorem~\ref{thm:A} via the exact spin-$S$ random-loop representation, multivariate Poisson--Mecke deletion, finite-range dyadic box selection, the deterministic time-grid dichotomy, aligned-field limits, and multi-point charged forest bounds. Section~\ref{sec:mass-gap} proves Theorem~\ref{thm:C} and the period-three reflection-positivity counterexample, concluding with open problems.
\item \textbf{Appendix~\ref{app:single-slice} (Unclustered exterior on-site fields):} Supplies the specialized interaction-picture single-slice derivation needed by Proposition~\ref{prop:5.2} and Theorem~\ref{thm:A}(v), where arbitrary-strength exterior on-site fields sit outside $\bigcup_{u\in X} B_{5D}(\pi u)$ without requiring a clustering ball, together with the explicit stability threshold $\eta_*=e^{-D_*^2}$.
\item \textbf{Appendix~\ref{app:higher-rank} (Higher-rank quantum magnets and classical spherical ferromagnets):} Uses a compact nested-cutoff version of the annulus engine to establish unconditional positive-temperature exponential decay (matching Theorem~\ref{thm:A}(i), (iii), (iv), with color factor $q_c^{2K}$ in place of $2^{2K}$) for two-dimensional and multilayer quantum $SU(N)$ symmetric-power/dual-bipartite magnets, $SO(N)$ positive swap/double-bar vector models, and sign-compatible $SO(3)/SO(4)$ bilinear models (and label-preserving insertions for finite direct sums), and derives finite-range multilayer classical $O(N\ge 3)$ spherical ferromagnet spin--spin exponential decay as a commuting specialization coupled to an embedded-Ising inequality.
\item \textbf{Appendix~\ref{app:obstructions} (Structural obstructions and sharpness boundaries):} Proves four exact boundaries governing the methods of this paper: (i) for the ferromagnetic spin-$\tfrac12$ Heisenberg model on every finite connected simple graph, the coherent-state POVM log density has strictly positive infinite-range mixed Hessian $\partial_{\theta_x}\partial_{\theta_y}\Phi|_0=\tfrac12\langle x|e^{-t\Delta_G/2}|y\rangle>0$ for all distinct vertices $x\ne y$ at the all-north-pole configuration (blocking direct finite-range classicalization); (ii) exact product-basis sign-problem obstructions for $SU(N\ge 3)$ same-fundamental antiferromagnets and $SO(N\ge 5)$ vector bilinears (both signs, plus $\bigwedge^2\mathbb C^4$ of $SU(4)$); (iii) nonvanishing fixed-center half-plane dimer wavelet limits (for all $b\ne 0$) and optimality of the $\ell^2$ scale exponent for the explicit wavelet coefficients~\eqref{eq:3.48} in the uniform square-sum bound~\eqref{eq:3.49} (Theorem~\ref{thm:7.12}; no necessary summability exponent is asserted for arbitrary test-independent bounding sequences in~\eqref{eq:1.19}); and (iv) a four-spin boundary-bond obstruction to general KMS loop positivity.
\item \textbf{Appendix~\ref{app:scalar} (Loop-contact percolation and critical scalar coexistence):} Proves that loop-contact clusters in the homogeneous nearest-neighbor spin-$\tfrac12$ square-lattice Heisenberg ferromagnet or bipartite antiferromagnet percolate whenever $\beta b>4\log 2$ despite exponential individual-loop decay, and constructs an explicit translation-invariant, reflection-positive, $SU(2)$-invariant multi-body model whose loops have identically zero planar diameter yet whose scalar sector maps exactly to the two-dimensional Ising model---at $K=K_c$ the unique critical Ising law lifts to the periodic critical quantum limit with $n^{-1/4}$ scalar correlations and zero scalar spatial mass gap, whereas for $K_c<K\le(\log 63)/8$ distinct $SU(2)$-invariant $\beta$-KMS states coexist.
\end{itemize}

All proofs are completely analytical and self-contained; a companion deterministic Python verification suite in the accompanying code repository provides independent finite-volume, exact-rational, exact-integer-trace, and adversarial combinatorial cross-checks of the core algebraic identities, Haar constants, random-loop traces, dyadic box-selection constants, and structural counterexamples.

\section{Quantum integration by parts, rotation invariance, and current moments}\label{sec:ibp}

Every zero-field thermal equilibrium state of the finite-layer system below is invariant under global \(SU(2)\) rotations. Two exact integration-by-parts identities hold in each state. Their real-time filters admit exponentially localized, rotation-covariant expansions. We use these facts to bound all fixed moments of gradient currents and the second moment of non-gradient currents tested against a common planar field projected onto the bonds. The bounds allow a separated positive exterior weight with the normalization specified below.

\emph{Proof strategy.} We represent the finite-volume thermal filters $F(z)$ and $P(z)$ as real-time Fourier--Laplace integrals of the Heisenberg dynamics $\tau_t$, localize each integral to exponentially decaying shells via Lieb--Robinson bounds~\cite{LiebRobinson1972,NachtergaeleSims2006}, and pass both integration-by-parts identities directly to arbitrary infinite-volume $\beta$-KMS states. Combining these identities with a real single-axis logarithmic cutoff of vanishing Dirichlet energy and a double-commutator estimate yields global $SU(2)$ invariance and uniform weighted gradient-current moments, while the non-Abelian bond-current commutator~\eqref{eq:1.26} upgrades gradient control to second-moment bounds on projected non-gradient currents.

\subsection{Geometry and the two identities}

Use the projected distance and boxes
\begin{equation}\label{eq:2.1}
\Gamma=\mathbb Z^2\times\{1,\ldots,h\},\qquad
 \pi(x,j)=x,\qquad d(u,v)=|\pi u-\pi v|_\infty,\qquad
 B_s(z)=\{u:|\pi u-z|_\infty\le s\}.
\end{equation}
Here \(h<\infty\), \(B_s=B_s(0)\), and a planar box in a support condition includes every layer. Distances between sets are minima of the projected distances. Different sites in a column can have distance zero. A ball of radius \(s\) contains at most \(h(\lfloor 2s\rfloor+1)^2\) sites. These bounds require no connectivity assumption.

At each site take a finite-dimensional unitary representation of \(SU(2)\) with Hermitian generators \(S_u^a\), \(a=1,2,3\). Representations may be reducible. Operators at distinct sites commute. Use \(\epsilon_{123}=1\) for the alternating tensor and sum a repeated component index in expressions containing \(\epsilon\). Let \(E\) be an undirected bond set of maximum degree \(\Delta<\infty\), counting multiplicity. Fix an integer \(R_0\ge1\). Assume
\begin{equation}\label{eq:2.2}
\begin{gathered}
 [S_u^a,S_u^b]=i\epsilon_{abc}S_u^c,\qquad \|S_u^a\|\le s_0,\qquad
 e=\{u,v\}\in E\ \Longrightarrow\ d(u,v)\le R_0,\\
 H_e=H_e^*,\qquad \operatorname{supp}H_e\subset\{u,v\},\qquad
 \|H_e\|\le b,\qquad [S_u^a+S_v^a,H_e]=0 .
 \end{gathered}
\end{equation}
There is no external field. The interaction may vary from bond to bond, with no restriction on its sign. Constants may depend on \(h,\Delta,R_0,s_0,b\) and \(0<\beta<\infty\), as well as on indicated test bounds and fixed moment orders. Here \(s_0=S_*\) and \(b=J_*\) in the notation of \eqref{eq:1.12}. For \eqref{eq:1.4} an interaction norm bound \(3S_*^2\sup_e|b_e|\) suffices.

The local algebra \(\mathcal A_X\) is the full matrix algebra on a finite set \(X\), embedded into larger sets by tensoring with identities. The quasi-local algebra is the norm completion of their union. In a finite free volume \(V\) take \(H_V=\sum_{e\subset V}H_e\). The proofs also apply to periodic graphs satisfying \eqref{eq:2.2} with the projected torus distance, including bonds across the seam. Balls on a torus obey the same upper bound. We use one planar lift wherever boxes, affine functions and their buffers are required, taking the periods large enough for those boxes and the range of incident bonds. In free volumes we intersect neighborhoods with the volume. Missing sites can be treated as isolated sites for geometric estimates. The finite state is \(\omega(A)=\operatorname{Tr}(e^{-\beta H_V}A)/\operatorname{Tr}e^{-\beta H_V}\). In infinite volume \(\omega\) is any \(\beta\)-KMS state for the dynamics constructed below.

Choose one orientation \(e=(u,v)\) per bond. Write \(x=\pi u,\ y=\pi v,\ d_e=x-y\), using the short displacement on a large torus. For a real, finitely supported planar function \(g\), define
\begin{equation}\label{eq:2.3}
Q_g^a=\sum_u g(\pi u)S_u^a,\qquad
 \delta_g^a A=-i[Q_g^a,A],\qquad
 (dg)_e=g(x)-g(y),\qquad \bar g_e=\tfrac12(g(x)+g(y)).
\end{equation}
The Hermitian currents and their combinations with finitely supported real coefficients are
\begin{equation}\label{eq:2.4}
\begin{aligned}
 J_e^a&=-i\beta[S_u^a,H_e],& J^a(f)&=\sum_e f_eJ_e^a,\\
 Y_g^a&=\beta\delta_g^a H=i\beta[H,Q_g^a]=J^a(dg),&
 \|J_e^a\|&\le 2\beta s_0 b .
 \end{aligned}
\end{equation}
Only finitely many terms in the commutator with the formal infinite sum \(H\) are nonzero. The last current identity follows from \([S_v^a,H_e]=-[S_u^a,H_e]\). Reversing a bond changes the signs of both \(J_e^a\) and \((dg)_e\). Same-column bonds have zero gradient coefficient and still enter the dynamics.

Let \(\alpha_k\), \(k\in SU(2)\), be conjugation by the on-site representations on the support of a local observable, extended by continuity. Write \(R(k)\) for the ordinary three-dimensional rotation induced by \(k\), with the convention
\begin{equation}\label{eq:2.5}
\alpha_k(S_u^a)=\sum_c R_{ca}(k) S_u^c,\qquad
 \alpha_k(J_e^a)=\sum_c R_{ca}(k) J_e^c .
\end{equation}
To see these laws directly, use the fundamental group elements \(k_a(t)=\exp(-it\sigma_a/2)\), where \(\sigma_a\) are the Pauli matrices. On a finite support their action is conjugation by \(\exp(-it\sum_u S_u^a)\). Its derivative at zero, denoted \(\delta^a\), takes \(S_u^b\) to \(\epsilon_{abc}S_u^c\). Exponentiating this real skew matrix gives the coordinate rotation about axis \(a\). These one-parameter groups generate \(SU(2)\). Indeed the top row of \(k_3(s)k_2(t)k_3(v)\) is \((e^{-i(s+v)/2}\cos(t/2),-e^{-i(s-v)/2}\sin(t/2))\), which ranges over all complex unit rows, and the top row determines the matrix in \(SU(2)\). By \eqref{eq:2.2} each bond is fixed by these rotations, proving the second formula in \eqref{eq:2.5}. Every finite Gibbs state above is invariant by cyclicity of the matrix trace.

Let \(A\circ B=(AB+BA)/2\). With \(\operatorname{ad}H=[H,\cdot]\), the finite-volume filters are
\begin{equation}\label{eq:2.6}
\begin{gathered}
 z=\tfrac{\beta}{2}\operatorname{ad}H,\qquad
 F(u)=\frac{\tanh u}{u},\qquad
 P(u)=-\tfrac12\left(\coth u-\frac1u\right),\qquad F(0)=1,\quad P(0)=0,\\
 T_g^a=F(z)Y_g^a,\qquad Z_g^a=P(z)Y_g^a .
 \end{gathered}
\end{equation}
Norm integrals below define the same notation in both volumes.

\begin{theorem}[Quantum integration by parts]\label{thm:2.1}
In each state specified above \(T_g^a\) is Hermitian, \(Z_g^a\) is anti-Hermitian, and every observable \(A\) satisfies
\begin{equation}\label{eq:2.7}
\omega(T_g^a\circ A)=\omega(\delta_g^a A),\qquad
 \omega(Y_g^a\circ A)=\omega\bigl(\delta_g^a A+[Z_g^a,A]\bigr).
\end{equation}
Neither identity presupposes rotation invariance of the state.

\emph{Finite-volume proof.} Suppress \(g,a\), write \(Q=Q_g^a\), and diagonalize \(H\) with energies \(E_m\) and normalized Gibbs weights \(p_m\). For \(u=\beta(E_m-E_n)/2\), the \(mn\) entries of \(Y,T,Z\) are \(Q_{mn}\) times \(2iu,2i\tanh u,2iuP(u)\), respectively. The first two multipliers are imaginary and odd, the third imaginary and even. This proves the adjoint assertions. In the sums over \(m,n\) the coefficients of \(Q_{mn}A_{nm}\) in \(\omega(\delta_g^a A)\), \(\omega(T\circ A)\), \(\omega(Y\circ A)\), \(\omega([Z,A])\) are, in order,
\begin{equation}\label{eq:2.8}
-i(p_m-p_n),\qquad i\tanh u\,(p_m+p_n),\qquad
 iu(p_m+p_n),\qquad 2iuP(u)(p_m-p_n).
\end{equation}
The reversed product has weight \(p_n\) after interchanging \(m,n\). Now \((p_m-p_n)/(p_m+p_n)=-\tanh u\) and \((1-2uP(u))\tanh u=u\). These prove both equalities, including at \(u=0\) by continuity. We next construct the real-time filters and prove the infinite-volume assertion.

\end{theorem}
\subsection{Real-time propagation and spatial localization}

\begin{lemma}[Finite propagation estimate and dynamics]\label{lem:2.2}
Set \(\tau_t^V(A)=e^{itH_V}Ae^{-itH_V}\). For fixed \(\mu>0\) one can take \(v_\mu=4b(1+\Delta)e^{\mu R_0}\) in the Lieb--Robinson bound~\cite{LiebRobinson1972,NachtergaeleSims2006}
\begin{equation}\label{eq:2.9}
\|[\tau_t^V(A),B]\|
 \le 2\|A\|\|B\|\,|X|\exp\{-\mu d(X,D)+v_\mu|t|\},
 \qquad A\in\mathcal A_X,\quad B\in\mathcal A_D .
\end{equation}
Here \(X,D\) are nonempty finite site sets. On the infinite graph the free-volume evolutions converge locally in norm, uniformly on compact time intervals, to a strongly continuous automorphism group \(\tau_t\) satisfying the same bound.

\end{lemma}
\begin{proof}
Fix \(B\) and put \(C_B(X,t)=\sup_{\|A\|\le1,\ A\in\mathcal A_X}\|[\tau_t^V(A),B]\|\). Let \(K_X\) be the sum of the bonds meeting \(X\). Then \([H_V,A]=[K_X,A]\). Differentiating \(f(t)=[\tau_t^V(A),B]\) gives
\begin{equation}\label{eq:2.10}
f'(t)=i[\tau_t^V(K_X),f(t)]-i[\tau_t^V(A),[\tau_t^V(K_X),B]].
\end{equation}
Conjugation by the unitary solving \(U'=i\tau_t^V(K_X)U,\ U(0)=1\), removes the first term when differentiating \(U^* f U\). Integration, also for negative time, gives for \(\varepsilon=\pm1,\ t\ge0\)
\begin{equation}\label{eq:2.11}
C_B(X,\varepsilon t)
 \le 2\|B\|\mathbf 1_{X\cap D\ne\varnothing}
 +2\sum_{e\cap X\ne\varnothing}\|H_e\|
       \int_0^t C_B(e,\varepsilon s)\,ds .
\end{equation}
After \(j\ge1\) steps a term from the initial value requires bonds \(e_1,\ldots,e_j\) with \(e_1\) meeting \(X\), successive bonds intersecting and \(e_j\) meeting \(D\). There are at most \(|X|\Delta(2\Delta)^{j-1}\) choices, with the first-step bound \(|X|\Delta\). Each contributes at most \(2\|B\|(2bt)^j/j!\). The remainder after \(j\) substitutions has the same bound summed over chains without the last intersection condition, since \(C_B\le2\|B\|\). It tends to zero. A contributing chain has \(d(X,D)\le jR_0\), so its indicator is bounded by \(e^{-\mu d(X,D)+\mu jR_0}\). This also bounds the initial intersection indicator at \(j=0\). Summing the exponential series proves \eqref{eq:2.9}.

Let \(U\) be the radius-\(m\) neighborhood of \(X\) in \(V\). Differentiate \(\tau_{s-q}^V(\tau_q^U(A))\) and integrate to obtain
\begin{equation}\label{eq:2.12}
\tau_s^V(A)-\tau_s^U(A)
 = i\int_0^s\tau_{s-q}^V\bigl([H_V-H_U,\tau_q^U(A)]\bigr)\,dq .
\end{equation}
Only bonds crossing the boundary of \(U\) occur. There are at most \(\Delta |U|\le C|X|(1+m)^2\) of them and their distance from \(X\) is at least \(m-R_0\). Apply \eqref{eq:2.9} to the dynamics in \(U\) extended by the identity outside it. This gives
\begin{equation}\label{eq:2.13}
\|(\tau_s^V-\tau_s^U)A\|
 \le C\|A\|\,|X|^2(1+m)^2 |s|\,e^{-\mu m+v_\mu|s|}.
\end{equation}
The factor \(e^{\mu R_0}\) is included in \(C\). The argument uses the actual interface even if a neighborhood wraps around a torus or a free boundary removes some bonds.

Any two sufficiently large free volumes contain the same full radius-\(m\) neighborhood of a fixed \(X\). Comparing both to that neighborhood proves the Cauchy property as \(m\) increases. Isometry extends the limit to the norm completion, and uniform convergence on compact time intervals gives strong continuity. Products and adjoints pass to the limit. The group law follows by approximating \(\tau_s(A)\) in norm by a local observable in the composition \(\tau_t^V\tau_s^V(A)\), using isometry to bound the approximation error. In particular \(\tau_{-t}\) is the inverse. Both \eqref{eq:2.9} and \eqref{eq:2.13} pass to the limit. For local \(A\), all bonds in \([H,A]\) are present eventually, so the integrated finite-volume equation gives
\begin{equation}\label{eq:2.14}
\tau_s(A)-A=i\int_0^s\tau_q([H,A])\,dq,\qquad
 \left.\frac{d}{ds}\tau_s(A)\right|_{s=0}=i[H,A].
\end{equation}
Every induced Hamiltonian is invariant under global rotations. Thus every evolution used here, including the limit, commutes with \(\alpha_k\).
\end{proof}

\begin{lemma}[Real-time kernels]\label{lem:2.3}
For \(t>0\) let
\begin{equation}\label{eq:2.15}
\begin{aligned}
 C_t(A)&=\tfrac12(\tau_{\beta t/2}(A)+\tau_{-\beta t/2}(A)),&
 S_t(A)&=\tfrac1{2i}(\tau_{\beta t/2}(A)-\tau_{-\beta t/2}(A)),\\
 K_F(t)&=\frac2\pi\log\coth\frac{\pi t}{4},&
 K_P(t)&=\frac1{e^{\pi t}-1}.
 \end{aligned}
\end{equation}
For any local \(A\) the following norm integrals exist, with the indicated finite-volume multipliers,
\begin{equation}\label{eq:2.16}
\mathcal F(A)=\int_0^\infty K_F(t) C_t(A)\,dt=F(z)A,\qquad
 \mathcal P(A)=-\int_0^\infty K_P(t) S_t(A)\,dt=P(z)A .
\end{equation}
In infinite volume the integrals define the right sides. We take \(T_g^a=\mathcal F(Y_g^a)\), \(Z_g^a=\mathcal P(Y_g^a)\).

\end{lemma}
\begin{proof}
For real \(u\ne0\), expand \(\cosh(ux)\) on \(0\le x\le1\) in cosines. Its constant coefficient is \(\sinh u/u\). Integrating against \(2\cos(\pi j x)\) gives \(2(-1)^j u\sinh u/(u^2+\pi^2j^2)\) for \(j\ge1\). The series converges uniformly by absolute summability. It equals the given function because their continuous difference is orthogonal to every polynomial in \(\cos(\pi x)\), a dense family by polynomial approximation on \([-1,1]\). Evaluate at \(x=1\) and divide by \(\sinh u\). This gives \(\coth u=1/u+2\sum_{j\ge1}u/(u^2+\pi^2j^2)\). In \(2\coth(2u)-\coth u=\tanh u\) the even indices cancel. Thus, with \(a_j=\pi(j+1/2)\),
\begin{equation}\label{eq:2.17}
F(u)=\sum_{j\ge0}\frac{2}{u^2+a_j^2},\qquad
 P(u)=-\sum_{j\ge1}\frac{u}{u^2+\pi^2j^2}.
\end{equation}
Both extend continuously to zero. The Laplace integrals of \(\cos(tu)\) and \(\sin(tu)\) with weight \(e^{-at}\) equal \(a/(a^2+u^2)\) and \(u/(a^2+u^2)\), respectively, by integrating \(e^{(-a+iu)t}\). The kernel sums are
\begin{equation}\label{eq:2.18}
K_F(t)=\sum_{j\ge0}\frac{2e^{-a_jt}}{a_j},\qquad
 K_P(t)=\sum_{j\ge1}e^{-\pi jt}.
\end{equation}
For the first equality use \(\sum_{j\ge0}q^{2j+1}/(2j+1)=\frac12\log((1+q)/(1-q))\) at \(q=e^{-\pi t/2}\). The second is a geometric series. As \(t\downarrow0\),
\begin{equation}\label{eq:2.19}
K_F(t)=\tfrac2\pi\log\frac4{\pi t}+O(t^2),\qquad
 K_P(t)=\frac1{\pi t}-\tfrac12+O(t).
\end{equation}
Both decay exponentially for \(t\ge1\). The bounds \(|\cos(tu)|\le1\) and \(|\sin(tu)|\le t|u|\) justify the scalar integrations term by term. In particular,
\begin{equation}\label{eq:2.20}
\int_0^\infty tK_P(t)\,dt=\sum_{j\ge1}\frac1{\pi^2j^2}
 =\lim_{u\to0}\frac{\coth u-1/u}{2u}=\tfrac16,\qquad
 \int_T^\infty K_P(t)\,dt=-\tfrac1\pi\log(1-e^{-\pi T})\quad(T>0).
\end{equation}
The limit uses the Taylor series of \(\sinh\) and \(\cosh\).

For an operator, \eqref{eq:2.14} integrated from \(-\beta t/2\) to \(\beta t/2\) yields
\begin{equation}\label{eq:2.21}
\|C_t(A)\|\le\|A\|,\qquad
 \|S_t(A)\|\le\min\{\|A\|,\tfrac{\beta t}{2}\|[H,A]\|\}.
\end{equation}
For \(A=J_e^a\), at most \(2\Delta\) bonds meet its support, giving \(\|[H,A]\|\le4\Delta b\|A\|\) for every induced evolution as well. Thus the factor \(O(t)\) cancels the entire \(O(1/t)\) singularity in norm. For any fixed local \(A\) the commutator norm is finite. This proves norm convergence. Applying the scalar formulas entrywise in an energy basis proves the finite-volume equalities. For Hermitian \(A\), \(C_t(A)^*=C_t(A)\) and \(S_t(A)^*=-S_t(A)\), giving the adjoint assertions in both volumes.
\end{proof}

\begin{proposition}[Exponential spatial decomposition]\label{prop:2.4}
For \(\mathcal K=\mathcal F\) or \(\mathcal P\) there are terms \(K_{e,m}^a\), \(m\ge0\), such that
\begin{equation}\label{eq:2.22}
\begin{gathered}
 \mathcal K(J_e^a)=\sum_{m\ge0}K_{e,m}^a,\qquad
 \operatorname{supp} K_{e,m}^a\subset N_m(e)=\{w:d(w,\{u,v\})\le m\},\\
 \|K_{e,m}^a\|\le C e^{-cm},\qquad
 \alpha_k(K_{e,m}^a)=\sum_b R_{ba}(k)K_{e,m}^b .
 \end{gathered}
\end{equation}
In particular each component is fixed by rotations around its own axis. The constants are independent of the bond, the volume, the allowed couplings and the state.

\end{proposition}
\begin{proof}
Define \(\mathcal K_{e,\le m}\) by \eqref{eq:2.16} with the induced Hamiltonian on \(N_m(e)\). For the two signs of time, \eqref{eq:2.13} gives
\begin{equation}\label{eq:2.23}
\|(\tau_{\pm\beta t/2}-\tau_{\pm\beta t/2}^{N_m(e)})J_e^a\|
 \le C(1+m)^2 t\,e^{-\mu m+v_\mu\beta t/2}.
\end{equation}
This bounds the difference of either pair of cosine or sine operators by the triangle inequality. No commutation between Hamiltonians is needed. Choose \(\xi>0\) with \(v_\mu\beta\xi/2\le\mu/2\). On \(0<t\le\xi m\) the error after integration is bounded by
\begin{equation}\label{eq:2.24}
C(1+m)^2e^{-\mu m/2}\int_0^\infty t(K_F(t)+K_P(t))\,dt .
\end{equation}
The integral is finite by \eqref{eq:2.19}--\eqref{eq:2.20} and the exponential tails. In particular it is the time factor in the \emph{difference} \eqref{eq:2.23} that preserves exponential accuracy for the sine filter. For \(t\ge\xi m\) and \(\xi m\ge1\), bound the difference by \(2\|J_e^a\|\) and use the exponential kernel tails. For the finitely many smaller \(m\), \eqref{eq:2.21} bounds both full integrals uniformly. Decreasing \(c>0\) to absorb the polynomial gives
\begin{equation}\label{eq:2.25}
\|(\mathcal K-\mathcal K_{e,\le m})(J_e^a)\|\le C e^{-cm}.
\end{equation}
Take \(K_{e,0}^a=\mathcal K_{e,\le0}(J_e^a)\) and for \(m\ge1\) subtract the radius-\((m-1)\) approximation from the radius-\(m\) approximation. Telescoping and \eqref{eq:2.25} prove the expansion and bound. Each induced evolution commutes with every global rotation, hence so do the integrals as maps. Applying \eqref{eq:2.5} before subtraction proves covariance at each radius. Once a finite neighborhood is the whole volume the subsequent differences vanish. In infinite volume the series converges absolutely in norm.
\end{proof}

\subsection{Detailed balance and global rotation invariance}

\emph{Infinite-volume proof of Theorem~\ref{thm:2.1}.} As in the finite-volume proof, abbreviate \(Q_g^a,Y_g^a,T_g^a,Z_g^a\) to \(Q,Y,T,Z\). The Kubo--Martin--Schwinger (KMS) condition at inverse temperature \(\beta\) means that for any \(B,A\) there is a bounded continuous function on \(0\le\operatorname{Im}z\le\beta\), holomorphic in the interior, with lower and upper boundary values \(\omega(B\tau_t(A))\) and \(\omega(\tau_t(A)B)\), respectively. Taking \(B=1\) gives equal boundary values. Repeating the strip periodically gives a bounded entire function, since the integrals along shared edges cancel in Morera's theorem. Liouville's theorem proves \(\omega\circ\tau_t=\omega\).

For clarity, the GNS Hilbert space is the completion of the algebra modulo the null space of \(\omega(A^*A)\), with inner product \(\langle B\Omega,A\Omega\rangle=\omega(B^*A)\) linear in its second variable. Here \(\Omega\) is the class of \(1\), and left multiplication is bounded by the operator norm since \(B^*A^*AB\le\|A\|^2B^*B\). Stationarity makes \(A\Omega\mapsto\tau_t(A)\Omega\) an isometry with inverse at \(-t\). Strong continuity follows first on these vectors and then by density. Denote this unitary group by \(e^{it\mathcal L}\), with self-adjoint generator \(\mathcal L\) and spectral resolution \(E_{\mathcal L}\). For Hermitian \(A,B\) set
\begin{equation}\label{eq:2.26}
d\mu_{B,A}(\lambda)=
 \langle B\Omega,E_{\mathcal L}(d\lambda) A\Omega\rangle,\qquad
 \omega(B\tau_t(A))=\int e^{it\lambda}\,d\mu_{B,A}(\lambda).
\end{equation}
The measures have finite total variation by Cauchy--Schwarz on disjoint spectral projections. The upper strip boundary is \(\omega(A\tau_{-t}(B))\) by stationarity. It has the reflected measure \(d\mu_{A,B}(-\lambda)\), where reflection means pushforward by \(\lambda\mapsto-\lambda\).

To compare the measures, choose \(\psi\in C_c^\infty(\mathbb R)\) and put \(h(z)=(2\pi)^{-1}\int e^{-iz\lambda}\psi(\lambda)\,d\lambda\). Repeated integration by parts gives rapid decay in \(\operatorname{Re}z\) uniformly on bounded imaginary intervals. Multiply the KMS function by \(h(z-i\beta)\) and integrate around a rectangle crossing the strip, taking the horizontal edges to the boundaries by continuity. The vertical integrals tend to zero as the rectangle widens. On the lower edge \(h(t-i\beta)\) has Fourier transform \(e^{-\beta\lambda}\psi(\lambda)\) with the positive sign in the transform. On the upper edge the factor is \(h(t)\). Fourier inversion and Fubini therefore give
\begin{equation}\label{eq:2.27}
\int\psi(\lambda)\,d\mu_{A,B}(-\lambda)
 =\int \psi(\lambda)e^{-\beta\lambda}\,d\mu_{B,A}(\lambda),\qquad
 d\mu_{A,Q}(-\lambda)=e^{-\beta\lambda}d\mu_{Q,A}(\lambda) .
\end{equation}
For the second identity take \(B=Q=Q_g^a\). Equality on compact sets gives equality of measures on the line, since the reflected measure has finite variation and bounds the variation of the weighted measure on every compact interval.

Put \(U=\beta\mathcal L/2\), \(u=\beta\lambda/2\), \(w=e^{-2u}\). By \eqref{eq:2.14}, \(Q\Omega\in\operatorname{Dom}\mathcal L\) and
\begin{equation}\label{eq:2.28}
Y\Omega=2iUQ\Omega,\qquad
 T\Omega=2i\tanh(U)Q\Omega,\qquad
 Z\Omega=2iU P(U)Q\Omega .
\end{equation}
Indeed \(C_t(Y)\Omega=\cos(tU)Y\Omega\) and \(S_t(Y)\Omega=\sin(tU)Y\Omega\). The spectral theorem applies first on a compact time interval away from zero. The cosine multipliers are bounded by \(\int_0^\infty K_F(t)\,dt\). For the sine multipliers, at each fixed \(u\) the absolute integral over any time interval is bounded by \(\int_0^\infty K_P(t)\min(1,t|u|)\,dt\le |u|/6\) by \eqref{eq:2.20}. Since \(Y\) is local, \eqref{eq:2.14} also gives \(Y\Omega\in\operatorname{Dom}U\). Dominated convergence in the spectral norm now gives \eqref{eq:2.28}. The functions \(P\) and \(F\) themselves are bounded on the real line by \eqref{eq:2.6}.

Take \(A=A^*\). For a vector \(M\Omega=m(U)Q\Omega\) with \(M^*=\sigma M,\ \sigma=\pm1\), the integrands of \(\omega(MA)\) and \(\omega(AM)\) against \(d\mu_{Q,A}\) are \(\sigma\overline{m(u)}\) and \(w m(-u)\), respectively. The first follows by moving \(M^*\) to the first vector and the second by reflection in \eqref{eq:2.27}. Factors linear in \(|\lambda|\) are integrable by
\(\int|\lambda|\,d|\mu_{Q,A}|\le\|\mathcal L Q\Omega\|\|A\Omega\|\), obtained by Cauchy--Schwarz on spectral partitions. The reflected measure obeys the same bound since \(\mu_{A,Q}=\overline{\mu_{Q,A}}\). Thus the corresponding integrands are
\begin{equation}\label{eq:2.29}
\begin{array}{c|c}
 \text{expectation} & \text{integrand against }d\mu_{Q,A}\\ \hline
 \omega(\delta_g^a A)&-i(1-w)\\
 \omega(T\circ A)&-i\tanh u\,(1+w)\\
 \omega(Y\circ A)&-iu(1+w)\\
 \omega([Z,A])&2iuP(u)(1-w)
 \end{array}
\end{equation}
In the last row \(\sigma=-1\) and \(uP(u)\) is even. The identities \((1+w)\tanh u=1-w\) and \(1-2uP(u)=u\coth u\) give \eqref{eq:2.7} directly, taking the continuous values at zero. Decomposing an arbitrary \(A\) into its Hermitian real and imaginary parts completes the proof. 

\begin{theorem}[Global \(SU(2)\) invariance]\label{thm:2.5}
For the above dynamics every infinite-volume \(\beta\)-KMS state satisfies \(\omega\circ\alpha_k=\omega\) for all \(k\in SU(2)\). For any finitely supported real \(g\), \(Q=Q_g^a\), and any \(A\), the Mermin--Wagner estimate (MW) is
\begin{equation}\label{eq:2.30}
|\omega(-i[Q,A])|^2
 \le 4s_0^2\beta b\,\|A\|^2
       \sum_{e=(u,v)}|g(\pi u)-g(\pi v)|^2 .
\end{equation}

\end{theorem}
\begin{proof}
For \(T=T_g^a\), let \(\mu=\mu_{Q,Q}\ge0\). The spectral formulas imply
\begin{equation}\label{eq:2.31}
\begin{aligned}
 \omega(T^2)
 &=4\int\tanh^2 u\,d\mu
 \le4\int u\tanh u\,d\mu
 =4\int u\,d\mu\\
 &=\beta\,\omega([Q,[H,Q]])=\omega(\delta_g^a Y_g^a).
 \end{aligned}
\end{equation}
For the inequality, \(u\) and \(\tanh u\) have the same sign and \(|\tanh u|\le|u|\). For the next equality, the positive and reflected negative frequencies contribute \(u(1+w)\tanh u=u(1-w)\) at each \(\lambda>0\), and the atom at zero contributes zero. Finally \([H,Q]\Omega=\mathcal LQ\Omega\), so \(\omega(Q[H,Q])=\int\lambda\,d\mu\) is real. Anti-Hermiticity of \([H,Q]\) gives \(\omega([H,Q]Q)=-\int\lambda\,d\mu\), proving the double commutator formula.

On a bond \([H_e,Q]=(dg)_e[H_e,S_u^a]\). The total \(S_u^a+S_v^a\) commutes with both entries in the last commutator. Consequently
\begin{equation}\label{eq:2.32}
[Q,[H_e,Q]]=(dg)_e^2[S_u^a,[H_e,S_u^a]],\qquad
 \|[S_u^a,[H_e,S_u^a]]\|\le4s_0^2 b .
\end{equation}
By \eqref{eq:2.7} and state Cauchy--Schwarz, each of \(|\omega(TA)|,|\omega(AT)|\) is at most \(\omega(T^2)^{1/2}\|A\|\), even for non-Hermitian \(A\). Combining these facts proves \eqref{eq:2.30}.

Fix a local \(A\) and an integer \(r_0\ge2R_0+2\) with \(\operatorname{supp}A\subset B_{r_0}\). For \(R>2r_0\) put \(\rho=|x|_\infty\) and take
\begin{equation}\label{eq:2.33}
g_R(x)=
 \begin{cases}
 1 & \rho\le r_0,\\
 \log(R/\rho)/\log(R/r_0)&r_0<\rho<R,\\
 0&\rho\ge R .
 \end{cases}
\end{equation}
Assign each bond to its smaller endpoint radius \(j\). Only \(r_0-R_0\le j<R\) can contribute. There are at most \(8h\Delta j\) such bonds at any \(j\ge1\), since the planar shell has \(8j\) points. The radii differ by at most \(R_0\). Integrating the absolute radial slope on the nonconstant part yields \(|(dg_R)_e|\le R_0/(j\log(R/r_0))\). Hence
\begin{equation}\label{eq:2.34}
\sum_e |(dg_R)_e|^2
 \le \frac{C}{\log^2(R/r_0)}
       \sum_{r_0-R_0\le j<R}\frac1j
 \le \frac{C'}{\log(R/r_0)}\longrightarrow0 .
\end{equation}
On \(A\) the derivation is exactly \(\delta^a\) for every \(R\). Thus \(\omega(\delta^a A)=0\). The rotated observable about axis \(a\) has the same support, so its expectation has derivative zero at every angle. Integrating gives invariance about each axis. The generation property proved after \eqref{eq:2.5} and norm density of local observables extend the invariance to the full group and algebra. This proves invariance for the original state individually.
\end{proof}

\subsection{A positive functional on the inner region}

Fix a large \(L\), a constant \(0<\sigma\le1/16\), and \(\ell=\lfloor\sigma L\rfloor\). Assume \(R_0\le L/100\). Use the sum of shells through \(\ell\) on every source bond, with notation
\begin{equation}\label{eq:2.35}
T_{g,\ell}^a=\sum_e (dg)_e\mathcal F_{e,\le\ell}(J_e^a),\qquad
 Z_{g,\ell}^a=\sum_e (dg)_e\mathcal P_{e,\le\ell}(J_e^a),\qquad
 \|dg\|_1=\sum_e |(dg)_e| .
\end{equation}
If \(g\) is supported in \(B_{3L}\), all source bonds, including their two endpoints, are in \(B_{3L+R_0}\), and \textbf{all truncated operators lie in \(B_{3L+R_0+\ell}\subset B_{4L}\)}. In the applications with source functions supported in \(B_{11L/4}\) they even lie in \(B_{3L}\). We require the indicated boxes and their local coordinate buffers to fit in the chosen geometry. Long shells in the exact identities have no such support restriction.

Let \(0\ne W\ge0\) belong to the algebra of the complement of \(B_{4L}\), with the norm closure allowed. Let \(dk\) be probability Haar measure on \(SU(2)\). Equivalently this is normalized surface measure on the unit three-sphere of top rows, since left and right multiplication act by real orthogonal transformations in these coordinates. With \(c\) as in \eqref{eq:2.25} choose \(0<c_*<c\sigma\). Constants for the weighted estimates may depend on the fixed \(\sigma,c_*\). Define
\begin{equation}\label{eq:2.36}
W_0=\int\alpha_k(W)\,dk,\qquad
 D_W=\omega(W)+e^{-c_*L}\|W\|,\qquad
 \nu(A)=\frac{\omega(W_0A)}{D_W},\qquad A\in\mathcal A_{B_{4L}} .
\end{equation}
The rotation action is norm continuous on every observable by uniform approximation with local observables. Thus the average exists, is positive, has norm at most \(\|W\|\), and is still exterior. In particular \(W_0\) commutes with every truncated inner operator and every product of them.

\begin{proposition}[Weighted identities and Jordan products]\label{prop:2.6}
The functional \(\nu\) is positive, invariant and of mass at most one on \(\mathcal A_{B_{4L}}\). If \(g\) is supported in \(B_{3L}\), \(A\in\mathcal A_{B_{4L}}\) and \(\kappa=c\sigma-c_*>0\), then
\begin{equation}\label{eq:2.37}
\begin{aligned}
 \nu(T_{g,\ell}^a\circ A)&=\nu(\delta_g^a A)+E_T(g,A),\\
 \nu(Y_g^a\circ A)&=\nu(\delta_g^a A+[Z_{g,\ell}^a,A])+E_Y(g,A),\\
 |E_T(g,A)|+|E_Y(g,A)|&\le C e^{-\kappa L}\|dg\|_1\|A\|.
 \end{aligned}
\end{equation}
For Hermitian inner observables set
\begin{equation}\label{eq:2.38}
(X,B)=\nu(X\circ B)=\operatorname{Re}\nu(XB),\qquad
 |X|_2=\nu(X^2)^{1/2}.
\end{equation}
This is a real positive semidefinite pairing. With \(T=T_{g,\ell}^a\), one has
\begin{equation}\label{eq:2.39}
(T\circ X,B)=\nu(\delta_g^a(X\circ B))
       +\tfrac14\nu([X,[T,B]])+E_T(g,X\circ B).
\end{equation}
The corresponding unweighted formula with the full \(T_g^a\) and \(\omega\) has zero error.

\end{proposition}
\begin{proof}
For every inner \(A\),
\begin{equation}\label{eq:2.40}
D_W\nu(A^*A)=
 \omega\bigl((AW_0^{1/2})^*(AW_0^{1/2})\bigr)\ge0.
\end{equation}
Invariance of \(\omega\) implies \(\omega(W_0)=\omega(W)\) and \(\nu\circ\alpha_k=\nu\), whence \(\nu(1)\le1\). Differentiation gives \(\nu(\delta^a A)=0\) for every inner \(A\). Positivity gives \(|\nu(A^*B)|^2\le\nu(A^*A)\nu(B^*B)\) by applying it to \((A+tB)^*(A+tB)\) for complex \(t\). In particular \(|\nu(A)|\le\|A\|\) and \eqref{eq:2.38} obeys Cauchy--Schwarz and the seminorm triangle inequality.

Apply \eqref{eq:2.7} to \(W_0A\). The derivation annihilates \(W_0\) by support. Move just the truncated terms and \(Y_g^a\) past \(W_0\). With \(\Delta T=T_g^a-T_{g,\ell}^a\), \(\Delta Z=Z_g^a-Z_{g,\ell}^a\), the errors are
\begin{equation}\label{eq:2.41}
E_T=-D_W^{-1}\omega(\Delta T\circ(W_0 A)),\qquad
 E_Y=D_W^{-1}\omega([\Delta Z,W_0 A]).
\end{equation}
By \eqref{eq:2.25} the sum of the tail norms is at most \(C e^{-c\ell}\|dg\|_1\). The ratio \(\|W_0\|/D_W\le e^{c_*L}\) proves \eqref{eq:2.37}, absorbing the rounding of \(\ell\) into \(C\). This estimates the long tails in the original state, with no positivity assertion concerning an extension of \(\nu\) outside its domain.

Direct multiplication gives the Jordan associator
\begin{equation}\label{eq:2.42}
\begin{aligned}
 (T\circ X)\circ B-T\circ(X\circ B)
 &=\tfrac14(XTB+BTX-TBX-XBT)\\
 &=\tfrac14[X,[T,B]] .
 \end{aligned}
\end{equation}
Apply the first equality of \eqref{eq:2.37} to \(X\circ B\) to obtain \eqref{eq:2.39}. The same calculation with \eqref{eq:2.7} proves the exact version. One further ordering identity for Hermitian \(X,M,B\) follows by expanding \(M\circ B\) inside \(\operatorname{Re}\nu(X(M\circ B))\),
\begin{equation}\label{eq:2.43}
(X,M\circ B)=\operatorname{Re}\nu(XMB)
              +\tfrac12\operatorname{Re}\nu(X[B,M]).
\end{equation}
Only the first term is directly bounded by \(|X|_2\|M\||B|_2\) via Cauchy--Schwarz.
\end{proof}

If a second, shorter truncation at \(m<\ell\) is made after \eqref{eq:2.36}, the norm of the change in each filtered sum is at most \(C e^{-cm}\|dg\|_1\) by \eqref{eq:2.22}. Both versions are inner operators. In any fixed product, telescoping multiplies this error only by the norms of the other factors, using \(\|\nu\|\le1\). There is no second factor \(e^{c_*L}\).

\begin{lemma}[Recovering the exterior weight]\label{lem:2.7}
For a Hermitian inner vector component \(V^a\) transforming as in \eqref{eq:2.5},
\begin{equation}\label{eq:2.44}
\omega(W(V^a)^2)\le 3\,\omega(W_0(V^a)^2)=3D_W\nu((V^a)^2).
\end{equation}
More generally the factor \(3\) can be replaced by \(35\) for a Hermitian inner \(V\) whose orbit is a linear combination of scalar, vector and symmetric traceless rank-two tensor components.

\end{lemma}
\begin{proof}
Invariance and the change \(k\mapsto k^{-1}\) give
\(\int\omega(W\alpha_k(V)^2)\,dk=\omega(W_0 V^2)\).
For the vector case the orbit is a linear combination of the three functions \(R_{ba}(k)\) with fixed \(a\). These span a left-translation invariant space of dimension at most three. In the general case take the space of all matrix entries of the three indicated actions. Its dimension is at most \(1^2+3^2+5^2=35\), since a symmetric traceless three-by-three matrix has five independent entries. This space too is invariant under left translation by the representation law.

For either space let \(\varphi_1,\ldots,\varphi_m\) be an orthonormal basis in Haar \(L^2\). Then \(\sum_j|\varphi_j(k)|^2\) is constant, because left translation changes the orthonormal basis by a unitary matrix. Its integral is \(m\). Expand \(\alpha_k(V)W^{1/2}\Omega=\sum_j\varphi_j(k)\xi_j\) in the state Hilbert space. Cauchy--Schwarz at the identity bounds the squared norm there by \(m\sum_j\|\xi_j\|^2\), which equals \(m\) times the Haar integral of the squared norm. Commutation with \(W^{1/2}\) identifies the squared norm at \(k\) with \(\omega(W\alpha_k(V)^2)\). This proves both claims. Invariance gives the equality after integration, so one must retain a comparison factor when estimating a particular component.

For completeness, an arbitrary common Hermitian inner candidate \(U_0\) can instead be projected by
\begin{equation}\label{eq:2.45}
V=3\int R_{33}(k)\alpha_k(U_0)\,dk,\qquad
 \omega(WV^2)\le3\,\omega(W_0 U_0^2).
\end{equation}
Indeed \(\int R_{33}^2\,dk=1/3\) since the three coordinates of a uniform unit vector have equal second moments. Integral Cauchy--Schwarz on \(\alpha_k(U_0)W^{1/2}\Omega\) proves the bound. If \(\omega(U_0 A)\) approximates \(\omega(\delta_g^3 A)\) within \(\varepsilon\|A\|\) on a rotation-stable set of tests, apply that estimate to \(\alpha_{k^{-1}}(A)\). Invariance gives the rotated target \(\sum_b R_{b3}(k)\omega(\delta_g^b A)\). The identity \(3\int R_{33}R_{b3}\,dk=\mathbf1_{b=3}\) follows from the same symmetry, with cross terms zero by half turns. Hence \(V\) preserves the target within \(\sqrt3\,\varepsilon\|A\|\) by Cauchy--Schwarz. This construction is independent of \(W\).
\end{proof}

\subsection{Counting local sums and bounding moments}

\begin{lemma}[Counting rule]\label{lem:2.8}
Consider \(k\) finite-index sums of the form
\begin{equation}\label{eq:2.46}
A_j=\sum_{p\in I_j} c_{j,p}\sum_{m\ge0} A_{j,p,m},\qquad
 |c_{j,p}|\le a_j,\quad
 \|A_{j,p,m}\|\le C e^{-cm},\quad
 \operatorname{supp}A_{j,p,m}\subset B_{R_0+m}(z_p).
\end{equation}
Each index set \(I_j\) is finite, and each \(p\in I_j\) is a site or bond with anchor \(z_p\) its projection or the projection of its first endpoint, with uniformly bounded multiplicities per anchor. A truncation may set any shells to zero. For any fixed bracketing by commutators using each sum once,
\begin{equation}\label{eq:2.47}
\|\mathcal C(A_1,\ldots,A_k)\|
 \le C_k\min_j |I_j|\prod_{j=1}^k a_j .
\end{equation}
For \(k=1\) the expression is just \(A_1\). If every term of \(A_j\) is invariant under rotations about \(a\), replacing \(A_j\) by \(\delta_g^a A_j\) adds a factor bounded by \(C_k\operatorname{Lip}g\), where the Lipschitz constant uses the projected sup distance.

\end{lemma}
\begin{proof}
Because each \(I_j\) is finite and each inner shell series converges absolutely in norm, \(\mathcal C(A_1,\ldots,A_k)\) expands into the absolutely norm-convergent sum over \(m_1,\ldots,m_k\ge0\) and \(p_j\in I_j\). Fix the shell radii \(m_1,\ldots,m_k\). A nonzero term requires the intersection graph of its supporting balls to be connected. This follows by induction on the bracketing, since a commutator is supported in the union of its two supports and vanishes for disjoint supports. Start with a sum minimizing \(|I_j|\). Every other anchor is within distance \(2kR_0+2\sum_jm_j\) of the chosen anchor along a path of intersecting balls. The number of possible anchors with multiplicities is at most \(C_k(1+\sum_j m_j)^2\) for each remaining sum. The commutator norm is bounded by \(2^{k-1}\) times the product of the term norms. The total bound at these radii is therefore
\begin{equation}\label{eq:2.48}
C_k\min_j |I_j|\,(1+\textstyle\sum_jm_j)^{2(k-1)}
       e^{-c\sum_jm_j}\prod_j a_j .
\end{equation}
Its sum is finite because the polynomial is bounded by a product of fixed powers of \(1+m_j\).

For an invariant term \(B=A_{j,p,m}\) supported in the indicated ball \(D\), \([\sum_{u\in D}S_u^a,B]=0\) by differentiating invariance. Thus
\begin{equation}\label{eq:2.49}
\delta_g^a B=-i\sum_{u\in D}(g(\pi u)-g(z_p))[S_u^a,B],\qquad
 \|\delta_g^a B\|\le C\,\operatorname{Lip}g\,(1+m)^3\|B\|.
\end{equation}
Here one power comes from the radius, two from the ball size. The support stays in \(D\), so the extra polynomial is summable in \eqref{eq:2.48}.
\end{proof}

Fix a shape bound \(K\ge1\). A gradient test of scale \(1\le r\le L\) and size \(m_0\ge0\) is a real planar \(g\) supported in \(B_{3L}\) and in a box of side at most \(Kr\), with
\begin{equation}\label{eq:2.50}
\|g\|_\infty\le K m_0,\qquad \operatorname{Lip}g\le K m_0/r .
\end{equation}
Lipschitz bounds include differences across the support boundary. It suffices to bound nearest-neighbor coordinate differences up to a fixed factor by walking along the two coordinate directions. In the rest of the section \(T_g^a,Z_g^a\) inside \(\nu\) denote their common truncations \eqref{eq:2.35}. The exact \(Y_g^a\) needs no truncation.

For size one there are at most \(C r^2\) incident bonds, \(|(dg)_e|\le C/r\) and \(\|dg\|_1\le Cr\). A current with coefficients bounded by \(C/r\) on at most \(Cr^2\) bonds satisfies the same counting estimates as a filtered sum at scale \(r\). In particular, for any \(k\) such sums \(M_j\) of scales \(r_j\), including \(Y,T,Z\) and unfiltered currents,
\begin{equation}\label{eq:2.51}
\|M_j\|\le C r_j,\qquad
 \|\mathcal C(M_1,\ldots,M_k)\|
 \le C_k\frac{(\min_j r_j)^2}{\prod_j r_j}\quad(k\ge2).
\end{equation}
This follows from \eqref{eq:2.47}. The second bound is at most \(C_k\) since every \(r_j\ge1\). At equal scales it is \(C_kr^{2-k}\). For sizes other than one, multiply by the product of the sizes.

\begin{proposition}[All fixed even moments]\label{prop:2.9}
For \(M=T_g^a\) or \(M=Y_g^a\) and any fixed integer \(d\ge1\),
\begin{equation}\label{eq:2.52}
0\le\nu(M^{2d})\le C_d m_0^{2d}.
\end{equation}
The constants are independent of \(r/L\), the exterior weight, the state and the volume.

\end{proposition}
\begin{proof}
By linearity reduce to \(m_0=1\), the zero case being immediate. Use the derivation \(D=\delta_g^a\) for \(T_g^a\) and \(D=\delta_g^a+[Z_g^a,\cdot]\) for \(Y_g^a\). Denote \(B=DM\). Equations \eqref{eq:2.22}, \eqref{eq:2.47} and \eqref{eq:2.49} give
\begin{equation}\label{eq:2.53}
\|\delta_g^a T_g^a\|+\|\delta_g^a Y_g^a\|+\|[Z_g^a,Y_g^a]\|\le C,\qquad
 \|(\operatorname{ad}M)^j B\|\le C_j r^{-j}\quad(j\ge0).
\end{equation}
Indeed the differentiated sum has \(O(r^2)\) anchors with coefficient \(O(1/r)\) and another \(O(1/r)\) from \eqref{eq:2.49}, since each summand is invariant about its own axis. Each of the \(j\) additional \(M\)'s contributes \(O(1/r)\) to \eqref{eq:2.47}. The commutator part of \(B\) uses \(j+2\) sums in \eqref{eq:2.51}.

Apply \eqref{eq:2.37} to \(M^{2d-1}\). Since \(M\) commutes with its powers and \(D\) obeys the product rule,
\begin{equation}\label{eq:2.54}
\nu(M^{2d})=\sum_{j=0}^{2d-2}
   \nu(M^j B M^{2d-2-j})+E_d,\qquad
 |E_d|\le C_d e^{-\kappa L} r^{2d}.
\end{equation}
For \(d=1\) the bound follows from \eqref{eq:2.53} and \(\nu(1)\le1\). For the induction let \(p=d-1\). If \(j=p+q\), \(0\le q\le p\), use \(MB=BM+[M,B]\) repeatedly to obtain
\begin{equation}\label{eq:2.55}
M^{p+q} B M^{p-q}
 =\sum_{i=0}^q {q\choose i} M^p\bigl((\operatorname{ad}M)^i B\bigr) M^{p-i},
\end{equation}
where \((\operatorname{ad}M)^i B\) is treated as a single factor. The binomial coefficients follow by applying the same commutation once more and adding adjacent coefficients. For \(j=p-q\), the corresponding expansion, using \(BM=MB-[M,B]\), is
\begin{equation}\label{eq:2.56}
M^{p-q} B M^{p+q}
 =\sum_{i=0}^q (-1)^i{q\choose i} M^{p-i}\bigl((\operatorname{ad}M)^i B\bigr) M^p .
\end{equation}
Both expressions have powers at most \(p\) on either side. For every inner \(C\) and integers \(l,k\ge0\),
\begin{equation}\label{eq:2.57}
|\nu(M^l C M^k)|
 \le \|C\|\nu(M^{2l})^{1/2}\nu(M^{2k})^{1/2}
\end{equation}
by Cauchy--Schwarz and \(C^*C\le\|C\|^2 1\). Thus \eqref{eq:2.53} and the induction hypothesis bound every term in \eqref{eq:2.54}. The error is at most \(C_d L^{2d}e^{-\kappa L}\), uniformly bounded and tending to zero at fixed \(d\). This proves \eqref{eq:2.52}.
\end{proof}

\begin{proposition}[Mixed moments]\label{prop:2.10}
Let \(M_1,\ldots,M_k\) be any gradient \(T\)'s or \(Y\)'s, with arbitrary axes and scales as in \eqref{eq:2.50}, of sizes \(m_1,\ldots,m_k\). Set \(\|A\|_{2,\nu}=\nu(A^*A)^{1/2}\), which agrees with \eqref{eq:2.38} for Hermitian \(A\). Then
\begin{equation}\label{eq:2.58}
|\nu(M_1\cdots M_k)|\le \|M_1\cdots M_k\|_{2,\nu}
 \le C_k\prod_{j=1}^k m_j .
\end{equation}
In particular, \(|T\circ Y|_2\le C m_Tm_Y\) at any two scales.

\end{proposition}
\begin{proof}
If a size vanishes, the product is zero. Otherwise normalize the sizes to one. The first inequality is Cauchy--Schwarz with \(1\). We first verify the two-factor assertion directly. For Hermitian \(T,Y\) one has
\begin{equation}\label{eq:2.59}
\begin{aligned}
 \tfrac12(YT^2Y+TY^2T)-(T\circ Y)^2&=\tfrac14[T,Y]^*[T,Y]\ge0,\\
 2YT^2Y&=Y^2T^2+T^2Y^2-[Y,[Y,T^2]],\\
 [Y,[Y,T^2]]&=[Y,[Y,T]]T+2[Y,T]^2+T[Y,[Y,T]] .
 \end{aligned}
\end{equation}
All three equalities follow by multiplication or the commutator product rule. If the scales of \(T,Y\) are \(r,s\), \eqref{eq:2.51} gives \(\|[Y,T]\|\le C\), \(\|[Y,[Y,T]]\|\le C/r\), and \(\|[T,[T,Y]]\|\le C/s\). Thus the last line is bounded in norm, as is its counterpart interchanging \(T,Y\). Cauchy--Schwarz bounds \(|\nu(Y^2T^2)|\) and \(|\nu(T^2Y^2)|\) by \(\nu(Y^4)^{1/2}\nu(T^4)^{1/2}\). This proves the stated two-factor bound by \eqref{eq:2.52}, without a cyclic permutation under \(\nu\).

For general \(k\) we give a word argument. The seminorm \(\|\cdot\|_{2,\nu}\) has the triangle inequality and \(\|CA\|_{2,\nu}\le\|C\|\|A\|_{2,\nu}\) by positivity. Fix the finite list of normalized letters occurring in the desired product and allow repetitions. Induct on word length \(k\), with the empty word and length one covered by the mass and \eqref{eq:2.52}. Let \(N\) be the maximum of \(\|w\|_{2,\nu}\) over all length-\(k\) words in the list. It is finite at every fixed \(L\).

An adjacent interchange in a length-\(k\) word changes the word by a term \(P[A,B]Q\), where \(P,Q\) are the surrounding subwords. Move the commutator to the far left using \(MC=CM+[M,C]\) for each preceding letter. The resulting at most \(2^k\) terms each consist of a nested commutator of at least two letters followed by a word of length at most \(k-2\). By \eqref{eq:2.51} the first factor has bounded operator norm, and the second has bounded \(\|\cdot\|_{2,\nu}\) by induction. The change is therefore bounded by \(C_k\) in that seminorm.

In an expectation of length \(2k\), divide the word into halves. A swap within a half changes the expectation by at most \(C_k N\) by Cauchy--Schwarz, applying the preceding argument to the adjoint of the left half if necessary. A swap at the division gives \(\nu(P[A,B]Q)\) with lengths \(k-1\) on both sides and is bounded by \(\|P^*\|_{2,\nu}\|[A,B]\|\|Q\|_{2,\nu}\le C_k\). Every permutation requires at most \((2k)^2\) adjacent swaps, so any two orderings of the same letters have expectations differing by at most \(C_k(1+N)\).

Choose a maximizing word \(w_0\) and a letter \(A\) in it. Suppose \(N\ge1\) and a word \(w\) containing \(A\) has \(\|w\|_{2,\nu}\ge N-D\), \(D\ge0\). If \(w\) contains a letter \(B\ne A\), let \(w_+\) replace one \(B\) by \(A\), and \(w_-\) replace one \(A\) by \(B\). The words \(w^*w\) and \(w_-^*w_+\) have identical multiplicities because the letters are Hermitian. Hence
\begin{equation}\label{eq:2.60}
N^2-2DN\le\|w\|_{2,\nu}^2
 \le N\|w_+\|_{2,\nu}+C_k(1+N).
\end{equation}
The first inequality holds also when \(D>N\), as its left side is then negative. Division by \(N\) gives \(\|w_+\|_{2,\nu}\ge N-2D-2C_k\). Starting at \(D=0\) and keeping \(w_+\) increases the number of \(A\)'s by one at each step. In at most \(k-1\) steps the word is \(A^k\) and the accumulated deficit is bounded only in terms of \(k\) and the fixed bounds. Now \(\|A^k\|_{2,\nu}^2=\nu(A^{2k})\le C_k\) by \eqref{eq:2.52}, which bounds \(N\). The case \(N<1\) is immediate. Rescaling the letters proves \eqref{eq:2.58}.
\end{proof}

\subsection{Local rotations of a bond current}

\begin{lemma}[Symmetric tensor remainder]\label{lem:2.11}
For a bond \(e=(u,v)\) set \(D_e^a=S_u^a-S_v^a\). Then
\begin{equation}\label{eq:2.61}
\begin{aligned}
 J_e^b&=-\tfrac{i\beta}{2}[D_e^b,H_e],\\
 \delta_g^a J_e^b
   &=\bar g_e\,\epsilon_{abc}J_e^c+(dg)_e Q_e^{ab},\\
 Q_e^{ab}&=-\tfrac{\beta}{4}[D_e^a,[D_e^b,H_e]]
          =Q_e^{ba}.
 \end{aligned}
\end{equation}
Each \(Q_e^{ab}\) is Hermitian and uniformly bounded. Whenever \(e\) and a vector observable \(V^c\) transforming as in \eqref{eq:2.5} are inner, with \(V^c\) Hermitian,
\begin{equation}\label{eq:2.62}
(Q_e^{ab},V^c)=0\qquad\text{for all }a,b,c.
\end{equation}

\end{lemma}
\begin{proof}
Put \(G_e^a=S_u^a+S_v^a\). Equation \eqref{eq:2.2} gives the first line of \eqref{eq:2.61}. The part of \(Q_g^a\) acting on the bond is \(\bar g_eG_e^a+(dg)_eD_e^a/2\). The first term acts by the vector law because \([G_e^a,D_e^b]=i\epsilon_{abc}D_e^c\) and \([G_e^a,H_e]=0\). The second yields the displayed double commutator since \((-i)^2=-1\). Two commutations with Hermitian operators give a Hermitian result, of norm at most \(4\beta s_0^2 b\) after the prefactor. By Jacobi,
\begin{equation}\label{eq:2.63}
Q_e^{ab}-Q_e^{ba}
 =-\tfrac{\beta}{4}[[D_e^a,D_e^b],H_e]
 =-\tfrac{i\beta}{4}\epsilon_{abc}[G_e^c,H_e]=0 .
\end{equation}
Covariance of \(D_e\) and invariance of \(H_e\) show that \(Q_e\) transforms on both indices by \(R\). Symmetry splits this tensor into its scalar trace part \(\delta_{ab}\sum_i Q_e^{ii}/3\) and a symmetric traceless part, the spin-zero and spin-two tensor spaces, respectively.

Here is a direct proof of the required orthogonality. The real array \(C_{abc}=(Q_e^{ab},V^c)\) is invariant under simultaneous rotations of its three indices by invariance of \(\nu\). A half turn about axis \(i\) multiplies a component by \((-1)^{3-n_i}\), where \(n_i\) is the number of indices equal to \(i\). A nonzero component would require each \(n_i\) odd, so the three indices would be distinct. The proper rotation interchanging axes \(a,b\) and reversing the remaining axis \(c\) then gives \(C_{abc}=-C_{bac}\), whereas \eqref{eq:2.63} gives equality. This proves \eqref{eq:2.62} without any restriction on the on-site representations.
\end{proof}

\subsection{Non-gradient currents for a common planar test field}

\begin{theorem}[Projected planar tests]\label{thm:2.12}
Let \(1\le r\le L\) and \(a\ge0\). For a real bond field \(f\) assume
\begin{equation}\label{eq:2.64}
f_e=d_e\cdot\mathbf F(x)+\eta_e,\qquad
 \|\mathbf F\|_\infty\le Ka/r,\quad
 \operatorname{Lip}\mathbf F\le Ka/r^2,\quad
 |\eta_e|\le Ka/r^2,\qquad x=\pi u,\quad e=(u,v).
\end{equation}
Here \(\mathbf F\) is a common two-component planar field. Its support and the first endpoints of nonzero \(\eta_e\) lie in a box of side at most \(Kr\) inside \(B_{5L/2}\). A fixed enlargement is allowed with the same inner buffer and an adjusted shape bound. The remainder can depend on the individual edge. For every spin component \(\alpha\),
\begin{equation}\label{eq:2.65}
|J^\alpha(f)|_2\le Ca+o_L(1)a .
\end{equation}
The support box may also extend to \(B_{3L}\) if the auxiliary functions use the spare buffer as detailed at the end of the proof. The main constant is independent of the fixed scale ratio \(r/L\). The error tends to zero uniformly in the allowed volumes, states, bonds and exterior weights. With the common truncation \eqref{eq:2.35} the proof gives \(Ca\) for all sufficiently large \(L\), uniformly for \(1\le r\le L\).

\end{theorem}
The common field allows both diagonal and longer displacements and applies simultaneously to all layers. A same-column edge contributes only through \(\eta_e\). There is no assertion here for independent leading coefficients on different layers or bond types having the same displacement.

\begin{proof}[Proof, reduction to two affine gradients]
\emph{Proof strategy.} We decompose the planar vector field on a scale-$r$ hat partition into two coordinate-aligned local gradients, then represent each projected bond current via the non-Abelian commutator~\eqref{eq:2.61} and the orthogonal symmetric-tensor remainder of Lemma~\ref{lem:2.11}. Iterating a quadratic moment recurrence on truncated powers of the local cutoff and taking the iteration depth to infinity at fixed scale closes the second-moment bound uniformly in $r\le L$, $\omega$, and $W$.

It suffices by homogeneity to take \(a=1\), with \(a=0\) trivial. The bound on \(J_e^\alpha\) and the count \(Cr^2\) of available bonds give \(\|J^\alpha(\eta)\|\le C\). They also give \(\|J^\alpha(f)\|\le Cr\), sufficient if \(r\le100R_0\). Suppose \(r>100R_0\).

We give a partition to ensure room for all auxiliary functions. Set \(t=r/100\) and for \(j\in\mathbb Z^2\) take the planar functions
\begin{equation}\label{eq:2.66}
\chi_j(z)=\prod_{i=1}^2\bigl(1-|z_i/t-j_i|\bigr)_+,\qquad (v)_+=\max(v,0).
\end{equation}
In one coordinate the two neighboring hats sum to one on each grid interval, so \(\sum_j\chi_j=1\). Each is supported in a box of radius \(t\) about \(z^0=tj\) and has Lipschitz constant at most \(2/t\). At most \((100K+4)^2\) meet the support box. Each field \(\chi_j\mathbf F\) satisfies the same size and Lipschitz bounds up to a fixed factor by the product rule for differences. It suffices by the triangle inequality to treat one such field, still written \(\mathbf F\). Its center \(z^0\) has radius at most \(5L/2+t\).

Let \(\theta(z)\) be one for \(|z-z^0|_\infty\le2t\), zero for \(|z-z^0|_\infty\ge3t\), and linear in the radius between them. Define
\begin{equation}\label{eq:2.67}
p_i(z)=\theta(z)\frac{z_i-z_i^0}{r},\qquad
 l_i(z)=\frac{r\mathbf F_i(z)}{C_0},\qquad i=1,2 ,
\end{equation}
with \(C_0\) fixed sufficiently large that \(|l_i|\le1\). Both functions are bounded and have Lipschitz constant \(C/r\). For \(p_i\) this follows from \(|z_i-z_i^0|\le3t\) on the support and the slope \(1/t\) of the cutoff, using the supported endpoint in the product difference if just one endpoint is inside. All these tests are supported in \(B_{5L/2+4t}\subset B_{11L/4}\). Their truncated operators are in \(B_{3L}\) by \eqref{eq:2.35}.

Whenever either endpoint has \(l_i\ne0\), both endpoints are within \(t+R_0\le2t\) of \(z^0\), giving \((dp_i)_e=d_{e,i}/r\). Thus on every edge
\begin{equation}\label{eq:2.68}
d_e\cdot\mathbf F(x)
 = C_0\sum_{i=1}^2\bar l_{i,e}(dp_i)_e+\zeta_e,\qquad
 \zeta_e=\tfrac12 d_e\cdot(\mathbf F(x)-\mathbf F(y)),\qquad
 |\zeta_e|\le C/r^2 .
\end{equation}
The error uses the full Lipschitz bound and \(|d_e|_\infty\le R_0\), and is supported on \(O(r^2)\) bonds. Its current is bounded in operator norm. It remains to bound \(|J^3(\bar l\,dp)|_2\) for one pair \(l,p\), since global invariance makes the three component seminorms equal for any fixed real bond coefficients.

\emph{Uniform estimates for powers.} For every positive integer \(n\) define
\begin{equation}\label{eq:2.69}
u_n=l^n,\quad b_n=\min(n,r),\quad v_n=u_n/b_n,\quad
 Y=Y_p^2,\quad X_n=J^3(\overline{u_n}\,dp),\quad
 T_n=T_{u_n,\ell}^1,\quad x_n=|X_n|_2 .
\end{equation}
The superscript in \(Y_p^2\) denotes the second spin component. On \([-1,1]\) the power difference satisfies \(|s^n-t^n|\le n|s-t|\) by factoring the difference, and it is also at most two. For distinct planar lattice points the distance is at least one. Thus \(\operatorname{Lip}u_n\le\min(Cn/r,2)\le C b_n/r\). The same estimate for bond differences includes a factor \(R_0\) absorbed in \(C\). All \(v_n\) satisfy \eqref{eq:2.50} with the same size-one constants. In particular
\begin{equation}\label{eq:2.70}
\begin{gathered}
 \|du_n\|_1\le C b_n r,\quad
 \|Y\|+\|X_n\|\le Cr,\quad
 \|T_n\|+\|Z_{u_n,\ell}^1\|\le C b_n r,\quad x_n\le Cr,\\
 |Y|_2\le C,\qquad |T_n\circ Y|_2\le C b_n,\qquad
 \|[Y,[T_n,X_n]]\|\le C b_n/r .
 \end{gathered}
\end{equation}
Indeed \(X_n\) has coefficients bounded by \(C/r\) on at most \(Cr^2\) bonds independently of \(n\). The first line follows by summation and \(\nu(1)\le1\). Use \eqref{eq:2.52} and \eqref{eq:2.58} with \(T_n=b_n T_{v_n,\ell}^1\) for the first two bounds on the second line. The last is the three-factor case of \eqref{eq:2.51}.

More explicitly, a \(k\)-fold commutator with \(k\ge2\) such sums of scale \(r\), of which \(j\) are filtered or gradient sums with parameter \(u_n\) and the others are \(Y,X_n\), has norm at most \(C_k b_n^j r^{2-k}\). Each same-axis derivative with parameter \(u_n\) on an invariant summand costs at most \(C b_n/r\) times a summable radius polynomial by \eqref{eq:2.49}. In \eqref{eq:2.53} the bounds for \(M=T_n\) or \(Y_{u_n}^1\) become \(C_i b_n^{i+2} r^{-i}\) for \((\operatorname{ad}M)^i DM\) with the corresponding derivation, by homogeneity. The ordinary filter tails have norm at most \(C b_n r e^{-c\ell}\) by \eqref{eq:2.25}. The weighted error in \eqref{eq:2.54} for these unnormalized powers is at most \(C_d b_n^{2d}r^{2d} e^{-\kappa L}\). Normalization by \(b_n\) therefore permits the moment estimates at all \(n\) with a single choice of \(L\). In the application of \eqref{eq:2.39} itself,
\begin{equation}\label{eq:2.71}
|E_T(u_n,Y\circ X_n)|\le C b_n r^3 e^{-\kappa L}
 \le C L^4 e^{-\kappa L}.
\end{equation}
These estimates display both the polynomial dependence on \(n\) and the uniform cutoff of that growth at \(b_n\le r\).

\emph{Rotation and the squaring inequality.} Write \(u=u_n\), \(\delta=\delta_u^1\), and \(Q^{ab}(q)=\sum_e q_e Q_e^{ab}\). Applying \eqref{eq:2.61} to the two currents gives
\begin{equation}\label{eq:2.72}
\begin{aligned}
 \delta Y&=X_n+Q^{12}(du\,dp),\\
 \delta X_n&=-J^2((\bar u)^2dp)+Q^{13}(du\,\bar u\,dp).
 \end{aligned}
\end{equation}
Here and below bond coefficient products are pointwise. The two tensor remainders have norm at most \(C b_n\) since each coefficient is at most \(C b_n/r^2\) on \(Cr^2\) bonds. Their pairings with \(X_n,Y\), respectively, vanish exactly by \eqref{eq:2.62}. The vector terms have norm at most \(Cr\). Using the derivation rule for the Jordan product gives
\begin{equation}\label{eq:2.73}
\nu(\delta(Y\circ X_n))
 =(\delta Y,X_n)+(Y,\delta X_n)
 = x_n^2-(Y,J^2((\bar u)^2dp)).
\end{equation}
Insert this expression into \eqref{eq:2.39} with \(T=T_n,\ X=Y,\ B=X_n\). Cauchy--Schwarz for \eqref{eq:2.38} and the mass bound give
\begin{equation}\label{eq:2.74}
\begin{aligned}
 x_n^2 \le{}&
 |T_n\circ Y|_2 x_n
 +|Y|_2\,|J^2((\bar u)^2dp)|_2\\
 &+\tfrac14\|[Y,[T_n,X_n]]\|+|E_T(u_n,Y\circ X_n)|.
 \end{aligned}
\end{equation}
The endpoint averages obey the exact identity
\begin{equation}\label{eq:2.75}
(\bar u_e)^2-\overline{u^2}_e=-\tfrac14(du)_e^2,\qquad
 \|J^2(((\bar u)^2-\overline{u^2})dp)\|\le C b_n^2/r .
\end{equation}
For the norm bound sum \(Cr^2\) contributions of size \(C(b_n/r)^2/r\). Since \(u^2=u_{2n}\), rotation invariance gives
\(|J^2(\overline{u^2}\,dp)|_2=|J^3(\overline{u_{2n}}\,dp)|_2=x_{2n}\).
Consequently \eqref{eq:2.70}--\eqref{eq:2.75} imply
\begin{equation}\label{eq:2.76}
x_n^2\le C b_n x_n+C x_{2n}
       +C(b_n^2/r+b_n/r+b_n r^3 e^{-\kappa L}).
\end{equation}
Use \(C b_n x_n\le x_n^2/2+C^2 b_n^2/2\), \(b_n,r\ge1\), and the uniform boundedness of \(L^4 e^{-\kappa L}\). Enlarging constants independently of \(n\) yields
\begin{equation}\label{eq:2.77}
x_n^2\le C(b_n^2+x_{2n})\le C(n^2+x_{2n}),\qquad
 z_n^2\le C_1 n^2 z_{2n},\qquad z_n=1+x_n,\quad C_1\ge1 .
\end{equation}
The second inequality follows from \((1+x_n)^2\le2+2x_n^2\) and \(n\ge1\).

\emph{Iteration at fixed scale.} Take logarithms of \eqref{eq:2.77} and substitute successively at \(n=2^j\) for \(j=0,\ldots,m-1\). The crude bound in \eqref{eq:2.70} gives
\begin{equation}\label{eq:2.78}
\log z_1\le
 \sum_{j=0}^{m-1}2^{-j-1}\bigl(\log C_1+2j\log2\bigr)
 +2^{-m}\log(1+Cr).
\end{equation}
For each fixed \(L,r\), in either finite or infinite volume, let \(m\to\infty\). The last term vanishes and the two sums of \(2^{-j-1}\) and \(j2^{-j-1}\) both equal one. Hence \(z_1\le4C_1\). In particular the estimate required for each affine pair in \eqref{eq:2.68} is uniform. Adding the two components, the finitely many partition pieces and the bounded errors, then restoring the size \(a\), proves \eqref{eq:2.65}. All errors were bounded before the infinite iteration, and \eqref{eq:2.71} even tends to zero uniformly in the entire sequence of powers.

Finally, if the original test box lies in \(B_{3L}\), the partition centers lie in \(B_{3L+t}\) and the auxiliary functions in \(B_{3L+4t}\). Their truncated operators lie in \(B_{3L+4t+R_0+\ell}\subset B_{4L}\) since \(t\le L/100,\ R_0\le L/100,\ \ell\le L/16\). This inclusion gives the same commutations with \(W_0\) and the same bound \eqref{eq:2.37} for these functions. The counting and moment proofs use only that inclusion and the size and Lipschitz bounds, so the constants are unchanged.
\end{proof}

\section{Non-Abelian annulus representation, cross-scale inner products, and wavelet square sums}\label{sec:wavelet}

A rotation of the inner box can be represented, up to an exponentially small error, by a self-adjoint operator supported strictly in the surrounding annulus. The cross-scale estimate for this representation is
\begin{equation}\label{eq:3.1}
|(P_r(f),U_s(g))|\le C\bigl(r/s+b_r^{1/4}\bigr)+o_L(1),
 \qquad \sum_{r\ {\rm dyadic}} b_r^2\le C .
\end{equation}
Here \(1\le r\le s\le R\le L\) and \(r\) runs over a dyadic progression. The pointwise assertion in \eqref{eq:3.1} is for \(R=L\). For \(R<L\) the same estimate holds after scaling each test by \(R/L\) and integrating the absolute value over its center with measure \(d^2w/R^2\). One sequence works for every such family. Its construction uses the full second moment, including the spatially varying mean.

\emph{Proof strategy.} Using the non-Abelian bond-current commutator~\eqref{eq:1.26}, we replace the inner-box axis-$3$ rotation by an annulus integral $U_r(d\phi_L)$ pairing filtered axis-$1$ currents with normalized axis-$2$ currents at wavelet scale $r$. Decomposing cross-scale pairings $(P_r(f),U_s(g))$ isolates a geometric scale-ratio term $O(r/s)$ together with a same-axis wavelet current fluctuation $b_r$, whose dyadic square sum $\sum_r b_r^2\le C$ follows from an exact continuous-center Fourier Plancherel identity.

\subsection{Geometry, rotations and integration by parts}

Consider a finite tensor product of finite-dimensional spin spaces with the simultaneous action of \(\mathrm{SU}(2)\). Each site \(u\) has a projected coordinate \(\pi u\in\mathbb Z^2\). Write \(B_t(z)=\{x:|x-z|_\infty\le t\}\), \(B_t=B_t(0)\), and use inverse images for site sets. We work in a coordinate chart large enough for all indicated boxes and their collars. There are uniformly bounded numbers of sites per coordinate and edges per site. Count each edge once with a chosen orientation \(e=(u,v)\). Set
\begin{equation}\label{eq:3.2}
x=\pi u,\quad y=\pi v,\quad d_e=x-y,\quad
 (dp)_e=p(x)-p(y),\qquad \bar p_e=\tfrac12(p(x)+p(y)).
\end{equation}
The range satisfies \(|d_e|_\infty\le R_0\), with \(R_0\ge1\) fixed. Missing edges contribute zero. Distances and derivatives of scalar cutoffs refer to projected coordinates. A support statement for an edge includes both endpoints.

The self-adjoint generators satisfy \([S_u^a,S_v^b]=i\mathbf1_{u=v}\sum_c\epsilon_{abc}S_u^c\), with \(\epsilon_{123}=1\) and uniformly bounded spin norms. Put \(K=\beta H=\sum_e K_e\), with uniformly bounded self-adjoint pair terms invariant under simultaneous rotations of the two endpoints. For the Heisenberg interaction \(K_e=\lambda_e\mathbf S_u\cdot\mathbf S_v\), \(\lambda_e=\beta b_e\). No regularity or periodicity of the couplings is assumed. Use
\begin{equation}\label{eq:3.3}
\begin{aligned}
 \omega(B)&=\operatorname{Tr}(e^{-K}B)/\operatorname{Tr}(e^{-K}),&
 S_p^a&=\sum_u p(\pi u)S_u^a,&
 \delta_p^a B&=-i[S_p^a,B],\\
 J_e^a&=-i[S_u^a,K_e],&
 J^a(f)&=\sum_e f_eJ_e^a,&
 \delta_p^a K&=J^a(dp).
 \end{aligned}
\end{equation}
The last equality uses \([S_u^a+S_v^a,K_e]=0\). In particular \(J_e^a=-\lambda_e(\mathbf S_u\times\mathbf S_v)^a\) for the Heisenberg interaction. Reversing an edge reverses both \(d_e\) and \(J_e^a\).

We use a positive, globally rotation-invariant functional \(\nu\) of mass at most one on the inner algebra. In addition to these properties we require the integration identities \eqref{eq:3.6}. Lemma~\ref{lem:3.1} derives them for the Gibbs state and gives sufficient normalization conditions for positive exterior weights. For self-adjoint \(B,C\) set
\begin{equation}\label{eq:3.4}
B\circ C=(BC+CB)/2,\qquad
 (B,C)=\nu(B\circ C)=\operatorname{Re}\nu(BC),\qquad
 |B|_2^2=\nu(B^2),\qquad \|V\|_{2,\nu}^2=\nu(V^*V).
\end{equation}
The last definition applies to arbitrary \(V\). We use \(|\nu(V^*W)|\le\|V\|_{2,\nu}\|W\|_{2,\nu}\) and \(\|VW\|_{2,\nu}\le\|V\|\|W\|_{2,\nu}\), both consequences of positivity. Here \(\|\cdot\|\) is the operator norm. Identities involving Jordan products extend complex linearly from self-adjoint inputs. No cyclic permutations inside \(\nu\) will be needed.

Every test scale \(t\) below satisfies \(1\le t\le L\). Constants may depend on the fixed geometric, interaction, test and cutoff bounds. Leading constants are independent of all scale ratios, the volume and the particular admissible weight. For estimates with \(o_L(1)\), first fix finitely many positive scale ratios to \(L\), then let \(L\) tend to infinity. The remainders tend to zero uniformly in the centers and admissible tests for these ratios. The square sum itself will be uniform down to \(r=1\).

\begin{lemma}[The two rotation identities]\label{lem:3.1}
We derive the identities of Section~\ref{sec:ibp} with the signs fixed by \eqref{eq:3.3}. There are self-adjoint filtered edge operators \(\widehat J_e^a\) and \(Z_e^a\) with exponentially decaying local expansions. Fix \textbf{one} truncation at radius \(m_*=\lfloor\alpha L\rfloor\), for a fixed small \(\alpha>0\), in every edge operator at every scale. With this truncation understood, write
\begin{equation}\label{eq:3.5}
T_p^a=\sum_e(dp)_e\widehat J_e^a,\qquad
 Z_p^a=\sum_e(dp)_e Z_e^a,\qquad
 \mathcal D_p^a B=\delta_p^a B-i[Z_p^a,B].
\end{equation}
For a real bounded cutoff \(p\) supported on \(O(L^2)\) sites and an inner observable \(B\), the following identities hold for \(\omega\) and for the weighted functionals specified in the proof. In a weighted identity the supports of \(p\) and the truncated operators in \eqref{eq:3.5} must lie in the inner algebra. With identical truncations the self-adjoint \(Z\) of \eqref{eq:3.5} is \(i\) times the skew-adjoint \(Z\) of \eqref{eq:2.6}.
\begin{equation}\label{eq:3.6}
\begin{aligned}
 \nu(T_p^a\circ B)&=\nu(\delta_p^a B)+\varepsilon_p^a(B),\\
 \nu(J^a(dp)\circ B)&=\nu(\mathcal D_p^a B)+\widetilde\varepsilon_p^a(B),\\
 |\varepsilon_p^a(B)|+|\widetilde\varepsilon_p^a(B)|
 &\le C e^{-cL}\|B\|.
 \end{aligned}
\end{equation}
For \(\omega\) these hold for arbitrary \(B\), with zero errors before truncation. Each shell of the first filter commutes with the constant rotation about its own axis.

\end{lemma}
\begin{proof}
Write \(\operatorname{ad}_K V=[K,V]\). Before truncation the two filters applied to \(J_e^a\) are \(\mathcal F(\operatorname{ad}_K)\) and \(-i\mathcal G(\operatorname{ad}_K)\), where
\begin{equation}\label{eq:3.7}
\mathcal F(t)=2\tanh(t/2)/t,\qquad
 \mathcal G(t)=\tfrac12\coth(t/2)-1/t,\qquad
 \mathcal F(0)=1,\quad \mathcal G(0)=0 .
\end{equation}
They preserve self-adjointness by evenness and oddness, respectively, with the factor \(-i\) in the second filter. In an eigenbasis of \(K\) let \(t=\kappa_i-\kappa_j\) and \(\rho_i=e^{-\kappa_i}/\operatorname{Tr}(e^{-K})\). The \(ij\) entry of \(J^a(dp)\) is \(it(S_p^a)_{ij}\). The coefficient of \(B_{ji}\) in \(\omega(\delta_p^a B)\) is \(i(\rho_j-\rho_i)(S_p^a)_{ij}\). Since
\[
\frac{\rho_j-\rho_i}{\rho_i+\rho_j}=\tanh(t/2),\qquad
 \frac{\rho_i+\rho_j}{2}
 =(\rho_j-\rho_i)\bigl(1/t+\mathcal G(t)\bigr)\quad(t\ne0),
\]
the coefficient of \(B_{ji}\) in the filtered Jordan product is \(\tfrac12(\rho_i+\rho_j)\mathcal F(t)it(S_p^a)_{ij}=i(\rho_j-\rho_i)(S_p^a)_{ij}\). Adding the coefficient of \(-i\omega([Z_p^a,B])\), namely \((\rho_j-\rho_i)\mathcal G(t)J^a(dp)_{ij}\), gives the unfiltered Jordan product. At \(t=0\) the current entry vanishes. This proves both untruncated identities.

Here are details of locality. With \(\tau_b(V)=e^{ibK}Ve^{-ibK}\), the cosine and sine of \(b\operatorname{ad}_K\) are the half sum and the difference divided by \(2i\) of \(\tau_b,\tau_{-b}\). The two scalar filters have integral formulas
\begin{equation}\label{eq:3.8}
\begin{aligned}
 \mathcal F(t)&=\int_0^\infty
  \left(8\sum_{n\ge0}\frac{e^{-(2n+1)\pi b}}{(2n+1)\pi}\right)\cos(bt)\,db,\\
 \mathcal G(t)&=\int_0^\infty
  \left(2\sum_{n\ge1}e^{-2n\pi b}\right)\sin(bt)\,db .
 \end{aligned}
\end{equation}
Indeed the Fourier coefficients of \(\sum_{m\in\mathbb Z}e^{-t|u+m|}\) for \(t>0\) are \(2t/(t^2+4\pi^2 n^2)\). Evaluation at \(u=0\) gives the partial fractions of \(\coth(t/2)\). Removing \(n=0\) gives the second formula, and \(2\coth t-\coth(t/2)=\tanh(t/2)\) gives the first by retaining the odd frequencies. The integrals converge on each edge current since \(\|[K,J_e^a]\|\le C\) and the sine applied to it has norm \(O(b)\) at zero.

For clarity, if \(V\) is supported on an edge and \(B\) outside its projected \(m\)-neighborhood, then
\begin{equation}\label{eq:3.9}
\|[\tau_b(V),B]\|\le C\|V\|\|B\|\,|b|e^{v|b|-\gamma m}.
\end{equation}
To see this, take the supremum \(c_B(X,b)\) of the commutator norm over operators of norm one supported on \(X\). For \(b\ge0\), differentiation and Jacobi give
\[
c_B(X,b)\le c_B(X,0)+
 2\sum_{e:e\cap X\ne\varnothing}\|K_e\|\int_0^b c_B(e,t)\,dt.
\]
The homogeneous term in the commutator equation is conjugation generated by \(\tau_b(\sum_{e:e\cap X\ne\varnothing}K_e)\), which preserves norm. Iteration from an edge counts chains of \(q\) touching edges, at most \(C^q\), weighted by \(b^q/q!\). The remainder tends to zero by \(c_B\le2\|B\|\). A contributing chain has \(q\ge1\) and \(qR_0\ge m\). Multiplying the summands by \(e^{\gamma(qR_0-m)}\ge1\) proves \eqref{eq:3.9}, also for reversed time.

Let \(\mathbb E_{e,m}\) be normalized partial trace over the complement of this neighborhood, tensored with the identity there. It is the average of conjugations by unitaries on that complement. Thus \eqref{eq:3.9} bounds \((1-\mathbb E_{e,m})\tau_b(V)\) in norm. For \(\eta m\ge1\) (choosing \(v\eta<\gamma/2\)), split the integrals in \eqref{eq:3.8} at \(b=\eta m\): on \([0,\eta m]\) the factor \(b\) in \eqref{eq:3.9} controls the singularity of both kernels at zero, and on \([\eta m,\infty)\) their exponential decay suffices. For the finitely many indices \(0\le m<1/\eta\), the contraction bound \(\|(1-\mathbb E_{e,m})\mathcal K(J_e^a)\|\le 2\|\mathcal K(J_e^a)\|\le C\) (with \(\mathcal K\) denoting either untruncated filter \(\mathcal F(\operatorname{ad}_K)\) or \(-i\mathcal G(\operatorname{ad}_K)\)) is absorbed into \(Ce^{-cm}\). Consequently the truncation error for either filtered edge is \(Ce^{-cm}\) for all \(m\ge0\). Taking successive differences of \(\mathbb E_{e,m}\), starting with \(\mathbb E_{e,0}\), gives shells of norm \(Ce^{-cm}\) within distance \(m+R_0\) of \(x\). The dynamics and these partial traces commute with global rotations. Each shell therefore transforms as a vector, proving the axial commutation assertion. Summing the discarded shells over \(O(L^2)\) edges with bounded coefficients proves \eqref{eq:3.6} for \(\omega\), after decreasing \(c\). One may equally use the induced dynamics of \eqref{eq:2.22} in every edge filter. This is the choice in \eqref{eq:1.15}. All arguments below require only the covariant shell bounds and \eqref{eq:3.6}.

We spell out the weighted hypothesis and its verification to specify the uniformity in \eqref{eq:3.6}. All cutoffs, the truncated filters used with them and the observables tested in the weighted identities lie in the inner algebra. For a positive exterior weight \(W\) disjoint from it, write \(\nu(B)=\omega(WB)/\mathcal N\), with \(\mathcal N>0\), \(\mathcal N\ge\omega(W)\). A common global rotation average of the entire weight gives invariance when necessary. Positivity on the inner algebra follows from commutation with \(W\). A sufficient tail normalization, also for products of disjoint positive exterior factors, is as follows. For each discarded radius \(m>m_*\), factor \(W=N_m H_m\) into near and far positive factors, with \(H_m\) commuting with \(N_m\), the inner algebra and all radius-\(m\) shells in use. Put \(K_m=\|N_m\|\omega(H_m)\), allowing the product of the near norms in place of \(\|N_m\|\). It suffices that
\begin{equation}\label{eq:3.10}
\mathcal N\ge \sum_{m>m_*}e^{-c_2m}K_m,\qquad 0<c_2<c_1,
\end{equation}
where \(c_1\) is a common shell decay rate. For a single arbitrary exterior weight one may always use \(H_m=1\). Apply the untruncated Gibbs identities to \(WB\). The local rotation annihilates \(W\) and both truncated filters commute with it. Every discarded summand can be written with \(H_m\) at the left. For the remaining product \(V\), which commutes with \(H_m\),
\[
|\omega(H_m V)|=|\omega(H_m^{1/2}V H_m^{1/2})|
 \le\omega(H_m)\|V\|.
\]
The same estimate holds under the common rotation average since \(\omega(H_m)\) is unchanged. Each error divided by \(\mathcal N\) is at most
\[
C\|B\|\frac{\sum_{m>m_*}P(L,m)e^{-c_1m}K_m}{\mathcal N}
 \le C\|B\|\sup_{m>m_*}P(L,m)e^{-(c_1-c_2)m}
 \le C e^{-cL}\|B\|
\]
for a fixed polynomial \(P\) accounting for the edges and coefficients. This proves \eqref{eq:3.6}. The argument below uses only \eqref{eq:3.6}, positivity, mass at most one and global invariance, so any normalization giving these properties is sufficient.
\end{proof}

\begin{lemma}[Rotation algebra and local counting]\label{lem:3.2}
Define
\[
Q_{ab,e}=-\tfrac i2[S_u^a-S_v^a,J_e^b],\qquad
 Q_{b,e}=Q_{1b,e},\qquad Q_b(v)=\sum_e v_eQ_{b,e}.
\]
Then \(Q_{ab,e}=Q_{ba,e}\), and
\begin{equation}\label{eq:3.11}
\begin{aligned}
 \delta_h^1 J^2(v)&= J^3(\bar h v)+Q_2(dh\,v),\\
 \delta_h^1 J^3(v)&=-J^2(\bar h v)+Q_3(dh\,v),\\
 (J^a(f),Q_b(v))&=0 .
 \end{aligned}
\end{equation}
For the Heisenberg interaction one also has
\begin{equation}\label{eq:3.12}
Q_{b,e}=\tfrac{\lambda_e}{2}(S_u^b S_v^1+S_u^1 S_v^b)
 \quad(b=2,3),\qquad
 \delta_\ell^1 Q_2(v)=Q_3(\bar\ell v)-\tfrac14J^2(d\ell\,v).
\end{equation}
If \(q\) local sums have uniformly exponentially decaying shells with coefficient bounds \(a_1,\ldots,a_q\), and one of them has at most \(Ct^2\) anchors, every connected nested commutator using each sum once has norm at most
\begin{equation}\label{eq:3.13}
C_q t^2\prod_{j=1}^q a_j .
\end{equation}
Here an anchor is the projected starting point of a summand, counted with bounded multiplicity. A single sum is included in this convention.

\end{lemma}
\begin{proof}
With \(D_a^-=-i[S_u^a-S_v^a,\cdot]\) one has \(J_e^a=\tfrac12 D_a^-K_e\). The commutator of \(D_a^-\) and \(D_b^-\) is a total rotation on the pair and kills \(K_e\). This proves symmetry of \(Q\). Decomposing the generator on the pair into its average and difference gives \eqref{eq:3.11} since the total rotation of a vector has matrix \(\epsilon_{1bc}\). In particular \(\delta_1^1J_e^2=J_e^3\) and \(\delta_1^1J_e^3=-J_e^2\), where \(1\) denotes the constant function. Directly, \(\delta_\ell^1S_u^2=\ell(x)S_u^3\) and \(\delta_\ell^1 S_u^3=-\ell(x)S_u^2\). In the Heisenberg case, substitution in \eqref{eq:3.3} gives
\[
\begin{aligned}
 \delta_h^1J_e^2&=\lambda_e\bigl(h(x)S_u^2S_v^1-h(y)S_u^1S_v^2\bigr),\\
 \delta_h^1J_e^3&=\lambda_e\bigl(h(x)S_u^3S_v^1-h(y)S_u^1S_v^3\bigr).
 \end{aligned}
\]
The average terms are \(+\bar h_eJ_e^3\) and \(-\bar h_eJ_e^2\), respectively. The differences give the displayed \(Q_{b,e}\). Splitting \(\lambda_e(\ell(x)S_u^3S_v^1+\ell(y)S_u^1S_v^3)/2\) into its average and difference proves the last identity in \eqref{eq:3.12}.

For any two edges the array \((J_e^a,Q_{bc,e'})\) is rotation invariant. Half turns about the coordinate axes force all nonzero components to have three distinct indices. A quarter turn about the first index exchanges the other two with a minus sign. Symmetry in those indices forces zero. The argument includes intersecting and identical edges. The same invariance makes the diagonal current pairings independent of the axis.

For \eqref{eq:3.13}, expand into shells of radii \(n_j+R_0\). A nonzero nested commutator requires a connected intersection graph of the shell supports, by induction over the brackets. Fix the anchor from the indicated sum first. Every other anchor lies within distance \(C_q(1+\sum_j n_j)\) of it. Bounded multiplicity bounds the remaining count by a fixed polynomial in the radii. The bound \(2^{q-1}\) times the product of the shell norms and summation against \(\exp(-c\sum_j n_j)\) prove \eqref{eq:3.13}. In products of two separate commutators this argument applies separately to each.

We will also use the following consequence. On a shell \(H_{x,n}\) invariant about axis \(a\), one can subtract \(p(x)\) in \(\delta_p^a H_{x,n}\). If the coordinate differences of \(p\) are bounded by \(b\), then
\begin{equation}\label{eq:3.14}
\|\delta_p^a H_{x,n}\|\le C b(1+n)^3 e^{-cn}.
\end{equation}
Two powers count sites and one bounds the variation. The polynomial can be absorbed by reducing the exponential rate.
\end{proof}

The exact algebra for moving a derivative is
\begin{equation}\label{eq:3.15}
\begin{aligned}
 (T\circ X)\circ B-T\circ(X\circ B)&=\tfrac14[X,[T,B]],\\
 (T_p^a\circ X,B)
 &=(\delta_p^a X,B)+(X,\delta_p^a B)
   +\tfrac14\nu([X,[T_p^a,B]])+\varepsilon_p^a(X\circ B).
 \end{aligned}
\end{equation}
The first line follows on expanding the four words of each Jordan product. The second uses \eqref{eq:3.6} and the Leibniz rule. The sign of the double commutator will be used in both directions.

\subsection{Projection tests and moment bounds}

A real edge test of the \textbf{projected planar class} at scale \(t\), center \(q\), amplitude \(a\ge0\), has the form
\begin{equation}\label{eq:3.16}
\begin{aligned}
 v_e&=d_e\cdot V(x)+\rho_e,\qquad x=\pi u,\\
 \|V\|_\infty&\le C a/t,\qquad
 \|\Delta V\|_\infty\le C a/t^2,\qquad
 \|\rho\|_\infty\le C a/t^2 .
 \end{aligned}
\end{equation}
Here \(\Delta\) ranges over the two unit coordinate differences on the entire projected lattice, including differences across the boundary of the support. The common vector field \(V\) and the anchors of the remainder are supported in \(B_{C_0t}(q)\) for a fixed \(C_0\), allowing a fixed edge collar. Absorb such collars in \(C_0\) when needed. The remainder can vary arbitrarily from edge to edge. A normalized test has \(a=1\). This convention includes gradients of smooth cutoffs with first and second derivatives bounded by \(C/t,C/t^2\), by Taylor's formula. Cutoffs used in \eqref{eq:3.6} need only be bounded, supported on the indicated scale and have unit differences \(O(1/t)\).

Throughout, the inner region contains the supports of all tests and auxiliary cutoffs used in a weighted identity, including the affine extensions below and the \(m_*+O(R_0)\) collars of filtered sources. In particular the algebra contains the filtered fields anchored in \(B_{3L}\). We will specify the additional condition for cutting off the \emph{anchors} at \(B_{3L}\) in the wavelet expansion.

\begin{lemma}[Gradient moments]\label{lem:3.3}
For bounded cutoffs \(l,p\) on scale \(t\) as above, let \(T'=T_l^1\), \(Y'=J^3(dp)\). For every fixed \(d\ge1\) and every fixed word \(W\) in these two operators,
\begin{equation}\label{eq:3.17}
\nu((T')^{2d})+\nu((Y')^{2d})\le C_d,
 \qquad |\nu(W)|\le C_{\operatorname{length}(W)} .
\end{equation}
These estimates also hold with the axes permuted.

\end{lemma}
\begin{proof}
For \(M=T'\) take \(\mathcal D=\delta_l^1\). For \(M=Y'\) take \(\mathcal D=\mathcal D_p^3\). Write \(G=\mathcal D M\). In the first case the coefficient \(dl\) and \eqref{eq:3.14} give two factors \(O(1/t)\). In the second, \(\delta_p^3J_e^3\) has only the difference term, and \(-i[Z_p^3,Y']\) is a commutator of two sums with coefficients \(O(1/t)\). Applying \eqref{eq:3.13} to each of these expressions, including any further commutators, gives
\begin{equation}\label{eq:3.18}
\|\operatorname{ad}_M^k G\|\le C_k t^{-k}\qquad(k\ge0).
\end{equation}
All powers in a fixed word have polynomial operator norm since \(\|M\|\le Ct\). Thus \eqref{eq:3.6} gives
\begin{equation}\label{eq:3.19}
\nu(M^{2d})=\sum_{j+b=2d-2}\nu(M^j G M^b)+O_d(L^{p_d}e^{-cL}).
\end{equation}
The induction starts with \(\nu(1)\le1\). If \(j>d-1\), let \(u=j-d+1\). Repeatedly use \(MH=HM+[M,H]\) to obtain
\[
M^jGM^b=\sum_{k=0}^u {u\choose k}
 M^{d-1}(\operatorname{ad}_M^kG)M^{b+u-k}.
\]
Here \(b+u=d-1\). For \(b>d-1\) take the adjoint of the analogous expression with \(j,b\) interchanged, using \(G^*=G\). In the balanced case no moves are needed. For \(a,b'\le d-1\),
\[
|\nu(M^a H M^{b'})|\le
 \|H\|\nu(M^{2a})^{1/2}\nu(M^{2b'})^{1/2}.
\]
This proves the even moment assertion by \eqref{eq:3.18} and \eqref{eq:3.19}.

For mixed words, a nested commutator of \(k\ge2\) single letters has norm \(O_k(t^{2-k})\) by \eqref{eq:3.13}. Regard each such commutator as one bounded middle factor. Sort single \(T'\)'s to the left and single \(Y'\)'s to the right, keeping the bounded factors between them. An adjacent swap gives an ordered term with one fewer inversion and a commutator term with fewer single letters. The latter is another bounded nested commutator when one letter meets a middle factor. There is no need to interchange two middle factors. Induction first on the number of single letters and then on inversions terminates in words \((T')^a H(Y')^b\) with bounded \(H\). Their expectations are bounded by \(\|H\|\nu((T')^{2a})^{1/2}\nu((Y')^{2b})^{1/2}\). This proves \eqref{eq:3.17}.
\end{proof}

\begin{lemma}[Affine extension and the projection estimate]\label{lem:3.4}
For every test in \eqref{eq:3.16},
\begin{equation}\label{eq:3.20}
|J^b(v)|_2\le Ca,\qquad \|J^b(v)\|\le Cat .
\end{equation}
For a normalized test and any bounded scale-\(t\) cutoff \(l\), one has \(|\delta_l^1J^2(v)|_2\le C\).

\end{lemma}
\begin{proof}
By homogeneity and rotation it suffices to bound \(X'=J^2(v)\) for \(a=1\). Enlarge \(C_0\) to include all anchors. Fix a small constant \(\gamma>0\) within the available relative margin. Set \(a_t=C_0+R_0/t\). Convolve the indicator of \(B_{a_t+\gamma/2}\) with a smooth probability density supported in \(B_{\gamma/4}\) to obtain \(\eta_t\). It is one on \(B_{a_t}\), zero outside \(B_{a_t+\gamma}\), and has uniformly bounded first derivatives. Thus the affine plateau reaches a full edge length beyond the test, while the outer layer uses only \(\gamma t\) additional width. Define, for \(i=1,2\),
\begin{equation}\label{eq:3.21}
l_i(x)=-t V_i(x),\qquad
 p_i(x)=-\frac{x_i-q_i}{t}\eta_t((x-q)/t),\qquad
 Y_i'=J^3(dp_i),\quad T_i'=T_{l_i}^1 .
\end{equation}
These functions are bounded with differences \(O(1/t)\). If either endpoint carries nonzero \(l_i\), both endpoints are on the affine plateau and \((dp_i)_e=-(d_e)_i/t\). In the outer cutoff layer both \(\bar l_i\) and \(dl_i\) vanish on edges where \(p_i\) departs from the affine formula. Accordingly, on every edge,
\[
v_e-\sum_i\bar l_{i,e}(dp_i)_e
 =\rho_e+\tfrac12 d_e\cdot(V(x)-V(y))=O(t^{-2}).
\]
The identity includes edges with only one endpoint in the support. For positive unit edges with \(V_i(x)=-v_{x,i}\) and zero remainder this is exactly \((v_{x,i}-v_{x+e_i,i})/2\) in direction \(i\). Edges with \(d_e=0\) contribute only the allowed remainder. By \eqref{eq:3.11},
\begin{equation}\label{eq:3.22}
\begin{aligned}
 X'&=-\sum_i\delta_{l_i}^1Y_i'+E',\\
 E'&=J^2\left(v-\sum_i\bar l_i\,dp_i\right)
       +\sum_i Q_3(dl_i\,dp_i).
 \end{aligned}
\end{equation}
Every coefficient of \(E'\) is \(O(t^{-2})\) on \(O(t^2)\) edges, so \(\|E'\|\le C\).

The operator norm in \eqref{eq:3.20} follows by summing coefficients. To prove the second moment without assuming a bound on an unknown transverse current, pair \eqref{eq:3.22} with \(X'\) and use \eqref{eq:3.15}. In detail,
\[
\begin{aligned}
 |X'|_2^2={}&(E',X')-\sum_i(T_i'\circ Y_i',X')
              +\sum_i(Y_i',\delta_{l_i}^1X')\\
 &+\tfrac14\sum_i\nu([Y_i',[T_i',X']])+O(e^{-cL}).
 \end{aligned}
\]
The terms with \(T_i'\circ Y_i'\) and \(E'\) are at most \(C|X'|_2\) by \eqref{eq:3.17} and the bound on \(E'\). Each double commutator is \(O(1/t)\) by \eqref{eq:3.13}. For the remaining terms expand
\[
(Y_i',\delta_{l_i}^1X')
 =(Y_i',J^3(\bar l_i v))+(Y_i',Q_2(dl_i\,v)).
\]
The tensor has bounded norm. For \(H_i=J^3(\bar l_i v)\), \eqref{eq:3.6} gives \((Y_i',H_i)=\nu(\delta_{p_i}^3H_i-i[Z_{p_i}^3,H_i])+O(e^{-cL}\|H_i\|)\). The constant axial derivative of every \(J_e^3\) vanishes, so the derivative has coefficients \(O(t^{-2})\). The commutator is \(O(1)\) by \eqref{eq:3.13}. We obtain \(|X'|_2^2\le C|X'|_2+C\), proving \eqref{eq:3.20}.

Here is the multiplier rule used below. Suppose \(v\) has scale \(R\), amplitude \(a\), and \(t\le R\). For a scalar \(m\) supported on a scale-\(t\) box with size \(b\) and differences \(O(b/t)\), the leading field of \(\bar m v\) is \(mV\), of size \(O(ab/R)\) and differences \(O(ab/(Rt))\). The remainder is
\[
\bar m_e\rho_e+(\bar m_e-m(x))d_e\cdot V(x)=O(ab/(Rt)).
\]
Thus the new test has scale \(t\) and amplitude \(O(abt/R)\). If the input is already localized to the smaller box, it suffices that the multiplier bounds hold on that box and its edge collar. Extend by multiplying by a cutoff equal to one there and supported on a fixed enlargement, with differences \(O(1/t)\). Products of finitely many such averages obey the same rule by iteration. Edge factors on the same support differing from these averages by \(O(b/t^2)\) also satisfy the rule by inclusion in the remainder. Applying it with \(R=t\) to \(\bar l v\) and bounding \(Q_2(dl\,v)\) directly proves the last assertion.
\end{proof}

\subsection{Moving a rotation to an annulus}

\begin{lemma}[Edge normalization]\label{lem:3.5}
Choose a nonnegative nonzero \(\psi\in C_c^\infty((-1,1)^2)\), let \(I_j=\int_{\mathbb R^2}\psi^j\), and set
\begin{equation}\label{eq:3.23}
\chi=(I_1/I_2)\psi,\qquad c_\chi=I_2/I_1^2,\qquad
 h=h_{r,z}=\chi((\,\cdot-z)/r),\qquad
 \int_r=c_\chi\int_{\mathbb R^2}\frac{d^2z}{r^2}.
\end{equation}
For each edge separately set \(a_e(r)=\int_r\bar h_e^2\), \(m_h(e)=\bar h_e/a_e(r)\). Then
\begin{equation}\label{eq:3.24}
\begin{aligned}
 a_e(r)&=1-\tfrac14\int_r(dh)_e^2
   =1+O(R_0^2/r^2),\qquad \tfrac12\le a_e(r)\le1,\\
 \int_r m_h(e)\bar h_e&=1,\qquad \int_r m_h(e)(dh)_e=0,\\
 \int_r m_h(e)&=\int_r m_h(e)^2=a_e(r)^{-1}
   =1+O(R_0^2/r^2).
 \end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
Translation and dilation of the continuous center give \(\int_r h(x)=\int_r h(x)^2=1\) for every \(x\). Now \(\bar h_e^2=\overline{h^2}_e-(dh)_e^2/4\), and the cross term in the square of \(h(x)+h(y)\) is nonnegative. These facts give the upper and lower bounds. The mean value estimate on \(dh\) and the bounded center measure for a fixed edge give the error. More precisely, changing variables and expanding the even autocorrelation of \(\chi\) gives
\[
a_e(r)=1-\frac{c_\chi}{4r^2}\int_{\mathbb R^2}
     |d_e\cdot\nabla\chi(u)|^2\,d^2u+O(R_0^4/r^4).
\]
Indeed the second derivative of \(\int\chi(u)\chi(u+\tau d_e)\,d^2u\) at zero is the negative integral in this formula by integration by parts, and the fourth derivative is \(O(R_0^4)\). Finally \(\bar h_e(dh)_e=d(h^2)_e/2\). Integration and division by the individual denominators prove all identities. No equality of denominators for distinct edge types is required.
\end{proof}

\begin{proposition}[Core and annulus identities]\label{prop:3.6}
For a normalized test \(f\) at scale \(R\) and \(1\le r\le R\), put
\begin{equation}\label{eq:3.25}
X_h(f)=J^2(m_h f),\qquad
 U_r(f)=\int_r T_h^1\circ X_h(f),\qquad
 P_r(f)=J^3(f)-U_r(f).
\end{equation}
Then
\begin{equation}\label{eq:3.26}
\begin{aligned}
 \int_r\delta_h^1X_h(f)&=J^3(f),\\
 (P_r(f),B)&=-\int_r(X_h(f),\delta_h^1 B)
  -\tfrac14\int_r\nu([X_h(f),[T_h^1,B]])\\
 &\quad-\int_r\varepsilon_h^1(X_h(f)\circ B).
 \end{aligned}
\end{equation}
The last term is \(O(e^{-cL})\|B\|\) after adjusting \(c\). Also \(\|U_r(f)\|\le CRr\).

Take a real smooth cutoff \(\phi_L(x)=\phi(x/L)\), with \(\phi=1\) on \(B_{1.3}\) and \(\phi=0\) outside \(B_{1.7}\). If \(2r/L+\alpha<0.3\) with fixed slack, then for large \(L\) the support of \(U_r(d\phi_L)\) lies strictly inside \(B_{2L}\setminus B_L\). For every \(A\) supported off that annulus,
\begin{equation}\label{eq:3.27}
\omega(U_r(d\phi_L)A)=\omega(\delta_{\phi_L}^3 A)
                       +O(e^{-cL})\|A\| .
\end{equation}

\end{proposition}
\begin{proof}
In the first line of \eqref{eq:3.11}, integrate the vector and tensor coefficients separately using \eqref{eq:3.24}. This gives the exact first identity of \eqref{eq:3.26}. Integrating \eqref{eq:3.15} and subtracting from \(J^3(f)\) gives the second, including the signs of both commutator terms. In the untruncated Gibbs identity the last integral is zero. This replacement uses the nonzero derivative of one current component under a constant rotation about another axis. A single \(\mathrm U(1)\) current is invariant under its own global rotation, so its derivative cannot supply the first line of \eqref{eq:3.26} by this argument.

A center is active for \(f\) only if its box touches an endpoint of a test edge. For a general \(B\) supported off all the active \(h,T_h^1\), both explicit terms on the right of \eqref{eq:3.26} vanish. The active measure is at most \(C(R/r)^2\). By coefficient summation, the multiplier rule and \eqref{eq:3.20},
\begin{equation}\label{eq:3.28}
\|T_h^1\|\le Cr,\qquad
 \|X_h(f)\|\le Cr^2/R,\qquad |X_h(f)|_2\le Cr/R.
\end{equation}
Indeed \(m_h-\bar h=O(R_0^2/r^2)\) on the same local support. Its product with \(f\) contributes at most \(C/R\) in current operator norm. The first two bounds in \eqref{eq:3.28} give \(C(R/r)^2 r(r^2/R)=CRr\) and the same polynomial control absorbs the error in \eqref{eq:3.26}.

For \(d\phi_L\), source endpoints have radii between \(1.3L-R_0\) and \(1.7L+R_0\). An active center is within \(r\) of one such endpoint. From there it takes at most \(r+R_0\) to reach either endpoint of a source edge of \(dh\), and at most \(m_*\) more to reach a filtered site. Hence all active \(h,X_h,T_h^1\), as well as \(J^3(d\phi_L)\) and \(Z_{\phi_L}^3\), are supported at radii in
\begin{equation}\label{eq:3.29}
[\,1.3L-2r-m_*-2R_0,\ 1.7L+2r+m_*+2R_0\,].
\end{equation}
For example \(r\le L/10\), \(\alpha\le1/20\) suffice. With \(\nu=\omega\), every active term has \(\delta_h^1 A=[T_h^1,A]=0\). The Jordan products with \(A\) are ordinary products because the supports are disjoint. Thus \eqref{eq:3.26} replaces \(U_r\) by \(J^3(d\phi_L)\) in the expectation, and the second line of \eqref{eq:3.6} gives \eqref{eq:3.27} since \([Z_{\phi_L}^3,A]=0\). Complex linearity gives the assertion for arbitrary \(A\), with no positivity or invariance requirement.
\end{proof}

\subsection{Cross-scale inner products}

\begin{proposition}[Pairing with a current]\label{prop:3.7}
For normalized scale-\(R\) tests \(f,g\), write
\begin{equation}\label{eq:3.30}
C(f,g)=(J^3(f),J^3(g)),\qquad
 C_r(f,g)=\int_r C(m_h f,m_h g).
\end{equation}
Then \(|C(f,g)|+|C_r(f,g)|\le C_*\), and
\begin{equation}\label{eq:3.31}
(P_r(f),J^3(g))=C_r(f,g)+O(1/r)+O(e^{-cL})
                 =C_r(f,g)+o_L(1).
\end{equation}

\end{proposition}
\begin{proof}
The bound follows from \eqref{eq:3.20}, \eqref{eq:3.28}, axis invariance and the active measure. Write \(X=X_h(f)\), \(T=T_h^1\). By \eqref{eq:3.26} and \eqref{eq:3.11},
\begin{equation}\label{eq:3.32}
\begin{aligned}
 (P_r(f),J^3(g))
 &=\int_r(X,J^2(\bar h g))-\int_r(X,Q_3(dh\,g))\\
 &\quad-\tfrac14\int_r\nu([X,[T,J^3(g)]])+O(e^{-cL}).
 \end{aligned}
\end{equation}
The positive sign is the product of the minus in \eqref{eq:3.26} and the minus in \(\delta_h^1J^3\) from \eqref{eq:3.11}. The second integral vanishes by the tensor symmetry in Lemma~\ref{lem:3.2}. For the third, \eqref{eq:3.13} gives \(Cr^2R^{-1}r^{-1}R^{-1}=Cr/R^2\) per center, hence \(C/r\) after integration. Replacing \(\bar h\) by \(m_h\) in the first integral costs at most
\[
C(R/r)^2(r/R)(1/R)=C/r
\]
by \eqref{eq:3.28} and the operator norm bound on the difference. In the unit square lattice case one can sharpen this replacement alone to \(C/r^2\). In each direction \(\bar h-m_h=(a_e(r)-1)m_h\) has size \(O(r^{-2})\) and unit differences \(O(r^{-3})\). On the square lattice with only nearest-neighbor bonds, restricting a projection test to one coordinate direction simply retains that component of the field and the corresponding edge remainders. Thus \eqref{eq:3.20} gives \(C r^{-2}(r/R)\) for the difference current in second moment. For general projected edges the preceding \(C/r\) bound avoids separating edge types. Finally rotate the two axis-2 currents together to axis 3. This proves \eqref{eq:3.31}.
\end{proof}

\begin{proposition}[All terms except the same-axis derivative]\label{prop:3.8}
Let \(r\le s\le R\). For independent centers \(z,u\), use
\begin{equation}\label{eq:3.33}
\begin{gathered}
 h=h_{r,z},\quad k=h_{s,u},\quad T=T_h^1,\quad D=T_k^1,\quad
 X=J^2(m_h f),\quad Y=J^2(m_k g),\\
 M=\delta_h^1D,\qquad E=\delta_h^1Y,\qquad
 \mathcal A_{r,s}(f,g)=\int_r\int_s (X,M\circ Y).
 \end{gathered}
\end{equation}
The subscript \(s\) means \(c_\chi d^2u/s^2\). Uniformly in the ratios in the leading bound,
\begin{equation}\label{eq:3.34}
\left|(P_r(f),U_s(g))+\mathcal A_{r,s}(f,g)\right|
 \le C\left(\frac rs+\frac1r+\frac1s\right)+o_L(1).
\end{equation}

\end{proposition}
\begin{proof}
Apply \eqref{eq:3.26} with \(B=D\circ Y\). The product rule gives
\begin{equation}\label{eq:3.35}
\begin{aligned}
 (P_r(f),U_s(g))+\mathcal A_{r,s}(f,g)
 ={}&-\int_r\int_s(X,D\circ E)\\
 &-\tfrac14\int_r\int_s\nu([X,[T,D\circ Y]])+O(e^{-cL}).
 \end{aligned}
\end{equation}
All applications of \eqref{eq:3.6} are to the original truncated filters. For local counting we may restrict to active centers with \(|u-z|_\infty\le C_1s\). Indeed after establishing the weighted identities one may compare each filter in a separated integrand with its truncation at \(\min(m_*,\lfloor r/10\rfloor)\). Each difference, including one derivative, costs at most \(C L^p e^{-c r}\) by the shell bounds and \(\nu(1)\le1\). No exterior normalization is used again. With the shorter radii the separated commutators and derivatives vanish for sufficiently large fixed \(C_1\), including the edge collars. Polynomial bounds on the center measures absorb the tails at fixed ratios. We retain the original filters on the near pairs, in particular for the wavelet field below. The near measure satisfies
\begin{equation}\label{eq:3.36}
\int_r\int_s\mathbf1_{\rm near,\ active}
 \le C\frac{R^2}{r^2}\frac{(r+s)^2}{s^2}
 \le C(R/r)^2 .
\end{equation}
Here the \(z\)-area is \(O(R^2)\) and for each \(z\) the \(u\)-area is \(O(s^2)\).

First consider the derivative on \(Y\). Put \(v=m_k g\), \(q=m_h f\). Its exact decomposition is
\begin{equation}\label{eq:3.37}
E=J^3(\bar h v)+Q_2(dh\,v),\qquad
 |J^3(\bar h v)|_2+\|Q_2(dh\,v)\|\le Cr/R .
\end{equation}
The current follows by applying the multiplier rule at \(s\) and then \(r\). For the tensor there are \(O(r^2)\) coefficients of size \(O(1/(rR))\). Thus \(E\) is a local sum in the smaller box with coefficient bound \(C/R\). Using \eqref{eq:3.15} with the roles of \(X,B\) there played by \(E,X\) gives
\begin{equation}\label{eq:3.38}
(X,D\circ E)=\nu(\delta_k^1(X\circ E))
       +\tfrac14\nu([E,[D,X]])+\varepsilon_k^1(E\circ X).
\end{equation}
The double commutator is bounded by \(Cr^2/(sR^2)\) by \eqref{eq:3.13}.

Global \(\mathrm{SU}(2)\) invariance gives \(\nu(\delta_1^1(X\circ E))=0\) by differentiating a simultaneous rotation. Consequently, with \(\ell=k-k(z)\),
\begin{equation}\label{eq:3.39}
\nu(\delta_k^1(X\circ E))=(\delta_\ell^1 X,E)+(X,\delta_\ell^1 E).
\end{equation}
Only the expectation of the derivative of the whole product was set to zero. On the smaller box and an enlarged edge collar, \(|\ell|\le Cr/s\) and the unit differences are bounded by \(C/s\). One can localize \(\ell\) there as in Lemma~\ref{lem:3.4}. The two vector derivatives are
\begin{equation}\label{eq:3.40}
\begin{aligned}
 \delta_\ell^1 X&=J^3(\bar\ell q)+Q_2(d\ell\,q),\\
 \delta_\ell^1J^3(\bar h v)&=-J^2(\bar\ell\bar h v)+Q_3(d\ell\,\bar h v).
 \end{aligned}
\end{equation}
The common fields in the currents have size \(O(r/(sR))\), differences \(O(1/(sR))\) and edge remainders \(O(1/(sR))\). Hence each current has second moment norm at most \(Cr^2/(sR)\). Both tensor norms are bounded by \(Cr^2/(sR)\) by coefficient summation. For the remaining derivative \eqref{eq:3.12} gives, in the Heisenberg case,
\begin{equation}\label{eq:3.41}
\begin{aligned}
 \delta_\ell^1 Q_2(dh\,v)
  &=Q_3(\bar\ell\,dh\,v)-\tfrac14 J^2(d\ell\,dh\,v),\\
 \|\delta_\ell^1 Q_2(dh\,v)\|
  &\le Cr^2\left(\frac{r/s}{rR}+\frac1{srR}\right)
  \le C\frac{r^2}{sR}.
 \end{aligned}
\end{equation}
For general invariant pair terms, differentiation at the two endpoints bounds each \(\delta_\ell^1 Q_{2,e}\) by \(C(|\ell(x)|+|\ell(y)|)\), giving the same estimate. Thus \eqref{eq:3.39} is bounded by \(C(r/s)(r/R)^2\) by Cauchy--Schwarz. Integrating \eqref{eq:3.38} gives \(C(r/s+1/s)+o_L(1)\).

It remains to estimate the Jordan associator in \eqref{eq:3.35}. Applying the derivation rule twice gives four terms, each with coefficient \(-1/4\) in that formula,
\begin{equation}\label{eq:3.42}
\begin{aligned}
 [X,[T,D\circ Y]]
   ={}&[T,D]\circ[X,Y]+[X,D]\circ[T,Y]\\
     &+[X,[T,D]]\circ Y+D\circ[X,[T,Y]] .
 \end{aligned}
\end{equation}
The following are bounds on the absolute expectations, with a common constant suppressed.
\begin{equation}\label{eq:3.43}
\begin{array}{c|c|c}
 \text{term}&\text{per pair of centers}&\text{after integration}\\ \hline
 {}[T,D]\circ[X,Y]&\dfrac{r^2}{rs}\dfrac{r^2}{R^2}&r/s\\
 {}[X,D]\circ[T,Y]&\dfrac{r^2}{Rs}\dfrac{r^2}{rR}&r/s\\
 {}[X,[T,D]]\circ Y&\dfrac{r^2}{Rrs}\dfrac{s}{R}&1/r\\
 D\circ[X,[T,Y]]&1\cdot\dfrac{r^2}{rR^2}&1/r
 \end{array}
\end{equation}
For the first row, \eqref{eq:3.13} bounds the commutator norms separately by \(Cr^2/(rs)\) and \(Cr^2/R^2\), even if their two clusters are disjoint. For the second row the respective bounds are \(Cr^2/(Rs)\) and \(Cr^2/(rR)\). The third row uses \(\|[X,[T,D]]\|\le Cr^2/(Rrs)\) and the \textbf{weighted} norm \(|Y|_2\le Cs/R\). The fourth uses \(|D|_2\le C\) by \eqref{eq:3.17} and \(\|[X,[T,Y]]\|\le Cr^2/(rR^2)\). In these last two rows positivity gives \(|\nu(H\circ V)|\le\|H\||V|_2\) for self-adjoint \(H,V\). This keeps the uncommuted large-box factor in the second moment and prevents any loss in \(s/r\). Multiplying by \eqref{eq:3.36} gives the last column and proves \eqref{eq:3.34}.
\end{proof}

\subsection{The same-axis derivative and its square sum}

\begin{lemma}[One field for all scales]\label{lem:3.9}
Use the original cutoff \(m_*\) of Lemma~\ref{lem:3.1} for every \(\widehat J_e^1\). For \(i,j\in\{1,2\}\) define
\begin{equation}\label{eq:3.44}
\begin{aligned}
 D_{ij}(x)
 &=\sum_{e=(u,u'):\,\pi u=x}(d_e)_i
      \left(-i\sum_v(\pi v-x)_j[S_v^1,\widehat J_e^1]\right)
      \quad (x\in B_{3L}),\\
 D_{ij}(x)&=0\quad(x\notin B_{3L}),\qquad
 F_j=\partial_j\chi,\\
 A_{r,z,ij}&=r^{-2}\sum_{x\in\mathbb Z^2}F_j((x-z)/r)D_{ij}(x).
 \end{aligned}
\end{equation}
The inner-region convention for the pointwise expansion is that every relevant small box, including its edge collar, stays inside \(B_{3L}\). In particular \(B_{r+2R_0}(z)\subset B_{3L}\) suffices. One may arrange this by placing the source tests in \(B_{2L}\) and taking \(2r+3R_0<L\). The larger cutoff boxes and the auxiliary affine cutoffs must still fit in the inner algebra as stipulated above. With this convention,
\begin{equation}\label{eq:3.45}
\begin{aligned}
 \|M\|&\le Cr/s,\qquad
 \|[X,M]\|+\|[Y,M]\|\le Cr/(sR),\\
 \frac{s}{r}M
 &=\sum_{i,j}s\partial_i k(z) A_{r,z,ij}
     +O_{\|\cdot\|}(r/s+1/r).
 \end{aligned}
\end{equation}
The first line holds without the anchor buffer. Each \(A_0=A_{r,z,ij}\) is self-adjoint, \(\|A_0\|\le C\), and for bounded \(l\) with differences \(O(1/r)\) and any local or filtered current \(V\) with coefficients \(O(1/r)\),
\begin{equation}\label{eq:3.46}
\|[A_0,V]\|+\|\delta_l^1 A_0\|\le C/r .
\end{equation}

\end{lemma}
\begin{proof}
Set
\[
H_{e,j}=-i\sum_{v'}(\pi v'-x)_j[S_{v'}^1,\widehat J_e^1].
\]
A shell at radius \(n\) contributes at most \(C(1+n)^3e^{-cn}\) by the site count and the coordinate weight. Jacobi and invariance of that shell under constant rotations about axis 1 show that each resulting shell of \(H_{e,j}\) is also invariant about axis 1. Bounded range and multiplicity carry these properties to \(D_{ij}\). The hard cutoff acts only on anchors. Thus \(A_0\) has \(O(r^2)\) anchors with coefficient \(O(r^{-2})\). Summation, \eqref{eq:3.13} and \eqref{eq:3.14} give \eqref{eq:3.46}.

Put \(d_x=\operatorname{dist}_\infty(x,B_r(z))\). On each shell subtract \(h(x)\) in the derivative. Taylor expansion at \(x\), using \(\|\nabla^2 h\|_\infty\le C/r^2\), gives
\begin{equation}\label{eq:3.47}
\delta_h^1\widehat J_e^1
 =\sum_j\partial_j h(x)H_{e,j}+\mathcal R_e,\qquad
 \|\mathcal R_e\|\le Cr^{-2}e^{-c'd_x}.
\end{equation}
Indeed the shell error is at most \(Cr^{-2}(1+n)^4e^{-cn}\). When \(n+R_0<d_x\), both the derivative and its linear approximation vanish on that shell. Summing gives \eqref{eq:3.47}. The same reasoning at first order gives a shell bound \(Cr^{-1}e^{-c'n}e^{-c'd_x}\) for the derivative, with the rate decreased as needed. Since \(\sum_x e^{-c'd_x}\le Cr^2\) by counting successive unit collars, the coefficients \(|dk|\le C/s\) give \(\|M\|\le Cr/s\). In a commutator with \(X\) or \(Y\), the other anchor must meet this shell and has coefficient \(O(1/R)\). Counting its possible positions by a polynomial in \(n\) gives \(Cr/(sR)\). This proves the first line of \eqref{eq:3.45}.

In \((s/r)M\) the sum of the remainders in \eqref{eq:3.47} is bounded by \(Cr^{-1}\sum_x r^{-2}e^{-c'd_x}\le C/r\). In the linear part only \(x\in B_r(z)\) occur. Along the segment from \(y\) to \(x\),
\[
s(dk)_e=\sum_i(d_e)_i\,s\partial_i k(z)
          +O(r/s+1/s)
\]
because \(s\|\nabla^2 k\|_\infty\le C/s\) and \(|d_e|_\infty\le R_0\). The sum of the freezing errors is \(O(r/s+1/s)\) since \(\partial_jh(x)=r^{-1}F_j((x-z)/r)\) and there are \(O(r^2)\) anchors. The buffer permits the replacement of the full anchor field by \eqref{eq:3.44} in this linear term. Collecting the coefficients proves \eqref{eq:3.45}. In particular all dependence on \(k\) in the leading expression occurs through the bounded numbers \(s\partial_i k(z)\).
\end{proof}

\begin{proposition}[Exact continuous-center square sum]\label{prop:3.10}
For distinct scales in \(\{L2^{-j}:j\in\mathbb Z_{\ge0},\ L2^{-j}\ge1\}\), define \(b_r\ge0\) by
\begin{equation}\label{eq:3.48}
b_r^2=L^{-2}\sum_{i,j}\int_{\mathbb R^2}|A_{r,z,ij}|_2^2\,d^2z .
\end{equation}
Then
\begin{equation}\label{eq:3.49}
\sum_r b_r^2\le C L^{-2}\sum_{i,j,x}|D_{ij}(x)|_2^2\le C .
\end{equation}
The estimate also holds on any dyadic progression of scales at least one.

\end{proposition}
\begin{proof}
Quotient the real self-adjoint inner algebra by the null space of \eqref{eq:3.4}, complete it, and take its Hilbert space complexification \(\mathcal H\). A self-adjoint \(V\) represents a vector of norm \(|V|_2\). Fix \(i,j\). With \(Q=[-1/2,1/2)^2\), set
\[
\mathcal D(\theta)=\sum_{x\in\mathbb Z^2}D_{ij}(x)e^{-2\pi i x\cdot\theta},
 \qquad
 \widehat F_j(\xi)=\int_{\mathbb R^2}F_j(t)e^{-2\pi i t\cdot\xi}\,d^2t .
\]
The field is a finite sum and \(\mathcal D\) is periodic with period lattice \(\mathbb Z^2\). In the Fourier transform in the \textbf{continuous variable} \(z\), substitute \(z=x-rt\). The Jacobian cancels \(r^{-2}\), giving
\[
\widehat{A_{r,\cdot,ij}}(\xi)=\mathcal D(\xi)\widehat F_j(-r\xi).
\]
Plancherel in the finite-dimensional span of the field, followed by the partition \(\mathbb R^2=\bigcup_{n\in\mathbb Z^2}(Q+n)\), gives the exact identity
\begin{equation}\label{eq:3.50}
\int_{\mathbb R^2}|A_{r,z,ij}|_2^2\,d^2z
 =\int_{[-1/2,1/2)^2}\|\mathcal D(\theta)\|_{\mathcal H}^2
   \sum_{n\in\mathbb Z^2}
     |\widehat F_j(-r(\theta+n))|^2\,d^2\theta .
\end{equation}
There is no spatial interpolation or discretization error.

Since \(\widehat F_j(\xi)=2\pi i\xi_j\widehat\chi(\xi)\), smooth compact support gives \(|\widehat F_j(\xi)|\le C\min(|\xi|,|\xi|^{-2})\), with value zero at zero. For \(n=0\) sum the squares using \((r|\theta|)^2\) up to \(r|\theta|=1\) and \((r|\theta|)^{-4}\) above it. Both geometric sums are uniformly bounded, including \(\theta=0\). For \(n\ne0\), coordinatewise \(|\theta_i+n_i|\ge |n_i|/2\) whenever \(n_i\ne0\). Thus
\begin{equation}\label{eq:3.51}
\sup_{\theta\in Q}\sum_r\sum_{n\ne0}
 |\widehat F_j(-r(\theta+n))|^2
 \le C\sum_r r^{-4}\sum_{n\ne0}|n|^{-4}\le C .
\end{equation}
Tonelli's theorem and orthogonality of the exponentials now bound the summed integral by \(C\int_Q\|\mathcal D(\theta)\|_{\mathcal H}^2\,d^2\theta=C\sum_x |D_{ij}(x)|_2^2\). There are \(O(L^2)\) anchors of uniformly bounded norm. Sum over \(i,j\) and divide by \(L^2\). This proves \eqref{eq:3.49} for arbitrary inhomogeneous couplings and arbitrary admissible \(\nu\). No translation invariance, differentiation of the hard boundary or subtraction of means entered the proof. The single common field in \eqref{eq:3.44} is essential in summing the multipliers.
\end{proof}

Pointwise cancellation at a fixed center cannot replace the spatially averaged square sum \eqref{eq:3.49}, even for a constant field or a half-plane array of independent antiferromagnetic dimers; exact Poisson sampling errors, the nonvanishing half-plane dimer limit, and optimality of the square-sum exponent are established in Appendix~\ref{app:obstructions} (Proposition~\ref{prop:7.10}, Example~\ref{ex:7.11}, and Theorem~\ref{thm:7.12}).

\subsection{A current multiplied by a wavelet coefficient}

\begin{lemma}[Ordered products of gradient currents]\label{lem:3.11}
Let \(A=A_0=A_{r,z,ij}\). Let \(T'=T_l^1\), \(Y'=J^3(dp)\) be scale-\(r\) gradient operators as in Lemma~\ref{lem:3.3}. For \(B'=T'\circ Y'\) or \(B'=Y'\),
\begin{equation}\label{eq:3.54}
\begin{aligned}
 \|[A,B']\|_{2,\nu}&\le C/r,\qquad
 \|[A,[A,B']]\|\le C/r^2,\\
 \|AB'\|_{2,\nu}+\|B'A\|_{2,\nu}
 &\le C\bigl(|A|_2^{1/2}+1/r\bigr).
 \end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
Write \(C_T=[A,T']\), \(C_Y=[A,Y']\). In \eqref{eq:3.13} the coefficients of \(A,T',Y'\) are \(O(r^{-2}),O(r^{-1}),O(r^{-1})\). Even when the boxes coincide, this gives
\begin{equation}\label{eq:3.55}
\begin{aligned}
 \|C_T\|+\|C_Y\|&\le C/r,\\
 \|[Y',C_T]\|+\|[T',C_Y]\|&\le C/r^2,\\
 \|[A,C_T]\|+\|[A,C_Y]\|&\le C/r^3.
 \end{aligned}
\end{equation}
To leave each uncommuted current on the right, expand and commute once more,
\begin{equation}\label{eq:3.56}
\begin{aligned}
 [A,T'\circ Y']
 &=\tfrac12(C_TY'+T'C_Y+C_YT'+Y'C_T)\\
 &=C_TY'+C_YT'+\tfrac12([Y',C_T]+[T',C_Y]).
 \end{aligned}
\end{equation}
Consequently
\[
\|[A,T'\circ Y']\|_{2,\nu}
 \le \|C_T\||Y'|_2+\|C_Y\||T'|_2+C/r^2\le C/r
\]
by \eqref{eq:3.17}. For the second commutator, the product rule gives \([A,C_T]\circ Y'+2C_T\circ C_Y+T'\circ[A,C_Y]\), bounded in operator norm by \(C/r^2\) using \eqref{eq:3.55} and \(\|T'\|+\|Y'\|\le Cr\). The case \(B'=Y'\) follows immediately from \eqref{eq:3.55}.

For either \(B'\), Lemma~\ref{lem:3.3} gives \(\nu((B')^4)+\nu((B')^2)\le C\) by expanding the words. Use the exact identities
\begin{equation}\label{eq:3.57}
\begin{aligned}
 2A(B')^2 A
 &=A^2(B')^2+(B')^2A^2-[A,[A,(B')^2]],\\
 {}[A,[A,(B')^2]]
 &=[A,[A,B']]B'+B'[A,[A,B']]+2[A,B']^2.
 \end{aligned}
\end{equation}
In expectation the first two terms of the second line each cost \(C/r^2\) by the second commutator bound and \(|B'|_2\le C\). Since \([A,B']\) is skew-adjoint, \(\nu([A,B']^2)=-\|[A,B']\|_{2,\nu}^2\). Hence
\[
\|B'A\|_{2,\nu}^2
 \le\sqrt{\nu(A^4)\nu((B')^4)}+C/r^2
 \le C|A|_2+C/r^2 .
\]
Here \(A^4\le\|A\|^2 A^2\). Taking a square root and using \(AB'=B'A+[A,B']\) proves \eqref{eq:3.54}.
\end{proof}

\begin{proposition}[Weighted projection estimate]\label{prop:3.12}
For \(A_0\) as above and every normalized scale-\(r\) projection test \(v\) in \eqref{eq:3.16},
\begin{equation}\label{eq:3.58}
\|A_0J^2(v)\|_{2,\nu}
 \le C\bigl(|A_0|_2^{1/4}+r^{-1/2}\bigr)+O(e^{-cL})
 \le C|A_0|_2^{1/4}+o_L(1).
\end{equation}
No vanishing mean of \(A_0\) is assumed.

\end{proposition}
\begin{proof}
\emph{Proof strategy.} Expressing the projected bond current through the localized non-Abelian rotation identity pairs the wavelet coefficient $A_{r,z,ij}$ with an exponentially localized filter; a short finite-depth moment iteration controls the resulting Jordan associators and boundary cutoffs uniformly in scale $r\le L$.

Use \eqref{eq:3.21}--\eqref{eq:3.22} at \(t=r\), retaining both coordinate directions. Write \(A=A_0\), \(X'=J^2(v)\), \(K'=A^2\circ X'\). In a summand of the decomposition suppress \(i\) on \(T_i',Y_i'\) and put \(\delta=\delta_{l_i}^1\). By Lemma~\ref{lem:3.4} and \eqref{eq:3.13},
\begin{equation}\label{eq:3.59}
\begin{aligned}
 |X'|_2+|\delta X'|_2+\|E'\|&\le C,\qquad \|X'\|\le Cr,\\
 \|[A,X']\|+\|[A,\delta X']\|&\le C/r,\qquad
 \|[A,E']\|\le C/r^2 .
 \end{aligned}
\end{equation}
Indeed \(\delta X'\) is a projection current with coefficients \(O(1/r)\) plus a tensor sum with coefficients \(O(1/r^2)\). All terms of \(E'\), including the tensor from the affine extension, have coefficients \(O(1/r^2)\).

Substitution in the first slot of \((X',K')\) and \eqref{eq:3.15} give
\begin{equation}\label{eq:3.60}
\begin{aligned}
 (X',K')={}&(E',K')+\sum_{i=1}^2\bigl\{
 -(T'\circ Y',K')+(Y',A^2\circ\delta X')\\
 &\qquad +(Y',\delta(A^2)\circ X')
  +\tfrac14\nu([Y',[T',K']])\bigr\}
  +O(e^{-cL}).
 \end{aligned}
\end{equation}
All omitted normalization errors are bounded by an exponential times a fixed polynomial, absorbed by reducing \(c\).

For the first two terms in braces take \((B',D')=(T'\circ Y',X')\) or \((Y',\delta X')\). The order of the factors can be verified from
\begin{equation}\label{eq:3.61}
\begin{aligned}
 (B',A^2\circ D')&=\tfrac12\operatorname{Re}
      \nu(B'A^2D'+B'D'A^2),\\
 B'A^2D'&=(AB')^*AD',\\
 B'D'A^2&=(AB')^*D'A+B'[D',A]A .
 \end{aligned}
\end{equation}
The last line uses \(D'A^2=AD'A+[D',A]A\). The two right factors have \(\|AD'\|_{2,\nu}+\|D'A\|_{2,\nu}\le 2\|A\||D'|_2+\|[D',A]\|\le C\). The last expectation is at most \(|B'|_2\|[D',A]\|\|A\|\le C/r\). Thus Cauchy--Schwarz and \eqref{eq:3.54} give
\begin{equation}\label{eq:3.62}
|(B',A^2\circ D')|\le C\bigl(|A|_2^{1/2}+1/r\bigr).
\end{equation}
For \((E',K')\) use \eqref{eq:3.61} with \(B'=E',D'=X'\). Now \(\|AE'\|_{2,\nu}\le\|E'\||A|_2+\|[A,E']\|\le C|A|_2+C/r^2\). This term is therefore \(O(|A|_2+1/r)\).

For the derivative on \(A^2\), put \(H=\delta(A^2)=(\delta A)A+A(\delta A)\). The shells in \(\delta A\) have coefficient \(O(r^{-3})\) by \eqref{eq:3.14}. Hence \(\|H\|\le C/r\) and \(\|[X',\delta A]\|\le C/r^2\). Expanding \([X',H]\) gives at most \(2\|A\|\|[X',\delta A]\|+2\|\delta A\|\|[X',A]\|\le C/r^2\). It follows that
\[
|H\circ X'|_2\le\|H\||X'|_2+\tfrac12\|[X',H]\|\le C/r .
\]
Pairing with \(Y'\) costs only a bounded factor.

For the last term in braces the full expansion is
\begin{equation}\label{eq:3.63}
\begin{aligned}
 [Y',[T',A^2\circ X']]
 ={}&[Y',[T',A^2]]\circ X'+[T',A^2]\circ[Y',X']\\
    &+[Y',A^2]\circ[T',X']+A^2\circ[Y',[T',X']].
 \end{aligned}
\end{equation}
The first double commutator with \(A^2\) is bounded by \(2\|A\|\|[Y',[T',A]]\|+2\|[Y',A]\|\|[T',A]\|\le C/r^2\). In the two middle terms the commutators with \(A^2\) cost \(C/r\) and those between two currents cost \(C\). The final double commutator of currents costs \(Cr^2 r^{-3}=C/r\). Thus the four operator norms are bounded respectively by \(C r^{-2}r,\ C r^{-1},\ C r^{-1},\ C r^{-1}\).

Finally, multiplying out the Jordan products gives
\begin{equation}\label{eq:3.64}
(X',K')=\|AX'\|_{2,\nu}^2+\tfrac14\nu([X',[X',A^2]]).
\end{equation}
The double commutator here is bounded by \(2\|A\|\|[X',[X',A]]\|+2\|[X',A]\|^2\le C/r^2\). Combining \eqref{eq:3.60}--\eqref{eq:3.64} yields
\[
\|AX'\|_{2,\nu}^2
 \le C\bigl(|A|_2^{1/2}+|A|_2+1/r\bigr)+O(e^{-cL}).
\]
Since \(|A|_2\le C\), the square root proves \eqref{eq:3.58}.
\end{proof}

\subsection{Integration over the centers}

\begin{theorem}[Global and local cross-scale bounds]\label{thm:3.13}
Let \(r\) belong to the dyadic progression of Proposition~\ref{prop:3.10} and \(r\le s\le R\le L\). Use the same \(\nu,L\), bump and original edge truncation throughout. For normalized tests at \(R=L\) satisfying the inner-region and anchor conventions of Lemma~\ref{lem:3.9},
\begin{equation}\label{eq:3.65}
|(P_r(f),U_s(g))|\le C\bigl(r/s+b_r^{1/4}\bigr)+o_L(1).
\end{equation}
For \(R<L\) let \(f_w,g_w\) be measurable families of normalized scale-\(R\) tests supported in \(B_{C_0R}(w)\) with the stated inner-region conventions. Put \(F_w=(R/L)f_w\) and \(G_w=(R/L)g_w\). Then
\begin{equation}\label{eq:3.66}
\int_{B_{2L}} |(P_r(F_w),U_s(G_w))|\,\frac{d^2w}{R^2}
 \le C\bigl(r/s+b_r^{1/4}\bigr)+o_L(1).
\end{equation}
For every normalized individual scale-\(R\) test and the corresponding local families,
\begin{equation}\label{eq:3.67}
|U_r(f)|_2^2\le C+o_L(1),\qquad
 \int_{B_{2L}}|U_r(F_w)|_2^2\,\frac{d^2w}{R^2}\le C+o_L(1).
\end{equation}

\end{theorem}
\begin{proof}
\emph{Proof strategy.} Combining Proposition~\ref{prop:3.8} with the weighted projection bound of Proposition~\ref{prop:3.12} reduces the cross-scale pairing $(P_r(f),U_s(g))$ to an integral of the same-axis wavelet field $A_{r,z,ij}$ against local scale-$r$ currents. Applying H\"older's inequality $(8,8/7)$ across centers and feeding in the exact continuous-center Plancherel square sum of Proposition~\ref{prop:3.10} yields the uniform bound~\eqref{eq:3.65}.

We first keep the two scale-\(R\) tests unscaled and estimate a near pair in \eqref{eq:3.33}. The exact rearrangement
\begin{equation}\label{eq:3.68}
(X,M\circ Y)=\operatorname{Re}\nu((MX)^*Y)
      +\tfrac12\operatorname{Re}\nu(X[Y,M])
\end{equation}
puts the small-box current beside \(M\) on the same side of Cauchy--Schwarz. The second term has magnitude at most \(C(r/R)\,r/(sR)=C(r/R)^2/s\) by \eqref{eq:3.45}. For the first, \((R/r)m_h f\) is a normalized scale-\(r\) test up to a fixed constant by Lemma~\ref{lem:3.4}. Applying \eqref{eq:3.58} to each coefficient of \eqref{eq:3.45} gives
\begin{equation}\label{eq:3.69}
\begin{aligned}
 \|MX\|_{2,\nu}
 &\le C\frac rs\frac rR
 \left(\sum_{ij}|A_{r,z,ij}|_2^{1/4}+\frac rs+r^{-1/2}\right)
 +O(e^{-cL}).
 \end{aligned}
\end{equation}
In particular the operator norm remainder acts on the left of \(X\), where it costs \(O((r/s)(r/s+1/r))|X|_2\). Multiplying by \(|Y|_2\le Cs/R\) and using \(1/s\le1/r\) yields
\begin{equation}\label{eq:3.70}
|(X,M\circ Y)|\le
 C\left(\frac rR\right)^2
 \left(\frac rs+\sum_{ij}|A_{r,z,ij}|_2^{1/4}+r^{-1/2}\right)
 +O(e^{-cL}).
\end{equation}
For any centers, including ones without the anchor buffer, \eqref{eq:3.68} also gives the coarse bound
\begin{equation}\label{eq:3.71}
|(X,M\circ Y)|\le
 |X|_2\left(\|M\||Y|_2+\tfrac12\|[Y,M]\|\right)
 \le C(r/R)^2 .
\end{equation}
This last use of \(\|M\|\) suffices for equal scales.

For fixed \(z\), the \(s\)-center integral of the near indicator is bounded by \(C\) by \eqref{eq:3.36}. Separated terms are treated as in Proposition~\ref{prop:3.8}. For \(R=L\), the prefactor and the \(r\)-center measure in \eqref{eq:3.70} give \((r/L)^2d^2z/r^2=d^2z/L^2\), apart from \(c_\chi\). The possible centers \(z\) form a set \(\Omega\) of area \(O(L^2)\), so the remaining measure can be taken as \(d\sigma_L=L^{-2}\mathbf1_{\Omega}\,d^2z\).

For the local families take the absolute value before integrating in \(w\). Bilinearity multiplies every unscaled estimate by \((R/L)^2\). In particular \eqref{eq:3.34} integrates with factor \((R/L)^2|B_{2L}|/R^2=O(1)\). For the same-axis term the exact cancellation is
\begin{equation}\label{eq:3.72}
\left(\frac RL\right)^2
 \frac rs\frac rR\frac sR\,\frac{d^2z}{r^2}
 =\left(\frac RL\right)^2\left(\frac rR\right)^2
       \frac{d^2z}{r^2}=\frac{d^2z}{L^2}.
\end{equation}
If \(m_h f_w\ne0\), then \(|w-z|_\infty\le C_0R+r+O(R_0)\le C_1 R\). Hence the multiplicity and the remaining measure satisfy
\begin{equation}\label{eq:3.73}
\begin{aligned}
 m_R(z)&=\int_{B_{2L}}\mathbf1_{\{m_h f_w\ne0\}}\,\frac{d^2w}{R^2}
       \le C,\qquad \int_{\mathbb R^2}m_R(z)\,d^2z\le CL^2,\\
 d\sigma_R(z)&=L^{-2}m_R(z)\,d^2z .
 \end{aligned}
\end{equation}
The second bound follows either by Fubini using the active \(z\)-area \(O(R^2)\) for each \(w\), or from the bounded multiplicity and the \(O(L^2)\) area of its support. No \(L/R\) factor remains.

For either measure \(\sigma=\sigma_L,\sigma_R\) put \(a_r(z)=(\sum_{ij}|A_{r,z,ij}|_2^2)^{1/2}\). Finite-dimensional H\"older gives \(\sum_{ij}|A_{r,z,ij}|_2^{1/4}\le4^{7/8}a_r(z)^{1/4}\). Applying H\"older with exponents \(8,8/7\), using \(\sigma(\mathbb R^2)\le C\) and \(d\sigma\le C L^{-2}d^2z\), gives
\begin{equation}\label{eq:3.74}
\begin{aligned}
 \int a_r^{1/4}\,d\sigma
 &\le \left(\int a_r^2\,d\sigma\right)^{1/8}
       \sigma(\mathbb R^2)^{7/8}\\
 &\le C\left(L^{-2}\int a_r^2\,d^2z\right)^{1/8}
 = C(b_r^2)^{1/8}=Cb_r^{1/4}.
 \end{aligned}
\end{equation}
This proves both estimates on adding \eqref{eq:3.34}. The explicit algebraic remainders \(1/r,1/s,r^{-1/2}\) vanish in the prescribed order of limits, as do the integrated polynomial times exponential tails.

For completeness, if the source endpoints are in \(B_{3L}\) but a small box crosses the artificial anchor boundary, the affected active \(z\)'s are within \(2r+O(R_0)\) of \(\partial B_{3L}\). Provided the weighted identities still hold throughout the enlarged inner region, use \eqref{eq:3.71} on this strip instead of the pointwise expansion. Its area is at most \(CLr\), and either remaining measure gives it mass at most \(Cr/L\le Cr/s\). This justifies the integrated bounds even with such boundary crossings.

Finally \eqref{eq:3.71} and \eqref{eq:3.36} give \(|\mathcal A_{r,r}(f,f)|\le C+o_L(1)\) for any individual normalized test. Equations \eqref{eq:3.34} and \eqref{eq:3.31} and symmetry of the pairing now give
\[
\begin{aligned}
 |U_r(f)|_2^2
 &=C(f,f)-(P_r(f),J^3(f))-(P_r(f),U_r(f))\\
 &\le C+o_L(1).
 \end{aligned}
\]
Scaling and integrating gives the second assertion of \eqref{eq:3.67}. The sequence in \eqref{eq:3.48} depends on the field and \(\nu,L\) alone once the bump is fixed. In particular \eqref{eq:3.49} bounds the number of scales with \(b_r^{1/4}>\epsilon\) by \(C\epsilon^{-8}\) simultaneously for all admissible \(R\) and all test families.
\end{proof}

\section{Uniform annulus operators, sharp rotation constants, and sparse correlations}\label{sec:annulus-sparse}

This section completes the proof of Theorem~\ref{thm:B}. One can choose a single state- and weight-independent annulus observable $V_L$ whose exterior-weighted second moment is arbitrarily small relative to the normalization in \eqref{eq:4.1}, yielding arbitrary-power decay at a single center and uniform multi-center sparse decay $D^{-p|\mathcal X|}$ across all finite-dimensional $SU(2)$, $SU(N)$ ($N\ge 2$), and $SO(N)$ ($N\ge 3$) models.

\emph{Proof strategy.} Averaging the multi-scale annulus operators $U_{r_j}(d\phi_L)$ over $N$ well-separated dyadic scales turns the Plancherel square sum~\eqref{eq:3.1} and bin-pigeonhole Gram control into an arbitrarily small rotation-averaged second moment once $N$ is fixed sufficiently large, and exact $SU(2)$ spherical-harmonic evaluation constants ($35$ generally, $8$ for $V_L$, $3$ axially) remove the Haar average uniformly in the state and exterior weight. Iterating this contraction across concentric annuli yields arbitrary-power one-center decay, while a multi-factor shell normalizer with exponential spatial tails inductively propagates the contraction across arbitrarily many linearly counted centers without accumulating any factor depending on $|\mathcal X|$.

\subsection{Setting and conclusions}

Use the square lattice with \(B_t(x)=\{y:|y-x|_\infty\le t\}\), also allowing a fixed finite number of sites over each lattice point. In the latter case, distances, balls and coordinates refer to the planar projection. A box has the induced coordinates. A torus uses periodic distance, with the small construction balls embedded in coordinate charts. Large shells may wrap around the torus. Write \(B_t=B_t(0)\) after choosing a center. In finite volume supports are intersected with the volume.

At each site take a finite dimensional unitary representation of \(SU(2)\) with Hermitian generators \(S^a\), \([S^a,S^b]=i\sum_c\epsilon_{abc}S^c\), of uniformly bounded norm. In the spin model the representation has spin \(S\). Write \(K=\beta H=\sum_e K_e\), with \(0<\beta<\infty\). Each two-site term is self-adjoint, has uniformly bounded norm, has projected range at most \(R_0\ge1\), and commutes with every \(S_u^a+S_v^a\) for \(e=(u,v)\). The number of incident terms per site is bounded. Zero terms, missing bonds and either sign of a Heisenberg coupling are allowed. The unperturbed states are finite Gibbs states and arbitrary infinite-volume KMS states at inverse temperature one for the dynamics of \(K\). The observable algebra on a set is the tensor product of its site matrix algebras, with norm closure for infinite sets. Write \(\alpha_g\) for global rotation. Haar measures have mass one. The finite expectation is \(\operatorname{Tr}(e^{-K}A)/\operatorname{Tr}(e^{-K})\). Our dynamics convention is \(\tau_t(A)=e^{itK}Ae^{-itK}\) in finite volume and its local norm limit in infinite volume. The KMS condition means that \(\omega(A\tau_t(B))\) and \(\omega(\tau_t(B)A)\) are respectively the lower and upper boundary values of a bounded continuous function on the closed strip \(0\le\operatorname{Im}t\le1\), analytic in its interior, for every pair \(A,B\).

Fix a real smooth planar \(\phi\) equal to one on \(B_{1.3}\) and zero outside \(B_{1.7}\). Put \(\phi_L(y)=\phi(y/L)\), using the same formula at continuous centers. Scalar parameters \(h\) below are real, of finite support on the columns and constant across layers, with the indicated planar extensions when needed. Write
\[
Q_h^a=\sum_y h(y)S_y^a,\qquad \delta_h^a A=-i[Q_h^a,A],\qquad
 \mathcal A_L=B_{2L}\setminus B_L .
\]
A constant parameter on the support of an observable acts there by the corresponding multiple of the global derivation \(\delta^a\). In particular \(S^+=S^1+iS^2\) has \(\delta^3 S^+=-i S^+\).

\begin{theorem}[Annulus and one-center bounds]\label{thm:4.1}
For \(0<q<1\) there is a common \(L_0\) such that whenever \(L\ge L_0\) and \(B_{4L}\) fits in the bulk, there is a self-adjoint \(V_L\) supported in \(\mathcal A_L\), with \(\|V_L\|\le C_q L^2\). It can also be used after averaging about axis 3. In either version, for \(A\) supported off \(\mathcal A_L\) and positive \(W\) supported outside \(B_{4L}\),
\begin{equation}\label{eq:4.1}
\begin{aligned}
 |\omega(\delta_{\phi_L}^3 A)-\omega(V_L A)|
      &\le C_q e^{-cL}\|A\|,\\
 \omega(WV_L^2)&\le q^2\{\omega(W)+e^{-c_*L}\|W\|\}.
 \end{aligned}
\end{equation}
The operator uses only the local interaction and predetermined cutoffs and scales. Neither the operator nor \(L_0\) depends on \(W\), the state, or the auxiliary functional used below. We write \(L_0(q,\beta,S)\) for fixed normalized spin-model data. A variable coupling bound \(b\) enters through \(\beta b\), and fixed geometry, representation and interaction bounds are implicit in the general case.

For every \(p>0\), if \(\operatorname{dist}(x,\operatorname{supp} B)\ge D\), then
\begin{equation}\label{eq:4.2}
|\omega(S_x^+B)|\le C_p(1+D)^{-p}\|B\|.
\end{equation}
In finite volume it suffices that the construction balls of radius \(4L\) used below fit in the bulk. A buffer \(B_{D/2}(x)\) suffices for large \(D\). The support of \(B\) may meet the boundary.

\end{theorem}
\subsection{Two integration identities and the initial normalization}

Orient each bond once. Write \(dh(e)=h(u)-h(v)\), \(\bar h(e)=(h(u)+h(v))/2\), \(d_e=u-v\) in planar coordinates, and
\[
J_e^a=i[K_e,S_u^a],\qquad J^a(F)=\sum_e F(e)J_e^a,\qquad
 Y_h^a=i[K,Q_h^a]=J^a(dh).
\]
The last equality follows by bond invariance. Use \(X\circ B=(XB+BX)/2\). Omitted axes in a single-generator formula are the same throughout that formula.

\begin{lemma}[Integration and locality]\label{lem:4.2}
There are a self-adjoint \(T_h\) and a skew-adjoint \(Z_h\), both linear in \(Y_h\), such that for every observable \(A\),
\begin{equation}\label{eq:4.3}
\omega(T_h\circ A)=\omega(\delta_h A),\qquad
 \omega(Y_h\circ A)=\omega(\delta_h A+[Z_h,A]).
\end{equation}
Each is a sum over \(e\) with coefficient \(dh(e)\) of covariant bond operators. The bond operators are norm-convergent sums over integers \(m\ge0\) of operators supported within distance \(m\) of the bond, of norms at most \(Ce^{-\kappa m}\). The constants are uniform in the state and volume. Every unperturbed state above is rotation invariant.

\end{lemma}
\begin{proof}
Let \(\tau_t\) be the dynamics of \(K\). On a component on which \(\tau_{t/2}\) has frequency \(x\), the multipliers on \(Y_h\) are
\[
t(x)=\tanh(x)/x,\qquad z(x)=-\tfrac12(\coth x-1/x)
\]
with continuous values at zero. Let \(\mu,\mu'\) be the Fourier measures of \(\omega(\tau_{t/2}(Q_h)A)\) and \(\omega(A\tau_{t/2}(Q_h))\), using \(e^{itx}\). These are finite complex measures by stationarity and the spectral theorem for the state-space unitaries implementing time translation. Indeed stationarity follows by taking one KMS argument equal to the identity and extending the bounded strip function periodically in imaginary time. Hence time translation on vectors represented by observables preserves inner products and extends by density. The KMS strip of height two for the second function has the first on its upper edge. Thus \(d\mu=e^{-2x}d\mu'\). Explicitly, Fourier transforming the Cauchy-Riemann equation at height \(y\) gives \(\partial_y\widehat F_y=-x\widehat F_y\) against smooth compactly supported frequency tests. Multiplication by \(e^{yx}\) and passage to the two bounded boundary values gives the relation.

The measures for \(Y_h\) are obtained by multiplying by \(2ix\), by differentiating the local source. The expectation of \(-i[Q_h,A]\) is the integral of \(i\tanh x\,(d\mu+d\mu')\). For \(Y_h\circ A\) the integrand is \(ix(d\mu+d\mu')\). The difference is \(2ix z(x)(d\mu-d\mu')\). This proves \eqref{eq:4.3}, including at zero. The local source has bounded local time derivatives of the first two orders, so the frequency moments used here exist by the spectral theorem and Cauchy-Schwarz.

Integrate \(\tau_{t/2}(J_e)\) against the respective kernels
\[
\sum_{j\ge0}\frac{e^{-a_j|t|}}{a_j},\quad a_j=\pi(j+1/2),
 \qquad
 \frac{i}{2}\operatorname{sgn}(t)\sum_{j\ge1}e^{-\pi j|t|}.
\]
For the odd kernel subtract \(J_e\) in the integrand. The difference is \(O(|t|)\) at zero and gives absolute norm convergence. The transforms follow by integrating each exponential and using
\(\coth x=1/x+\sum_{j\ge1}2x/(x^2+\pi^2 j^2)\) and
\(\tanh x=2\coth(2x)-\coth x\). The first expansion follows by evaluating the cosine series of \(\cosh(xu)\) on \([-1,1]\) at \(u=1\), with constant term \(\sinh(x)/x\) and \(j\)-th coefficient \(2(-1)^j x\sinh(x)/(x^2+\pi^2j^2)\). Both kernels have exponential tails.

Replace the dynamics by that of the induced Hamiltonian on the \(m\)-neighborhood of the bond. Take the result at \(m=0\) and successive differences thereafter. For clarity, for \(B\) on \(Y\) put \(C_B(X,t)=\sup_{\|A\|=1,\,A\text{ on }X}\|[\tau_t(A),B]\|\) in an induced finite system. Differentiating the commutator, using Jacobi and removing the commutator with the self-adjoint sum of the evolved terms meeting \(X\) by unitary conjugation, gives
\[
C_B(X,t)\le 2\|B\|{\bf1}_{X\cap Y\ne\varnothing}
 +2\sum_{e:e\cap X\ne\varnothing}\|K_e\|
     \int_0^{|t|} C_B(e,\operatorname{sgn}(t)s)\,ds .
\]
Successive terms follow chains of overlapping bonds, at most \(|X|C^j\) weighted choices in \(j\) steps. Each chain reaching \(Y\) has \(jR_0\ge\operatorname{dist}(X,Y)\). Multiplying the terms by \(e^{\mu(jR_0-\operatorname{dist}(X,Y))}\) on such chains and summing the factorial series bounds the commutator by \(C|X|\|B\|e^{v|t|-\mu\operatorname{dist}(X,Y)}\). The iteration remainder tends to zero by the same factorial bound. In the Duhamel comparison of full and induced dynamics only crossing bonds contribute, since exterior terms commute with the induced evolution. There are at most \(C(1+m)^2\) crossing bonds at distance at least \(m-O(R_0)\) from the source. The comparison error for a bond source is at most
\[
C|t|(1+m)^2 e^{v|t|-\mu m}
\]
with adjusted constants, and always at most twice the source norm. This comparison also gives norm convergence on local observables. Split the time integral at a sufficiently small positive multiple of \(m\). The factor \(|t|\) handles the odd kernel at zero and the large-time tail handles the rest. This proves the shell bounds after decreasing \(\kappa\). Each induced scalar Hamiltonian intertwines rotations, giving covariance shell by shell.

Finite-volume invariance follows by conjugating the Gibbs density. For an infinite-volume KMS state use the first identity with \(A=T_h^a\). Each axis-\(a\) bond shell is invariant under constant rotations about \(a\). In \(\delta_h^a\) acting on that shell subtract \(h(u)\) from the parameter. Bound each difference \(h(y)-h(u)\) by a sum of nearest-neighbor differences on a planar path of length \(O(m+R_0+1)\). Write \(\nabla_{\rm lat}\) for all planar nearest-neighbor differences, including across absent bonds. Multiplying by \(|dh(e)|\), using \(2|ab|\le a^2+b^2\), and summing gives
\[
0\le\omega((T_h^a)^2)\le\|\delta_h^a T_h^a\|
 \le C\sum_z|\nabla_{\rm lat}h(z)|^2 .
\]
Each path stays within \(C(m+R_0+1)\) of the anchor, so each difference occurs for at most polynomially many anchors, sites and path steps, summable against \(e^{-\kappa m}\). For a fixed support in \(B_b\), \(b\ge2\), take \(h=1\) there, \(h=0\) beyond \(B_M\), and \(h(y)=\log(M/|y|_\infty)/\log(M/b)\) in between. The energy is at most \(C/\log(M/b)\) by counting \(O(k)\) differences at distance \(k\). Equation \eqref{eq:4.3} and Cauchy-Schwarz give \(|\omega(\delta^a A)|\le\omega((T_h^a)^2)^{1/2}\|A\|\to0\). Apply this to all rotated local observables and integrate along rotations. Norm density gives the general assertion.
\end{proof}

Fix \(a=1/20\). Use the superscript \(<\) for shells through \(\lfloor aL\rfloor\), and omit it on \(T,Z\) in inner calculations. Sources, including the endpoints of their active bonds, will lie in \(B_{3L}\). All short operators then belong to the inner algebra on \(B_{4L}\). For \(W\ge0\) outside this ball set
\[
W_0=\int\alpha_g(W)\,dg,\qquad
 \mathcal D_1=\omega(W)+e^{-c_*L}\|W\|,\qquad
 \nu(A)=\omega(W_0 A)/\mathcal D_1,\qquad 0<c_*<\kappa a/2 .
\]
A zero weight needs no estimate. The functional on the inner algebra is invariant, positive by commutation with \(W_0^{1/2}\), and has mass at most one. Insert \(W_0 A\) into \eqref{eq:4.3}. Only the short operators are moved through \(W_0\). With \(\ell(h)=\sum_z|\nabla_{\rm lat}h(z)|\), the two errors are bounded by \(C\ell(h)\|A\|e^{-\kappa aL}\|W\|/\mathcal D_1\), since \(\sum_e|dh(e)|\le C\ell(h)\). Consequently
\begin{equation}\label{eq:4.4}
\begin{aligned}
 \nu(T_h\circ A)&=\nu(\delta_h A)+\mathcal E_T(A),\\
 \nu(Y_h\circ A)&=\nu(\delta_h A+[Z_h,A])+\mathcal E_Y(A),\\
 |\mathcal E_T(A)|+|\mathcal E_Y(A)|&\le C e^{-\gamma L}\ell(h)\|A\|.
 \end{aligned}
\end{equation}
Here and below the displayed positive exponents can be decreased. Only inner positivity, mass at most one, invariance and \eqref{eq:4.4} are used until the rotation average is removed. In particular, no division by \(\nu(1)\) will occur. On this algebra write \(|X|_2=\nu(X^*X)^{1/2}\), and for self-adjoint arguments \((X,B)=\nu(X\circ B)\). The latter is the real part of the state-space pairing. Both satisfy Cauchy-Schwarz by positivity.

\subsection{Local estimates for currents}

A real bond test of scale \(s\ge1\) and amplitude \(b\) has support in a box of radius \(Cs\) and has the form
\[
F(e)=\frac b s\sum_{\mu=1}^2 (d_e)_\mu u_\mu(u)+E(e),\qquad
 \|u_\mu\|_\infty+s\operatorname{Lip}(u_\mu)\le C,\qquad
 |E(e)|\le Cb/s^2 .
\]
The profiles have support in the same enlarged box. Gradients of smooth cutoffs of height \(b\) with derivative bounds \(Cb/s,Cb/s^2\) have this form by Taylor's formula. Bounded smooth multipliers at scale \(s\) preserve it. This definition keeps the first-order dependence on bond displacement even if several bond lengths occur. We require room for smooth affine cutoffs on the profile supports. For profiles in \(B_{2L}\), \(s\le L\), split the box, if needed, by a smooth partition into a bounded number of boxes of radius \(s/20\) with derivative bounds \(C/s\). Such a partition is obtained by translating a fixed bump on a grid and dividing by the sum of the translates on the covered region. Each piece allows a cutoff within \(B_{3L}\). The number of pieces depends only on the displayed fixed support constant. Fixed \(R_0\) margins are understood for large scales.

\begin{lemma}[Second moments]\label{lem:4.3}
For the above tests and smooth scalar profiles \(h\) of scale \(s\), height at most a constant and Lipschitz constant at most \(C/s\), one has
\begin{equation}\label{eq:4.5}
|J^a(F)|_2\le Cb,\qquad
 \nu((Y_h^a)^{2k})+\nu((T_h^a)^{2k})\le C_k
 \quad(1\le k\le4).
\end{equation}
The scalar moment assertion needs only the Lipschitz bound and support of radius \(Cs\). For profiles with bounds multiplied by \(1+n\) the constants grow at most polynomially in \(1+n\). Products of at most four such \(Y,T\) at one scale, with possibly different axes, have bounded \(2\)-seminorm.

\end{lemma}
\begin{proof}
We give the commutator counting used here and later. Regard a sum as anchored at its bonds, with the norm of each radius-\(m\) piece bounded by \(Cw(1+m)^C e^{-\kappa m}\). A current without a filter has only radius zero. In an iterated commutator each newly adjoined support must meet the union already present. Thus for fixed radii every anchor is within \(C_k(1+R_0+\sum m_i)\) of any chosen one. Counting the other anchors costs a fixed polynomial in this quantity. The commutator norm costs at most a factor two per bracket. Summing all radii gives \(C_k\) times the number of choices of the chosen anchor times \(\prod w_i\). For scale \(s\) currents of weight \(C/s\) this is \(C_k s^{2-k}\) for \(k\) entries. A same-axis derivative of a covariant axis component gains another \(C(1+m)^C/s\) per piece by subtracting the anchor value of its parameter. This subtraction also works on any piece invariant about that axis. A general bounded-parameter derivative costs only a polynomial in the radius, by summing over its support.

For \(M=Y_h^a\) use the derivation \(\mathcal L=\delta_h^a+[Z_h^a,\cdot]\), and for \(M=T_h^a\) use \(\mathcal L=\delta_h^a\). The counting just proved bounds \(\mathcal L M\) and each fixed iterated commutator of it with \(M\) in operator norm. Indeed the same-axis derivative has weight \(O(s^{-2})\) and the other term has two connected entries. Apply \eqref{eq:4.4} to \(M^{2k-1}\). Its error is bounded by \(C_k e^{-\gamma L}(1+L)^{2k}\) since \(\|M\|\le Cs\). The main terms are
\(\nu(M^j(\mathcal L M)M^{2k-2-j})\).
If \(j>k-1\), pass the excess left powers through the middle operator by \(MB=BM+[M,B]\), and use the reverse identity when the right exponent is larger. This leaves bounded middle operators between powers at most \(k-1\) on each side. Cauchy-Schwarz and induction from \(\nu(1)\le1\) prove the pure moments. The same proof gives polynomial dependence on the profile bounds.

For mixed products apply the word proof of Proposition~\ref{prop:2.10} with the pure moments just proved and the connected commutator bound above. For a product of length \(k\le4\) that proof uses pure moments only up to \(2k\). In particular, before comparing permutations of eight letters one bounds the seminorm of every three-letter word by the \(k=3\) step, using pure sixth moments. The argument works for any positive invariant inner functional of mass at most one satisfying \eqref{eq:4.4}.

To pass to general tests, put \(D_e^a=(S_u^a-S_v^a)/2\). This is half the difference denoted by \(D_e^a\) in \eqref{eq:2.61}. Then \(J_e^a=i[K_e,D_e^a]\), and
\begin{equation}\label{eq:4.6}
\delta_h^a J_e^b
 =\bar h(e)\sum_c\epsilon_{abc}J_e^c+dh(e)H_e^{ab},
 \qquad H_e^{ab}=[D_e^a,[K_e,D_e^b]]=H_e^{ba}.
\end{equation}
The last equality follows from Jacobi and \([K_e,[D_e^a,D_e^b]]=0\). The \(H_e^{ab}\) form a symmetric tensor under rotations. Its pairing with any vector current vanishes. Indeed an invariant rank-three tensor has vanishing entries unless its indices are all distinct, by the three half turns, and changes sign upon interchanging two different indices by a signed coordinate interchange of determinant one. Symmetry in two indices forces zero.

By scaling, splitting and absorbing a remainder of operator norm \(O(1)\), it is enough to treat \(J^3(\bar u\,dg)\) for \(|u|\le1\), where \(g\) is a smooth cutoff of an affine coordinate divided by \(s\), with the cutoff identically one on the profile support and its \(R_0\)-neighborhood. Subtract the coordinate of the box center before cutting off. Replacing the value of the profile at the first endpoint by its endpoint average costs \(O(s^{-2})\) per bond. Put \(X_n=J^3(\overline{u^n}\,dg)\), \(x_n=|X_n|_2\), \(n\ge1\). In \eqref{eq:4.6}, \(\delta_{u^n}^1Y_g^2=X_n+\) a symmetric tensor term. Pair with \(X_n\) and use \eqref{eq:4.4} on \(Y_g^2\circ X_n\). This gives
\[
x_n^2=\nu(T_{u^n}^1\circ(Y_g^2\circ X_n))
        -(Y_g^2,\delta_{u^n}^1X_n)
        +O((1+n)^C (1+L)^C e^{-\gamma L}).
\]
Use the algebraic identity
\((T\circ X)\circ B-T\circ(X\circ B)=[X,[T,B]]/4\),
obtained by expanding the products. The first term is bounded by \(C(1+n)^C(1+x_n)\) by connected counting and the product estimate. The vector in the second term is \(-J^2((\overline{u^n})^2 dg)\). Its difference from \(-J^2(\overline{u^{2n}}\,dg)\) has norm \(O(n^2/s)\) because the coefficient difference before \(dg\) is \(-(du^n)^2/4\). The tensor term pairs to zero. Rotation invariance identifies the axis-2 seminorm with \(x_{2n}\). Absorbing the linear \(x_n\) by Young's inequality gives \(x_n^2\le C(1+n)^C(1+x_{2n})\). The polynomial growth follows also for nonsmooth \(u^n\) from \(\operatorname{Lip}(u^n)\le Cn/s\). Thus
\[
\log(1+x_1)\le C\sum_{j=0}^{k-1}2^{-j}(1+j)
                 +2^{-k}\log(1+x_{2^k}).
\]
At fixed \(s\), \(x_n\le Cs\) uniformly in \(n\) by summing bond norms. Letting \(k\) tend to infinity proves \eqref{eq:4.5}.
\end{proof}

\subsection{Moving the derivative and comparing scales}

Use \(h_*=\chi\) of \eqref{eq:1.15}, with \(c_\chi\int h_*=c_\chi\int h_*^2=1\). In \(\int_r\) use \(h=h_{r,z}=h_*((\cdot-z)/r)\) and measure \(c_\chi d^2z/r^2\). For each bond set
\[
D_r(e)=\int_r\bar h(e)^2=1-\tfrac14\int_r(dh(e))^2,\qquad
 m_h(e)=\bar h(e)/D_r(e).
\]
The identity uses \(\int_r h(u)^2=\int_r h(v)^2=1\). Thus \(D_r=1+O(R_0^2/r^2)\) uniformly, and \(D_r\ge1/2\) at all scales used. Furthermore
\[
\int_r m_h\bar h=1,\qquad \int_r m_h\,dh=0,\qquad
 \int_r m_h=\frac{c_\chi\int_{\mathbb R^2}h_*}{D_r},\qquad
 \int_r m_h^2=D_r^{-1}.
\]
Thus \(\int_r m_h=D_r^{-1}\). This normalization is used in the local pairing below. All subsequent center measures of the form \(\int_r\) include \(c_\chi\), with fixed factors absorbed in estimates. The definition of \(b_r\) in \eqref{eq:4.11} uses ordinary Lebesgue measure.

Write \(J=J^3\) and define
\begin{equation}\label{eq:4.7}
\begin{aligned}
 X_h(F)&=J^2(m_h F),&
 U_r(F)&=\int_r T_h^1\circ X_h(F),&
 P_r(F)&=J(F)-U_r(F),\\
 C(F,G)&=(J(F),J(G)),&
 C_r(F,G)&=\int_r C(m_hF,m_hG).
 \end{aligned}
\end{equation}
By \eqref{eq:4.6} and the two exact integrals, \(\int_r\delta_h^1 X_h(F)=J(F)\). For \(f=d\phi_L\), the active endpoints have radii between \(1.3L-R_0\) and \(1.7L+R_0\). An active center lies within \(r\) of such an endpoint, and its short sources and shells are within \(r+R_0+aL\) of that center. Take \(r/L\le1/100\), with \(L\) sufficiently large for \(2r+2R_0+aL<0.3L\). Thus all these short operators and \(Z_{\phi_L}^{<}\) lie in \(\mathcal A_L\). There are \(O((L/r)^2)\) units of active center measure. Since \(\|T_h\|\le Cr\) and \(\|X_h(f)\|\le Cr^2/L\), \(\|U_r(f)\|\le CLr\). For \(A\) off the annulus, \eqref{eq:4.3} first gives \(\omega(\delta_{\phi_L}^3 A)=\omega(Y_{\phi_L}^3 A)\) up to the commutator with the omitted \(Z\) shells. Next use \(\delta_h^1 A=0\) at active centers and \eqref{eq:4.3} on \(X_h(f)A\). The short terms give \(U_r(f)A\), and the omitted terms have exponentially small norm after the polynomial center count. Thus
\begin{equation}\label{eq:4.8}
|\omega(\delta_{\phi_L}^3 A)-\omega(U_r(f)A)|
 \le C e^{-cL}\|A\|.
\end{equation}

In the next estimates \(r\le s\le t\le L\), \(s\le L/100\), with the test endpoints in \(B_{2L}\) and a finite list of positive ratios to \(L\) held fixed when \(L\to\infty\). Constants in leading bounds are independent of those ratios. An \(o_L(1)\) may depend on the fixed list, uniformly in the functional. Once \eqref{eq:4.4} holds, any further restriction of short kernels to radii at most \(\min(\lfloor aL\rfloor,\lfloor r/10\rfloor)\) costs at most \(\operatorname{poly}(L)e^{-c\min(aL,r/10)}\) in the inner calculations. Both versions belong to the inner algebra and \(|\nu(B)|\le\|B\|\). This also holds after the finitely many derivatives and center integrations, whose norm costs are polynomial. We always keep the initial cutoff in the definition of \(U_r\).

\begin{lemma}[Pairings]\label{lem:4.4}
For unit-amplitude tests \(F,G\) of scale \(t\) as above,
\begin{equation}\label{eq:4.9}
(P_r(F),J(G))=C_r(F,G)+o_L(1).
\end{equation}
There exist nonnegative \(b_r\), common to the global test and the local tests specified below, such that on the dyadic scales \(r=L2^{-j}\ge1\),
\begin{equation}\label{eq:4.10}
\sum_r b_r^2\le C,\qquad
 |(P_r(F),U_s(G))|\le C(r/s+b_r^{1/4})+o_L(1).
\end{equation}
The second estimate holds for the global tests of scale \(L\). For tests localized by \(m_l\), \(l=h_{t,w}\), with amplitude \(t/L\), it holds \textbf{after integrating the absolute pairing} against \(c_\chi d^2w/t^2\), with the same \(b_r\). More explicitly, for \(f_l=m_lf\) the bound is
\[
\int_t |(P_r(f_l),U_s(f_l))|\le C(r/s+b_r^{1/4})+o_L(1).
\]
The corresponding integrated error in \eqref{eq:4.9} is also \(o_L(1)\).

\end{lemma}
\begin{proof}
\emph{Proof strategy.} We transfer the single-scale annulus replacement and cross-scale pairing estimates of Section~\ref{sec:wavelet} into the exterior-weighted functional $\nu$ by peeling off filter shells outside the annulus collar; the exponential tail of the filter localization enters strictly through the normalizer $\mathcal N$.

At a finer scale \(r\le t\), \(m_hF\) is an amplitude-\(r/t\) test of scale \(r\). In the leading profile use \(h(u)u_\mu(u)\), whose Lipschitz constant is \(O(1/r)\). The endpoint replacement, the factor \(D_r^{-1}\), and the original remainder together cost \(O(1/(rt))\) per bond. This observation also applies with \(s\) in place of \(r\).

For self-adjoint inner \(B\) of polynomial norm, rebracket \((T_h^1\circ X_h(F))\circ B\) by the Jordan identity in Lemma~\ref{lem:4.3} and apply \eqref{eq:4.4} to \(X_h(F)\circ B\). The derivative of its first factor integrates to \(J(F)\). Subtraction from \((J(F),B)\) gives
\[
(P_r(F),B)=-\int_r\left\{(X_h(F),\delta_h^1 B)
                  +\tfrac14\nu([X_h(F),[T_h^1,B]])\right\}+o_L(1).
\]
For \(B=J(G)\), the derivative in \eqref{eq:4.6} leaves only \(-J^2(\bar h G)\) in the pairing. Replacing \(\bar h G\) by \(m_hG\) costs \(O(1/t)\) in operator norm at each center, by the bound on \(D_r-1\). The double commutator has norm \(O(r/t^2)\) by counting \(O(r^2)\) anchors with weights \(1/t,1/r,1/t\). Since \(|X_h(F)|_2\le Cr/t\) by \eqref{eq:4.5} and there are \(O((t/r)^2)\) active center units, both errors are \(O(1/r)\). Rotation invariance gives \eqref{eq:4.9}.

Now use \(B=U_s(G)\), writing \(k=h_{s,y}\), \(X=X_h(F)\), \(X'=X_k(G)\). Temporarily shorten both filters to \(r/10\) as described above. The integrands vanish unless \(|y-z|_\infty\le C s\), since the two sets of short supports are otherwise disjoint. For each active \(z\) this costs \(O(1)\) in \(d^2y/s^2\). All subsequent per-pair estimates are for unit amplitudes.

Expand \([X,[T_h,T_k\circ X']]\) by the product rule. The two terms with three connected entries have norms for the nested bracket bounded respectively by \(Cr/(ts)\) and \(Cr/t^2\), by counting \(O(r^2)\) fine anchors with weights \((1/t,1/r,1/s)\) and \((1/t,1/r,1/t)\), respectively. Their remaining factors have seminorms at most \(Cs/t\) and \(C\), so their expectations cost \(Cr/t^2\) per pair and \(O(1/r)\) after integration, as in \eqref{eq:3.43}. The other two terms are Jordan products of two commutators. The bounds for \([T_h,T_k],[X,X'],[X,T_k],[T_h,X']\) are respectively \(Cr/s,Cr^2/t^2,Cr^2/(ts),Cr/t\). Thus the two products cost \(C(r/t)^2 r/s\). These estimates include the terms in which the two commutators have disjoint supports.

For the derivative of \(X'\) put \(B'=\delta_h^1 X'\). Both \(X\) and \(B'\) are supported within \(r+R_0\) of \(z\) and have seminorm \(O(r/t)\). Indeed \eqref{eq:4.6} gives a vector test with bounded smooth multipliers at scale \(r\) and a tensor with norm at most \(Cr^2/(rt)\). By the Jordan identity and \eqref{eq:4.4},
\[
(X,T_k^1\circ B')=\nu(\delta_k^1(X\circ B'))+O(r^2/(st^2))+o_L(1).
\]
The rebracketing uses a connected triple with weights \(1/t,1/s,1/t\) and \(O(r^2)\) anchors. The active near pairs have measure \(O((t/r)^2)\), giving a total rebracketing cost \(O(1/s)\). Subtract \(k(z)\) from the parameter in the expectation using invariance of \(\nu\). On the fine support this parameter is \(O(r/s)\) with Lipschitz constant \(C/s\). Each of \(\delta_{k-k(z)}^1 X,\delta_{k-k(z)}^1 B'\) has seminorm at most \(C(r/t)(r/s)\). For the vector part this follows from \eqref{eq:4.6} and \eqref{eq:4.5}, since the coefficient profile has gained \(r/s\) in scale-\(r\) units and the difference term has norm \(O(r^2/(st))\). On the tensor part bound the two endpoint parameters separately by \(Cr/s\) and use its norm sum \(Cr/t\). Hence the derivative expectation costs \(C(r/t)^2 r/s\).

It remains to treat \(\delta_h^1 T_k^1\). Use the common initial axis-1 bond filter \(T_e^1\), so \(T_k^1=\sum_e dk(e)T_e^1\). Anchor the bond at the planar position \(x\) of \(u\). Define
\begin{equation}\label{eq:4.11}
\begin{aligned}
 D_{ij}(x)&=\sum_{e:\,u\mapsto x}(d_e)_j
       \sum_v(v-x)_i\,(-i[S_v^1,T_e^1]),\\
 B_{ij,r}(z)&=r^{-2}\sum_x(\partial_i h_*)((x-z)/r)D_{ij}(x),\\
 b_r^2&=L^{-2}\int_{\mathbb R^2}\sum_{i,j=1}^2 |B_{ij,r}(z)|_2^2\,d^2z .
 \end{aligned}
\end{equation}
Here \(v\) in the inner sum runs over sites, using their projected positions. Set \(D_{ij}\) to zero outside \(B_{3L}\). The norm per anchor is bounded by a polynomial shell sum, and each piece is invariant about axis 1 by Jacobi. In particular \(D_{ij}\) is independent of \(r,s\). In computing nearby pairings the common version can be restored after shortening because the norm difference, including the position factors, is \(O(\operatorname{poly}(L)e^{-cr})\) for the scales used. The order of the two spatial indices here is reversed relative to \eqref{eq:3.44}, so \(D_{ij}^{(4)}=D_{ji}^{(3)}\) for the same filters.

Subtract \(h_{r,z}(x)\) in the derivative of each shell by same-axis invariance. Taylor expansion on the shell gives the linear term \(\sum_i(\partial_i h_*)((x-z)/r)(v-x)_i/r\) with remainder \(C(1+m+R_0)^2/r^2\). Also
\(dk(e)=s^{-1}\sum_j(d_e)_j(\partial_j h_*)((z-y)/s)+O((r+1+m)/s^2)\)
for anchors within \(r+R_0+m\) of \(z\), the only contributing anchors. For a fixed shell the Taylor remainders before the factor \(s/r\) cost at most
\[
C(1+m)^C e^{-\kappa m}(r+R_0+m)^2
 \left(\frac{1}{sr^2}+\frac{r+1+m}{s^2 r}\right).
\]
Here the square counts the anchors, \(1/(sr^2)\) comes from the linearization of the fine parameter, and \((r+1+m)/(s^2r)\) comes from replacing the coarse difference by its derivative at \(z\). Summing the shells yields
\[
(s/r)\delta_h^1 T_k^1
    =\sum_{ij}(\partial_j h_*)((z-y)/s) B_{ij,r}(z)+E,\qquad
 \|E\|\le C(r/s+1/r)+o_L(1).
\]
All entries on both sides are sums of shells of weight at most \(C r^{-2}(1+m)^C e^{-\kappa m}\) on these anchors. This follows for the left side by the subtraction just made. Consequently their commutators with \(X'\) are \(O(1/t)\). The error term in the pairing can therefore be put to the left of \(X'\) at cost \(O(|X|_2/t)\), then estimated by \(\|E\||X|_2|X'|_2\) before restoring \(r/s\). This keeps the error linear in \(r/s\).

We verify square summability. Extend \(D_{ij}\) to a step function on unit squares centered at the lattice points, with values in the Hilbert space obtained by quotienting the inner seminorm by its null space. Its squared integral divided by \(L^2\) is bounded. Replacing the sum defining \(B_{ij,r}\) by convolution of the step function with the reflected rescaled derivative costs \(C/r\) pointwise, by the mean value theorem applied on each unit square and \(O(r^2)\) contributing squares. This error is supported in \(B_{5L}\), so its normalized squared integrals sum to \(O(\sum_r r^{-2})=O(1)\). For the convolution, the multiplier in absolute value is bounded by \(C\min(r|\xi|,(r|\xi|)^{-2})\), using zero integral and two integrations by parts. It vanishes at zero. The dyadic sum of its squares is uniformly bounded by two geometric series split at \(r|\xi|=1\). Plancherel in each Hilbert coordinate proves the first bound in \eqref{eq:4.10}. No invariance under spatial shifts enters.

We detail the weighted estimate needed to use this square sum. If \(B=B_{ij,r}(z)\) and \(X_s\) is a unit-amplitude axis-2 test at scale \(s\ge r\), then
\begin{equation}\label{eq:4.12}
|BX_s|_2+|X_s B|_2
 \le C\bigl(|B|_2^{1/4}+s^{-1/4}\bigr)+o_L(1).
\end{equation}
Indeed \(B=B^*\) has bounded norm. A nested commutator starting with \(B\) and adjoining \(j\) scale-\(s\) currents or filtered gradients is bounded by \(C_j s^{-j}\), by using the \(O(r^2)\) fine anchors and the weight \(r^{-2}\). For a bounded scale-\(s\) Lipschitz parameter \(u\), \(\delta_u^1 B\) satisfies the same bounds with an additional \(s^{-1}\) by same-axis subtraction. These bounds also apply with polynomial factors in the shell radii absorbed by summation.

First let \(A\) be a self-adjoint gradient or a Jordan product of two gradients \(Y,T\) at scale \(s\). Then
\[
|BA|_2+|AB|_2\le C(|B|_2^{1/2}+s^{-1/2}).
\]
To check this, for every word \(P\) of at most four gradients, \(|[B,P]|_2\le C/s\). Expand the commutator by the product rule, then move each bracket to the left across preceding letters. All new nested brackets have the bounds just proved and the remaining words have bounded seminorm by Lemma~\ref{lem:4.3}. Thus
\[
|AB|_2^2=\nu(BA^2B)=\nu(B^2A^2)+\nu(B[A^2,B])
 \le |B^2|_2 |A^2|_2+C/s\le C |B|_2+C/s .
\]
The commutator bound gives the other order.

Now split \(X_s\) into the affine pieces of Lemma~\ref{lem:4.3} and bounded remainders. A remainder \(H\) has anchor weight \(O(s^{-2})\), hence \(|HB|_2\le C|B|_2\) and \(\|[B,H]\|\le C/s^2\). For one piece \(X_s=J^2(\bar u\,dg)\) put \(Y=-Y_g^3\), \(T=T_u^1\), \(\delta=\delta_u^1\). Equation \eqref{eq:4.6} gives \(\delta Y=X_s+H\) with another such \(H\), and \(|\delta X_s|_2\le C\) by \eqref{eq:4.5} and the norm sum of the tensor term. Also \(\|[B,\delta X_s]\|\le C/s\). Set \(P=BX_sB\). Then \(|X_sB|_2\le \|B\||X_s|_2+\|[X_s,B]\|\le C\), and
\[
\begin{aligned}
 |BX_s|_2^2
 &= (X_s,P)+O(1/s)\\
 &=\nu((T\circ Y)\circ P)-(Y,\delta P)-(H,P)
                +O(1/s)+o_L(1).
 \end{aligned}
\]
For the first equality the difference is bounded by \(|X_s|_2\|B\|\|[B,X_s]\|\). For the second apply \eqref{eq:4.4} to \(Y\circ P\). The rebracketing error \([Y,[T,P]]\) is \(O(1/s)\). Indeed two brackets on \(B\) contribute \(O(s^{-2})\) times \(\|X_s\|=O(s)\), two on \(X_s\) cost \(O(1/s)\), and split brackets cost at most \(C/s\).

By Cauchy-Schwarz the first main term is bounded by \(|B(T\circ Y)|_2 |X_s B|_2\), and the \(H\) term by \(|BH|_2 |X_s B|_2\). In \(\delta P\), the middle term costs \(|BY|_2|(\delta X_s) B|_2\), with the second factor bounded by commuting \(B\) left. For the two end terms bound \(|\nu(Y(\delta B)X_sB)|\) by \(|Y|_2\|\delta B\||X_sB|_2\) and \(|\nu(YBX_s(\delta B))|\) by \(|BY|_2|X_s(\delta B)|_2\). The latter seminorm is at most \(\|\delta B\||X_s|_2+\|[X_s,\delta B]\|\le C/s\). The terms in the opposite Jordan order are complex conjugates of these two in reversed order. These bounds prove \(|BX_s|_2^2\le C(|B|_2^{1/2}+s^{-1/2})+o_L(1)\). Commuting \(B\) once more gives \eqref{eq:4.12}.

Apply \eqref{eq:4.12} to \(X'\) after extracting \(s/t\). Restoring \(r/s\) and \(|X|_2\le Cr/t\), the derivative of \(T_k\) costs at most
\[
C(r/t)^2\left(r/s+\sum_{ij}|B_{ij,r}(z)|_2^{1/4}
               +s^{-1/4}+1/r\right)+o_L(1)
\]
per pair. The two derivative terms and all commutators have now been counted. At \(t=L\), integration in \(y\) costs \(O(1)\) for each \(z\), and \((r/L)^2 d^2z/r^2=d^2z/L^2\) on a region of area \(O(L^2)\). H\"older bounds the integral of the fourth root by \(C b_r^{1/4}\). For \(F=G=m_l f\) the per-pair estimates acquire \((t/L)^2\) by bilinearity. For a fixed \(z\) only \(|w-z|_\infty\le t+r+2R_0\) contributes, of measure \(O(1)\) in \(d^2w/t^2\). The remaining factor is again \((r/L)^2\), and the same \(B_{ij,r}\) and \(b_r\) apply. The one-center errors in \eqref{eq:4.9} acquire \((t/L)^2\) and are integrated over \(O((L/t)^2)\) units. This proves Lemma~\ref{lem:4.4}.
\end{proof}

\subsection{Local orthogonality and a state-independent average}

\begin{proposition}[Dyadic comparisons]\label{prop:4.5}
Fix integers \(m_0,m,N\), with \(2^{-m_0}\le1/100\) and \(\lambda=2^{-m}\le1/2\). Write
\[
r_j=L2^{-m_0-mj}\quad(1\le j\le N),\qquad
 U_j=U_{r_j},\quad f=d\phi_L,\quad c_0=C(f,f),\quad c_j=C_{r_j}(f,f).
\]
Then \(0\le c_j\le K_0'\) including \(j=0\), with \(K_0'\) independent of the list for sufficiently large \(L\). For \(i<j\),
\begin{equation}\label{eq:4.13}
(U_j(f),U_i(f))=c_0-c_i+O(\lambda+b_{r_j}^{1/4})+o_L(1).
\end{equation}
For \(R=r_i\), \(t=r_j\), \(l=h_{R,w}\), put \(f_l=m_l f\). Let \(\eta\) be smooth, one on \(B_3\) and zero outside \(B_4\), and set
\(p_l(x)=\eta((x-w)/R)(\phi_L(x)-\phi_L(w))\).
With \(\int_R=c_\chi\int d^2w/R^2\), one has
\begin{equation}\label{eq:4.14}
\begin{aligned}
 \int_R C(f_l,f_l)&=c_i,\\
 \int_R C_t(f_l,f_l)&=c_j+O(\lambda)+o_L(1),\\
 \int_R (U_j(f_l),Y_{p_l}^3)&=c_0-c_j+o_L(1),\\
 \int_R |Y_{p_l}^3|_2^2&\le K'.
 \end{aligned}
\end{equation}

\end{proposition}
\begin{proof}
The localized test \(m_h f\) has amplitude \(r/L\) at scale \(r\). Indeed its leading profiles are \(h_{r,z}\) times the rescaled derivatives of \(\phi_L\), and replacing an endpoint value by the average and dividing by \(D_r\) costs \(O(1/(rL))\) per bond. Its squared seminorm bound \(C(r/L)^2\) cancels the active measure \(O((L/r)^2)\). This proves uniform boundedness, and positivity follows from the definitions. For \(r\le s\) expand
\[
(U_r(F),U_s(F))
 = C(F,F)-(P_s(F),J(F))-(P_r(F),U_s(F)).
\]
Equations \eqref{eq:4.9} and \eqref{eq:4.10} give \eqref{eq:4.13} with \(r=r_j\), \(s=r_i\). The larger radius supplies \(c_i\), and the smaller one supplies \(b_{r_j}\). The same expansion at \(r=s\) bounds \(|U_r(f)|_2^2\) by a constant, since the square sum bounds each \(b_r\). Its local integral version gives a uniform diagonal bound for \(\int_R |U_t(f_l)|_2^2\), \(t\le R\), by dropping the subtracted nonnegative term.

We verify the four lines separately.

\begin{enumerate}
\item The definition of \(C_R\) gives the first equality exactly.

\item At the finer center \(z\) write \(h=h_{t,z}\), \(F_z=m_h f\), \(E_{w,z}=(m_l-l(z))m_h f\). On the active bonds \(|m_l-l(z)|\le C(t+R_0)/R+C/R^2\le Ct/R\). To check the test class, use \(l(u)-l(z)\) as the leading multiplier on the \(t\)-box. Its size is \(O(t/R)\) there and its Lipschitz constant is \(C/R\). The endpoint and denominator errors are \(O(1/R)\). Multiplication by \(m_h f\) gives a leading profile with size \(O(t/(RL))\) and first differences \(O(1/(RL))\), with remainder \(O(1/(RL))\) even for different displacements. Thus
   \[
|J(F_z)|_2\le Ct/L,\qquad
    |J(E_{w,z})|_2\le C(t/R)(t/L).
\]
   Expanding the square of \(l(z)J(F_z)+J(E_{w,z})\) costs \(C(t/L)^2 t/R\) beyond its first square. For each \(z\) the relevant \(w\) have \(|w-z|_\infty\le R+t+2R_0\), of normalized measure \(O(1)\), and the \(z\) measure is \(O((L/t)^2)\). The integrated cost is \(O(t/R)\). The leading term integrates exactly to \(c_j\) because \(\int_R l(z)^2=1\) at every continuous \(z\). This use of the bump differs from integrating \(m_l(e)^2=D_R(e)^{-2}\bar l(e)^2\).

\item From \eqref{eq:4.9},
   \[
(U_j(f_l),Y_{p_l}^3)=C(f_l,dp_l)-C_t(f_l,dp_l)+o_L(1).
\]
   Both tests have amplitude \(O(R/L)\) at scale \(R\), as also checked below. The integrated error tends to zero at fixed ratios. Put \(g=\phi_L-p_l\). It is the constant \(\phi_L(w)\) on \(B_{3R}(w)\). The endpoints in \(J(f_l)\) lie in \(B_{R+R_0}(w)\), and \([S_u^3+S_v^3,J_e^3]=0\). Thus \(\delta_g^3 J(f_l)=0\) exactly. Every source bond for \(dg\) has at least one endpoint outside \(B_{3R}(w)\). Its distance from the test is at least \(2R-2R_0\). The initial short cutoff may exceed this distance, so we bound the commutator by summing the shells that can meet the test. This gives
   \[
\|[Z_g^{3,<},J(f_l)]\|
      \le C(R^2/L)\sum_e|dg(e)|
                     \sum_{m\ge2R-2R_0}e^{-\kappa m}
      \le C R^2 e^{-cR}.
\]
   Here \(\|J(f_l)\|\le CR^2/L\) and \(\ell(g)\le C(L+R^2/L)\). Equation \eqref{eq:4.4} therefore gives \(C(f_l,dp_l)=C(f_l,f)+o_L(1)\). The commutator is already in the inner algebra and its bound incurs no exterior normalization factor.
\end{enumerate}

   If \(m_h f_l\ne0\), then \(|z-w|_\infty\le R+t+R_0\). Every endpoint on which \(m_h\) can be nonzero is in \(B_{R+2t+2R_0}(w)\subset B_{3R}(w)\) once \(t/R\le1/2\) and \(R>2R_0\). Hence \(m_hdp_l=m_h f\) on all those bonds. If \(m_h f_l=0\) both pairings vanish. This proves \(C_t(f_l,dp_l)=C_t(f_l,f)\) exactly.

   In both remaining pairings the first argument integrates to \(D_R^{-1}f\) bond by bond. If \(D_R\) is constant over bonds the result is \(D_R^{-1}(c_0-c_j)\). In general \(\|(D_R^{-1}-1)f\|_\infty\le C/(LR^2)\). Its current norm is at most \(CL/R^2\), and after multiplication by \(m_h\) at most \(Ct^2/(LR^2)\). Pairing the latter with a current of seminorm \(Ct/L\) and integrating over \(O((L/t)^2)\) units costs \(Ct/R^2\). Both errors tend to zero at fixed ratios. This proves the third line without any \(O(\lambda)\) loss.

\begin{enumerate}
\item On the cutoff support \(|\phi_L(x)-\phi_L(w)|\le CR/L\). Differentiating the product gives \(\|\nabla p_l\|_\infty\le C/L\), \(\|\nabla^2p_l\|_\infty\le C/(RL)\). Taylor expansion along every allowed bond gives the claimed scale-\(R\) test for \(dp_l\). Thus \(|Y_{p_l}^3|_2\le CR/L\), and the \(w\) measure is at most \(C(L/R)^2\). Indeed \(p_l\ne0\) somewhere requires \(|w|_\infty\le1.7L+4R\), and its nonzero sites lie in \(B_{1.7L+4R}\) since either \(w\) or the site is in \(B_{1.7L}\). The endpoints add at most \(R_0\). These boxes, the fine centers and the affine cutoff neighborhoods all fit within the specified margins for \(R/L\le1/100\) and large \(L\). This proves the final bound and verifies the support conditions used throughout. 
\end{enumerate}

\end{proof}
\begin{theorem}[Pigeonhole argument]\label{thm:4.6}
The operator
\begin{equation}\label{eq:4.15}
\begin{aligned}
 V_L&=\frac1N\sum_{j=1}^N U_j(f),\\
 \nu(V_L^2)&\le C\left[\sqrt{M^{-1}+\epsilon}
  +\frac{1+\epsilon^{-8}+M(1+K_0'/\epsilon)}{N}\right]+o_L(1)
 \end{aligned}
\end{equation}
works simultaneously for all functionals satisfying the inner hypotheses with the common error bound \eqref{eq:4.4}. In particular one can impose \(\nu(V_L^2)\le q^2/35\), or the smaller \(q^2/140\).

\end{theorem}
\begin{proof}
\emph{Proof strategy.} Using the dyadic square sum $\sum_j b_{r_j}^2\le C$, all but $O(\epsilon^{-8})$ scales have small wavelet amplitude, and binning the bounded scalar pairings $c_j$ (matching $(P_j(f),J^3(f))$ up to $o_L(1)$) isolates at most $O(M/\epsilon)$ sparse-bin indices. On every populated bin, the Gram inequality forces $c_j$ within $O(\sqrt{M^{-1}+\epsilon})$ of $c_0$, so the state-independent uniform average $V_L=N^{-1}\sum_{j=1}^N U_j(f)$ achieves an arbitrarily small weighted second moment once $N$ is fixed sufficiently large.

Fix \(0<\epsilon<1/2\), take \(2^{-m}\le\epsilon\), and call \(j\) bad if \(b_{r_j}^{1/4}>\epsilon\). Each bad index contributes more than \(\epsilon^8\) to the square sum, so at most \(C\epsilon^{-8}\) are bad. Partition \([0,K_0']\) into at most \(1+K_0'/\epsilon\) intervals of width at most \(\epsilon\), assigning each endpoint to just one interval. In an interval with at least \(M+1\) good indices choose
\(i<j_1<\cdots<j_M\).
Use \(R=r_i\), \(t_a=r_{j_a}\) and write
\[
G_{ab}=\int_R (U_{j_a}(f_l),U_{j_b}(f_l)).
\]
The integrated diagonal bound gives \(0\le G_{aa}\le C+o_L(1)\). For \(a<b\), the integrated expansion with \(r=t_b\), \(s=t_a\), and the first two lines of \eqref{eq:4.14} give
\[
G_{ab}=c_i-c_{j_a}
    +O(t_a/R+t_b/t_a+b_{t_b}^{1/4})+o_L(1).
\]
The common square sum in Lemma~\ref{lem:4.4} permits this single choice of good indices for all centers. Each off-diagonal entry has absolute value at most \(C\epsilon+o_L(1)\). Consequently
\[
\int_R\left|\frac1M\sum_a U_{j_a}(f_l)\right|_2^2
   =M^{-2}\left(\sum_aG_{aa}+2\sum_{a<b}G_{ab}\right)
   \le C(M^{-1}+\epsilon)+o_L(1).
\]
Pair this mean with \(Y_{p_l}^3\) in the integrated real Hilbert space. Cauchy-Schwarz and the last two lines of \eqref{eq:4.14} give
\[
\left|c_0-\frac1M\sum_a c_{j_a}\right|
        \le C\sqrt{M^{-1}+\epsilon}+o_L(1).
\]
Every value in that interval lies within \(\epsilon\) of the mean. The number of exceptional indices, counting all bad indices and all good indices in less populated intervals, is at most \(E=C\epsilon^{-8}+M(1+K_0'/\epsilon)\). In the full \(N^2\) ordered pairs there are \(N\) diagonal pairs and at most \(2NE\) pairs involving an exception. They have bounded pairings by the diagonal estimate and Cauchy-Schwarz. All other pairs are bounded in absolute value by \(C\sqrt{M^{-1}+\epsilon}+o_L(1)\) by \eqref{eq:4.13}. Summing proves \eqref{eq:4.15}.

Choose \(\epsilon\) small and \(M\) large for the desired target, then \(m\) with \(2^{-m}\le\epsilon\), then \(N\) large. The geometric \(m_0\) was fixed independently. Finally choose \(L_0\) so the smallest radius \(L2^{-m_0-mN}\) clears all fixed margins and the finitely many errors meet the remaining target for every \(L\ge L_0\). The estimates for those errors involve only fixed ratios, inverse radii and polynomials times decaying exponentials, with common constants. The choices of bad indices and intervals may depend on \(\nu\). They enter only the estimate of the sum. Every prescribed index occurs with coefficient \(1/N\) in the operator, including the exceptions. This proves both independence assertions, even when \(\omega(W)/\|W\|\) is arbitrarily small. We henceforth choose the smaller target \(q^2/140\) so that the same operator serves both weighted estimates.
\end{proof}

\subsection{Sharp rotation bounds and the one-center iteration}

\begin{proposition}[Undoing the rotation average]\label{prop:4.7}
Suppose the orbit of a self-adjoint inner observable \(V\) involves only matrix coefficients of spins \(0,1,2\). Then
\begin{equation}\label{eq:4.16}
\omega(W V^2)\le 35\int\omega(W\alpha_g(V)^2)\,dg
            =35\,\omega(W_0 V^2).
\end{equation}
For \(V=V_L\) in \eqref{eq:4.15} one has the stronger bound
\begin{equation}\label{eq:4.17}
\omega(W V_L^2)\le8\int\omega(W\alpha_g(V_L)^2)\,dg
                         =8\,\omega(W_0 V_L^2).
\end{equation}
The two inequalities with the integral hold also with any fixed rotation of \(V\) on the left, even for a noninvariant state. The equalities with \(W_0\) use invariance.

\end{proposition}
\begin{proof}
On the inner algebra take the complex Hilbert space obtained from \(\langle X,Y\rangle_W=\omega(WX^*Y)\) by quotienting the null space. Positivity follows from \([W^{1/2},X]=0\). Apply the point evaluation estimate to \(F(g)=\alpha_g(V)\) in that Hilbert space before taking the square. Let \(D^\ell\) be the unitary spin-\(\ell\) matrices, \(d_\ell=2\ell+1\). For a rectangular matrix \(A\) between two representation spaces, the average of \(D^\ell(g)A D^{\ell'}(g)^*\) intertwines the two actions by Haar invariance. Its kernel and range are invariant, so it vanishes for inequivalent irreducibles. An endomorphism intertwining an irreducible is scalar since the eigenspace of any eigenvalue is invariant. Taking the trace gives \(\operatorname{tr}(A)I/d_\ell\) for equal representations. Applying this to matrix units proves
\[
\int D^\ell_{ij}(g)\overline{D^{\ell'}_{km}(g)}\,dg
 =\delta_{\ell\ell'}\delta_{ik}\delta_{jm}/d_\ell .
\]
Thus for \(F=\sum_{\ell=0}^2\sum_{ij}\sqrt{d_\ell}D^\ell_{ij}F_{\ell ij}\),
\[
\int\|F(g)\|_W^2\,dg=\sum_{\ell ij}\|F_{\ell ij}\|_W^2,\qquad
 \|F(h)\|_W^2\le
 \left(\sum_{\ell ij}d_\ell |D^\ell_{ij}(h)|^2\right)
 \int\|F(g)\|_W^2\,dg.
\]
Unitarity makes the parenthesis \(1^2+3^2+5^2=35\). The scalar function \(\sum_{\ell=0}^2 d_\ell\operatorname{tr}D^\ell(g)\) has value 35 at the identity and squared integral 35, proving optimality on this coefficient space. Finally \(\omega(W\alpha_g(V^2))=\omega(\alpha_{g^{-1}}(W)V^2)\) in an invariant state, proving \eqref{eq:4.16}.

For the actual construction the same two axes occur at every scale. Covariance and bilinearity give a fixed linear map \(\mathcal B\) on complex \(3\)-by-\(3\) matrices with
\[
F(g)=\mathcal B(R_g v R_g^{\mathsf T}),\qquad v=e_1e_2^{\mathsf T},
\]
where \(R_g\) is the spatial rotation on the three generator labels. In fact \(\mathcal B(E_{ab})\) is \eqref{eq:4.15} with axes \(a,b\) substituted for \(1,2\). Under conjugation by \(R_g\) the matrix space splits orthogonally into scalars, antisymmetric matrices and traceless symmetric matrices. The last two are the irreducible spin-1 and spin-2 spaces. To verify irreducibility, identify them by the cross product with the vector space and by \(A\mapsto x^{\mathsf T}A x\) with the harmonic quadratics. In coordinates \(u=x_1+ix_2,\ v'=x_1-ix_2,\ z=x_3\), weight bases for rotations around axis 3 are
\[
(u,z,v'),\qquad
 (u^2,uz,2z^2-uv',v'z,(v')^2).
\]
Any invariant subspace contains every weight component of each of its vectors by circle integration. The complexified rotation \(2z\partial_u-v'\partial_z\) takes each listed entry except the last to a nonzero multiple of the next, as direct differentiation shows. Its conjugate reverses the links. Hence each nonzero invariant subspace is the full space.

Let \(P_-,P_+\) project onto the antisymmetric and traceless symmetric spaces. The trace of \(v\) vanishes and \(P_\pm v=(E_{12}\pm E_{21})/2\), with squared Hilbert-Schmidt norms \(1/2\) each. Write \(x_g=R_gvR_g^{\mathsf T}\). The intertwining calculation just proved gives the positive Gram operator and its inverse on the range,
\[
G=\int |x_g\rangle\langle x_g|\,dg=\tfrac16P_-+\tfrac1{10}P_+,
 \qquad G^+=6P_-+10P_+ .
\]
In components, writing \(\xi=R_g e_1,\ \zeta=R_g e_2\), the Gram identity gives
\[
\int \xi_i\zeta_j\xi_k\zeta_l\,dg
 =\frac{4\delta_{ik}\delta_{jl}-\delta_{il}\delta_{jk}-\delta_{ij}\delta_{kl}}{30}.
\]
Indeed \(P_-\) sends \(A\) to \((A-A^{\mathsf T})/2\) and \(P_+\) sends it to \((A+A^{\mathsf T})/2-\operatorname{tr}(A)I/3\). Thus \(v=GG^+v=\int k(g)x_g\,dg\), where
\[
k(g)=\langle x_g,G^+v\rangle
     =8(R_g)_{11}(R_g)_{22}+2(R_g)_{21}(R_g)_{12},
 \qquad \int |k|^2=\langle v,G^+v\rangle=8 .
\]
All entries here are real. Apply \(\mathcal B\) and Cauchy-Schwarz to obtain \eqref{eq:4.17} at the identity. Left translation gives every evaluation point, since it just changes \(\mathcal B\). The function \(k\) lies in the scalar coefficient space of this orbit and \(k(1)=8\), proving sharpness for that space. Neither sharpness statement presupposes saturation by a particular Gibbs model.
\end{proof}

\begin{lemma}[Axial averaging]\label{lem:4.8}
For the circle \(\gamma_\theta\) about the target axis take \(V_\theta=\gamma_\theta(V_L)\) and \(\overline V_L=\int V_\theta\,d\theta/(2\pi)\), with the parameter taken over a full period of the action on \(V_L\). The rotation of its vector factors has period \(2\pi\). Then
\begin{equation}\label{eq:4.18}
\delta^3\overline V_L=0,\qquad
 \int V_\theta^2\,\frac{d\theta}{2\pi}-\overline V_L^2
 =\int (V_\theta-\overline V_L)^2\,\frac{d\theta}{2\pi}\succeq0 .
\end{equation}
In particular \eqref{eq:4.1} holds for both \(V_L\) and \(\overline V_L\).

\end{lemma}
\begin{proof}
Translation of the circle parameter gives neutrality and expanding the squares gives the operator Jensen inequality without pairwise commutation. Apply the positive inner functional \(X\mapsto\omega(WX)\) to this inequality and use the all-point estimate \eqref{eq:4.16} or \eqref{eq:4.17} followed by \eqref{eq:4.15}. This yields at most \(35\mathcal D_1 q^2/140\). The norm and support bounds follow from \eqref{eq:4.7} and averaging. The first inequality in \eqref{eq:4.1} for the raw operator follows by averaging \eqref{eq:4.8}. For the rotated one, \(\delta_{\phi_L}^3\) commutes with \(\gamma_\theta\), so apply the raw inequality to \(\gamma_{-\theta}(A)\) and use state invariance. Integrate the result. In fact averaging \(v\) under the circle leaves just \(P_-v\), so the squared evaluation constant for this averaged input alone is \(3\) by the same Gram calculation.
\end{proof}

\begin{proof}[Proof of \eqref{eq:4.2}]
By homogeneity let \(\|B\|\le1\). Center the balls at \(x\), fix \(q<8^{-2p-4}\), put \(L_1=\lceil\log^3(2+D)\rceil\), \(L_j=8^{j-1}L_1\), and take the largest \(n\) with \(8L_n<D\). For large \(D\) these scales exist and exceed \(L_0\). Denote the neutral operators by \(V_j\). They have disjoint supports, and \(2L_{j-1}=L_j/4\) puts every previous annulus in the new plateau. For \(A=S_x^+B\) one therefore has
\[
\delta_{\phi_{L_j}}^3\left(A\prod_{i<j}V_i\right)
       =-i A\prod_{i<j}V_i .
\]
The support of this product misses \(\mathcal A_{L_j}\). Iterating the first inequality of \eqref{eq:4.1} and taking absolute values costs at most \(C_q n e^{-cL_1}\|S_x^+\|\prod_j(1+\|V_j\|)\) beyond \(|\omega(A\prod_j V_j)|\). For the square product take \(W=\prod_{i>j}V_i^2\) at step \(j\), a positive operator outside \(B_{4L_j}(x)\). The second inequality in \eqref{eq:4.1}, from the smallest annulus outward, yields
\[
\omega\left(\prod_{j=1}^n V_j^2\right)
 \le q^{2n}+ n e^{-c_* L_1}\prod_j(1+\|V_j\|)^2 .
\]
Here each successive error is multiplied by a power of \(q^2\) at most one. The logarithm of the product bound is \(O_q(\log^2(2+D))\), since \(n=O(\log D)\) and each norm is \(O_q(D^2)\). Cauchy-Schwarz gives \(|\omega(A\prod V_j)|\le\|A\|\omega(\prod V_j^2)^{1/2}\). The errors, also after taking the square root, are smaller than any inverse power, and \(q^n=O(D^{-p})\) since \(n=\log_8 D-O(\log\log D)\). Increase \(C_p\) for bounded \(D\). Norm approximation in the exterior algebra extends the result to all bounded observables in that algebra. This completes Theorem~\ref{thm:4.1}.
\end{proof}

\subsection{Spatial tails and arbitrary exterior products}

\begin{theorem}[Sparse products]\label{thm:4.9}
Fix \(K_0<\infty\) and \(p>0\). Let \(\mathcal X\) be any finite set of centers such that
\begin{equation}\label{eq:4.19}
\operatorname{dist}(x,y)\ge20D\quad(x\ne y),\qquad
 \#(\mathcal X\cap B_m(z))\le K_0(1+m/D)\quad\text{for every }z,\ m\ge0 .
\end{equation}
Require a bulk buffer \(B_{5D}(x)\) at each center in finite volume. On a torus use torus balls in the counting condition. There is \(D_0(p,K_0)\) independent of the number of centers such that
\begin{equation}\label{eq:4.20}
\left|\omega\left(\prod_{x\in\mathcal X} S_x^3\right)\right|
 \le D^{-p|\mathcal X|}\quad(D\ge D_0(p,K_0)).
\end{equation}
\end{theorem}
The proof needs relative control of errors after retaining all distant factors. We first derive two spatial estimates.

\begin{proposition}[Two spatial estimates]\label{prop:4.10}
Write \(R\) for an annulus radius, \(V\) for the raw or neutral operator at this radius, and \(\phi=\phi_R\) in the next formulas. The target axis \(a'\) may be any of the three axes, using a cyclically permuted triple. There are constants \(\sigma,c_1,c_2>0\), \(C_1<\infty\), independent of all exterior factors, such that for \(A\) supported off \(\mathcal A_R\),
\begin{equation}\label{eq:4.21}
\begin{aligned}
 \omega(\delta_\phi^{a'} A)
 &=\omega(VA)+\sum_{m\ge\sigma R}
         \{\omega(E_m A)+\omega(AE'_m)\},\\
 \operatorname{supp} E_m,\ \operatorname{supp} E'_m&\subset B_{C_1m},
 \qquad \|E_m\|+\|E'_m\|\le C_q e^{-c_1m}.
 \end{aligned}
\end{equation}
Here and below shell sums use integer indices. Let \(W=\prod_{\alpha\in\mathcal F}W_\alpha\) be any finite product of positive operators on pairwise disjoint supports outside \(B_{4R}\). Set \(I_m=\{\alpha:\operatorname{supp}W_\alpha\cap B_{C_1m}\ne\varnothing\}\) and \(W_{\rm far}(m)=\prod_{\alpha\notin I_m}W_\alpha\), with empty product one. Then
\begin{equation}\label{eq:4.22}
\omega(WV^2)\le (q/2)^2
 \left\{\omega(W)+\sum_{m\ge\sigma R} e^{-c_2m}
 \left(\prod_{\alpha\in I_m}\|W_\alpha\|\right)\omega(W_{\rm far}(m))\right\}.
\end{equation}
The same \(V\) works in both estimates and for every such family.

\end{proposition}
\begin{proof}[Proof of \eqref{eq:4.21}]
Take the third axis. Use the original cutoff \(M_R=\lfloor aR\rfloor+1\) and split each full filter as its short part plus shells \(m\ge M_R\). Write \(\langle\cdot\rangle_r\) for the arithmetic mean over the predetermined scales within this annulus. Since \(Y_\phi^3,Z_\phi^{3,<}\) commute with \(A\), the second identity of \eqref{eq:4.3} gives
\[
\omega(\delta_\phi^3 A)=\omega(Y_\phi^3 A)
          +\sum_{m\ge M_R}\{-\omega(Z_{\phi,m}^3 A)+\omega(AZ_{\phi,m}^3)\}.
\]
For any one scale, \(X_h=X_h(d\phi)\) commutes with \(A\), and \(\delta_h^1 A=0\) at every active center. Hence
\[
\begin{aligned}
 \omega(Y_\phi^3 A)
 &=\int_r\omega(\delta_h^1(X_h A))\\
 &=\tfrac12\int_r\{\omega(T_h^1 X_h A)+\omega(X_h A T_h^1)\}\\
 &=\omega(U_r(d\phi) A)+\tfrac12\sum_{m\ge M_R}\int_r
       \{\omega(T_{h,m}^1 X_h A)+\omega(A X_h T_{h,m}^1)\}.
 \end{aligned}
\]
Here the middle line uses the full filter. Only \(X_h\) was moved past \(A\) in the long right term. Thus take
\[
E_m=-Z_{\phi,m}^3+\tfrac12\left\langle\int_r T_{h,m}^1 X_h\right\rangle_r,\qquad
 E'_m=Z_{\phi,m}^3+\tfrac12\left\langle\int_r X_h T_{h,m}^1\right\rangle_r .
\]
In particular \(E'_m=E_m^*\). Use \(\sigma=a/2\) and pad by zero for \(m<M_R\). We may take \(C_1\ge 1+4/\sigma\), so that \(4R+m\le C_1m\) on the summation range. This covers the whole inner algebra and every shell from sources in \(B_{3R}\). The bounds
\[
\|Z_{\phi,m}^3\|\le CR e^{-\kappa m},\quad
 \|T_{h,m}^1\|\le Cr e^{-\kappa m},\quad
 \|X_h\|\le Cr^2/R,\quad
 \int_r {\bf1}_{\rm active}\le C(R/r)^2
\]
give a total at most \(C(R+Rr_{\max})e^{-\kappa m}\). Absorb this polynomial since \(m\ge\sigma R\). The equality and bounds survive axial averaging by applying the same rotation to the short and error operators in the identity for the inversely rotated \(A\). All sums converge absolutely.

\end{proof}
\begin{proof}[Proof of \eqref{eq:4.22}]
Define
\[
d_m=\left(\prod_{\alpha\in I_m}\|W_\alpha\|\right)\omega(W_{\rm far}(m)),\quad
 \mathcal D=\omega(W)+\sum_{m\ge\sigma R} e^{-c_2m}d_m,\qquad
 0<c_2<\min\{\kappa,c_1\} .
\]
For a finite family the series converges by the product of norms. If \(\mathcal D=0\), positivity and commutation alone give \(0\le\omega(WV^2)\le\|V\|^2\omega(W)=0\). Otherwise take the inner functional
\(\nu(A)=\omega(W_0 A)/\mathcal D\)
with the entire product rotated by a single common group element. It is positive, invariant and of mass \(\omega(W)/\mathcal D\le1\).

To prove \eqref{eq:4.4} with this denominator, first use the \textbf{full} identities on \(W_0 A\). The derivative of \(W_0\) with the local parameter vanishes. Write \(T_m,Z_m\) for the shells of the chosen source. Keeping their actual positions gives
\[
\begin{aligned}
 \mathcal D\{\nu(T^{<}\circ A)-\nu(\delta A)\}
  &=-\tfrac12\sum_{m\ge M_R}
      \{\omega(T_m W_0 A)+\omega(W_0 A T_m)\},\\
 \mathcal D\{\nu(Y\circ A)-\nu(\delta A+[Z^{<},A])\}
  &=\sum_{m\ge M_R}
      \{\omega(Z_m W_0 A)-\omega(W_0 A Z_m)\}.
 \end{aligned}
\]
This expansion retains the commutator with the exterior weight.

Fix \(g,m\). Put \(N_g=\prod_{\alpha\in I_m}\alpha_g(W_\alpha)\) and \(Q=\alpha_g(W_{\rm far}(m))\). Since on-site rotation preserves each support, \(Q\ge0\) commutes with \(N_g,A,T_m,Z_m\) separately. The near product may fail to commute with either shell. For any \(B\) commuting with \(Q\), including a non-self-adjoint product in its prescribed order, the functional \(\psi_Q(X)=\omega(Q^{1/2}XQ^{1/2})\) satisfies
\[
|\omega(QB)|^2=|\psi_Q(B)|^2
 \le \psi_Q(1)\psi_Q(B^*B)\le \omega(Q)^2\|B\|^2 .
\]
As \(\omega(Q)=\omega(W_{\rm far}(m))\), this is precisely
\[
|\omega(\alpha_g(W_{\rm far}(m))B)|
 \le\omega(W_{\rm far}(m))\|B\|.
\]
For \(K_m=T_m\) or \(Z_m\), use \(B=K_mN_g A\) and \(B=N_g A K_m\) in this order. Both terms cost at most \(d_m\|K_m\|\|A\|\). The argument uses neither commutation with a density matrix nor a trace. It holds pointwise in the same \(g\) for all factors, so Haar integration preserves the bound.

Now \(t_m=e^{-c_2m}d_m/\mathcal D\ge0\) has \(\sum t_m\le1\). The sum of the two normalized errors is bounded by
\[
C\ell(h)\|A\|\sum_{m\ge M_R}t_m e^{-(\kappa-c_2)m}
 \le C\ell(h)\|A\| e^{-(\kappa-c_2)\sigma R}.
\]
There is no factor depending on \(|\mathcal F|\), any \(\|W_\alpha\|\), or a lower bound on \(\nu(1)\). Use in \eqref{eq:4.4} a common exponent valid for both denominators. \textbf{Only after this normalization}, replace short filters in the comparison calculation by the further cutoff \(t_r=\min(\lfloor aR\rfloor,\lfloor r/10\rfloor)\). For inner \(L_1,L_2\) and either filter \(K\) one has
\[
|\nu(L_1(K^{<}-K^{(\le t_r)})L_2)|
 \le C\|L_1\|\|L_2\|\ell(h)e^{-\kappa t_r}.
\]
Indeed these omitted shells are still inner operators, so the bound uses only the norm of the normalized functional. Even for \(r/10<\sigma R\) the bound suffices because the minimum of the finitely many \(r/R\) is positive, and all polynomial losses times this exponential tend to zero. The denominator is unchanged.

It follows from \eqref{eq:4.15} that \(\nu(V^2)\le q^2/140\) for the raw operator. Equation \eqref{eq:4.16} gives \(\omega(WV^2)\le35\mathcal D\,\nu(V^2)\le(q/2)^2\mathcal D\). By the all-point bound the same is true for every axial rotation, so \eqref{eq:4.18} gives \eqref{eq:4.22} for the neutral version. Equivalently, common axial rotation of all exterior factors preserves \(I_m\), the norms, and both expectations entering \(\mathcal D\). This finishes the proof.
\end{proof}

\subsection{The two inductions}

Use \(R_j=8^{j-1}\sqrt D\) and let \(n\) be maximal with \(R_n\le D\). Thus \(n=\lfloor\log D/(2\log8)\rfloor+1\). For large \(D\) all radii exceed \(L_0\). Denote by \(V_{x,j}\) the neutral operators, with a common target axis at each given center. Different centers may use different triples with common bounds. The annuli have pairwise disjoint supports.

\begin{lemma}[All subfamilies of squares]\label{lem:4.11}
For every \(\mathcal F\subset\mathcal X\times\{1,\ldots,n\}\) and all sufficiently large \(D\) depending only on \(q,K_0\) and the fixed model bounds,
\begin{equation}\label{eq:4.23}
\omega\left(\prod_{(x,j)\in\mathcal F}V_{x,j}^2\right)
 \le q^{2|\mathcal F|}.
\end{equation}

\end{lemma}
\begin{proof}
The empty product gives equality. Assume the bound for all sizes less than \(k=|\mathcal F|>0\). Choose a member of smallest radius \(R\), centered at \(x\). The other annuli at \(x\) start at radii at least \(8R\), and the other centers have supports at distance at least \(20D-2D=18D\) from \(x\). Use their squares as the factors in \eqref{eq:4.22}. Apply the induction hypothesis to the \(k-1\) remaining factors and separately to the \(k-1-|I_m|\) far factors. Dividing the bound by \(q^{2k}\) gives at most
\[
\frac14\left(1+\sum_{m\ge\sigma R}e^{-c_2m}
         \prod_{\alpha\in I_m}\max(1,\|V_\alpha\|^2/q^2)\right).
\]
A touched annulus has center in \(B_{C_1m+2D}(x)\). Hence \(|I_m|\le n K_0(3+C_1m/D)\). The individual bounds are \(\|V_\alpha\|\le C_qD^2\) and \(\|V_\alpha^2\|\le C_q^2D^4\). The logarithm of the product is at most \(C_{q,K_0}(1+m/D)\log^2 D\). Uniformly for every \(m\ge\sigma\sqrt D\),
\[
\frac{(1+m/D)\log^2D}{m}
 \le \left(\frac1{\sigma\sqrt D}+\frac1D\right)\log^2D\longrightarrow0 .
\]
Take \(D\) large enough that the logarithm is at most \(c_2m/2\). The resulting sum is at most \(e^{-c_2\lceil\sigma\sqrt D\rceil/2}/(1-e^{-c_2/2})=o(1)\). Thus the displayed ratio is at most one, including when a shell meets all centers. This completes the induction.
\end{proof}

\begin{lemma}[Replacement at one center]\label{lem:4.12}
Fix a choice of sign at each center and put \(B_x=S_x^3\pm i S_x^2\). Then \(\delta^1 B_x=\lambda_x B_x\), with \(\lambda_x=\pm i\), and \(\|B_x\|\le C_S\) for a fixed \(C_S\ge1\). Use axis 1 for \(V_{x,j}\). If \(A\) is supported outside \(B_{3D}(x)\), then
\begin{equation}\label{eq:4.24}
\begin{aligned}
 \omega(B_x A)&=\omega(F_x A)
       +\sum_{m\ge\sigma\sqrt D}\{\omega(F'_{x,m} A)+\omega(A F''_{x,m})\},\\
 F_x&=\lambda_x^{-n}B_x\prod_{j=1}^n V_{x,j},\\
 \operatorname{supp}F'_{x,m},\ \operatorname{supp}F''_{x,m}
       &\subset B_{C_3(D+m)}(x),\\
 \|F'_{x,m}\|+\|F''_{x,m}\|&\le \exp(C_q\log^2D-c_1m).
 \end{aligned}
\end{equation}

\end{lemma}
\begin{proof}
Write \(C_j=B_x\prod_{i\le j}V_{x,i}\), \(C_0=B_x\). At radius \(R_j\) the earlier annuli are in \(B_{R_j/4}(x)\) and neutral, while \(A\) is off the plateau and off the annulus. Thus the derivative of \(C_{j-1} A\) is exactly \(\lambda_x C_{j-1} A\). Apply \eqref{eq:4.21}, divide by \(\lambda_x\), and continue only with the leading term. In the right error \(C_{j-1} A E'_{j,m}\) move \(C_{j-1}\) through \(A\). Summing the resulting finite telescoping identity gives
\[
F'_{x,m}=\sum_{j:\,\sigma R_j\le m}\lambda_x^{-j} E_{j,m} C_{j-1},\qquad
 F''_{x,m}=\sum_{j:\,\sigma R_j\le m}\lambda_x^{-j} C_{j-1} E'_{j,m}.
\]
Thus there is exactly one tail operator in each summand. Its support together with \(B_{2D}(x)\) fits the stated ball. Enlarge \(C_q\) to at least one. The estimate
\[
\max_{j\le n}\|C_j\|\le H_D=C_S(C_q D)^n8^{n(n-1)},
 \qquad \log H_D=\frac{3}{4\log8}\log^2D+O_q(\log D)
\]
follows by multiplying \(C_q R_i^2\) and using the formula for \(n\). The norm sum is at most \(C_q n H_D e^{-c_1m}\), giving \eqref{eq:4.24}.
\end{proof}

\begin{proposition}[Simultaneous replacement]\label{prop:4.13}
Set \(\alpha=D^{-p-1}\) and choose \(q<8^{-2p-4}\), so \(C_S q^n\le\alpha/2\) for large \(D\). For disjoint \(\mathcal I,\mathcal J\subset\mathcal X\) and any \(P\) supported off the \(B_{3D}\) balls of their union,
\begin{equation}\label{eq:4.25}
\left|\omega\left(P\prod_{x\in\mathcal I} B_x
                       \prod_{y\in\mathcal J} F_y\right)\right|
 \le\|P\|\,\alpha^{|\mathcal I|}(\alpha/2)^{|\mathcal J|}.
\end{equation}

\end{proposition}
\begin{proof}
\emph{Proof strategy.} We induct on the number of unreplaced centers $|\mathcal I|$, applying the one-center concentric-annuli replacement of Lemma~\ref{lem:4.12} at one chosen site while keeping all remaining insertions and already-inserted annuli outside its $B_{3D}$ buffer. Every shell error at radius $m\ge\sigma\sqrt D$ touches at most $O(1+m/D)$ centers by the linear box count~\eqref{eq:4.19}, so its norm-and-factor cost $\exp(O((1+m/D)\log^2 D))$ is uniformly beaten by $e^{-c_1 m}$.

Induct on \(|\mathcal I|\) for all choices of \(\mathcal J,P\) simultaneously. If \(\mathcal I\) is empty, commute all annuli to the right, retaining all \(B_y\) and \(P\) on the left. Cauchy-Schwarz and \eqref{eq:4.23} bound the absolute expectation by
\(\|P\| C_S^{|\mathcal J|}(q^{2n|\mathcal J|})^{1/2}\),
as required. Otherwise take \(x\in\mathcal I\) and move \(B_x\) first. The remaining product \(A\) is outside \(B_{3D}(x)\). Apply \eqref{eq:4.24}. The main term moves \(x\) into \(\mathcal J\), and the induction hypothesis bounds it by half the claimed right side.

For each \(m\), remove \(x\) and every other center whose \(B_{3D}\) intersects \(B_{C_3(D+m)}(x)\). Let \(u,v\) count the removed members of \(\mathcal I,\mathcal J\), respectively, so \(u\ge1\) includes \(x\). The removed product apart from \(x\) is \(M_m\) and the retained product is \(G_m\). Before encountering the tail we may write \(A=PM_m G_m\) by support separation. The two errors have the exact forms
\[
\omega\big((F'_{x,m} P M_m)G_m\big),\qquad
 \omega\big((P M_m F''_{x,m})G_m\big).
\]
Only \(G_m\) moved past the right tail. In either case the parenthesized product serves as a new \(P\). The old \(P\) misses all retained balls, the removed ordinary operators lie in their own disjoint \(B_{2D}\) balls, and the choice of removals separates the tail from each retained ball. There is no reordering of the tail through the old \(P\) or \(M_m\).

For \(\|P\|>0\), divide the two inductive bounds by the claimed right side. Their sum at \(m\) is at most
\[
C_q n H_D e^{-c_1m} C_S^{u-1}H_D^v
          D^{(p+1)(u+v)}2^v
 \le \exp[-c_1m+C_{q,p}(u+v)\log^2D].
\]
The case \(P=0\) is immediate. The removed centers lie inside \(B_{C_3(D+m)+3D}(x)\), so \(u+v\le C_{K_0}(1+m/D)\) by \eqref{eq:4.19}. The uniform limit in Lemma~\ref{lem:4.11} shows that the total relative cost is bounded by
\[
\sum_{m\ge\sigma\sqrt D}
  \exp[-c_1m+C_{q,p,K_0}(1+m/D)\log^2D]<1/2
\]
for large \(D\). Adding the main term closes the induction. The sums are absolutely convergent and no infinite product was used.
\end{proof}

Taking \(\mathcal I=\mathcal X\), \(\mathcal J=\varnothing\), \(P=1\) proves the bound for each sign choice. Since \(S_x^3=(B_{x,+}+B_{x,-})/2\), the sum of absolute coefficients of all choices is exactly one. This gives even \(D^{-(p+1)|\mathcal X|}\) and proves Theorem~\ref{thm:4.9}. The same proof allows an additional \(P\) outside the specified balls, at cost \(\|P\|\).

\subsection{Broken boundary symmetry and a small field at a fixed scale}

\begin{proposition}[Clean interior of a finite box]\label{prop:4.14}
Allow symmetry-breaking modifications of the Hamiltonian in a finite box. If the modified interaction has fixed range, bounded local strength and bounded support size, the interior conclusions \eqref{eq:4.1}, \eqref{eq:4.2} and \eqref{eq:4.20} hold with uniform constants wherever all sources, incident interactions and initial short dynamics are in the unmodified interior. The stated bulk buffers suffice for large scales. With no uniform bound on the strengths or range of the modifications, the following clustered version holds. Suppose the centers are in \(B_d(x_0)\), the required scale is \(D_*\), and \(B_{8(d+D_*)}(x_0)\) fits in the box and is disjoint from the \textbf{support} of every modification. Then \eqref{eq:4.20} holds at \(D=D_*\) for large \(D_*\), uniformly in the exterior Hamiltonian. The corresponding one-center bound holds with \(D_*\) the separation scale. In finite dimension arbitrary strength means arbitrary finite self-adjoint exterior terms with no common norm bound.

\end{proposition}
\begin{proof}
Keep \(W\) fixed. Use either denominator \(\mathcal D_1\) or \(\mathcal D\), calculated with the original \(W\) and original state, and denote it by \(\mathcal N\). For positive denominator define
\begin{equation}\label{eq:4.26}
\widetilde\nu(A)=\mathcal N^{-1}\int\omega(W\alpha_g(A))\,dg.
\end{equation}
The zero case was disposed of by positivity. The inner functional is positive by separation, has mass \(\omega(W)/\mathcal N\le1\), and is exactly invariant by right translation of Haar measure.

First consider uniformly bounded finite-range modifications. For each \(g\) use \eqref{eq:4.3} in the actual Gibbs state with source \(\alpha_g(Q_h)\) and observable \(W\alpha_g(A)\). The spectral proof of \eqref{eq:4.3} applies to every self-adjoint source. In the clean interior,
\[
i[K,\alpha_g(Q_h)]=\alpha_g(Y_h),\qquad
 -i[\alpha_g(Q_h),W\alpha_g(A)]=W\alpha_g(\delta_h A).
\]
Only the terms meeting the source enter the first commutator. The initial induced dynamics is unmodified, so the short filters of the rotated source are exactly \(\alpha_g(T_h^{<}),\alpha_g(Z_h^{<})\). The full filters can depend on \(g\) in other ways. The proof of Lemma~\ref{lem:4.2} gives their uniform shell bounds because the overlap-chain estimate uses only range and local norm bounds. For bounded many-site terms one uses their supports in the same recurrence, with the maximum support size absorbed in its constant. In the two error expansions of Proposition~\ref{prop:4.10} the far weight is now \(W_{\rm far}(m)\) itself. It commutes with the rotated observable and the actual shell by support. The square-root argument for both orders gives exactly the same estimates. Integrating over \(g\) proves \eqref{eq:4.4} for \eqref{eq:4.26}. In particular \eqref{eq:4.15} applies.

The evaluation argument of Proposition~\ref{prop:4.7} and Jensen give
\[
\omega(W\overline V^2)\le\sup_h\|\alpha_h(V)\|_W^2
       \le35\mathcal N\,\widetilde\nu(V^2).
\]
No invariance of the actual Gibbs state was used. To obtain \eqref{eq:4.21} for the neutral operator, hold the target axis fixed and rotate the first two axes together about it. Equation \eqref{eq:4.6} still gives the same \(Y_\phi^3\) after the center integral. The induced short operators are the corresponding rotations of the original ones. Compute the long filters directly in the actual dynamics for each rotated source. Their estimates are uniform in the angle. Averaging these equalities gives \eqref{eq:4.21}, and summing the norms gives the first part of \eqref{eq:4.1}. All subsequent inductions apply unchanged.

For arbitrary exterior strength or range, put \(m_*=\lceil d+D_*\rceil\). For every center, every source in \(B_{3R}\), \(R\le D_*\), and every shell through \(m_*\), the induced system and all interface bonds are in the clean region. Indeed their distance from \(x_0\) is at most \(d+3D_*+m_*+2R_0<8(d+D_*)\) for large \(D_*\). Keep these shells and assign the entire remaining difference between the full and radius-\(m_*\) filters to one additional term with full-volume support. Its norm per bond is at most \(Ce^{-\kappa' m_*}\) uniformly in the exterior Hamiltonian. To verify this, with \(K_{\rm in}\) the induced Hamiltonian on the source neighborhood, compare the two dynamics via
\[
\|\tau_t(A)-\tau_t^{\rm in}(A)\|
 \le\int_0^{|t|}\|[K-K_{\rm in},
                   \tau_{\operatorname{sgn}(t)s}^{\rm in}(A)]\|\,ds .
\]
This follows by differentiating the full evolution of the induced evolution at complementary times. Terms wholly outside the neighborhood commute exactly. The interface terms are original bounded bonds. The chain bound is needed only for the induced evolution. Splitting the filter integral at a small multiple of \(m_*\) as in Lemma~\ref{lem:4.2} yields the assertion, including the factor of time at the odd kernel singularity.

In \eqref{eq:4.22} stop the ordinary shell sum at \(m_*\) and add
\(e^{-c_2m_*}\prod_{\alpha}\|W_\alpha\|\)
inside the braces, with \(c_2<\min(\kappa,\kappa')\). This is a separate term even if there is an ordinary shell at that index. The far product for it is one, so the normalized error argument applies verbatim. In \eqref{eq:4.21} add a separate pair of full-volume errors of norm sum \(C_q e^{-c_1m_*}\) after absorbing the polynomial in \(R\le m_*\). In \eqref{eq:4.23} count every remaining factor as touched, and in \eqref{eq:4.25} remove every remaining center when this error appears. The relevant bound is now
\[
|\mathcal X|\le K_0(1+d/D_*)\le K_0(1+m_*/D_*).
\]
The extra relative costs are bounded by \(\exp[-c m_*+C(1+m_*/D_*)\log^2D_*]\), tending to zero uniformly in \(d\) by the same division by \(m_*\). The earlier strict tail bounds can each be made smaller than \(1/4\) before adding this term. For one center the additional absolute and weighted errors are exponentially small in \(m_*\ge D_*\) and are absorbed in the proof of \eqref{eq:4.2}. This argument requires no propagation estimate through the modified region.
\end{proof}

\begin{proposition}[Single-scale stability]\label{prop:4.15}
Fix \(p,K_0\), then a sufficiently large finite \(D_*\). There exists \(\eta_*=\eta_*(D_*,p,K_0)>0\), with the fixed model bounds understood, such that \eqref{eq:4.20} at \(D=D_*\) holds uniformly in the number of centers for a field perturbation \(K\mapsto K+\sum_y H_y\), \(\sup_y\|H_y\|\le\eta_*\), with self-adjoint on-site \(H_y\). This includes a uniform magnetic field, measured here in dimensionless operator norm. The one-center bound at separation \(D_*\) and the annulus inequalities at the finitely selected radii persist as well. In the arbitrary-strength exterior version the field bound is needed only in the clean region. There is no assertion of a common positive field threshold as \(D_*\to\infty\).

\end{proposition}
\begin{proof}
Fix the zero-field choices with common exponents allowing a reduction by a factor two. Use the same short zero-field observables in the perturbed state, and use \eqref{eq:4.26}. Write \(\eta_0=\sup_y\|H_y\|\le1\) in the controlled region. The source for a rotated \(Q_h\) is now \(\alpha_g(Y_h)+Y^{\rm fld}_{h,g}\), with
\[
Y^{\rm fld}_{h,g}=i\sum_y h(y)[H_y,\alpha_g(S_y^a)],
 \qquad \|Y^{\rm fld}_{h,g}\|\le C\eta_0\sum_y|h(y)|.
\]
For support in \(B_{3R}\), \(\sum_y|h(y)|\le C(1+R)\ell(h)\), by telescoping to zero along each row. The locality proof applies to site sources too. The sum of full shell bounds is therefore controlled at shell \(m\) by \(C(1+R)\ell(h)e^{-\kappa m}\) uniformly for \(\eta_0\le1\). The extra polynomial is absorbed by reducing the exponent for \(m\ge\sigma R\). The terminal comparison, when needed, uses the same bounded interior and interface.

For each short induced system the change in its dimensionless Hamiltonian has norm at most \(C(1+D_*)^2\eta_0\). Duhamel bounds the change of its real-time evolution on a bond source \(J\) by \(C|t|(1+D_*)^2\eta_0\|J\|\). Both filter kernels are integrable with weight \(|t|\). For a field source itself, the short-time subtraction in the odd kernel is bounded by \(C|t|\) times the source norm by the uniform incident interaction bound. Summing sources gives
\[
\|\Delta T_h^{<}\|+\|\Delta Z_h^{<}\|+\|Y^{\rm fld}_{h,g}\|
       \le C_{D_*}\eta_0\,\ell(h),
\]
where the differences compare actual rotated-source short filters with the rotated zero-field ones. Every difference is inner. On an inner \(B\) the inequality \(|\omega(W B)|\le\omega(W)\|B\|\) holds by the square-root argument, and \(\omega(W)/\mathcal N\le1\). Hence these additional errors in \eqref{eq:4.4} cost at most \(C_{D_*}\eta_0\ell(h)\|A\|\) after normalization. This estimate is uniform even for arbitrarily small positive denominators.

For \eqref{eq:4.21} keep the zero-field \(Y_\phi\) in the center identity. The extra terms from \eqref{eq:4.3} are \(\omega(Y^{\rm fld}_\phi\circ A)-\omega([\Delta Z_\phi^{<},A])\) and the two short-filter differences from \(T_h\) in the integral. Split the Jordan and commutator terms into left and right multiplication. In the right \(T\) term only \(X_h\) is moved across \(A\). The resulting two error operators lie in \(B_{4R}\), with total norm at most \(C_{D_*,q}\eta_0\) by the finite center counts. Assign them to \(m=\lceil\sigma R\rceil\), where \(B_{C_1m}\) contains \(B_{4R}\). This also works for the jointly rotated source axes.

More explicitly, take the uniform shell and normalization exponents for fields bounded by one first, decrease them to absorb the displayed polynomial factors, and choose the zero-field scales using these weaker bounds. Increase the fixed constants to allow one further copy of each error. Over the finite set of radii \(R\le D_*\), choose \(\eta_*\le1\) so that \(C_{D_*,q}\eta_*\le\min_R\{e^{-\gamma R},e^{-c_1\lceil\sigma R\rceil}\}\), enlarging this constant to cover both comparisons. This positive choice gives the required bounds in \eqref{eq:4.4} and \eqref{eq:4.21}, hence \eqref{eq:4.22} and the two inductions with the same uniform slack. The construction works also for KMS states of the uniformly bounded perturbed interaction, using the spectral identities without assuming state invariance.
\end{proof}

\subsection{Arbitrary finite dimensional \(SU(N)\) and \(SO(N)\) models}

\begin{theorem}[Haar-zero local insertions]\label{thm:4.16}
Let \(G=SU(N)\), \(N\ge2\), or \(G=SO(N)\), \(N\ge3\). Keep the two-dimensional geometry, bounded degree, fixed finite range and uniform interaction bound. Allow a fixed finite list of finite-dimensional unitary site representations (or, for \(G=SU(2)\), arbitrary finite-dimensional reducible site representations with uniformly bounded spins \(S\le S_*\) and possibly unbounded multiplicities, as in Theorem~\ref{thm:B}), and arbitrary self-adjoint two-body interactions invariant bond by bond under the simultaneous \(G\)-action. Let \(A_i\), \(1\le i\le n\), be equal-time observables supported in \(B_b(x_i)\) with fixed \(b\), uniformly bounded norms, and
\[
\mathcal P_G A_i=\int_G\alpha_g(A_i)\,dg=0.
\]
For pairwise distinct centers satisfying \eqref{eq:4.19} and the same bulk buffers, every \(p>0\) has a threshold independent of \(n\) such that
\begin{equation}\label{eq:4.27}
\left|\omega\left(\prod_{i=1}^n A_i\right)\right|
       \le D^{-pn}\qquad(D\ge D_0).
\end{equation}
The same conclusion holds in the clean-interior and fixed-scale regimes of Propositions~\ref{prop:4.14} and~\ref{prop:4.15} with their respective hypotheses. The threshold may depend on the local representation types (for \(G=SU(2)\) with unbounded multiplicities, only on the spin bound \(S_*\)), layer thickness, diameter and norm bounds.

\end{theorem}
\begin{proof}
Work with a finite family of normalized triples. For \(SU(N)\) on two coordinates \(a<b\) take
\[
(E_{ab}+E_{ba})/2,\qquad (E_{ab}-E_{ba})/(2i),\qquad
 (E_{aa}-E_{bb})/2 .
\]
Their commutators have the spin normalization, and the off-diagonal entries together with diagonal differences span the traceless Hermitian generators. For \(SO(N)\) write \(L_{ab}=-i(E_{ab}-E_{ba})\). On each three distinct coordinates \(a,b,c\) use \(L_{bc},L_{ca},L_{ab}\). Matrix-unit multiplication gives \([L_{bc},L_{ca}]=iL_{ab}\) and its cyclic partners. These triples contain every coordinate plane rotation, including for \(SO(4)\). The lower bound \(N\ge3\) for this group is essential for this construction. In any site representation take the corresponding differentiated Hermitian generators. Restriction to the subgroup, or its \(SU(2)\) cover, preserves the brackets and the simultaneous invariance of each bond.

For each triple every calculation through \eqref{eq:4.25} uses only these brackets, bond invariance, finite norm bounds and the geometry. In particular the vector law is the law for a \textbf{global derivative} of a bond current, given by \eqref{eq:4.6} with constant parameter. No Lie bracket between two bond currents is assumed. The orthogonality of the symmetric tensor and the vector is applied only to the chosen triple. For \(SU(N)\) with \(N\ge3\) the traceless part of the anticommutator of two traceless Hermitian matrices is a nonzero equivariant symmetric bilinear map back to the same space, so a general full-group orthogonality argument of that kind would fail. Taking the maximum of finitely many threshold constants and the minimum of their positive exponents provides common estimates. In particular \eqref{eq:4.22} permits exterior positive factors constructed from other triples.

We give the decomposition on a fixed local matrix algebra \(\mathcal M\) with Hilbert-Schmidt inner product. Each axis derivation \(D_a=-i[Q^a,\cdot]\) for the diagonal action on this support is skew-adjoint, by cyclicity of the finite matrix trace. It has an orthogonal eigenbasis with imaginary eigenvalues, as is also seen by diagonalizing \(Q^a\). Its kernel consists of operators commuting with that axis. Since the selected axes span the Lie algebra, the intersection of these kernels is the invariant subspace. Indeed the exponentials of the Lie algebra generate the connected group, as their products contain an identity neighborhood and any open subgroup of a connected group is the whole group. Both groups here are connected, by unitary diagonalization with eigenangles summing to zero for \(SU(N)\), and by reduction to real plane rotations for \(SO(N)\). Haar averaging is the orthogonal projection onto the invariant subspace, by invariance of the inner product, change of variables and inversion. Taking orthogonal complements in finite dimension now gives
\[
\ker\mathcal P_G
   =\left(\bigcap_a\ker D_a\right)^\perp
   =\sum_a(\ker D_a)^\perp
   =\sum_a\ \sum_{\lambda\ne0}\ker(D_a-i\lambda).
\]
The last sum uses the real nonzero frequencies on that support. Although the spaces for different axes can overlap, the addition map from their external direct sum onto \(\ker\mathcal P_G\) has a bounded linear right inverse obtained by restricting it to the orthogonal complement of its kernel and inverting the resulting bijection. All norms on these finite spaces are equivalent. The support bound and the fixed finite list of site types give only finitely many representation types on such supports. More generally, when \(G=SU(2)\) with arbitrary finite-dimensional reducible site representations of spins at most \(S_*\) (possibly unbounded multiplicities, as in Section~\ref{sec:intro} and Theorem~\ref{thm:B}(iii)--(iv)), decompose the block representation on \(B_b(x_i)\) as \(\bigoplus_j V_j\otimes M_j\). Haar neutrality \(\mathcal P_G A_i=0\) annihilates the scalar part of every diagonal block (\(k=j\)), so each diagonal block lies in \(\operatorname{Hom}_0(V_j,V_j)\otimes\operatorname{Hom}(M_j,M_j)\) (traceless in the spin factor \(V_j\)), while off-diagonal blocks lie in \(\operatorname{Hom}(V_k,V_j)\otimes\operatorname{Hom}(M_k,M_j)\). Fixing a basis \(\{E_a\}\) of each finite-dimensional charged spin space \(\operatorname{Hom}(V_k,V_j)\) (\(k\ne j\)) or \(\operatorname{Hom}_0(V_j,V_j)\) (\(k=j\)) and expanding any block as \(\sum_a E_a\otimes X_a\), each coefficient operator \(X_a\) is a fixed linear combination of spin-factor matrix entries and hence satisfies \(\|X_a\|\le C'_{S_*,b,h}\|A_i\|\) uniformly in the multiplicity spaces \(M_j\). Applying a fixed right inverse \(T\) on each charged spin factor via \(\sum_a T(E_a)\otimes X_a\) therefore yields a component count \(N_{\rm comp}\), minimum nonzero frequency \(\lambda_*>0\), and right-inverse operator-norm constant \(C_0\) depending only on \(S_*\), \(b\), and \(h\) (independently of multiplicities), so each component has norm at most \(C_*=C_0\sup_i\|A_i\|\) (depending only on \(S_*\), \(b\), \(h\), and the uniform insertion norm bound, independently of multiplicities). Consequently each \(A_i\) is a sum of at most \(N_{\rm comp}\) components of norm at most \(C_*\), each obeying \(D_a B=i\lambda B\) for a possibly different axis and \(|\lambda|\ge\lambda_*>0\). If there are no nonzero eigenspaces the insertion is zero and the claim is immediate.

Fix one component per center. For large \(D\) its whole support lies in the first plateau, since \(b<\sqrt D\). Use that component's axis as target, cycling its triple if needed. Write \(n_R=\lfloor\log D/(2\log8)\rfloor+1\) for the number of annuli, to distinguish it from the number of insertions, and set \(K_\lambda=\max(1,\lambda_*^{-1})\). In \eqref{eq:4.24} the coefficients are now \((i\lambda)^{-j}\), of modulus at most \(K_\lambda^j\). The leading Cauchy-Schwarz bound per replaced center is \(C_*(K_\lambda q)^{n_R}\). Choose \(K_\lambda q<8^{-2p-4}\), so this is at most \(D^{-p-1}/2\) for large \(D\). The norm bounds for the leading and error operators acquire at most \(K_\lambda^{n_R}\), with logarithm \(O(\log D)\) absorbed in the existing \(O(\log^2D)\) terms. Support separation and the count of removed centers are unchanged. Lemma~\ref{lem:4.11} and Proposition~\ref{prop:4.13} therefore give \(D^{-(p+1)n}\) for each choice. Summing at most \(N_{\rm comp}^n\) choices costs no more than \(D^n\) once \(D\ge N_{\rm comp}\), proving \eqref{eq:4.27}. The version with one insertion and an arbitrary distant observable follows by taking the latter as \(P\) in \eqref{eq:4.25} at a scale \(D'\) at most one fifth of its distance (so \(B_{5D'}\subset B_D\subset B_{D+1}\) matches the finite-volume buffer of Theorem~\ref{thm:B}(iii)) and absorbing the fixed rescaling into \(C_p\).
\end{proof}

\section{Positive random loops and exponential decay in charged channels}\label{sec:loops}

This section proves Theorem~\ref{thm:A}, combining the exact spin-$S$ positive random-loop representation with the uniform single-slice sparse estimate (Proposition~\ref{prop:5.2}, whose unclustered exterior-field derivation is completed in Appendix~\ref{app:single-slice}).

\emph{Proof strategy.} Representing each spin-$S_u$ site as the symmetric projection of $k_u=2S_u$ spin-$\tfrac12$ sublines expresses the partition function and charged correlations via independent Poisson swap ($P$) and double-bar ($Q$) marks weighted by $2^L$. Given any long loop of projected diameter $\ge r$, recursive dyadic bisection selects $n_0\ge\gamma N_0$ well-separated crossing boxes of scale $D_*$, and intersecting the loop with $M$ deterministic time slices forces a dichotomy: either the loop traverses at least $n_0/2$ boxes via short open-arc multi-edge crossings (exponentially suppressed by disjoint-edge Poisson--Mecke factorial deletion), or it visits at least $n_0/(4M)$ separated boxes on one common time slice (exponentially suppressed by Proposition~\ref{prop:5.2} at the single frozen scale $D_*$).

\begin{theorem}[Loop diameter and charged correlations; detailed form of Theorem~\ref{thm:A}]\label{thm:5.1}
At every \(0<\beta<\infty\), a finite-range Heisenberg ferromagnet or bipartite Heisenberg antiferromagnet on a fixed finite number of planar layers has a positive loop representation with an exponential tail for the diameter of a loop visiting a prescribed column. In zero field this gives exponential decay of spin correlations and of time-ordered charged correlations at the separation specified below. One rate works for all finite supports, nontrivial \(SO(3)\) channels and finite insertion counts.

A site \(u=(x,a)\) has column \(\pi u=x\in\mathbb Z^2\) and layer \(1\le a\le h<\infty\). Use the planar maximum norm and its quotient distance on a torus. Write \(d(u,v)=|\pi u-\pi v|_\infty\), use minimum distance between sets and write \(B_r(x)\) for a closed planar ball, including all layers when used as a site set. Diameters are planar. Take degree at most \(\Delta\), projected edge length at most the integer \(R_0\ge1\), and one edge per unordered pair of distinct sites after combining couplings. The spin at \(u\) is \(S_u=k_u/2\) with integers \(1\le k_u\le k<\infty\) (one can take \(k=\lfloor2S_*\rfloor\)). Delete spin-zero sites. Write
\begin{equation}\label{eq:5.1}
H=\sum_{e=uv}b_e\,\mathbf S_u\cdot\mathbf S_v,\quad
 |b_e|=J_e\le b,\qquad
 \omega(B)=Z_{\rm phys}^{-1}\operatorname{Tr}_{\rm phys}(e^{-\beta H}B),
 \quad Z_{\rm phys}=\operatorname{Tr}_{\rm phys}e^{-\beta H}.
\end{equation}
In fact it suffices that signs \(\sigma_u\) agree across negative bonds and disagree across positive bonds. Take all signs positive for ferromagnets. For antiferromagnets the actual nonzero edge graph must be bipartite. Periodic identification must respect these conditions, including vertical bonds. Even horizontal periods alone need not make a general finite-range graph bipartite.

Define the events
\begin{equation}\label{eq:5.2}
\begin{split}
 E_x(r)&=\{\exists C\text{ visiting }x\text{ and a column }y
                              \text{ with }|y-x|_\infty\ge r\},\\
 G_x(r)&=\{\exists C\text{ visiting }x,\ \operatorname{diam}_\pi C\ge r\}.
\end{split}
\end{equation}
Visits may occur at \textbf{any time} on any real subline of the column. There exist \(D_*\in\mathbb N,\ C_\beta\ge1,\ c_\beta>0\) depending only on \(\beta,b,k,h,R_0,\Delta\) such that
\begin{equation}\label{eq:5.3}
\mathbb P(E_x(r))\le\mathbb P(G_x(r))\le C_\beta e^{-c_\beta r},
 \qquad
 |\omega(\mathbf S_u\cdot\mathbf S_v)|
 \le \tfrac34 k_u k_v C_\beta e^{-c_\beta d(u,v)}
 \quad(x=\pi u,\ r=d(u,v),\ u\ne v).
\end{equation}
Require \(B_{8(r+D_*)}(x)\) in the interior of a free volume or minimum of the two planar periods \(>16(r+D_*)\) on a compatible torus. The proof needs the sign assignment on the torus itself and the indicated local lifts. No extra parity condition is used.

For a group \(X\) of insertions whose tensor has zero simultaneous rotational average and a second group \(Y\), denote their spatial supports also by \(X,Y\). If \(K\) counts sublines with multiplicity over the insertions, then
\begin{equation}\label{eq:5.4}
\left|\omega_{\rm E}\left(\mathcal T\prod_i A_i\right)\right|
 \le C_\beta |\pi X|\,2^{2K}e^{-c_\beta d(X,Y)}\prod_i\|A_i\|.
\end{equation}
For general groupings the separation is the least possible longest edge \(r_*\) of a forest of rotationally neutral blocks, defined in Proposition~\ref{prop:5.10}. In finite volume impose the buffer of \eqref{eq:5.3} at the columns in the union bound with the distance in the corresponding estimate. All zero-field spin conclusions hold in every subsequential interior thermodynamic limit of these Gibbs states. Every local weak limit of the loop laws has only finite loops almost surely. All statements concern uniformly bounded layer number and spin. No conclusion for a frustrated sign pattern or for an arbitrary zero-field equilibrium state without the indicated limiting construction is needed or asserted. Propositions~\ref{prop:5.8} and~\ref{prop:5.9} specify the field extensions.

We first give the probabilistic argument. Its entire spin input is the following estimate, proved in Appendix~\ref{app:single-slice}. Stating it separately also gives a criterion for other positive systems.

\end{theorem}
\begin{proposition}[Uniform single-slice estimate]\label{prop:5.2}
Set \(K_0=32\). Call a finite set \(X\) admissible at scale \(D\) if
\begin{equation}\label{eq:5.5}
d(u,v)\ge20D\quad(u\ne v\in X),\qquad
 |X\cap B_m(z)|\le K_0(1+m/D)\quad(m\ge0,\ z\text{ arbitrary}).
\end{equation}
For every \(p>0\) and all sufficiently large integers \(D\), simultaneously for every admissible set with embedded \(B_{5D}(\pi u)\) about each site,
\begin{equation}\label{eq:5.6}
\left|\omega\left(\prod_{u\in X} A_u\right)\right|
 \le D^{-p|X|},\qquad A_u=2\sigma_u S_u^3.
\end{equation}
This remains true with arbitrary finite on-site fields outside the union of these balls and longitudinal fields \(-\sum_z h_z S_z^3\) of magnitude \(\sup|h_z|\le e^{-D^2}\) inside, after increasing the threshold for \(D\). This smallness condition suffices. Only one scale will be used. No sign condition is needed for \eqref{eq:5.6} itself.

\end{proposition}
\subsection{The positive measure and the physical trace}

Put at most \(k\) sublines at each site with \(q_c\ge2\) colors. On \(\mathbb T_\beta=\mathbb R/\beta\mathbb Z\) join the sublines at a fixed cut by random local permutations with a nonnegative probability law independent of the reference marks. On subline pairs over endpoints of spatial edges run independent Poisson processes of the two types
\begin{equation}\label{eq:5.7}
P|ij\rangle=|ji\rangle,\qquad Q=|\Omega\rangle\langle\Omega|,
 \qquad \Omega=\sum_{i=1}^{q_c}|ii\rangle .
\end{equation}
The total reference rate per spatial edge is at most \(\rho_0\). The swap pairs each incoming leg with the opposite outgoing leg. The double bar pairs the two legs below together and the two above together, since its matrix element between the lower pair \(j_1,j_2\) and upper pair \(i_1,i_2\) is \(\delta_{i_1i_2}\delta_{j_1j_2}\). Thus \(Q\) is unnormalized. Unmarked lines propagate identically. Each leg has exactly one continuation, giving closed loops in finite volume. Write \(\xi=(\eta,\pi_{\rm cut})\) for the marks and permutations, \(L(\xi)\) for the loop count and \(\nu\) for the reference law. Every nonzero local matrix element is one. Summing index assignments gives weight \(q_c^L\), hence the graph law
\begin{equation}\label{eq:5.8}
d\mu(\xi)=\frac{q_c^{L(\xi)}}{\mathbb E_\nu q_c^L}\,d\nu(\xi).
\end{equation}
Given the graph, loop colors are independent and uniform. The denominator is finite by the Poisson exponential moment and the one-mark bound below. All graph probabilities use the weighted law.

For the abstract single-slice criterion require a physical insertion \(A_u\) represented up to a known site sign by the sum over sublines of \(D_c=\operatorname{diag}(1,-1,0,\ldots,0)\). Require its moments to be given by the trace at every deterministic noncut slice and to satisfy \eqref{eq:5.6}. These are substantive hypotheses. Positivity alone supplies no small moment estimate.

\begin{proposition}[Exact Heisenberg realization]\label{prop:5.3}
Take \(q_c=2\), independent uniform permutations at the cut, and rate \(J_e/2\) on each subline pair, of type \(P\) on ferromagnetic bonds and \(Q\) on antiferromagnetic bonds. Thus \(\rho_0=bk^2/2\) suffices. Exactly
\begin{equation}\label{eq:5.9}
Z_{\rm phys}=\exp\left(\frac{\beta}{4}\sum_{e=uv}J_e k_u k_v\right)
                 \mathbb E_\nu 2^L .
\end{equation}

\end{proposition}
\begin{proof}
At \(u\) the symmetric subspace of \((\mathbb C^2)^{\otimes k_u}\) has one normalized symmetric vector for each number \(j=0,\ldots,k_u\) of down spins. The sum of third components has eigenvalue \(k_u/2-j\) there. The sum of lowering operators takes \(j\) to \(j+1\) with coefficient \(\sqrt{(j+1)(k_u-j)}\), by counting preimages of a set of \(j+1\) down spins. These are the spin-\(S_u\) matrices. On the enlarged space write \(\mathbf S_u=\sum_\alpha\mathbf s_{u\alpha}\), with \(\mathbf s=(X,Y,Z)/2\) in Pauli notation. The physical projection is
\begin{equation}\label{eq:5.10}
\Pi=\prod_u\left(\frac1{k_u!}\sum_{\tau\in\mathfrak S_{k_u}}U_u(\tau)\right).
\end{equation}
Each average is self-adjoint and idempotent with range the permutation invariants. Each permutation commutes with all total site spins and the enlarged Hamiltonian. The enlarged trace with one \(\Pi\) is the physical trace. The factors \(1/k_u!\) are already in the reference law.

Conjugate by \(U=\prod_{\sigma_u=-1}e^{-i\pi S_u^2}\). It sends a rotated subline to \((-s^1,s^2,-s^3)\). Rotating both ends preserves a dot product. On a ferromagnetic pair \(2P=I+X\otimes X+Y\otimes Y+Z\otimes Z\), checked on the four basis vectors, gives \(\mathbf s_i\cdot\mathbf s_j=P/2-I/4\). On an antiferromagnetic pair exactly one end rotates, so
\begin{equation}\label{eq:5.11}
\begin{aligned}
 U(-\mathbf s_i\cdot\mathbf s_j)U^\dagger
 &=\tfrac14(X\otimes X-Y\otimes Y+Z\otimes Z)\\
 &=|\Phi^+\rangle\langle\Phi^+|-\tfrac14 I
   =\tfrac12 Q-\tfrac14 I,\qquad
 \Phi^+=(|\uparrow\uparrow\rangle+|\downarrow\downarrow\rangle)/\sqrt2 .
 \end{aligned}
\end{equation}
Indeed \(I+Z\otimes Z\) is twice the diagonal projection onto equal spins, and \(X\otimes X-Y\otimes Y\) exchanges those two states with coefficient two and kills the others. This proves the positive sign. Also \(US_u^3U^\dagger=\sigma_u S_u^3\).

Let \(a\) index subline pairs, \(r_a=J_e/2\), and \(T_a=P\) or \(Q\). Then
\begin{equation}\label{eq:5.12}
-UHU^\dagger=\sum_a r_a(T_a-I/2)
             =\sum_a r_a(T_a-I)+\tfrac12\sum_a r_a I .
\end{equation}
At ordered times \(0<t_1<\cdots<t_n<\beta\) the reference density of types \(a_1,\ldots,a_n\) is \(e^{-\beta\sum r_a}\prod_i r_{a_i}\,dt_i\). Integrating \(T_{a_n}\cdots T_{a_1}\) and summing types gives \(e^{-\beta\sum r_a}\beta^n(\sum_a r_aT_a)^n/n!\). Summation, insertion of the cut average and contraction of indices prove \eqref{eq:5.9}. Expansion on separate time intervals inserts operators in trace order. By cyclicity and commutation of \(\Pi\) with the Hamiltonian and total-spin insertions, a common slice can be placed anywhere off the cut. This uses no time-stationarity of an individual subline.
\end{proof}

\begin{proposition}[The two directions of the color estimate]\label{prop:5.4}
Let \(H_t(X)\) mean that one loop visits some subline of every site of \(X\) at time \(t\). For distinct \(u_1,\ldots,u_m\) let \(j_C\) count selected \((u_i,\alpha_i,t)\) on \(C\). In the Heisenberg representation
\begin{equation}\label{eq:5.13}
2^m\left(\prod_i\sigma_{u_i}\right)
       \omega\left(\prod_i S_{u_i}^3\right)
  =\sum_{\alpha_1=1}^{k_{u_1}}\cdots\sum_{\alpha_m=1}^{k_{u_m}}
       \mathbb P\{j_C\text{ is even for every }C\}.
\end{equation}
For any abstract realization above and positive even \(m=|X|\),
\begin{equation}\label{eq:5.14}
\mathbb P(H_t(X))\le\frac{q_c}{2}
                \left|\omega\left(\prod_{u\in X}A_u\right)\right|.
\end{equation}
For distinct Heisenberg sites \(u,v\), with \(d=d(u,v)\),
\begin{equation}\label{eq:5.15}
\begin{aligned}
 |\omega(\mathbf S_u\cdot\mathbf S_v)|
 &=\frac34\sum_{\alpha,\delta}
   \mathbb P\{(u,\alpha,t)\leftrightarrow(v,\delta,t)\}\\
 &\le\frac{3k_u k_v}{4}\mathbb P(H_t(\{u,v\}))
 \le\frac{3k_u k_v}{4}\mathbb P(E_{\pi u}(d)).
 \end{aligned}
\end{equation}

\end{proposition}
\begin{proof}
Expand the subline sums. For \(j>0\) the color average is \(q_c^{-1}\operatorname{Tr}D_c^j\), zero for odd \(j\) and \(2/q_c\) for even \(j\). An unvisited loop contributes one. A two-color third component is half the color sign with its physical sublattice sign, proving \eqref{eq:5.13}. After removal of site signs every term is nonnegative. On \(H_t(X)\) at least one tuple places all \(m\) selections on one loop and contributes \(2/q_c\). This proves \eqref{eq:5.14} without a subline counting factor. For two sites the even event for a specified pair is exactly same-loop connectivity. Each such event lies in \(H_t(\{u,v\})\). In zero field the physical trace is invariant under simultaneous rotations, so the rank-two correlation matrix is a multiple of the identity with trace the dot product. This gives \eqref{eq:5.15}, now with the subline counting factor.
\end{proof}

\subsection{Counting marks}

\begin{lemma}[Factorial moments and the disjointness requirement]\label{lem:5.5}
A mark includes its spatial edge, subline pair, type and time. Denote the reference intensity on this space by \(\rho\) and the number in a set \(A\) by \(N(A)\). If the \(A_i\) are \textbf{pairwise disjoint mark sets}, each over a single spatial edge and times in \(I_i\), then
\begin{equation}\label{eq:5.16}
\mathbb E_\mu\prod_{i=1}^s N(A_i)
 \le\prod_{i=1}^s q_c\rho(A_i)
 \le\prod_{i=1}^s(q_c\rho_0|I_i|).
\end{equation}
Different edges may use identical time arcs. On one edge, unequal time intervals alone do not suffice.

\end{lemma}
\begin{proof}
Cut two unmarked vertical strands at a proposed mark. Outside this neighborhood, paths pair the four ends, possibly with other closed components. The original vertical pairing, swap and double bar are the three perfect matchings. Matching the exterior pairing makes two loops and either other choice makes one. Hence \(|\Delta L|\le1\) for insertion or deletion, for every cut permutation.

For arbitrary sets count \textbf{distinct atoms} in the ordered sum below. With \(w=q_c^L\) the multivariate Poisson identity gives
\begin{equation}\label{eq:5.17}
\mathbb E_\mu\sum_{z_1,\ldots,z_s\in\eta}^{\ne}
       \prod_i {\bf1}_{A_i}(z_i)
 =\int_{\prod_i A_i}
 \frac{\mathbb E_\nu w(\eta+\sum_i\delta_{z_i},\pi_{\rm cut})}
      {\mathbb E_\nu w(\eta,\pi_{\rm cut})}
 \prod_i\rho(dz_i).
\end{equation}
Indeed fix the permutations, expand the reference law as
\(e^{-\rho(\mathcal M)}\rho^{\otimes n}/n!\) on the whole mark space \(\mathcal M\), and choose the ordered \(s\) atoms in \(n!/(n-s)!\) ways. Symmetry of the integrand after relabeling gives \(s\) specified integration variables and the Poisson series on the other \(n-s\). Average over the unchanged permutations and divide by the normalizer. Coincident times are null by diffuseness. This also proves the identity for general nonnegative test functions of the ordered atoms by simple approximation. Successive reconnections bound the ratio between \(q_c^{-s}\) and \(q_c^s\). For disjoint sets the sum equals the ordinary product, proving \eqref{eq:5.16}. For a Heisenberg edge the sharper single factor is \(J_e k_u k_v|I|\le bk^2|I|\).

For a counterexample take two colors and a positive-rate edge, using its actual total rate as \(\rho_0\) in a one-edge system. Take nested arcs giving \(A\subsetneq B\) over all its labels, with \(0<\rho(A)<\rho(B)<1/8\). Then
\begin{equation}\label{eq:5.18}
\mathbb E_\mu[N(A)N(B)]\ge\mathbb E_\mu N(A)
 \ge\tfrac12\rho(A)>4\rho(A)\rho(B).
\end{equation}
The common atom contributes a term absent from the factorial sum.
\end{proof}

\subsection{Geometry of the crossings}

\begin{lemma}[Finite-range dyadic box selection]\label{lem:5.6}
Let a loop visit column \(x\) and reach distance \(d_0\ge D\), where \(D\ge4R_0\) is an integer. Set \(N_0=2^n\) by \(N_0D\le d_0<2N_0D\) and \(R=N_0D\). In the embedded neighborhood of Theorem~\ref{thm:5.1} there is a binary tree of crossed closed lattice squares with root of side \(R\) and \(N_0\) leaves of side \(D\). Its geometry satisfies
\begin{equation}\label{eq:5.19}
x\in Q_{\rm root}\subset B_R(x),\qquad
 \#\mathcal T\le(2D)^{C N_0},\qquad
 C=16,\quad K_0=32,\quad\gamma=1/672 .
\end{equation}
Here \(\mathcal T\) includes all possible square and direction data for this \(x,D,N_0\). A deterministic choice from each tree retains \(n_0\ge\gamma N_0\) leaves mutually at distance at least \(20D\). Choosing one site over each of any subset of those leaves always gives \eqref{eq:5.5}.

\end{lemma}
\begin{proof}
Start at a visit to \(x\), follow the loop to its first reach of distance at least \(d_0\), and project to the plane. Replace each jump by a fixed Manhattan path between its endpoints, contained in their coordinate rectangle. For example, fix the path once for each oriented representative of an undirected edge and reverse it for reverse traversal. The path has at most \(2R_0\) unit steps and every point is within \(R_0\) of both endpoints. Give all those steps the mark time. A layer change of zero displacement contributes no planar step. The cut joins lines in one site. The resulting parametrized path has continuous circle-valued time even when a bar reverses its direction. Virtual vertices are used only for geometry. No spin is inserted there. The prefix, including the final jump, lifts inside \(B_{d_0+R_0}(x)\) on a buffered torus. The rest of the loop may wind arbitrarily.

Stop the padded walk when a running coordinate span first equals \(R\). Such a time exists by unit steps and the final displacement. Both spans are then at most \(R\). With the two running minima as lower left corner the square of side \(R\) contains the prefix and \(x\), hence lies in \(B_R(x)\). The subwalk between occurrences of the two extremes of a coordinate of span \(R\) crosses opposite sides. The crossing itself need not contain \(x\).

Translate a horizontal parent crossing to \([0,2a]^2\) and read it from left to right, reversing the parametrization if necessary. The prefix to the first visit to the midline \(x_1=a\) and the suffix from the last visit stay respectively in the left and right half rectangles. In either half let the ordinate extremes of its subwalk be \(u,v\). If \(v-u\le a\), use the square with the full half width and bottom at \(\max(0,v-a)\). Its bottom is at most \(u\), its top at least \(v\) and at most \(2a\). Otherwise stop the subwalk at the first running vertical span \(a\). Between its vertical extremes it crosses vertically in the square with that ordinate range and the full half width. For a vertical parent interchange coordinates. Both children are inside their respective halves, with disjoint interiors. Iteration gives disjoint interiors throughout each level, since interiors of children are contained in interiors of parents. Every crossing is a continuous portion of the same padded loop. No restriction on repeated vertices or path length entered the construction.

Allow four oriented directions. There are at most \(4(R+1)^2\) roots including direction. A child of side \(2^{j-1}D\) is fixed in one coordinate by its half rectangle and has at most \(2^{j-1}D+1\) choices in the other. Thus
\begin{equation}\label{eq:5.20}
\#\mathcal T\le4(R+1)^2
 \prod_{j=1}^{n}[4(2^{j-1}D+1)]^{2N_0/2^j}
 \le(2D)^{16N_0}.
\end{equation}
In units of \(\log(2D)\) the root costs at most \(4+2n\le6N_0\), and the sum costs at most \(2N_0\sum_{j\ge1}2^{-j}(j+2)=8N_0\). In particular no choices of subwalks or times are counted.

For \(0\le m\le R\) take the smallest ancestor side \(a=2^jD\ge\max(m,D)\). All such ancestors meeting \(B_m(z)\) lie inside \(B_{m+a}(z)\). Disjoint interiors and continuous area bound their number by \(4(m+a)^2/a^2\le16\), including corner contacts. Each has exactly \(a/D\) descendant leaves. For \(m>R\) use the total leaf count. Consequently
\begin{equation}\label{eq:5.21}
\#\{Q\text{ leaf}:Q\cap B_m(z)\ne\varnothing\}
 \le
 \begin{cases}16,&0\le m<D,\\32m/D,&m\ge D.\end{cases}
\end{equation}
For a torus ball with \(m\le R\), two distinct lifts of its center meeting the root within distance \(m\) would imply a period of maximum norm at most \(2m+R\), excluded by the buffer. Distances within the root are the lifted distances as well.

In a fixed order keep a remaining leaf and remove it and all remaining leaves at distance less than \(20D\) from it. Each removed leaf meets the ball of radius \(21D\) about one fixed corner of the kept leaf. The second line of \eqref{eq:5.21} gives at most \(32\cdot21=672\) removals, including the kept leaf. This proves the claimed fraction and, by \eqref{eq:5.21}, the asserted bound on all point selections.
\end{proof}

\subsection{From continuous time to one slice}

\begin{proposition}[Universal loop estimate]\label{prop:5.7}
In the abstract system, \eqref{eq:5.14}, \eqref{eq:5.16} and \eqref{eq:5.6} at the scale chosen below imply the loop bounds of \eqref{eq:5.3}. The constants may now also depend on \(q_c,\rho_0\) and the threshold for \eqref{eq:5.6}.

\end{proposition}
\begin{proof}
\emph{Proof strategy.} Lemma~\ref{lem:5.6} extracts $n_0\ge\gamma N_0$ mutually $20D$-separated crossing squares from any loop reaching distance $d_0\ge D$. Intersecting with $M$ deterministic time slices forces either at least $n_0/2$ squares to be crossed inside single short arcs of length $\beta/M$ (suppressed via disjoint-edge Mecke factorial deletion, Lemma~\ref{lem:5.5}) or one grid slice to see the loop simultaneously in $l\ge n_0/(4M)$ squares (bounded via Proposition~\ref{prop:5.4} and the frozen single-slice sparse estimate Proposition~\ref{prop:5.2}); fixing $M\to p\to D_*$ beats the tree count $(2D_*)^{16N_0}$.

Choose \(M\) deterministic equally spaced times avoiding the cut. Almost surely no mark is on this grid. Fix a deterministic tree and its retained leaves. Set
\begin{equation}\label{eq:5.22}
s_D=\left\lfloor\frac{D}{2R_0}\right\rfloor,\qquad
 L_D=h(D+2R_0+1)^2,\qquad \lambda=\Delta q_c\rho_0\beta/M .
\end{equation}

Suppose a crossing misses the grid. Its time image is connected, hence lies in one open grid arc of length \(\beta/M\), even with reversals and even if the arc contains the cut. Restore a partially used first or last jump to its whole spatial edge. These marks are still in that arc. The real walk has all vertices in the \(R_0\)-neighborhood of the square, and its projected endpoints are separated by at least \(D-2R_0\). Include any actual changes of layer, forgetting changes of subline at the same site. Erase closed subwalks between repeated actual vertices until a simple path remains. The two endpoints are preserved and every surviving edge had a mark in the arc. There need not have been a long contiguous simple portion of the original walk. The simple path has length at least \((D-2R_0)/R_0\ge D/(2R_0)\). Keep its first \(s_D\) distinct edges. Even a mark traversed in two pairings only needs to be present once.

The \(R_0\)-neighborhoods of different retained leaves are pairwise disjoint. For a specified collection of \(l\) leaves, let the witness in each be the existence of such a marked simple path in one grid arc. There are at most \(M L_D\Delta^{s_D}\) choices per leaf. For a fixed choice the indicator is at most the product of the corresponding mark counts. All these sets are disjoint, even when their time arcs coincide. By \eqref{eq:5.16} the probability of the simultaneous witnesses is at most
\begin{equation}\label{eq:5.23}
[M L_D\lambda^{s_D}]^l=:a_D^l .
\end{equation}
For a single nearest-neighbor layer with planar unit axial steps there is no padding. One can take \(s_D=D,\ L_D=(D+1)^2\), giving \([M(D+1)^2(4bk^2\beta/M)^D]^l\) in the square-lattice Heisenberg case. If \(a_D\le1\), the event \(F_T\) that at least half the retained leaves have path witnesses has probability at most \(2^{n_0}a_D^{n_0/2}\).

If instead at least half the crossings hit the grid, each hit is a real subline point, since padded steps occur only at mark times. A single grid time has visits of the same loop to at least \(n_0/(2M)\) different retained leaves. For \(n_0\ge8M\) take
\begin{equation}\label{eq:5.24}
l=2\left\lfloor\frac{n_0}{4M}\right\rfloor,\qquad
 n_0/(4M)\le l\le n_0/(2M).
\end{equation}
Let \(G_T\) be the existence of a common loop at one grid time in some such \(l\) leaves. Sum over times, subsets and one actual site per leaf. There are at most \(h(D+1)^2\) choices of the latter per leaf. For each fixed choice apply \eqref{eq:5.14} and \eqref{eq:5.6}, since Lemma~\ref{lem:5.6} gives \eqref{eq:5.5}. This yields
\begin{equation}\label{eq:5.25}
\mathbb P(G_T)\le(q_c/2) M\,2^{n_0}
             [h(D+1)^2D^{-p}]^l=:(q_c/2)M\,2^{n_0}b_D^l .
\end{equation}
No subline is prescribed. Equivalently, applying a bound \(D^{-pl}\) directly to a product of unscaled third components in the one-layer case gives \(M2^{n_0}[2(D+1)^2D^{-p}]^l\).

Neither witness requires the graph to select \(T\). Pointwise the construction gives \(E_x(d_0)\subseteq\bigcup_T(F_T\cup G_T)\) when every \(n_0\ge8M\). In particular \textbf{no probability or moment is conditioned on the choice of a tree, a crossing or a visit}. All candidate sites are over \(Q_{\rm root}\subset B_{d_0}(x)\), and the union of their \(5D\) balls lies in \(B_{d_0+5D}(x)\). This and the first-reach lift justify all uses of the volume buffer.

The choices are made successively from left to right in
\begin{equation}\label{eq:5.26}
M\text{ so large that }\lambda<1/4,\qquad
 p>3\text{ so large that }\frac{\gamma(p-3)}{4M}>2C+4,
 \qquad D=D_*\text{ sufficiently large}.
\end{equation}
Specifically take \(D\ge4R_0\) above the threshold of \eqref{eq:5.6}, with \(b_D\le D^{3-p}\). As \(D\) grows, \(\log a_D\le-cD\) for some \(c>0\) (a zero rate makes the path term zero). For \(N_0\ge8M/\gamma\) the union bound is at most
\begin{equation}\label{eq:5.27}
(2D)^{CN_0}\left[(2\sqrt{a_D})^{\gamma N_0}
        +(q_c/2)M(2b_D^{1/(4M)})^{\gamma N_0}\right].
\end{equation}
Indeed both bases are less than one for large \(D\). The logarithms per \(N_0\), omitting the fixed prefactor, are bounded by \(C\log(2D)+\gamma\log 2-\gamma cD/2\) and \(C\log(2D)+\gamma\log 2-\gamma(p-3)\log D/(4M)\). Both can be made at most \(-1\). Freeze this \(D_*\). Then \(N_0>d_0/(2D_*)\), and \(d_0<D_*\) or \(N_0<8M/\gamma\) involves only bounded distances. Enlarging the prefactor covers those cases. Finally
\begin{equation}\label{eq:5.28}
E_x(d)\subseteq G_x(d)\subseteq E_x(d/2),\qquad
 \mathbb P(G_x(d))\le C_\beta e^{-c_\beta d},
 \quad c_\beta=1/(4D_*)\ \text{is sufficient}.
\end{equation}
The second inclusion follows by the triangle inequality from a diameter pair. This proves \eqref{eq:5.3} by \eqref{eq:5.15}, subject only to Proposition~\ref{prop:5.2}.
\end{proof}

\subsection{Limits of states and of graphs}

\begin{proposition}[Interior limits]\label{prop:5.8}
Along any interior exhaustion by free volumes or compatible tori of diverging periods, the spin bound passes to every subsequential limit of the zero-field Gibbs states. The graph laws are locally tight, and every local weak limit satisfies \eqref{eq:5.28} and almost surely has no infinite line component.

\end{proposition}
\begin{proof}
Identify each fixed finite neighborhood with its eventual copy in the volumes. For fixed \(u,v\) the buffer eventually holds and the spin product is a fixed local matrix. Passing its expectation to the limit proves the first assertion without taking a graph limit. This argument does not cover a site staying at the boundary of a half-plane exhaustion.

For graphs use counting measures on the compact time circle with discrete edge, pair and type labels, together with discrete cut permutations. On any finite label set the mean total count is uniformly bounded by \eqref{eq:5.17}, and bounded counts form a compact space allowing multiplicities. The permutations have finite range. Exhausting the labels and using a summable sequence of bounds on the probabilities of exceeding the respective count cutoffs gives tightness in the countable product. Equivalently one can extract subsequences on successively larger finite sets. For varying bounded local data include those data as coordinates or first extract a locally converging subsequence.

On a fixed finite set, the probability of an atom within time \(\epsilon\) of a specified time is \(O(\epsilon)\) by the first moment. The probability of a pair of distinct atoms at circular time distance less than \(\epsilon\) is \(O(\epsilon)\) by the second factorial estimate, including repeated labels. Both events with strict inequalities are open on counting measures, counting two atoms at the same position with multiplicity. Thus the upper bounds hold in a weak limit by the open-set inequality. Sending \(\epsilon\) to zero and taking countable unions excludes simultaneous marks, cut marks and marks at any prescribed countable set of times. Counts are locally finite.

To decide \(E_x(r)\) for \(r>0\), start from every line piece at column \(x\) and follow in both directions until a first reach of distance at least \(r\) or closure. Until that reach only marks incident to columns of distance less than \(r\) are needed, with endpoints in \(B_{r+R_0}(x)\). This is a finite graph search, including the possibility of a line with no marks. It depends only on the discrete data and time order relative to the cut and is locally constant away from the excluded degeneracies. Consequently the reach estimate passes to the limit, and the diameter estimate follows from the same halving argument. Let \(r\) tend to infinity and take a countable union over \(x\). No component is spatially unbounded almost surely. In a bounded set there are finitely many strands and marks, and a component with every leg paired must then close.
\end{proof}

\subsection{Fields of one sign in the loop basis}

\begin{proposition}[Boundary fields and vanishing bulk fields]\label{prop:5.9}
Add \(-\sum_z h_zS_z^3\) to \eqref{eq:5.1} and write \(\widetilde h_z=\sigma_z h_z\). Suppose \(\widetilde h_z\ge0\) (a common reversal is equivalent). With \(D_*\) chosen as in \eqref{eq:5.26} above the perturbed-field threshold of Proposition~\ref{prop:5.2}, taking \(\eta_*=e^{-D_*^2}>0\) yields \eqref{eq:5.28} (with constants adjusted to this \(D_*\)) whenever \(\widetilde h_z\le\eta_*\) throughout the indicated buffer. The fields outside it may have arbitrary finite magnitude of the same transformed sign. In particular this covers receding boundary fields and uniformly small bulk fields. The zero-field spin decay holds in every interior limit with receding boundary fields and uniformly vanishing bulk fields of that sign.

\end{proposition}
\begin{proof}
Expand the marks with diagonal field evolution between marks. A loop \(C\) now has weight and conditional color mean
\begin{equation}\label{eq:5.29}
w_C=2\cosh a_C,\qquad
 a_C=\tfrac12\int_C\widetilde h_{z(t)}\,|dt|,\qquad
 \mathbb E(\varepsilon_C\mid\xi)=\tanh a_C .
\end{equation}
Here the integral sums all vertical pieces regardless of orientation. This follows by summing \(e^{\varepsilon_C a_C}\) over the two colors. Conditional colors are still independent. Replace \(2^L\) by \(\prod_C w_C\) also in \eqref{eq:5.9}. Merging two loops of parameters \(a,b\ge0\) multiplies the weight by \((1+\tanh a\tanh b)/2\in[1/2,1]\). Splitting reverses this ratio. A reconnection preserving the loop count preserves the affected single loop's total integral. Thus \eqref{eq:5.16} and the factorial estimates still hold with \(q_c=2\). For a fixed selection the factor is one on even multiplicities and \(\tanh a_C\ge0\) on odd ones. Therefore
\begin{equation}\label{eq:5.30}
\sum_{\boldsymbol\alpha}\mathbb P_h\{j_C\text{ even for every }C\}
 \le 2^m\left(\prod_i\sigma_{u_i}\right)
                 \omega_h\left(\prod_i S_{u_i}^3\right).
\end{equation}
This is the direction required by \eqref{eq:5.25}. Choose \(D_*\) in \eqref{eq:5.26} above the perturbed-field threshold of Proposition~\ref{prop:5.2}, and then set \(\eta_*=e^{-D_*^2}\) \textbf{after} fixing \(M,p,D_*\). Apply the field version of Proposition~\ref{prop:5.2} at this one scale and repeat Proposition~\ref{prop:5.7}. The proof never requires \eqref{eq:5.6} at arbitrarily large \(D\) for a fixed positive field.

For fields supported only on \(F\) at the boundary let \(s\) be the lesser of the distances of \(u,v\) to \(F\cup\partial\Lambda\), in the projected metric, and \(d'=\min(d(u,v),\lfloor s/16\rfloor)\). For \(s\ge16D_*\), \(8(d'+D_*)\le s\). If a buffer touches \(F\) at equality, the proof only uses \(B_{d'+5D_*}\), strictly inside it. The same-loop term forces a reach of \(d(u,v)\), and a nonzero distinct-loop term requires both loops to meet \(F\). Thus
\begin{equation}\label{eq:5.31}
|\omega_h(S_u^3S_v^3)|\le (k_u k_v/4)\,\mathbb P_h(E_{\pi u}(d')) .
\end{equation}
For a vanishing bulk field bounded by \(\eta_\Lambda\to0\) off the receding set \(F\), fix an integer \(r\) and take the volume large enough that \(B_r(\pi u)\) misses \(F\). On the complement of \(E_{\pi u}(r)\) a loop through \(u\) has total vertical length at most \(kh\beta(2r+1)^2\), by summing the lengths of all sublines there. Its color mean is at most \(\eta_\Lambda kh\beta(2r+1)^2/2\). The product of two distinct-loop means is bounded by this quantity on the complement and by one otherwise. For each pair of sublines the distinct-loop contribution is thus bounded by
\begin{equation}\label{eq:5.32}
\eta_\Lambda kh\beta(2r+1)^2/2+C_\beta e^{-c_\beta r}.
\end{equation}
Take the volume limit at fixed \(r,u,v\), then \(r\to\infty\). The same-loop contribution is bounded by the reach estimate at \(d(u,v)\). The rotation argument below shows directly that the limiting state is isotropic and gives the factor three for the dot product.

For clarity, a fixed positive uniform ferromagnetic field \(h_{\rm f}\) precludes the untruncated spin conclusion. Swap loops run monotonically around the time circle and have length at least \(\beta\). Same-loop signs multiply to one and distinct-loop means are at least \(\tanh(\beta h_{\rm f}/2)\). In the physical third-component basis the ferromagnetic \(-H_h\) has nonnegative off-diagonal entries, so adding a sufficiently large scalar and expanding its exponential proves entrywise nonnegativity of \(e^{-\beta H_h}\). The transverse term \((S_u^+S_v^-+S_u^-S_v^+)/2\) also has nonnegative entries. Hence
\begin{equation}\label{eq:5.33}
\omega_h(\mathbf S_u\cdot\mathbf S_v)
 \ge \omega_h(S_u^3 S_v^3)
 \ge(k_u k_v/4)\tanh^2(\beta h_{\rm f}/2)>0 .
\end{equation}
Even uncoupled sites illustrate this distinction. Conversely on a single square nearest-neighbor layer the same-sign mark bound gives \(\mathbb P_h(E_x(d))\le(4bk^2\beta)^d\) for positive integer \(d\), by erasing cycles, taking \(d\) distinct edges from \(x\), and using the full time circle in \eqref{eq:5.16}. This is useful when \(4bk^2\beta<1\).
\end{proof}

\subsection{Cancellation in each graph and the multipoint distance}

\begin{proposition}[Charged insertions]\label{prop:5.10}
For arbitrary local matrices \(A_i\) on finite site sets \(X_i\), insert them at prescribed imaginary times on the circle. Use a specified order at ties. In zero field the normalized time-ordered trace satisfies \eqref{eq:5.4} and the forest bound \eqref{eq:5.37} below. These estimates pass to the zero-field limits in Proposition~\ref{prop:5.8} and the receding-field and vanishing-field limits in Proposition~\ref{prop:5.9}.

\end{proposition}
\begin{proof}
\emph{Proof strategy.} Cutting strands at each insertion yields a multilinear functional $F_\xi$ bounded uniformly by $q_c^{2K}\prod_i\|A_i\|$ without requiring positivity. Independent global rotations on each connected component of the group-adjacency graph leave every uncut swap, double-bar, and seam pairing invariant, so Haar averaging kills every graph lacking an admissible spanning forest of actual loops.

Place the cut at a noninsertion time. Reindex the list of \eqref{eq:1.2} in reverse, including the order of the indices at ties, so that the left-to-right operator order at a tie is unchanged. For \(0<t_1\le\cdots\le t_m<\beta\) the quantity is
\begin{equation}\label{eq:5.34}
\omega_{\rm E}\left(\mathcal T\prod_i A_i\right)
 =Z_{\rm phys}^{-1}\operatorname{Tr}_{\rm phys}
 \left(e^{-(\beta-t_m)H}A_m e^{-(t_m-t_{m-1})H}\cdots
                          A_1e^{-t_1H}\right).
\end{equation}
Use the isometric symmetric-subspace embedding on the support of each operator, extending by zero on its orthogonal complement there and by identity off the support. Conjugate by the same \(U\) as the Hamiltonian. This preserves norms and covariance, and every extension commutes with \(\Pi\). Thus one cut suffices. At a tie, consecutive operators are joined by identity segments of zero time length.

For an uninserted graph cut the strands at the
\(K=\sum_i\sum_{u\in X_i}k_u\) subline positions of the insertions and contract the corresponding matrix elements. Divide by \(q_c^{L(\xi)}\) to obtain the multilinear functional \(F_\xi\). Untouched loops cancel. The remaining line segments identify colors among at most \(2K\) free end indices. Each matrix element has magnitude at most its operator norm and the remaining denominator is at least one. Thus
\begin{equation}\label{eq:5.35}
\omega_{\rm E}\left(\mathcal T\prod_i A_i\right)=\mathbb E_\mu F_\xi,
 \qquad |F_\xi|\le q_c^{2K}\prod_i\|A_i\|.
\end{equation}
This argument assumes no positivity of \(F_\xi\). It applies to the abstract color systems whenever their operator embeddings and invariant pairings have the stated properties.

Partition the insertion labels into prescribed groups. Form a graph on the groups by joining two if some \textbf{uncut} loop touches positions of both. For each connected component one may rotate all its insertions by the same group element independently of other components. Indeed the fundamental \(SU(2)\) matrix \(g\) on an unrotated subline acts as \(\bar g\) on a rotated one, since \((-iY)g(-iY)^\dagger=\bar g\), as is seen from \(g=\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)\). A vertical segment, a swap pairing and a cut pairing connect like representations, so the two end matrices cancel by unitarity. For a bar,
\((g\otimes\bar g)\Omega=\Omega\) since \(\sum_j g_{ij}\bar g_{kj}=\delta_{ik}\), and the adjoint pairing is invariant as well. The same calculation works for real orthogonal representations with \(\bar g=g\). Each pairing at a mark is separately invariant, even if the other pairing lies on a different loop. Following a segment from any cut end therefore cancels the inserted group matrices all the way to its paired end. All touched ends of a given loop belong to one graph component. This proves the asserted independent invariance. The central element of \(SU(2)\) acts by a scalar on each fixed physical site representation, so conjugation of operators factors through \(SO(3)\).

Write \(\alpha_g\) for physical conjugation. For any collection \(B\) of groups let
\(\mathcal P_B=\int\bigotimes_{i\in B}\alpha_g\,dg\), with normalized Haar measure and with \(i\in B\) ranging over their insertion labels. By multilinearity the value is unchanged on replacing the tensor in a graph component \(B\) by its image under \(\mathcal P_B\). A zero average kills that graph. For two groups with the first charged, every surviving graph must have a common loop. Such a loop visits some column in \(\pi X\) and has diameter at least \(d(X,Y)\). A union bound using \eqref{eq:5.35} and \eqref{eq:5.28} gives
\begin{equation}\label{eq:5.36}
\left|\omega_{\rm E}\left(\mathcal T\prod_i A_i\right)\right|
 \le C_\beta|\pi X|q_c^{2K}e^{-c_\beta d(X,Y)}\prod_i\|A_i\|.
\end{equation}
In particular the other end can be any fixed local operator. The charged end alone has mean zero, so this also bounds the corresponding truncated two-group correlation. At a common time one can treat a block operator directly. For a linear combination \(C=\sum_j C_j\) of insertion tensors in the charged group with \(\mathcal P_G C=0\), summands with distinct supports cannot be embedded on separate supports before cancelling, because the physical identity embeds as the symmetrizer rather than the strand-space identity. Instead, one either embeds every summand on the common union support of each slot (so \(F_\xi\) is strictly linear on the common physical block algebra and uses the union strand count), or equivalently rewrites \(C=\sum_j(C_j-\mathcal P_G C_j)\) in the physical algebra first; each term \(C_j-\mathcal P_G C_j\) keeps its own slot supports and strand count \(K_j\), vanishes under \(F_\xi\) on every unlinked graph by invariance of \(F_\xi(\alpha_g(C_j),\cdot)\), and satisfies \eqref{eq:5.35} with an extra factor \(2\) (absorbed into \(C_\beta\)), giving the sum of the corresponding prefactors over \(j\) (or its infimum over expansions). This includes projection onto any total spin \(j>0\), since averaging a nontrivial irreducible representation projects onto its zero invariant subspace. Examples include a spin component and any nonzero-rank irreducible tensor.

For multiple groups allow precisely those partitions into blocks \(B\) for which every block tensor has nonzero \(\mathcal P_B\) image. For a pure tensor this is a test on each block separately. For a general linear combination of multi-group insertion tensors, embed every summand on the common union support at each slot (taking \(K\) for those common supports) so \(F_\xi\) is multilinear on the common physical tensor algebra, and allow precisely those partitions whose product of block projections \(\prod_B\mathcal P_B\) does not annihilate the summed tensor. If no partition is allowed the correlation is zero. Otherwise choose a spanning tree within each block, using as edge lengths the minimum distances between the respective group supports. A singleton has longest length zero. Define \(r_*\) as the minimum over all allowed partitions and choices of trees of the largest length in the resulting forest. Every contributing graph supplies an allowed component partition and spanning trees made of actual same-loop adjacencies. Thus if \(r_*>0\) some loop touching an insertion has diameter at least \(r_*\). Summing over columns and using \eqref{eq:5.35} directly for \(r_*=0\) gives
\begin{equation}\label{eq:5.37}
\left|\omega_{\rm E}\left(\mathcal T\prod_i A_i\right)\right|
 \le C_\beta\left(1+\sum_i|\pi X_i|\right)q_c^{2K}
          e^{-c_\beta r_*}\prod_i\|A_i\| .
\end{equation}
If every group is charged and distinct groups have distance at least \(d\), no singleton is allowed and \(r_*\ge d\). One charged group at distance at least \(d\) from all others also suffices. Only the prefactor depends on the insertion data.

For the limits with fields, take a common noninsertion cut, passing to a joint subsequence with the discrete sublattice signs fixed locally, and keep the same cut contraction and divide by \(\prod_C2\cosh a_C\). On each touched loop the absolute field factor of \textbf{any} assignment of segment colors is bounded by \(e^{a_C}\le2\cosh a_C\), because the transformed fields have one sign. Untouched loops again cancel, proving the same domination as \eqref{eq:5.35}. Along a converging graph subsequence every touched loop is eventually determined inside a finite neighborhood, in the following precise sense. Restrict to graphs on which all touched loops close before reaching distance \(r\) from their respective starting columns. This restriction and the contraction there are determined by a finite search with an \(R_0\) buffer. They are continuous in mark times away from ties and specified insertion times. For fixed \(r\) the transformed fields there vanish uniformly in the limit. Each affected integral is bounded by the field supremum times the total vertical length in that finite neighborhood. Thus the normalized contractions there converge to the zero-field contractions, uniformly in the field error. The omitted expectation is bounded in modulus by \eqref{eq:5.35} times \(\sum_i|\pi X_i| C_\beta e^{-c_\beta r}\). Proposition~\ref{prop:5.8} applies by the factorial and reach estimates already established for these fields. First pass to the local limit and then let \(r\to\infty\). This proves a zero-field graph formula in every such joint limit. Applying the component invariance to a single block proves isotropy. Applying the same union bounds as above proves the charged estimates. In particular this completes the isotropy step in \eqref{eq:5.31}--\eqref{eq:5.32}. For any given spin subsequence we may extract a graph subsequence without changing its equal-time spin limit. No identification of an arbitrary equilibrium state with a loop measure is made here.

For completeness, the limiting time-ordered values are determined by the equal-time state when the local interaction converges to the specified bulk interaction. Here is a direct justification. Combine ties. For fixed matrices the traces are holomorphic in complex times with ordered real parts strictly between zero and \(\beta\). Their modulus is at most \(\prod_i\|A_i\|\) by trace H\"older applied to the Gibbs factors with exponents \(\beta/s\) for positive real gaps \(s\) (including the two end gaps), since their imaginary parts give unitaries. This also bounds each differentiated trace with the affected matrix replaced by \([H,A_i]\). In a fixed neighborhood of the supports the interactions are eventually uniformly bounded. For any fixed total differentiation order \(n\), in sufficiently large volumes the sum of norms in each iterated commutator expansion of order \(j\le n\) is at most
\(\|A_i\| C^j\prod_{\ell=0}^{j-1}(|X_i|+\ell)\).
Indeed each additional commutator must meet the current support, has norm cost at most twice the interaction norm and enlarges the support by at most one site. The constant is independent of \(n\) once the fixed \(nR_0\) neighborhoods have entered the bounded bulk. Along times \(t_i=t_0+s v_i\) with fixed ordered \(v_i\) and \(s\ge0\), the multinomial rule therefore bounds the Taylor remainder of order \(n-1\) at \(s=0\) by
\(\prod_i\|A_i\|(C\max_i|v_i|s)^n\binom{\sum_i|X_i|+n-1}{n}\)
for all sufficiently large volumes at that \(n\). Its coefficients converge by local convergence of commutators and of the state. Taking the volume limit first gives unique values on an open real set of small ordered gaps. Local boundedness gives normality of the holomorphic family, and uniqueness on this open real set implies uniqueness throughout the connected ordered tube by successive one-variable continuation. Thus all subsequential time-ordered limits there agree. Equal times are covered by the combined insertions.
\end{proof}

\begin{remark}[Two dimers]\label{rem:5.11}
Take two independent spin-\(1/2\) antiferromagnetic dimers of coupling \(b>0\) at arbitrarily large separation and insert \(S^3\) at all four ends. A dimer has singlet energy \(-3b/4\) and triplet energy \(b/4\), by squaring the total spin. Isotropy gives one third of the dot product for its third-component pair. Independence therefore gives the four-point moment
\begin{equation}\label{eq:5.38}
\left(\frac{e^{\beta b}-1}{4(e^{\beta b}+3)}\right)^2 .
\end{equation}
Each dimer can form a neutral block. The moment stays positive as the total diameter diverges. Total diameter cannot replace \(r_*\), and the argument does not control general connected correlations between scalar blocks.
\end{remark}

\section{Charged spatial transfer-matrix mass gap and open problems}\label{sec:mass-gap}

This section establishes Theorem~\ref{thm:C}: on reflection-positive bipartite antiferromagnetic geometries~\cite{FILS1978}, the uniform multi-time charged exponential decay rate $c_\beta$ of Theorem~\ref{thm:A}(iii) upgrades directly to a strict operator-norm spectral gap for the one-step horizontal transfer contraction on the entire rotationally charged subspace $(1-\Pi_0)\mathcal H_{\mathrm{RP}}$, whereas bipartiteness, translation invariance, and mirror symmetry alone fail to enforce reflection positivity once crossing bonds have range three.

\emph{Proof strategy.} Expanding the imaginary-time ordered trace in the mirror-crossing antiferromagnetic bonds expresses $(F,G)_{\mathrm{RP}}$ as a positively weighted integral of half-volume trace squares, while iterated Cauchy--Schwarz bounds establish that the one-step horizontal shift $T$ defines a self-adjoint contraction commuting with global rotations. Applying Theorem~\ref{thm:A}(iii) to Haar-subtracted local strings bounds the even spectral moments $\langle v,T^{2n}v\rangle\le C_v e^{-2c_\beta n}$ on a dense subspace of $(1-\Pi_0)\mathcal H_{\mathrm{RP}}$, forcing the entire charged spectrum into $[-e^{-c_\beta},e^{-c_\beta}]$. For the period-three counterexample, conservation of horizontal residue modulo $3$ decouples the torus into three independent subsystems and reduces $\omega(\Theta(F)F)$ to a strictly negative two-point correlation witnessed by a single double-bar event.

\begin{theorem}[Charged spatial transfer matrix; detailed form of Theorem~\ref{thm:C}]\label{thm:6.1}
At every \(0<\beta<\infty\) the uniform nearest-neighbor square-lattice quantum Heisenberg antiferromagnet of fixed finite spin has a self-adjoint one-step spatial transfer contraction \(T\) satisfying
\begin{equation}\label{eq:6.1}
\big\|T\big|_{(1-\Pi_0)\mathcal H_{\rm RP}}\big\|
       \le e^{-c_\beta}<1 .
\end{equation}
Here \(\Pi_0\) projects onto \textbf{all} rotation-invariant vectors. The conclusion holds on the space generated by local imaginary-time strings and on its equal-time version, in every simultaneous thermodynamic limit from even tori carrying the same translation and reflection symmetries and the crossing decomposition \eqref{eq:6.5}. It extends to the finite stacks specified below.

Use sites \(u=(x,a)\) over columns \(x\in\mathbb Z^2\), \(1\le a\le h\), with projection \(\pi u=x\) and
\begin{equation}\label{eq:6.2}
d(u,v)=|\pi u-\pi v|_\infty,\qquad
 d(X,Y)=\min_{u\in X,v\in Y}d(u,v).
\end{equation}
Boxes contain every layer. Write \(H=\sum_{uv}b_{uv}\mathbf S_u\cdot\mathbf S_v\), counting each bond once, with \(b_{uv}\ge0\). For stacks assume a bipartite interaction graph, invariance under the unit shift \(\tau\) in direction 1 and the reflection \(\vartheta(x_1,x_2,a)=(1-x_1,x_2,a)\), and matching spins at identified sites. Every crossing bond must join a site to its mirror. Examples include identical square layers with vertical nearest-layer bonds and free layer boundaries, colored by \(x_1+x_2+a\bmod 2\). A periodic layer direction must also respect the coloring. All thicknesses, ranges, local dimensions and coupling bounds below are fixed. Constants may depend on these bounds and on \(\beta\).

\end{theorem}
\subsection{Reflection and the spectral argument}

\begin{proof}[Proof of Theorem~\ref{thm:6.1}]
For \(0\le t_1\le\cdots\le t_m<\beta\), put
\begin{equation}\label{eq:6.3}
\omega_{\rm E}(\mathcal T A_m(t_m)\cdots A_1(t_1))
 =\frac{\operatorname{Tr}
 (e^{-(\beta-t_m)H}A_m e^{-(t_m-t_{m-1})H}\cdots
     A_1e^{-t_1H})}{\operatorname{Tr}e^{-\beta H}} .
\end{equation}
Fix the displayed order at ties. The cyclic heat lengths \(s_i\) sum to \(\beta\). Schatten H\"older with exponents \(\beta/s_i\) on heat factors and \(\infty\) on insertions bounds the absolute value by \(\prod_i\|A_i\|\), since \(\|e^{-sH}\|_{\beta/s}=(\operatorname{Tr}e^{-\beta H})^{s/\beta}\) for \(s>0\). Zero lengths give identities. Compactness of the product of these closed disks gives simultaneous limit subnets. The finite-volume symmetries and inequalities persist in every such limit.

Use the right half \(x_1\ge1\). The antilinear multiplicative map \(\Theta\) reflects sites and conjugates by spin time reversal. In the \(S^3\) basis the latter antiunitary is \(e^{-i\pi S^2}\) times complex conjugation. Thus
\begin{equation}\label{eq:6.4}
\Theta S_u^a=-S_{\vartheta u}^a,\qquad
 \Theta(AB)=(\Theta A)(\Theta B),\qquad
 \Theta\tau=\tau^{-1}\Theta .
\end{equation}
It preserves times and orders. Time reversal squares to a scalar on each fixed spin, so its conjugation squares to the identity. On a torus of length \(2m\) take \(1\le x_1\le m\). Write \(H=H_R+\Theta H_R+H_c\). Both seams are included in
\begin{equation}\label{eq:6.5}
-H_c=\sum_{\lambda} b_\lambda(\Theta C_\lambda)C_\lambda,
 \qquad C_\lambda=S_u^a,\quad b_\lambda\ge0 ,
\end{equation}
where \(u\) is the right endpoint.

Expand each heat interval of \eqref{eq:6.3} in \(-H_c\) about the two internal Hamiltonians. For ordered marks \(\xi=((s_j,\lambda_j))_{j=1}^k\) let \(R_\xi(F)\) be the unnormalized right trace with \(F\) and the extra \(C_{\lambda_j}(s_j)\) interleaved in time. The left trace for the reflected string is \(\overline{R_\xi(F)}\) by antiunitary conjugation. Opposite halves commute even at coincident times. For finite linear combinations this gives
\begin{equation}\label{eq:6.6}
\begin{split}
 (F,G)_{\rm RP}
 &=\omega_{\rm E}(\mathcal T\,\Theta F\,G)\\
 &=\frac1{\operatorname{Tr}e^{-\beta H}}
 \sum_{k\ge0}\sum_{\lambda_1,\ldots,\lambda_k}
 \int_{0<s_1<\cdots<s_k<\beta}
 \overline{R_\xi(F)}R_\xi(G)\prod_{j=1}^k b_{\lambda_j}\,ds_j .
 \end{split}
\end{equation}
The simplex volume \(\beta^k/k!\) dominates the exponential growth of the finite-dimensional norm bounds. This proves absolute convergence and \((F,F)_{\rm RP}\ge0\), also after taking the limit. Divide by the null space and complete to obtain \(\mathcal H_{\rm RP}\).

By \eqref{eq:6.4} and translation invariance, \((F,\tau G)_{\rm RP}=(\tau F,G)_{\rm RP}\). Put \(a_n=(\tau^n F,\tau^n F)_{\rm RP}\). Cauchy--Schwarz gives
\begin{equation}\label{eq:6.7}
a_n^2=|(\tau^{n-1}F,\tau^{n+1}F)_{\rm RP}|^2
         \le a_{n-1}a_{n+1}\qquad(n\ge1).
\end{equation}
The bound following \eqref{eq:6.3} bounds this sequence by the square of the sum of absolute coefficients times the respective products of norms. If \(a_0=0\) then \(a_1=0\). If \(a_1>a_0>0\), the positive successive ratios are nondecreasing from \(a_1/a_0>1\), contradicting boundedness. Consequently \(T[F]=[\tau F]\) is well defined and extends to a bounded symmetric, hence self-adjoint, contraction with \(T[1]=[1]\). Its square is positive. The one-step spectrum may have either sign.

Physical rotations commute with \(\Theta\) because time reversal changes the signs of both \(i\) and the spins. They act unitarily, commute with \(T\), and are strongly continuous by finite-dimensional continuity on strings and density. Write \(\mathcal P_G\) for their normalized Haar average acting simultaneously on all entries of a string. The corresponding Hilbert-space average is \(\Pi_0\), since invariance of Haar measure makes the average self-adjoint, idempotent and the identity on the fixed vectors. Thus the classes of \(F-\mathcal P_G F\) are dense in the reducing subspace in \eqref{eq:6.1}. Each average belongs to a finite-dimensional span for fixed supports and times.

Use the two-group charged estimate \eqref{eq:1.8} of Theorem~\ref{thm:A}(iii) (proved in Section~\ref{sec:loops}; see also \eqref{eq:6.11} in Appendix~\ref{app:higher-rank} for higher-rank generalizations). For \(v=[F-\mathcal P_G F]\), the two groups in \(\|T^n v\|^2\) are at distance at least \(2n+1\). Haar subtraction acts on the full tensor of each string. The spectral measure \(\mu_v\) of \(T\) therefore satisfies
\begin{equation}\label{eq:6.8}
0\le\langle v,T^{2n}v\rangle=\|T^n v\|^2
   =\int_{-1}^1 t^{2n}\,d\mu_v(t)
   \le C_v e^{-2c_\beta n}.
\end{equation}
For \(\delta>0\), the mass on \(|t|\ge e^{-c_\beta}+\delta\) is at most \(C_v(1+\delta e^{c_\beta})^{-2n}\) for every \(n\), hence zero. The corresponding spectral projections are bounded and vanish on a dense set of charged vectors. Taking a countable sequence \(\delta\downarrow0\) proves \eqref{eq:6.1}. A bound on the spectral measure of a single spin would leave the other cyclic subspaces untreated. The rate common to all local strings is essential here. The mass per lattice step is \(-\tfrac12\log\|T^2|_{1-\Pi_0}\|\ge c_\beta\), allowing \(+\infty\). This includes staggered spin. The argument leaves the invariant space orthogonal to \([1]\) uncontrolled and gives no real-time energy gap for \(H\).
\end{proof}

\begin{proposition}[The horizontal period-three obstruction]\label{prop:6.2}
Bipartiteness, translation invariance and mirror symmetry together do not imply positivity of \eqref{eq:6.6}.

\end{proposition}
\begin{proof}
Use spin \(1/2\), strength \(b>0\), horizontal displacements \(\pm3e_1\) and vertical displacements \(\pm e_2\). All bonds change checkerboard parity. The horizontal residue modulo three is conserved, so the trace factors into three independent systems on tori of horizontal length a sufficiently large multiple of six and even vertical length. Suppress the second coordinate zero. For \(F=S_1^3-S_3^3\) the distances one and five give zero by independence and zero means. Translation invariance gives
\begin{equation}\label{eq:6.9}
\omega(\Theta F\,F)
 =\omega((-S_0^3+S_{-2}^3)(S_1^3-S_3^3))
 =2\omega(S_0^3S_3^3)<0 .
\end{equation}
For strictness, the two-color random-loop expansion of Section~\ref{sec:loops} gives \(\omega(S_0^3 S_3^3)=-\tfrac14\mathbb P(0,3\text{ on one loop at time }0)\). Require exactly one double bar on the specified bond and no further mark on any edge incident to either endpoint. This joins their time-zero lines. Condition on all marks off this finite edge set. Each added mark changes the loop count by at most one. Relative to the empty interior the color weight for \(n\) marks lies between \(2^{-n}\) and \(2^n\). With total unweighted Poisson mean \(\Lambda\) inside and mean \(\beta b/2\) on the specified bond, the conditional probability is at least
\begin{equation}\label{eq:6.10}
\frac{\tfrac12 e^{-\Lambda}\beta b/2}{\mathbb E_{\rm Pois(\Lambda)}2^n}
 =(\beta b/4)e^{-2\Lambda}.
\end{equation}
This is uniform in volume and proves the strict inequality in the limit.
\end{proof}

\subsection{Open problems}\label{sec:open-problems}

We conclude by highlighting four natural problems left open by the present results and the structural boundaries proved in Appendices~\ref{app:obstructions} and~\ref{app:scalar}.

\begin{enumerate}
\item \textbf{Quantitative low-temperature correlation length.} The multi-scale annulus argument yields an effective decay rate $c_\beta=1/(4D_*(\beta))>0$ at every finite $\beta$, but the existential pigeonhole selection of $D_*(\beta)$ in Proposition~\ref{prop:5.7} is non-asymptotic in $\beta$. Establishing sharp quantitative lower and upper bounds on $\log\xi(\beta)$ as $\beta\to\infty$---in particular testing Polyakov's renormalization-group prediction $\xi(\beta)\sim e^{c\beta}$ for two-dimensional quantum Heisenberg magnets---remains open.
\item \textbf{Scalar-sector clustering, full-space transfer gap, and $\beta$-KMS uniqueness.} Theorem~\ref{thm:A} controls all nontrivial $SO(3)$-charged channels, and Theorem~\ref{thm:C} establishes a uniform gap on $(1-\Pi_0)\mathcal H_{\mathrm{RP}}$. As Appendix~\ref{app:scalar} demonstrates, individual-loop exponential decay combined with reflection positivity cannot by itself rule out critical scalar correlations or phase coexistence in general $SU(2)$-invariant models, and loop-contact clusters percolate for $\beta b>4\log 2$; any affirmative proof must therefore exploit two-body rigidity beyond individual loop-diameter bounds and spatial reflection positivity. Determining whether the purely bilinear nearest-neighbor two-dimensional quantum Heisenberg ferromagnet or antiferromagnet exhibits exponential clustering in the $SO(3)$-invariant scalar sector and a unique $\beta$-KMS state at every positive temperature---and, for reflection-positive geometries such as the bipartite antiferromagnet (or under an alternative positive transfer construction for the ferromagnet, where the form~\eqref{eq:1.28} is not positive even on the scalar sector), a strict gap on $\Pi_0\mathcal H_{\mathrm{RP}}\ominus\mathbb C[1]$---remains a fundamental open problem.
\item \textbf{Exponential decay for frustrated and sign-problem quantum magnets.} Theorem~\ref{thm:B} establishes uniform arbitrary-power and multi-center sparse decay $D^{-p|\mathcal X|}$ for every zero-field $\beta$-KMS state of arbitrary frustrated finite-range $SU(2)$-invariant (and higher-rank $SU(N)/SO(N)$) interactions, while Appendix~\ref{app:obstructions} proves sharp product-basis sign-problem obstructions for $SU(N\ge 3)$ same-fundamental antiferromagnets and $SO(N\ge 5)$ vector bilinears. Upgrading arbitrary-power sparse decay to exponential decay without a positive random-loop representation remains open.
\item \textbf{Real-time spectral gap and dynamical clustering.} Theorem~\ref{thm:C} controls the Euclidean spatial transfer contraction $T$, not the real-time Liouvillian or Hamiltonian spectrum. Extending the non-Abelian annulus mechanism to control real-time dynamical correlation functions or establish exponential mixing in the scalar sector is left for future work.
\end{enumerate}

\appendix

\section{Unclustered exterior on-site fields and explicit single-slice threshold}\label{app:single-slice}

This appendix supplies the self-contained finite-volume proof of Proposition~\ref{prop:5.2} used in Theorem~\ref{thm:A}(v) (Proposition~\ref{prop:5.9}). Whereas Sections~\ref{sec:ibp}--\ref{sec:annulus-sparse} treat arbitrary infinite-volume $\beta$-KMS states and clustered arbitrary-range exterior perturbations, here we remove arbitrary-strength exterior \emph{on-site} fields outside $\bigcup_{u\in X} B_{5D}(\pi u)$ directly via the product interaction picture, obtaining the explicit small-field threshold $\eta_*=e^{-D_*^2}$ without a clustering ball.

We give the analytic argument here to make explicit both uniformity in the number of sites and the order of the field and scale choices. Only this appendix uses the special spin algebra to obtain \eqref{eq:5.6}. Work in the original spin basis. Letters \(c,C\) in estimates below denote positive constants which may change and depend on the fixed local bounds and \(\beta\). A subscript indicates an additional dependence. All norms without a state subscript are operator norms. We use the Jordan product \(A\circ B=(AB+BA)/2\).

\subsection{Local transfer of a rotation}

\begin{lemma}[Two thermal identities and locality]\label{lem:5.12}
For a self-adjoint source \(Q_0\) put \(\delta=-i[Q_0,\cdot]\), \(Y=\beta\delta H\), where \(H\) here includes any fields. In an energy basis let \(T,Z\) be obtained from \(Y\) by multiplying matrix entries of energy difference \(t=\beta(E_a-E_b)\) by
\begin{equation}\label{eq:5.39}
f_T(t)=2\tanh(t/2)/t,\qquad
 f_Z(t)=1/(e^t-1)-1/t ,
\end{equation}
with continuous values at zero. For every matrix \(B\)
\begin{equation}\label{eq:5.40}
\omega(\delta B)=\omega(T\circ B)
                =\omega(YB)+\omega([Z,B]).
\end{equation}
On a local input of bounded support the two filters have exponentially local expansions, uniformly in the volume. Arbitrary on-site terms outside the input neighborhood do not affect the propagation constants. In the notation of \eqref{eq:2.6} the present \(Z\) is \(-Z^{(2)}-Y/2\). This convention uses \(YB\) in \eqref{eq:5.40}.

\end{lemma}
\begin{proof}
Writing \(\rho_a=e^{-\beta E_a}/Z_{\rm phys}\), the coefficient of \(B_{ba}\) on the left is \(-i(\rho_a-\rho_b)(Q_0)_{ab}\). On the right use \(Y_{ab}=it(Q_0)_{ab}\) and \(\rho_b=e^t\rho_a\), giving the same coefficient twice. In particular \(T\) is self-adjoint. To see locality, put \(\tau_s(B)=e^{is\beta H}Be^{-is\beta H}\) and let \(C_s=(\tau_s+\tau_{-s})/2,\ S_s=(\tau_s-\tau_{-s})/(2i)\). The filters on an input \(B\) are
\begin{equation}\label{eq:5.41}
\begin{split}
 \mathcal F_T B&=8\sum_{n\ge0}\frac1{a_n}\int_0^\infty
                    e^{-a_ns} C_s(B)\,ds,\qquad a_n=(2n+1)\pi,\\
 \mathcal F_Z B&=-B/2+2\int_0^\infty\frac{S_s(B)}{e^{2\pi s}-1}\,ds .
 \end{split}
\end{equation}
Indeed the Fourier coefficients of \(\cosh(t(x-1/2))\) on \([0,1]\) at integer \(n\) are \(2t\sinh(t/2)/(t^2+4\pi^2n^2)\), by integration twice. Evaluating its absolutely convergent series at zero gives \(\sum_{n\in\mathbb Z}(t^2+4\pi^2n^2)^{-1}=\coth(t/2)/(2t)\). Subtract the even frequencies from the corresponding sum with \(\pi n\) and use \(2\coth t-\coth(t/2)=\tanh(t/2)\) for the first formula. The second follows by integrating the sine against each exponential. The apparent singularity is integrable since \(\|S_s(B)\|\le s\|[\beta H,B]\|\).

Here are details of the local comparison used with these integrals. For an input supported on one site or bond, write \(\tau_s^{(r)}\) for dynamics restricted to its radius \(r\) neighborhood, omitting crossing interactions. Uniformly for \(r\ge2R_0\),
\begin{equation}\label{eq:5.42}
\|\tau_s B-\tau_s^{(r)}B\|
 \le C\|B\|\min(1,|s|e^{v|s|-cr}).
\end{equation}
To verify this bound, first remove all on-site evolution by a product interaction picture. The remaining bonds depend on time but have unchanged supports and bounded norms. For a fixed observable \(O\), take the supremum of \(\|[\tau_s A,O]\|/\|A\|\) over inputs on \(X\), denoted \(C_O(X,s)\) for the bond dynamics. Differentiating the commutator and using Jacobi gives a commutator of the evolving commutator with the sum of evolved bonds meeting \(X\), plus terms bounded by \(2\|A\|\sum_{e\cap X\ne\emptyset}\|\beta H_e\|C_O(e,s)\). The first term generates unitary conjugation and drops from the integrated norm bound. Thus one iterates the latter integral with initial bound \(2\|O\|{\bf1}_{X\cap{\rm supp}\,O\ne\varnothing}\). A chain of \(n\) meeting edges has at most \(C^n\) choices from a site or bond, time volume \(|s|^n/n!\), and can reach only distance \((n+1)R_0\). Multiplying each term by \(e^{(n+1)R_0-\operatorname{dist}(X,{\rm supp}\,O)}\) when the chain reaches \(O\) gives a bound \(C\|O\|e^{v|s|-\operatorname{dist}(X,{\rm supp}\,O)}\). The iterated remainder tends to zero by the factorial. The same argument holds on any time interval and the removed rotations preserve supports. Differentiate the composition of full and restricted evolutions in the splitting time. Only crossing bonds contribute to the difference on the restricted input. Integrating the commutator bound against those \(O((1+r)^2)\) bonds gives \eqref{eq:5.42} after decreasing \(c\), together with the trivial norm bound.

Use \eqref{eq:5.42} up to \(s=cr/(2v)\), then the exponential tails of \eqref{eq:5.41}. The factor \(s\) cancels the singularity in the second kernel. Either filter differs from its radius \(r\) version by \(C e^{-c' r}\|B\|\). Successive differences give sums of operators supported within radius \(r\) with this exponential norm bound, starting at a fixed radius where the local field on the input is bounded. The difference estimate itself is independent of the distant fields. In a finite restricted ball \(V\), changing a field of supremum \(\eta\) to zero costs at most \(2|s|\beta(k/2)|V|\eta\|B\|\) in the dynamics by the same differentiation. Integration costs \(C |V|\eta\|B\|\) for either filter. This proves the assertions.
\end{proof}

Fix a center, translated to zero, and a large length \(L\). The argument below uses \(\sqrt D\le L\le D\). Assume \(B_{5D}\) is embedded and fields there have magnitude at most \(e^{-D^2}\). Fix a smooth real function \(g_0\) equal to one on \(B_{11/10}\) and zero outside \(B_{3/2}\) in the plane. Put \(g(x)=g_0(x/L)\). For any real site profile \(l\) constant across layers let
\(\delta_l^a=-i[\sum_u l(\pi u)S_u^a,\cdot]\).
Orient every edge once, with projected endpoints \(x,y\), midpoint \(z_e=(x+y)/2\), and displacement \(d_e=x-y\). Define
\begin{equation}\label{eq:5.43}
\begin{split}
 j_e^a&=\beta b_e\sum_{b',c'}\epsilon_{ab'c'} S_u^{c'}S_v^{b'},\qquad
 J^a(v)=\sum_e v_e j_e^a,\\
 (dl)_e&=l(x)-l(y),\qquad f=dg,\qquad
 Y_l^a=J^a(dl),\qquad T_l^a=\sum_e(dl)_e\,\widehat j_e^a .
 \end{split}
\end{equation}
Here \(\epsilon\) is the alternating tensor with \(\epsilon_{123}=1\). In \(\widehat j_e\) apply the \textbf{zero-field} first filter of \eqref{eq:5.41} to \(j_e\), restricted to radius \(\lfloor L/100\rfloor\) about the edge. Use the same convention for \(Z_l^a\) with the second filter. All short filters for the same input and \(L\) are identical throughout the argument. By the spin commutation relations \(Y_l^a=\beta\delta_l^a H\) in zero field. In a field the extra term is the sum of the on-site commutators in the support of \(l\).

We record precisely how errors are measured. Let \(W=\prod_\alpha W_\alpha\) consist of positive matrices on mutually disjoint supports outside \(B_{3L}\). The empty product is allowed. For integer \(m\ge m_L=\lfloor L/100\rfloor\) put
\begin{equation}\label{eq:5.44}
\begin{split}
 I_m&=\{\alpha:{\rm supp}\,W_\alpha\cap B_{A m}\ne\varnothing\},\qquad
 W_{\rm far}(m)=\prod_{\alpha\notin I_m}W_\alpha,\\
 K_m&=\omega(W_{\rm far}(m))\prod_{\alpha\in I_m}\|W_\alpha\|,\qquad
 \mathcal N=\omega(W)+\sum_{m\ge m_L}e^{-c_2m}K_m .
 \end{split}
\end{equation}
Here \(A\) is a sufficiently large fixed constant, for instance \(1000(1+R_0)\), and \(c_2>0\) is sufficiently small compared with the exponent in Lemma~\ref{lem:5.12}. Zero factors may be discarded by treating the desired inequality as trivial. On matrices in \(B_{3L}\) use the positive rotationally invariant functional
\begin{equation}\label{eq:5.45}
\nu_L(B)=\mathcal N^{-1}\int\omega(W\alpha_g(B))\,dg ,
 \qquad \nu_L(1)\le1 .
\end{equation}
The group variable in this integral denotes a rotation. In particular the exterior product is held fixed. Positivity follows by commuting \(W\) past interior matrices. Use \(\langle B,C\rangle=\nu_L(B\circ C)\) for self-adjoint matrices and \(\|B\|_2^2=\nu_L(B^*B)\) in general.

For profiles supported in \(B_{2L}\) with bounded amplitude and for local polynomials \(B\) of fixed degree in the short sums below, supported in \(B_{5L/2}\) with polynomial norm, \eqref{eq:5.40} gives
\begin{equation}\label{eq:5.46}
\nu_L(\delta_l^a B)
 =\nu_L(T_l^a\circ B)+o(1)
 =\nu_L(Y_l^a B+[Z_l^a,B])+o(1).
\end{equation}
Here and below \(o(1)\) tends uniformly to zero as \(L\to\infty\) for each fixed finite set of relative scales and bounded test norms. In \eqref{eq:5.46} it is exponentially small up to a polynomial. To check this apply \eqref{eq:5.40} to \(W\alpha_g(B)\) with source rotated by the same \(g\). Its derivative on \(W\) is zero. The short zero-field filters rotate covariantly. By Lemma~\ref{lem:5.12} all differences from the exact formulas are sums over \(m\ge m_L\) of left or right multiplications supported in \(B_{A m}\) of norm at most \(P(L,m)e^{-cm}\), where \(P\) is a fixed polynomial. Indeed telescope the two filters in radius starting at \(m_L\) and use the field comparison there. The additional field source has at most \(O(L^2)\) terms of norm \(O(e^{-D^2})\) and its short filtered terms have the same smallness up to a polynomial, since the local commutator for \eqref{eq:5.41} is uniformly bounded. Place all these short differences at \(m=m_L\). No bound on the on-site field outside the embedded region is needed.

For any remaining product \(B'\) commuting with the far product, positivity gives
\(|\omega(W_{\rm far}B')|\le\omega(W_{\rm far})\|B'\|\) by inserting \(W_{\rm far}^{1/2}\) on both sides of the density matrix. Hence even with arbitrarily many exterior factors the normalized error is bounded by
\begin{equation}\label{eq:5.47}
\frac{\sum_{m\ge m_L}P(L,m)e^{-cm}K_m}{\mathcal N}
 \le\sup_{m\ge m_L}P(L,m)e^{-(c-c_2)m}=o(1).
\end{equation}
No division by a lower estimate on \(\omega(W)\) was made. These proofs also apply to bounded linear combinations and integrals of the tests at fixed scale ratios.

\subsection{Estimates for local currents}

We give details of the moment bounds used in the scale calculation. The midpoint notation \(lv\) means \(l(z_e)v_e\). In a ball of size \(r\) we use smooth profiles with derivatives of orders \(j=0,1,2,3\) bounded by \(C r^{-j}\). A vector test \(v\) has the form \(v_e=d_e\cdot V(z_e)\) with \(|V|\le C/r,\ |\nabla V|\le C/r^2\), supported in that ball. Call a test unit size if \(\max(r\sup|V|,r^2\operatorname{Lip}V)\le1\), and a profile unit size if \(\max(\sup|l|,r\operatorname{Lip}l)\le1\). The constants in moment estimates scale by homogeneity in these bounds. A smooth gradient difference has this form up to \(O(r^{-3})\) per edge by Taylor's formula for the smooth fixed profiles used below. This discrepancy is an order-three sum in the terminology below and costs \(O(r^{-1})\) in operator norm. It also has commutator of norm \(O(r^{-2})\) with an order-one sum. Consequently adding it to a current of bounded second and fourth moments changes the second moment norm of the squared current by \(o(1)\). Indeed in the two cross products move the discrepancy to the left before applying Cauchy--Schwarz. In the estimates \(r/L\) is fixed while \(L\to\infty\), and the leading bounds are independent of that ratio. The small testing balls and their cutoff enlargements used below are inside \(B_{2L}\). In particular the small testing balls can be enlarged by a fixed factor when a cutoff is needed.

For later use local sums with coefficients \(O(r^{-j})\) over \(O(r^2)\) sites or edges and uniformly bounded exponentially localized summands have norm \(O(r^{2-j})\). The commutator of two such sums of orders \(j,j'\) is again of this kind with order \(j+j'\). Indeed expand both in the radii of Lemma~\ref{lem:5.12}. For each first anchor and radii \(a,b\) there are \(O((1+a+b)^2)\) second anchors with intersecting supports. The union is in radius \(O(1+a+b)\) about the first anchor. The exponential weights absorb this polynomial, including under any fixed number of iterations. With two different radii of testing balls one can count from the smaller ball and keep the respective coefficient bounds. In particular two order-one sums have bounded commutator, and a third commutator with an order-one sum has norm \(O(r^{-1})\). Exponentially small spatial tails can always be shortened at any fixed positive fraction of \(r\), by a norm error \(o(1)\) even after multiplication by fixed polynomials in \(L\).

The edge algebra gives
\begin{equation}\label{eq:5.48}
\delta_l^a J^b(v)
 =\sum_c\epsilon_{abc}J^c(lv)+K^{ab}(dl,v)+o(1),\quad
 K^{ab}(dl,v)=\sum_e (dl)_e v_e k_e^{ab}.
\end{equation}
Here \(H_e=b_e\mathbf S_u\cdot\mathbf S_v\) and \(k_e^{ab}=(\delta_u^a-\delta_v^a)j_e^b/2\), with single-site derivations at the endpoints. They form a bounded symmetric spin tensor. Indeed \(\delta_u^a+\delta_v^a\) rotates \(j_e\) as a vector, and \(j_e^b=(\delta_u^b-\delta_v^b)(\beta H_e)/2\). The antisymmetric part of the two difference derivatives is proportional to \((\delta_u^c+\delta_v^c)H_e=0\). The exact scalar multiplier in the vector term is \((l(x)+l(y))/2\), differing from \(l(z_e)\) by \(O(r^{-2})\), which gives the stated norm error. For merely Lipschitz profiles of size one and Lipschitz constant \(C/r\) keep this difference as a bounded order-two sum. By invariance of \eqref{eq:5.45}, the pairing of a vector with a symmetric two-index spin tensor is zero. Indeed the only invariant three-index tensor is alternating, as follows by the three coordinate half-turns and quarter-turns interchanging two axes. This observation also applies to any linear combination of components of such tensors.

\begin{lemma}[Uniform moments]\label{lem:5.13}
For a unit test as above,
\begin{equation}\label{eq:5.49}
\|J^a(v)\|_2+\nu_L(J^a(v)^4)^{1/4}\le C+o(1).
\end{equation}
For \(Y_l^a,T_l^a\) with a unit profile of Lipschitz constant \(C/r\), every fixed even moment is bounded by \(C_n+o(1)\).

\end{lemma}
\begin{proof}
All estimates use \eqref{eq:5.46}. For \(X=T_l^a\), \(\delta_l^a X\) is an order-two sum. On each filtered current one may replace the profile by \(l-l(z_e)\) in the generator since a global rotation about \(a\) fixes its \(a\)-component. The differences on a shell of radius \(s\) are \(O((1+s)/r)\), which proves the assertion by exponential summability. The same holds for \(X=Y_l^a\), and \([Z_l^a,Y_l^a]\) is order two. Apply the corresponding identity \eqref{eq:5.46} to \(X^{2n-1}\). The right side for \(\nu_L(X^{2n})\) is a sum of products \(X^j B X^{2n-2-j}\) with \(B\) order two, plus \(o(1)\). Move \(B\) to the left using \(XB=BX+[X,B]\) repeatedly. Each new iterated commutator is bounded by the order count. For an order-two coefficient or one of its fixed iterated commutators \(B'\) the expectation of \(B'X^m\) is bounded by \(C(1+\nu_L(X^{2n-2}))\) for \(m\le2n-2\) after moving enough powers back to balance both sides of \(B'\). More explicitly, for \(m>n-1\) use \(B'X^m=X B'X^{m-1}+[B',X]X^{m-1}\) until both outside powers are at most \(n-1\), then apply Cauchy--Schwarz. This proves the even-moment assertion by induction.

We spell out a useful reordering detail. Any fixed word of gradient sums \(Y,T\) of bounded test size has bounded expectation, also with bounded order-two coefficients interspersed. To see this, induct on the number of gradient factors, moving all bounded coefficients to an end by commutation. For words with no coefficients any adjacent transposition costs a word with two fewer gradient factors and an order-two coefficient. For even length \(2n\), take the supremum of absolute expectations of coefficient-free words with at least \(j\) copies of a given factor, maximizing also over that factor. For \(j\ge n\) place \(n\) equal copies first and apply Cauchy--Schwarz, bounding by a constant times the square root of the unrestricted supremum plus a bounded reordering error. For \(j<n\) put all \(j\) copies in the first half. Cauchy--Schwarz bounds the result by the geometric mean of the supremum for \(2j\) copies and the unrestricted one, plus a bounded error. Descend from \(j=n\) to \(1\). The unrestricted supremum \(M\) then satisfies \(M\le C(1+M^\theta)\) for some \(\theta<1\). It is finite before this estimate by the finite-volume norm bounds. Odd lengths and words having a bounded coefficient at one end are bounded by Cauchy--Schwarz on two halves, using the just established even bounds for the squared halves. For precision in this induction, when proving the coefficient-free length \(2n\), the reordering errors have at most \(2n-2\) factors. To handle one end coefficient at length \(2n\), move it to the middle first, with errors of length at most \(2n-1\). At odd length \(2n-1\) the same move gives halves of lengths \(n-1,n\), with shorter errors. This proves the simultaneous induction.

Now fix one vector test component, say \(V_i\), and put \(l=rV_i\). Choose a smooth \(p\) equal to \((x_i-z_i)/r\) on a neighborhood of its support, cut off in the enlarged ball about \(z\). Then \(dp=d_{e,i}/r\) on all edges touching the support. With suitable axes and sign, \eqref{eq:5.48} gives
\begin{equation}\label{eq:5.50}
X=J^b(d_{e,i}V_i(z_e))=\pm\delta_l^a Y_p^c+B,\qquad
 \delta_l^a X=X'+B',
\end{equation}
where \(B,B'\) are bounded order-two sums and \(X'\) is a current of the same one-component test class up to a fixed constant. Indeed the new test is proportional to \(lV_i\), still supported in the original ball with the same scaled Lipschitz bounds up to a constant. The plateau covers the support boundary as well. Take suprema \(M_j\) of \(\nu_L(X^j)\) over unit one-component Lipschitz tests on this ball and spin indices, for \(j=2,4\).

For \(M_2\) pair \eqref{eq:5.50} with \(X\) and move the derivative using \eqref{eq:5.46} on \(Y_p^c X\). The first resulting term is \(\nu_L(T_l^a\circ(Y_p^c X))\), bounded by \(C(1+\sqrt{M_2})\) by moving \(X\) to the end, since \([X,T_l^a]\) is bounded and gradient words have bounded moments. The other terms are \(\nu_L(Y_p^c\delta_l^a X)\) and \(\nu_L(BX)\) up to sign and have the same bound. This yields \(M_2\le C(1+\sqrt{M_2})+o(1)\).

For \(M_4\) use \(Y_p^c X^3\) instead. Here are details controlling the ordering. Write \(T=T_l^a,\ Y=Y_p^c\). A word with one nongradient current and any fixed number of gradient factors and bounded coefficients has bounded expectation by moving that current to an end and using \(M_2\) and the gradient bounds. A word with two nongradient currents and bounded coefficients only is bounded by putting one at either end. For \(P=Y\) or \(TY\) or \(YT\),
\begin{equation}\label{eq:5.51}
\|P X\|_2^2=\nu_L(XP^*P X)
 \le C(1+\sqrt{M_4}).
\end{equation}
Move the left \(X\) through \(P^*P\) and use Cauchy--Schwarz with \(X^2\). The commutation errors have only one nongradient current. The same bound holds for \(X P\) by commuting once through \(P\), and for \(X'\) in place of \(X\). In \(\nu_L(T\circ(YX^3))\), moving the last \(T\) next to \(Y\) costs terms \(Y X^i[X,T]X^{2-i}\), \(0\le i\le2\). Move the bracket to the left of the two \(X\)'s. The leading term is bounded by \(C\sqrt{M_4}\) by Cauchy--Schwarz and the remaining terms contain at most one \(X\). The main terms \(\nu_L(PX^3)\) are at most \(C(1+M_4^{1/4})\sqrt{M_4}\) by \eqref{eq:5.51}. In differentiating \(X^3\) move \(X'+B'\) to the front of the three factors. The commutator errors contain at most one \(X\) and bounded coefficients besides \(Y\), and the main term is bounded by \eqref{eq:5.51} and Cauchy--Schwarz with \(X^2\). Finally \(\nu_L(BX^3)\) is bounded by \(C\sqrt{M_4}\) since \(\|XB^*\|_2\le C\) by commutation. Thus \(M_4\le C(1+M_4^{3/4})+o(1)\). For two vector components add the two currents. Mixed squared products satisfy \(\|X_1X_2\|_2^2\le\sqrt{\nu_L(X_1^4)\nu_L(X_2^4)}+C\) by commuting the left \(X_2\) in \(\nu_L(X_2 X_1^2 X_2)\) to the right, using the two-current bound just proved for the errors. This proves \eqref{eq:5.49}.
\end{proof}

\subsection{A square estimate for the same-axis derivative}

Choose a real \(\chi\in C_c^\infty((-1,1)^2)\) with \(\int\chi^2=1\). For \(i\ge1\) put \(r_i=2^{-i-8}L\), \(l(x)=\chi((x-z)/r_i)\), and write \(\int_i\) for integration in \(dz/r_i^2\). For another index \(j\) use \(m(x)=\chi((x-y)/r_j)\) and \(\int_j\) in \(dy/r_j^2\). Integrate centers in the lifted plane. Only bumps meeting the indicated tests occur. In particular \(\int_i l(x)^2=1\) and \(\int_i l(x)\partial_\alpha l(x)=0\) at each real \(x\). All balls used for the small bump tests and fixed-factor enlargements lie well inside the region of \eqref{eq:5.46}.

\begin{lemma}[Same-axis derivative]\label{lem:5.14}
For \(i\le j\) write \(a=r_i,\ s=r_j\). There are bounded local averages \(A_{s,y,\alpha\lambda}\), independent of the coarser bump, such that, for \(D_{lm}=\delta_l^1 T_m^1\),
\begin{equation}\label{eq:5.52}
\begin{split}
 D_{lm}&=\sum_{\alpha,\lambda}s\partial_\alpha l(y)
           A_{s,y,\alpha\lambda}+O((s/a)^2)+o(1),\\
 b_j^2&=L^{-2}\int dy\sum_{\alpha,\lambda}
                   \|A_{s,y,\alpha\lambda}\|_2^2,\qquad
 \sum_{j=1}^N b_j^2\le C .
 \end{split}
\end{equation}
The square sum bound is uniform in \(N\) with \(r_N\ge1\). As in \eqref{eq:5.46}, the vanishing errors are taken at fixed \(N\). The centers in the derivative estimates are those of bumps meeting the annular tests below. Also \(\|\delta_m^1 T_l^1\|\le C s/a+o(1)\). In integrals involving only overlapping supports we may restrict the centers to distance \(O(a)\) of one another, with \(o(1)\) error for fixed ratios.

\end{lemma}
\begin{proof}
Decompose \(\widehat j_e^1\) into the covariant local differences of Lemma~\ref{lem:5.12}. On each shell the global rotation about axis one has zero derivative. Expand \(l\) about \(z_e\) to first order after subtracting \(l(z_e)\). The linear coefficients of the derivative are the bounded exponentially localized matrices
\(B_{e,\alpha}=\sum_u(\pi u-z_e)_\alpha\delta_u^1\widehat j_e^1\), where the sum is taken on the lifted support, with a uniformly summable shell expansion. The norm error per edge is \(O(a^{-2})\) by the bounded second derivative and exponential summability. In \(D_{lm}\) use \((dm)_e=\sum_\lambda d_{e,\lambda}\partial_\lambda m(z_e)+O(s^{-3})\) and replace \(\partial_\alpha l(z_e)\) by \(\partial_\alpha l(y)\), at cost \(O(s/a^2)\) per derivative. Summing \(O(s^2)\) terms gives the first line of \eqref{eq:5.52} with
\begin{equation}\label{eq:5.53}
A_{s,y,\alpha\lambda}
 =s^{-2}\sum_w (\partial_\lambda\chi)((w-y)/s)
            B_{\alpha\lambda}(w),\qquad
 B_{\alpha\lambda}(w)=\sum_{e:z_e=w}d_{e,\lambda}B_{e,\alpha}.
\end{equation}
Take one common cutoff of the midpoint array to \(B_{19L/10}\), containing all contributing midpoints. Its norm is bounded at each \(w\) by the layer, degree and range bounds, and all entries live in \(B_{3L}\). For the reverse derivative, only \(O(s^2)\) anchors near the fine bump matter after shortening the exponential tails to radius \(s\), and the coefficients are \(O(1/(as))\) by the same subtraction. This gives the reverse bound and the overlap assertion.

Regard the entries as vectors in the Hilbert space with norm \(\|\cdot\|_2\), quotienting out null vectors. The midpoints lie in \((\tfrac12\mathbb Z)^2\). For \(F=\partial_\lambda\chi\) take Fourier transform with kernel \(e^{-2\pi i x\cdot\theta}\). Plancherel in the continuous center and periodicity of \(\mathcal B(\theta)=\sum_w B_{\alpha\lambda}(w)e^{-2\pi i w\cdot\theta}\) give
\begin{equation}\label{eq:5.54}
\int\|A_{s,y,\alpha\lambda}\|_2^2\,dy
 =\int_{[-1,1)^2}\|\mathcal B(\theta)\|_2^2
       \sum_{n\in\mathbb Z^2}|\widehat F(-s(\theta+2n))|^2\,d\theta .
\end{equation}
Since \(|\widehat F(\xi)|\le C\min(|\xi|,|\xi|^{-2})\), the \(n=0\) branch summed over dyadic \(s\) is bounded by two geometric sums split at \(s|\theta|=1\), including zero frequency where it vanishes. For \(n\ne0\), \(|\theta+2n|_\infty\ge |n|_\infty\), and \(\sum_s s^{-4}\sum_{n\ne0}|n|_\infty^{-4}\le C\) for \(s\ge1\). Orthogonality on the frequency cell gives \(\int\|\mathcal B\|_2^2=4\sum_w\|B_{\alpha\lambda}(w)\|_2^2\le CL^2\). This proves \eqref{eq:5.52}. No pointwise cancellation of an inhomogeneous mean was used.
\end{proof}

\subsection{Covariances of the transferred currents}

Write \(J(w)=(J^1(w),J^2(w),J^3(w))\) for the vector of currents, and write \(e_1\times J\) for the vector with components \(0,-J^3,J^2\). For \(c=2,3\) put
\begin{equation}\label{eq:5.55}
\begin{split}
 X^c(w)&=(e_1\times J(w))^c,\qquad
 R_i^c(w)=\int_i T_l^1\circ X^c(lw),\\
 B_i^c(w)&=\int_i\big(\delta_l^1 X^c(lw)-T_l^1\circ X^c(lw)\big)
             =J^c(w)-R_i^c(w)+o(1),\\
 C(w,v)&=\langle J^c(w),J^c(v)\rangle,\quad
 C_i(w)=\int_i C(lw,lw),\quad C_0(w)=C(w,w).
 \end{split}
\end{equation}
The last \(o(1)\) in the expression for \(B_i^c\) is in norm. Indeed \eqref{eq:5.48} gives \(J^c(l^2w)\) in the derivative and the extra term integrates to zero to leading order, since
\(\int_i (dl)_e l(z_e)=0\) exactly by the evenness of the autocorrelation of \(\chi\). The covariance \(C\) is independent of \(c\) by rotational invariance. In identities with a differentiated \(B_i^c\) the same replacement is valid. The error from the exact average multiplier in \eqref{eq:5.48} is a linear combination of edge currents of total absolute coefficient \(O_N(L^{-1})\) for fixed ratios, and its derivative by a bounded profile has the same bound. Here the implied constant may depend on those ratios.

\begin{lemma}[Covariance estimates]\label{lem:5.15}
Put \(c_i=C_i(f)\) including \(c_0=C_0(f)\). For each fixed \(N\), all \(1\le i\le j\le N\) satisfy
\begin{equation}\label{eq:5.56}
\begin{aligned}
 0\le c_i,c_0&\le C+o(1),\\
 \langle J^c(f),R_i^c(f)\rangle&=c_0-c_i+o(1),\\
 \langle R_i^c(f),R_j^c(f)\rangle
    &=c_0-c_i+O(b_j+r_j/r_i)+o(1).
 \end{aligned}
\end{equation}
For \(i<j\le k'\le N\) one also has
\begin{equation}\label{eq:5.57}
\int_i\langle R_j^2(l f),R_{k'}^2(l f)\rangle
 =c_i-c_j+O(b_{k'}+r_{k'}/r_j+r_j/r_i)+o(1).
\end{equation}
All leading constants are independent of \(N\). Finally, for \(i<j\),
\begin{equation}\label{eq:5.58}
\int_i\langle T_l^1\circ J^3(f),B_j^2(lf)\rangle
                     =O(r_j/r_i)+o(1).
\end{equation}

\end{lemma}
\begin{proof}
We detail the bookkeeping because the interior functional need not be tracial. In the first calculation take \(c=3\) and write \(w=f\). The calculation for \(c=2\) follows by rotating axes two and three about axis one. We also use \(w=n f\) for an additional bump \(n\) of radius \(t\ge a=r_i\), integrating its center in the normalized measure \(dz'/t^2\). All estimates below apply to this extra integral. Write \(s=r_j\le a\). On a bump of radius \(u\le t\) the tests \(l w,m w,lm w\) have scaled test norm \(O(u/L)\) when \(u\) is the smallest bump radius. This follows by differentiating the multiplier, using the finite-range Taylor expansion of \(f\). Lemma~\ref{lem:5.13} gives the same bound up to \(o(1)\) for the second and fourth moment norms. There are \(O(L^2/u^2)\) units of center measure for one bump. For overlapping bumps of radii \(a,s\) the measure in \(\int_i\int_j\) is \(O(L^2/s^2)\), since for a fixed fine center the coarse center occupies area \(O(a^2)\). An extra larger bump meeting these supports costs only \(O(1)\) units of its normalized center measure. This proves the boundedness of the \(c_i\).

For \(X=J^2(l w)\) and a self-adjoint test \(P\), \eqref{eq:5.46} on \(X\circ P\) gives
\begin{equation}\label{eq:5.59}
\langle\delta_l^1 X-T_l^1\circ X,P\rangle
 =-\langle X,\delta_l^1 P\rangle
 +\nu_L\big(T_l^1\circ(X\circ P)-(T_l^1\circ X)\circ P\big)+o(1).
\end{equation}
For three linear sums the associator is a double commutator divided by four, by the identity \((A\circ B)\circ C-A\circ(B\circ C)=[B,[A,C]]/4\). Its norm is \(o(1)\). Thus \eqref{eq:5.48}, with the symmetric tensor paired against a vector, gives
\(\langle B_i^3(w),J^3(w)\rangle=C_i(w)+o(1)\).

For \(P=T_m^1\circ J^2(mw)\) the double commutator also produces two products of commutators. Counting from the smaller support gives
\begin{equation}\label{eq:5.60}
\begin{array}{ll}
 \|[T_l^1,T_m^1]\|\le C s/a,&
 \|[J^2(lw),J^2(mw)]\|\le C s^2/L^2,\\
 \|[T_l^1,J^2(mw)]\|\le C s^2/(aL),&
 \|[J^2(lw),T_m^1]\|\le C s/L .
 \end{array}
\end{equation}
Here and in such bounds a vanishing error from shortening tails is understood. Products of the two entries in either row cost \(O(s/a)\) after integration. Terms with a double commutator times one linear sum have expectation \(o(1)\) by Cauchy--Schwarz and \eqref{eq:5.49} or the gradient bounds. Disjoint supports give zero associator. The same estimates apply with \(P=T_l^1\circ J^3(f)\), derivative at the fine bump \(m\) and \(X=-J^3(mlf)\) in \eqref{eq:5.59}. In that case count the commutator with \(J^3(f)\) from the fine bump. This verifies the only quadratic associator costs used below.

Apply \eqref{eq:5.59} with \(P=B_j^3(w)\), substitute \eqref{eq:5.55}, and expand the derivative. Up to \(O(s/a)+o(1)\), the result is \(C_i(w)+I+II\), where
\begin{equation}\label{eq:5.61}
\begin{split}
 I&=\int_i\int_j\langle J^2(lw),D_{lm}\circ J^2(mw)\rangle,\\
 II&=\int_i\int_j
 \langle J^2(lw),T_m^1\circ
            (J^3(lmw)+K^{12}(dl,mw))\rangle .
 \end{split}
\end{equation}
For \(I\) move \(D_{lm}\) to the end of each word. Its commutator with a linear sum is \(o(1)\) in norm for fixed ratios, and the other linear sum is bounded in second moment. The product of the two currents has second moment norm at most \(C as/L^2+o(1)\). Indeed normalize each by its own scaled size, commute one through the two copies of the other as at the end of Lemma~\ref{lem:5.13}, and use \eqref{eq:5.60} and the bounded second and fourth moments. The commutator of the normalized currents has norm \(O(s/a)\) and its commutator with a third normalized current is \(o(1)\). Hence this estimate is uniform in the ratios. By \eqref{eq:5.52}, Cauchy--Schwarz and the center measures,
\begin{equation}\label{eq:5.62}
|I|\le C\frac{as}{L^2}\frac{L^2}{s^2}
          \left(\frac{s}{a} b_j+\frac{s^2}{a^2}\right)+o(1)
       \le C(b_j+s/a)+o(1).
\end{equation}
The \(L^1\) average of the \(\|A_{s,y,\alpha\lambda}\|_2\) over the contributing centers divided by \(L^2\) is at most \(C b_j\). This explains why one common array in \eqref{eq:5.53} is required.

For \(II\) reassociate three linear sums, or two linear sums and an order-two sum, at cost \(o(1)\). Apply \eqref{eq:5.46} to move \(T_m^1\) onto the other two factors as \(\delta_m^1\). For the \(J^3\) term the two derivatives give
\begin{equation}\label{eq:5.63}
\int_i\int_j C(lmw,lmw)-\int_i\int_j C(lw,lm^2w)
 =:C_{ij}(w)-C_i(w),
\end{equation}
since mixed symmetric tensor and vector pairings vanish. For the \(K^{12}\) term the derivative on \(J^2(lw)\) gives a vector, which pairs to zero, and \(K^{12}(dm,lw)\). In its pairing with \(K^{12}(dl,mw)\), the factors \(l,m\) occur at different edges. We give the cancellation estimate explicitly. At edges \(e,e'\) the coarse factor integrates to \(\int_i l(z_e)(dl)_{e'}\), of magnitude \(O((1+|z_e-z_{e'}|)/a^2)\) by subtracting \(l(z_{e'})\). The fine factor \(\int_j(dm)_e m(z_{e'})\) is \(O(1/s)\) and vanishes unless the two midpoints are within \(O(s)\). There are \(O(L^2 s^2)\) such edge pairs and \(|w_e w_{e'}|\le C/L^2\). Thus this entire term is \(O((s/a)^2)\). The derivative on \(K^{12}\) is, up to \(o(1)\), a sum of the simultaneous rotations of the symmetric tensors times the scalar \(m(z_e)\). The difference of endpoint rotations costs \(O(1/s)\) times the sum of absolute coefficients, hence \(o(1)\) for fixed ratios. Each simultaneous derivative is a linear combination of symmetric tensor components, again pairing to zero with a vector.

Finally
\begin{equation}\label{eq:5.64}
C_{ij}(w)=C_j(w)+O(s/a)+o(1).
\end{equation}
On the fine bump replace \(l\) by \(l(y)\). The test error has scaled size \(C(s/a)(s/L)\) by the mean value theorem and the product rule. Lemma~\ref{lem:5.13} and Cauchy--Schwarz bound the covariance error by \(C(s/a)(s/L)^2+o(1)\) before center integration. Integrate \(l(y)^2\) to one. This proves \eqref{eq:5.64} also with the larger bump averaged. Equations \eqref{eq:5.61}--\eqref{eq:5.64} now give \(\langle B_i^3(w),B_j^3(w)\rangle=C_j(w)+O(b_j+s/a)+o(1)\) with the indicated averaging if present. For fixed ratios \(\|R_i^c(w)\|_2=O_N(1)\) by Cauchy--Schwarz on fourth moments and commuting one current past the other as in \eqref{eq:5.51}. Thus the norm error in \eqref{eq:5.55} still gives \(o(1)\) in these pairings. Expanding \(R=J-B+o(1)\) proves \eqref{eq:5.56}. With \(w=lf\) and the two smaller radii \(r_j,r_{k'}\), integrate the outer \(l\). The first covariance becomes \(c_i\) and the second becomes \(c_j+O(r_j/r_i)+o(1)\) by \eqref{eq:5.64}. This gives \eqref{eq:5.57}.

It remains to verify \eqref{eq:5.58}. We first record a locality consequence of the second identity in \eqref{eq:5.46}. If \(P\) lives on a bump of radius \(u\) about \(y\) up to exponentially small tails, replace \(J^3(f)=Y_g^3\) in \(\langle Y_g^3,P\rangle\) by \(Y_{g'}^3\), where \(g'\) is \(g-g(y)\) times a smooth cutoff equal to one on the twice enlarged bump and zero outside a fixed larger enlargement. The cost is \(o(1)\). Indeed \(g-g'\) is constant on the support of the shortened \(P\), so its derivative there has zero expectation by rotational invariance. The commutator with \(Z_{g-g'}^3\) is exponentially small by the distance to the support of its gradient and Lemma~\ref{lem:5.12}. The same holds for reversed order by taking adjoints. The new gradient has second moment norm \(O(u/L)+o(1)\) by Lemma~\ref{lem:5.13}, since its scaled profile size is \(O(u/L)\).

Use \eqref{eq:5.59} on \(B_j^2(lf)\) with \(X=-J^3(mlf)\) and \(P=T_l^1\circ Y_g^3\). The two terms after differentiation, with the associator cost already bounded, are
\begin{equation}\label{eq:5.65}
\begin{split}
 &\int_i\int_j\langle J^3(mlf),(\delta_m^1 T_l^1)\circ Y_g^3\rangle,\\
 &\int_i\int_j\langle J^3(mlf),T_l^1\circ
                         (-J^2(mf)+K^{13}(dm,f))\rangle .
 \end{split}
\end{equation}
Reassociate the first term and localize \(Y_g^3\) at the fine bump as just proved. The product of \(J^3(mlf)\) with \(\delta_m^1 T_l^1\) has second moment norm at most \(C(s/L)(s/a)+o(1)\) by commuting the bounded derivative to the left and using Lemma~\ref{lem:5.14}. Its support can be shortened to the fine bump with a fixed enlargement, because each contributing commutator meets that bump. The first integral is therefore \(O(s/a)+o(1)\). In the second, move \(T_l^1\) by \eqref{eq:5.46}. The current terms give \(c_j-C_{ij}(f)\). Mixed vector and symmetric tensor terms vanish as above. For the two \(K^{13}\)'s the coarse factor is now \(\int_i(dl)_e l(z_e)=0\) on the very same edge. The derivative of the other tensor gives only rotated symmetric components up to \(o(1)\). Equation \eqref{eq:5.64} proves \eqref{eq:5.58}.
\end{proof}

\subsection{Small transfer matrices and iteration}

\begin{lemma}[Uniformly small transfer]\label{lem:5.16}
Given \(\epsilon>0\), at every sufficiently large \(L\) in the range above there is a self-adjoint matrix \(V_L^a\) supported in \(B_{2L}\setminus B_{L/2}\), invariant under rotations about axis \(a\), with \(\|V_L^a\|\le C_\epsilon L^2\), such that
\begin{equation}\label{eq:5.66}
\omega((V_L^a)^2 W)\le \epsilon^2\mathcal N .
\end{equation}
It is independent of \(W\). For \(B\) supported in \(B_{L/2}\) and \(F\) supported outside \(B_{3L}\), with no positivity assumption,
\begin{equation}\label{eq:5.67}
\omega((\delta_g^a B)F)
 =\omega(V_L^a B F)
   +\sum_{m\ge m_L}\big[\omega(U_m B F)+\omega(B F U'_m)\big],
 \qquad
 \|U_m\|+\|U'_m\|\le C_\epsilon e^{-c_3m}.
\end{equation}
The two errors at radius \(m\) are supported in \(B_{A m}\), and \(c_3>0\) can be fixed independently of \(\epsilon\).

\end{lemma}
\begin{proof}
We first show that the squared second moment norm of
\(N^{-1}\sum_{i=1}^N R_i^3(f)\) can be made arbitrarily small, uniformly in \eqref{eq:5.45}, by taking a fixed large \(N\) and then sufficiently large \(L\). Fix \(0<\delta<1\). By \eqref{eq:5.52} at most \(C\delta^{-2}\) indices have \(b_i>\delta\). Partition the bounded interval of the \(c_i\)'s into at most \(C/\delta\) intervals of width \(\delta\). Remove the bad indices just described and flag the last \(q\) remaining indices in each interval, or all of them if fewer, where \(q\) is a large integer. For each unflagged remaining \(i\) choose \(q\) later good indices \(J_i\) in its interval. With \(P_l=q^{-1}\sum_{j\in J_i}R_j^2(lf)\), \eqref{eq:5.57} implies
\begin{equation}\label{eq:5.68}
\int_i\|P_l\|_2^2\le C(\delta+q^{-1})+o(1).
\end{equation}
Indeed all covariance differences \(c_i-c_j\) are at most \(\delta\) in modulus. For a fixed earlier index the dyadic ratios to later indices sum to at most one. The diagonal costs \(O(q)\) in the double sum, the \(r_j/r_i\) errors after counting multiplicities also cost \(O(q)\), and the \(b_{k'}\) terms cost \(O(q^2\delta)\).

By \eqref{eq:5.55}, \eqref{eq:5.56} and \eqref{eq:5.58},
\begin{equation}\label{eq:5.69}
c_0-c_i=\int_i\langle T_l^1\circ Y_g^3,P_l\rangle
                      +O(q^{-1})+o(1).
\end{equation}
In fact the initial pairing with \(R_i^3(f)\) can be reassociated at cost \(o(1)\) for three linear sums. Replace \(J^2(lf)\) there by \(P_l+q^{-1}\sum_{j\in J_i}B_j^2(lf)\). The latter sum costs \(O(q^{-1})+o(1)\) by the geometric series in \eqref{eq:5.58}. In the remaining term localize \(Y_g^3\) about the coarse center \(z\) at radius \(a=r_i\). All factors of \(T_l^1,P_l\) lie within a fixed enlargement of this bump after exponentially accurate shortening. The removed gradient commutes with both up to exponentially small errors, so the localization argument following \eqref{eq:5.64} applies also in this ordering. The localized \(Y_{g'}^3\) and \(T_l^1\) are gradient sums of scaled sizes \(O(a/L)\) and \(O(1)\). The gradient word bound of Lemma~\ref{lem:5.13} gives
\(\|T_l^1\circ Y_{g'}^3\|_2\le C a/L+o(1)\).
There are \(O(L^2/a^2)\) units of coarse center measure. By Cauchy--Schwarz and \eqref{eq:5.68},
\begin{equation}\label{eq:5.70}
|c_0-c_i|\le C\sqrt{\delta+q^{-1}}+o(1)
\end{equation}
for all the unflagged good indices. This choice of indices is only a device to bound numbers. The operator to be used is always the average over \textbf{all} \(N\) indices.

In \eqref{eq:5.56} the pairs whose earlier index was excluded or flagged have fraction at most \(C(\delta^{-2}+q/\delta)/N\), and each entry is bounded uniformly. The average of \(b_j\) is at most \(C/\sqrt N\) by \eqref{eq:5.52}, and that of \(r_j/r_i\) over \(i\le j\) is \(O(1/N)\). Consequently
\begin{equation}\label{eq:5.71}
\left\|N^{-1}\sum_i R_i^3(f)\right\|_2^2
 \le C\left(\sqrt{\delta+q^{-1}}+
          \frac{\delta^{-2}+q/\delta}{N}+N^{-1/2}\right)+o(1).
\end{equation}
This bound is simultaneous in \(W\) because the number of excluded indices is uniform and the average on the left does not use the exclusions. First decrease \(\delta\), then increase \(q\), then \(N\), and finally \(L\). All errors tending to zero at fixed \(N\) are uniform in the positive exterior product by \eqref{eq:5.47}.

Define a vector of operators by
\begin{equation}\label{eq:5.72}
V_L^a=\frac1{2N}\sum_{i=1}^N\int_i
         \sum_{b',c'}\epsilon_{ab'c'} T_l^{b'}\circ J^{c'}(lf).
\end{equation}
Each component is a half sum of two rotated copies of the average in \eqref{eq:5.71}, with the appropriate signs. For instance the rotation taking axes \(1,2,3\) to \(2,-1,3\) supplies the second half of \(V_L^3\). The vector transforms covariantly, so each component is invariant about its own axis and \(\sum_a(V_L^a)^2\) is rotation invariant. The support assertion follows from the support of \(dg\), the bump radii, the range and the \(L/100\) truncation. In particular the only contributing centers have distance at most \(r_i+R_0\) from the transition region of \(g\). The norm bound follows by summing absolute coefficients at fixed \(N\), since each linear sum has norm \(O_N(L)\) and the contributing center measure is \(O_N(1)\). Make \eqref{eq:5.71} less than \(\epsilon^2/3\). The sum of the three squared norms for \eqref{eq:5.45} is then at most \(\epsilon^2\). Since the sum of squares is invariant, its unaveraged expectation with \(W\) equals this sum times \(\mathcal N\). Each summand is nonnegative against \(W\), proving \eqref{eq:5.66}.

For the exact transfer formula a small discretization detail is essential. In \eqref{eq:5.55} the product \(l(z_e)\) gave a vanishing norm error. In \eqref{eq:5.67} we need an exact identity up to exponentially small terms. For the construction of \eqref{eq:5.72} and \eqref{eq:5.67} use in place of \(lf\) the test
\begin{equation}\label{eq:5.73}
(l f)^{\rm ex}_e=l(z_e)f_e/\kappa_{i,e},\qquad
 \kappa_{i,e}=\int_i l(z_e)\frac{l(x)+l(y)}2 .
\end{equation}
The identity \(\int\chi(v)\chi(v+t)\,dv=1-\tfrac12\int(\chi(v+t)-\chi(v))^2\,dv\) gives \(\kappa_{i,e}=1+O(R_0^2/r_i^2)\), positive for large \(L\). The correction to each \(J(lf)\) has norm \(O_N(1/L)\). Its Jordan product with \(T_l^{b'}\) has second moment norm \(o(1)\), since one may move the correction to the left at commutator cost \(O_N(L^{-2})\) and use the second moment bound on \(T_l^{b'}\). Thus \eqref{eq:5.71} and \eqref{eq:5.66} hold for the corrected construction with room to spare by first taking a strict margin. We henceforth use the corrected \(V_L^a\).

Use the exact endpoint multiplier in \eqref{eq:5.48}. The integrated vector term is now exact by \eqref{eq:5.73}, and \(\int_i (dl)_e l(z_e)=0\). Hence for each cyclic triple \(a,b',c'\),
\(\int_i\delta_l^{b'} J^{c'}((lf)^{\rm ex})=Y_g^a\).
For the reversed pair the right side changes sign. Apply the first identity \eqref{eq:5.40} with the bump source to \(J^{c'}((lf)^{\rm ex})BF\). Only bumps with nonzero current test are needed and their derivatives annihilate \(B,F\). Their short \(T_l\) commute with \(B,F\). Replacing the exact filtered source by the short one in this formula yields the integrated Jordan product in \eqref{eq:5.72}. The second identity \eqref{eq:5.40} applied to \(BF\) with profile \(g\) gives \(Y_g^a BF\) plus the field source and the commutator error, since the short \(Z_g^a\) commutes with \(BF\). The radius expansions preceding \eqref{eq:5.47} give exactly \eqref{eq:5.67} after moving the short current, which commutes with \(BF\), beside any tail on its own side of \(BF\). In particular, if \(J\) denotes that current and \(E\) a filter error, the two products are \(EJBF\) and \(BFJE\). This uses no exchange of \(E\) with \(B\) or \(F\). Polynomial costs and the finite center integrals are absorbed by decreasing the exponent. This derivation uses the original state without averaging.
\end{proof}

\begin{lemma}[Products at separated centers]\label{lem:5.17}
At each site of an admissible set use concentric radii
\begin{equation}\label{eq:5.74}
L_j=8^{j-1}\sqrt D,\quad 1\le j\le n,\qquad
 n=1+\lfloor\log_8\sqrt D\rfloor .
\end{equation}
Take one fixed axis at each center. For any subcollection \(\mathcal I\) of the corresponding transfers,
\begin{equation}\label{eq:5.75}
\omega\left(\prod_{\lambda\in\mathcal I}V_\lambda^2\right)
       \le (2\epsilon)^{2|\mathcal I|}
\end{equation}
for all sufficiently large \(D\), uniformly in the collection. Here \(0<2\epsilon<1\).

\end{lemma}
\begin{proof}
The annuli are disjoint, and the next annulus starts at radius \(4L_j>3L_j\). Other centers are at least \(20D\) away. Choose an innermost remaining annulus at any represented center and use all the other squares as \(W\) in \eqref{eq:5.66}. They lie outside \(B_{3L}\). Induct on the number of factors, beginning with the empty product. Write \(t=2\epsilon\). The first term of \(\epsilon^2\mathcal N\) is at most \(\epsilon^2 t^{2(|\mathcal I|-1)}\). In a term of radius \(m\), the near factors come from centers in \(B_{Am+2D}\), so by \eqref{eq:5.5} their number \(j_m\) is at most \(C n(1+m/D)\). Their norms are at most \(C_\epsilon^2 D^4\) per square. The far product satisfies the induction hypothesis. Dividing the resulting bound by \(t^{2|\mathcal I|}\) gives at most
\begin{equation}\label{eq:5.76}
\frac{\epsilon^2}{t^2}\left[1+
 \sum_{m\ge m_L} e^{-c_2m}
       (C_\epsilon^2D^4/t^2)^{C n(1+m/D)}\right].
\end{equation}
For \(m\ge\lfloor\sqrt D/100\rfloor\) the extra logarithmic cost is \(O_\epsilon((1+m/D)\log^2 D)=o(m)\) uniformly in \(m\). Thus the sum tends to zero and the ratio is at most one. This proves \eqref{eq:5.75}.
\end{proof}

\emph{Completion of Proposition~\ref{prop:5.2}.} Use axis one and write \(2\sigma_u S_u^3\) as a combination of \(S_u^2\pm iS_u^3\), which have eigenvalues \(\mp i\) under \(\delta^1\) with our convention for the commutator. The two coefficients have modulus one, and the two matrices have norm at most \(k\). It suffices to treat products of unit-norm eigenoperators \(P_u\), absorbing the factor \((2k)^{|X|}\) at the end. Zero terms can be dropped. For a fixed center \(u\), transfer from the smallest to the largest annulus. At each step the previous transfers are in \(B_{L/2}\) and invariant under rotation about axis one. Thus the derivative in \eqref{eq:5.67} of \(P_u\) times those transfers is its original eigenvalue times the product. Dividing by that eigenvalue costs one in modulus. Write the completed local factor as \(G_u=P_u\prod_{j=1}^n V_{u,j}\) up to the unit phase.

For clarity, we justify the error bookkeeping for arbitrarily many centers. Let \(U\) be a set of unprocessed centers, \(V\) a disjoint set of completed ones, and \(B_0\) a spectator of norm at most one supported outside every \(B_{3D}\) of centers in \(U\cup V\). All centers belong to the original admissible set. Choose
\begin{equation}\label{eq:5.77}
z=D^{-p}/(2k),\qquad
 \epsilon\text{ sufficiently small that }(2\epsilon)^n\le z
 \text{ for all sufficiently large }D .
\end{equation}
This is possible by \eqref{eq:5.74}. We claim
\begin{equation}\label{eq:5.78}
\left|\omega\left(B_0\prod_{u\in U}P_u\prod_{v\in V}G_v\right)\right|
       \le (2z')^{|U|}(z')^{|V|},
 \qquad z'=z/2 ,
\end{equation}
taking \(\epsilon\) small enough for the stronger \((2\epsilon)^n\le z'\). If \(U\) is empty, Cauchy--Schwarz and \eqref{eq:5.75} prove this since the \(P_v\) have norm at most one and commute with all transfers. Induct on \(|U|\), choosing \(u\in U\) and applying the successive transfers there with the other factors as exterior. The completed term has half the claimed bound by induction. For an error of radius \(m\) in any step, absorb into the spectator the error matrix, \(P_u\), all earlier transfers there, and all factors at other centers within \(Am+5D\) of \(u\). The remaining centers are farther than \(3D\) from the new error support. They are also farther than \(3D\) from any absorbed ordinary support by the original \(20D\) separation. Thus after moving only commuting factors the two possible left and right errors both give legitimate spectators in the induction. There are at most \(C(1+m/D)\) absorbed centers, including \(u\). Every partial or completed product at one center has norm at most \((1+C_\epsilon D^2)^n\). Normalizing the new spectator, using induction and dividing by the target bound gives for all errors together at most
\begin{equation}\label{eq:5.79}
2 n C_\epsilon
 \sum_{m\ge\lfloor\sqrt D/100\rfloor} e^{-c_3m}
 \left[\frac{(1+C_\epsilon D^2)^n}{z'}\right]^{C(1+m/D)} .
\end{equation}
This tends to zero by the same estimate as in \eqref{eq:5.76}, hence is at most one half. This proves \eqref{eq:5.78}. Set \(B_0=1,\ V=\varnothing\) and sum the eigenoperator expansion. Equations \eqref{eq:5.77}--\eqref{eq:5.78} yield \eqref{eq:5.6}.

All locality constants used here were chosen for bounded interactions and fields of magnitude at most one in the short neighborhoods. The field comparison was used only on those neighborhoods with \(L\le D\), and the exterior entered only through \eqref{eq:5.44} or the left and right errors. Thus the proof includes the stated field version with no dependence on the number of sites. This completes Proposition~\ref{prop:5.2} and Theorem~\ref{thm:5.1}. 

\section{Higher-rank quantum magnets and classical spherical ferromagnets}\label{app:higher-rank}

This appendix extends unconditional positive-temperature exponential decay beyond $SU(2)$ Heisenberg magnets to higher-rank quantum $SU(N)$ and $SO(N)$ positive-loop models and to finite-range multilayer classical $O(N\ge 3)$ spherical ferromagnets (Theorem~\ref{thm:B-main}). After deriving the classical commuting reduction directly from the embedded-Ising inequality~\eqref{eq:1.35}, we present a compact nested-cutoff formulation of the annulus engine (Lemmas~\ref{lem:6.5}--\ref{lem:6.9}) adapted jointly to higher-rank quantum representations and classical spherical spins, closing all quantum claims of Theorem~\ref{thm:B-main} via Propositions~\ref{prop:6.10}--\ref{prop:6.11} and Theorem~\ref{thm:6.3}.

\begin{theorem}[Higher-rank quantum magnets and classical spherical ferromagnets]\label{thm:B-main}
Fix the geometry \eqref{eq:1.1}, \(0<\beta<\infty\) and free or compatible periodic zero-field volumes. In each of the following quantum models, the conclusions of Theorem~\ref{thm:A}(i), (iii) and (iv) hold, with the indicated physical group, strands, and color factor \(q_c^{2K}\) in place of \(2^{2K}\) in \eqref{eq:1.8}--\eqref{eq:1.9}. In particular all two-point functions of local generators decay exponentially. The constants may additionally depend on the fixed group, representation bounds and bond strength bounds. Within each class the rate is uniform over all local charges.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Unitary group.} For \(SU(N)\), \(N\ge2\), take \(\operatorname{Sym}^{k_u}\mathbb C^N\) or its dual at each site, \(1\le k_u\le k_*<\infty\). Use the bilinear interaction \(H_e=b_e\sum_a t_u^a t_v^a\), \(|b_e|\le b\), with generators induced from \(\operatorname{Tr}(t^at^b)=\delta_{ab}/2\) on the defining representation. Require \(b_e\le0\) on like types and \(b_e\ge0\) on unlike types. There are \(q_c=N\) colors, \(k_u\) strands and marks of rate \(|b_e|/2\) per strand pair, swaps on like types and bars on unlike types.
\item \textbf{Orthogonal vector representation.} For \(SO(N)\), \(N\ge3\), on \(\mathbb C^N\) take \(-H_e=a_e P+c_e Q\) up to a scalar, \(a_e,c_e\ge0\), \(\sup_e(a_e+c_e)<\infty\). Use \(q_c=N\), one strand at each site, and swaps and bars of respective rates \(a_e,c_e\).
\item \textbf{Low-rank bilinear models.} For \(SO(3)\) use bounded integer spins. For \(SO(4)\) take irreducibles \((s_{u,+},s_{u,-})\) of its double cover \(SU(2)_+\times SU(2)_-\), with \(s_{u,\pm}\in\{0,\tfrac12,1,\ldots\}\) uniformly bounded and \(s_{u,+}+s_{u,-}\in\mathbb Z\). Contract the generators using a fixed positive invariant inner product, with coefficients \(b_e\) satisfying \eqref{eq:1.4}. The two simple ideals are orthogonal, so the latter model is a sum of two independent Heisenberg Hamiltonians with positive rescalings of the couplings. Use their two loop families, \(q_c=2\), and count \(2s_{u,+}+2s_{u,-}\) strands at \(u\). A zero-spin factor contributes no strand. A connection can use a loop of either family. For finite direct sums, condition on all irreducible site labels and use the maximum strand counts in \(K\). The estimates then extend by averaging to label-preserving insertions. This last assertion concerns only those insertions and gives no mixing estimate for the label distribution.
\end{enumerate}

For the \textbf{classical model} take unit vectors \(s_u\in\mathbb S^{N-1}\) with normalized surface measure, integer \(N\ge3\), and Gibbs density proportional to
\begin{equation}\label{eq:1.32}
\exp\!\left(\beta\sum_{\{u,v\}} J_{uv}s_u\cdot s_v\right),
 \qquad 0\le J_{uv}\le b<\infty .
\end{equation}
For every such free or periodic limit, including \(h=1\), and all sites \(u,v\),
\begin{equation}\label{eq:1.33}
0\le \omega(s_u\cdot s_v)\le C_\beta e^{-c_\beta d(u,v)} .
\end{equation}
The constants are uniform at fixed \(\beta,N,b,h,\Delta,R_0\). The spins have a separate unit-length constraint at each site.

\end{theorem}
\textbf{Subgroups and colors.} Conditional on the site labels in all these quantum cases the loop weight is \(q_c^{\#\mathrm{loops}}\), with a separate symmetrizing cut for each symmetric power. The annulus argument uses one normalized \(\mathfrak{su}(2)\) triple at a time. The Pauli triples on coordinate pairs in \(SU(N)\), or the rotation triples on coordinate triples in \(SO(N)\), span the Lie algebra. The common kernel of the corresponding derivations on a finite operator space is its invariant subspace, by connectedness. The block-charge decomposition of Theorem~\ref{thm:4.16} (see also Lemma~\ref{lem:6.8}) therefore gives the arbitrary-power and sparse bounds also for bounded invariant pair interactions with a fixed finite list of site representations of these groups. This restriction to triples avoids any assumption that the symmetric square of a general adjoint representation is orthogonal to the adjoint.

For \(SU(N)\) in the defining and dual representations the completeness identity is
\begin{equation}\label{eq:1.34}
\sum_a t^a\otimes t^a=\tfrac12(P-I/N),\qquad
 \sum_a t^a\otimes(-\overline{t^a})=-\tfrac12(Q-I/N).
\end{equation}
Symmetrization at the cut is a positive permutation average. In both the unitary and orthogonal vector cases use \(D=\operatorname{diag}(1,-1,0,\ldots,0)\) summed over strands, correcting the dual sign in the unitary case. This is a charged insertion, also for the orthogonal group. A loop selected \(j>0\) times contributes \(N^{-1}\operatorname{Tr}D^j\), zero for odd \(j\) and \(2/N\) for even \(j\). Thus for an even number of specified distinct sites the probability of a common loop at a fixed slice is at most \(N/2\) times the absolute moment of these sums. Each inserted mark changes the loop count by at most one. These two facts give the same geometric argument as for two colors. In \eqref{eq:1.8}--\eqref{eq:1.9} the bar is invariant under \(U\otimes\bar U\), or \(U\otimes U\) in the real vector representation.

\textbf{Reduction for the classical model.} We give the details since its positive representation has no time variable. Rotate the first three coordinates with \(L^a s^b=\sum_{c=1}^3\epsilon_{abc}s^c\) for \(b\le3\) and \(L^a s^b=0\) otherwise. Set \(\delta_g^a=\sum_u g(\pi u)L_u^a\), \(J_e^a=\beta L_u^a H_e\) and \(H_e=-J_{uv}s_u\cdot s_v\). Integration by parts in the invariant single-site measure gives \eqref{eq:1.16} exactly with \(T_g^a=Y_g^a\), \(Z_g^a=0\) and ordinary multiplication. The second term of \eqref{eq:1.26} becomes
\(\frac{\beta}{4}(dl)_e(L_u^1-L_v^1)(L_u^2-L_v^2)H_e\), symmetric in the axes since \((L_u^3+L_v^3)H_e=0\).

These substitutions give the commuting case of the annulus estimates. In detail, every fixed derivative of a bond current is bounded, supported on that bond, and its same-axis derivative with profile \(l\) gains the difference \((dl)_e\). Thus \(\|\delta_g^a Y_g^a\|_\infty\le C\sum_e |(dg)_e|^2\). The gradient moment induction is simply
\(\nu(Y^{2j})=(2j-1)\nu(Y^{2j-2}\delta_g^a Y)\) for the corresponding axis and an exterior invariant weight. All Jordan associators and commutator errors vanish. The same-axis term in \eqref{eq:1.19} uses the same spatial convolution, with the local rotational derivative in place of the commutator and no filter tail. The non-gradient current estimate and the localization in \eqref{eq:1.15} use only \eqref{eq:1.26}, these moment bounds and the product rule. Consequently \eqref{eq:1.17} has zero replacement error and second moment at most \(q^2\omega(W)\). For separated centers the annuli can be inserted successively without tails. Their squared product has expectation at most \(q^{2n|\mathcal X|}\) for \(n\) radii per center, by removing the smallest remaining radius first. Splitting \(s^1\) into the two unit charges for axis 3 gives \eqref{eq:1.23} for \(A_x=s_{(x,a_x)}^1\).

Write \(s_u^1=\varepsilon_u r_u\), \(r_u=|s_u^1|\). Conditional on the magnitudes and the transverse coordinates, the signs have an Ising law with couplings \(\beta J_{uv}r_ur_v\). Given the signs, open equal-sign bonds independently with probabilities \(1-e^{-2\beta J_{uv}r_ur_v}\), keeping unequal-sign bonds closed \cite{EdwardsSokal1988}. The joint edge factors for the signs and a bond variable, apart from the transverse interaction, are \(e^{-\beta J_{uv}r_ur_v}\) for a closed bond and \(2\sinh(\beta J_{uv}r_ur_v)\mathbf1_{\varepsilon_u=\varepsilon_v}\) for an open one. Given the graph and the unsigned data, the signs are therefore independent fair signs on its components. For any even set \(I\) of distinct sites,
\begin{equation}\label{eq:1.35}
\omega\left(\prod_{u\in I}s_u^1\right)
 =\mathbb E\left[\prod_{u\in I} r_u\,
    \mathbf1_{\{\text{each component meets } I\text{ evenly}\}}\right]
 \ge \delta^{|I|}\mathbb P\{I\text{ lies in one component}\}
\end{equation}
for a number \(\delta>0\) uniform in \(I\) and the volume. To verify the lower bound, fix the graph, the signs and all spins except at \(u\), and parametrize the transverse vector there by \(\sqrt{1-r_u^2}\) times a direction, also held fixed. Relative to the one-coordinate absolute-value marginal of surface measure, the density of \(r_u\) is a nondecreasing product of open factors times a factor between \(e^{-2\beta b\Delta}\) and \(e^{2\beta b\Delta}\), up to normalization. Hence the conditional mean of \(r_u\) is at least \(\delta=e^{-4\beta b\Delta}\int_{\mathbb S^{N-1}}|s^1|\,ds>0\), by the elementary covariance inequality for increasing functions of one variable. Successive conditioning proves \eqref{eq:1.35}.

A path reaching projected distance \(r\) has, for \(n=2^j\) with \(nD\le r<2nD\), a crossing of a square of side \(nD\) after filling each jump by coordinate steps in its endpoint rectangle. Bisect in the crossing direction and take one crossing in each half. If its transverse range exceeds half the side length, use a transverse crossing of that length instead. Iteration gives \(n\) squares of side \(D\) with disjoint interiors. As in \eqref{eq:5.21}, a ball of radius \(t\) meets at most \(16\) leaves when \(t<D\) and at most \(32t/D\) leaves when \(t\ge D\) (using ancestors of side in \([t,2t)\) for \(D\le t\le nD\) and the total count for \(t>nD\)). Take \(D\ge 4R_0\) and greedily retain squares at mutual distance at least \(21D\); each retained square removes only leaves meeting the ball of radius \(22D\) about one of its corners, at most \(32\cdot 22=704\) leaves, leaving \(n_0\ge\gamma n\) retained squares with \(\gamma=1/704\). Discarding at most one square yields an even count \(l=2\lfloor n_0/2\rfloor\ge \gamma n-1\) (positive for \(n\ge 2/\gamma\)). Picking one actual path vertex within \(R_0\le D/4\) of each retained square yields vertices at mutual distance at least \(21D-2R_0\ge 20.5D>20D\), and any ball \(B_t(z)\) meets at most \(32(1+(t+D/4)/D)\le 40(1+t/D)\) of them, verifying \eqref{eq:1.22} and the box-count hypothesis of Lemma~\ref{lem:6.8} with \(C_0=40\). The number of possible square trees is at most \((2D)^{Cn}\), since at side \(2^jD\) there are at most \(n/2^j\) parents with polynomially many choices in \(2^jD\). The same bound, with a larger \(C\), includes the root near the starting column and the choice of a subfamily.

For fixed selected sites, \eqref{eq:1.35} together with the commuting specialization of \eqref{eq:1.23} and Lemma~\ref{lem:6.8} (which covers general \((h,R_0,\Delta)\) and handles free boxes via isolated-site padding (see Section~\ref{sec:ibp} and Subsection~\ref{subsec:local-annulus} below) and tori at large periods) bounds their common connection probability by \((\delta^{-1}D^{-p})^l\). There are at most \(h(D+2R_0+1)^2\) choices per square. Choose \(p\) with \(\gamma(p-2)>C+1\), then fix a sufficiently large \(D\ge 4R_0\). Since \(l\ge\gamma n-1\), the union bound is exponentially small in \(n\) (with the single-square parity adjustment absorbed into the fixed prefactor), hence in \(r\). Finally \(\omega(s_u\cdot s_v)=N\mathbb E[r_ur_v\mathbf1_{\{u\leftrightarrow v\}}]\) for \(u\ne v\). Taking fixed-distance volume limits proves \eqref{eq:1.33}.

\subsection{Decay statements and local rotation identities}

\begin{theorem}[Charged correlations]\label{thm:6.3}
On the fixed stack of \eqref{eq:6.2} consider uniformly bounded two-site couplings of fixed projected range \(R=R_0\ge1\) and degree at most \(\Delta\), in zero field. The following estimates hold in free boxes, in their thermodynamic limits and in limits of compatible tori at every \(0<\beta<\infty\). On tori the finite-separation estimates are uniform once the periods are sufficiently large for that separation.

\begin{enumerate}[label=\textup{(\roman*)}]
\item For \(SU(N)\), \(N\ge2\), use \({\rm Sym}^{k_u}\mathbb C^N\) or its dual at each site, with bounded \(k_u\). Contract generators using the fundamental normalization \(\operatorname{Tr}(t^a t^b)=\delta_{ab}/2\). The coefficient in \(H\) is nonpositive for like types and nonnegative for opposite types. This includes the fundamental ferromagnet, its dual, and the bipartite fundamental--dual antiferromagnet.
\item For the complexified real vector of \(SO(N)\), \(N\ge3\), use \(-H_e=a_eP+c_eQ+\text{scalar}\), \(a_e,c_e\ge0\). The swap is \(P|ij\rangle=|ji\rangle\) and \(Q=|\Omega_N\rangle\langle\Omega_N|\) with \(\Omega_N=\sum_i|ii\rangle\).
\item For spin \(SU(2)\), \(SO(3)\) and \(SO(4)\) take bilinear couplings defined by a positive invariant metric, ferromagnetic or bipartite antiferromagnetic. More generally, signs \(\sigma_u=\pm1\) may be assigned so that negative bonds join like signs and positive bonds join opposite signs. Bounded spins and fixed finite direct sums of the indicated representations are allowed in this item.
\end{enumerate}

A group of entries \(A_i(t_i)\) is called charged if the tensor \(\bigotimes_i A_i\) has zero average under simultaneous conjugation by the physical rotation group. Use linear extension for sums of tensors. Let \(X,Y\) be the spatial unions of two groups of insertions, with the first group charged. For fixed irreducible site representations,
\begin{equation}\label{eq:6.11}
\left|\omega_{\rm E}\!\left(\mathcal T A_X B_Y\right)\right|
 \le C_\beta |\pi X|\,q_c^{\,2K} e^{-c_\beta d(X,Y)}
               \prod_i\|A_i\| .
\end{equation}
Here \(A_i\) lists the entries of both groups, \(q_c=N\) in the first two models and \(2\) in the spin construction, and \(K\) counts their occupied strands with multiplicity at each insertion, counting both spin factors for \(SO(4)\). For linear combinations \(C=\sum_j C_j\) with \(\mathcal P_G C=0\), either embed all summands on common slot supports or replace each summand by \(C_j-\mathcal P_G C_j\) in the physical algebra, using the sum of the corresponding prefactors (with the factor \(2\) from the subtraction absorbed into \(C_\beta\)). For direct sums take the maximum strand count over labels. Allow a further factor \(\exp(C_\beta(|X|+|Y|))\) for strings that change local representation labels at intermediate times. No such enlargement is needed for two disjoint equal-time blocks. The rate is independent of times, supports, number of entries and representation channel. The estimate is for nonempty groups, with the one-group charged expectation zero by symmetry. It also bounds the truncated two-group correlation under the same hypothesis.

\end{theorem}
We give the annulus argument of Sections~\ref{sec:ibp}--\ref{sec:annulus-sparse} in a form using two nested cutoffs. It keeps the current paired with the inner rotation a gradient throughout. Lemmas~\ref{lem:6.5}--\ref{lem:6.9} supply the common estimates. The quantum proof then uses Propositions~\ref{prop:6.10} and~\ref{prop:6.11}. For the general finite-range multilayer classical model, the commuting specialization above combines directly with Lemma~\ref{lem:6.8} and the embedded-Ising inequality~\eqref{eq:1.35}.

Fix one rotation triple at a time. In the quantum case write \(K=\beta H=\sum_e K_e\), \(\omega(A)=\operatorname{Tr}(e^{-K}A)/\operatorname{Tr}e^{-K}\), and \(\partial_u^a A=-i[S_u^a,A]\), with \([S_u^a,S_u^b]=i\epsilon_{abc}S_u^c\). In the classical case \(K=-\beta\sum J_{uv}S_u\cdot S_v\) and \(\partial^a\) differentiates the pullback by the inverse coordinate rotation in a fixed three-dimensional coordinate subspace. In either case \([\partial^a,\partial^b]=\epsilon_{abc}\partial^c\), different sites commute, and \((\partial_u^a+\partial_v^a)K_e=0\) on \(e=(u,v)\). We sum repeated Lie algebra indices in bracket formulas. Couplings, generators in the quantum case, and each fixed order of derivatives of a classical bond are uniformly bounded. Here \(K\) denotes the dimensionless Hamiltonian, leaving \(K_0\) reserved for the linear box-count constant in \eqref{eq:1.22}, for which this appendix uses \(C_0\).

Orient edges arbitrarily. For real functions of the column put \(dg_e=g(\pi u)-g(\pi v)\), \(\bar g_e=(g(\pi u)+g(\pi v))/2\), and set
\begin{equation}\label{eq:6.13}
\begin{split}
 \delta_g^a&=\sum_u g(\pi u)\partial_u^a,\quad
 J_e^b=\partial_u^b K_e,\quad J^b(f)=\sum_e f_eJ_e^b,\quad
 Y_g^b=J^b(dg)=\delta_g^bK,\\
 \delta_g^aJ_e^b&=\bar g_e\epsilon_{abc}J_e^c+dg_e\,Q_e^{ab},
 \qquad Q_e^{ab}=\tfrac12(\partial_u^a-\partial_v^a)\partial_u^b K_e
                =Q_e^{ba}.
 \end{split}
\end{equation}
Indeed, the sum derivative gives the bracket by bond invariance, and \(\partial_v^a\partial_u^b K_e=-\partial_u^b\partial_u^a K_e\). Under the triple, \(Q\) transforms as a symmetric rank-two tensor. Its scalar and traceless parts have spins zero and two, whereas \(J\) has spin one. Thus any rotation-invariant bilinear pairing of \(Q\) with \(J\) vanishes. Directly, rotations by \(\pi\) about coordinate axes kill every entry of an invariant three-index tensor except those with three distinct indices. A quarter-turn interchanging the first two coordinate directions up to one sign then forces antisymmetry in the first two indices, incompatible with the symmetry of \(Q\). Restriction to this triple is important since the analogous tensor assertion for an entire higher-rank algebra can fail.

\begin{lemma}[Two Ward identities]\label{lem:6.5}
Write \(B\circ A=(BA+AB)/2\). There are self-adjoint \(T_g^a,Z_g^a\), linear in \(dg\), such that
\begin{equation}\label{eq:6.14}
\omega(\delta_g^a A)=\omega(T_g^a\circ A),\qquad
 \omega(Y_g^a\circ A)=\omega(\delta_g^a A)+\omega(i[Z_g^a,A]).
\end{equation}
The subscripted \(T_g^a\) is a current. In the classical case \(T_g^a=Y_g^a,\ Z_g^a=0\), the Jordan product is ordinary multiplication, and all operator commutators vanish. In both cases the coefficient of \(dg_e\) in either current is a sum of covariant terms supported within distance \(m\) of the bond, of norms at most \(C e^{-\alpha m}\), \(m=0,1,\ldots\), with volume-independent constants.

\end{lemma}
\begin{proof}
Classical integration by parts in the invariant product measure gives the assertion directly. For matrices let \(\mathcal L A=[K,A]\), \(\alpha_t A=e^{itK}Ae^{-itK}\). Suppressing the axis, take
\begin{equation}\label{eq:6.15}
T_g=F(\mathcal L)Y_g,\quad Z_g=iG(\mathcal L)Y_g,\qquad
 F(x)=2\tanh(x/2)/x,\quad G(x)=\tfrac12\coth(x/2)-1/x,
\end{equation}
with removable values \(1,0\). In an eigenbasis of \(K\), put \(x=\kappa_i-\kappa_j,\ p_i=e^{-\kappa_i}/\sum_j e^{-\kappa_j}\). Then \((Y_g)_{ij}=ix(\sum g S)_{ij}\) and \((p_i-p_j)/(p_i+p_j)=-\tanh(x/2)\). Substituting these in the coefficient of \(A_{ji}\) gives \eqref{eq:6.14}, using \(2G(x)\tanh(x/2)=1-F(x)\). Parity gives self-adjointness. With identical truncations this \(Z\) is \(-i\) times the operator in \eqref{eq:2.6}, and hence the negative of the one in \eqref{eq:3.5}.

For a single bond matrix \(B\), with \(a_j=(2j+1)\pi\), the kernels are
\begin{equation}\label{eq:6.16}
\begin{split}
 F(\mathcal L)B&=\int_0^\infty
   \sum_{j\ge0}\frac4{a_j}e^{-a_jt}(\alpha_t B+\alpha_{-t} B)\,dt,\\
 iG(\mathcal L)B&=\int_0^\infty
   \frac{\alpha_t B-\alpha_{-t} B}{e^{2\pi t}-1}\,dt .
 \end{split}
\end{equation}
For verification, the Fourier coefficients of \(\cosh(xt)\) on \([-1/2,1/2]\) are \(2(-1)^j x\sinh(x/2)/(x^2+4\pi^2 j^2)\). Evaluate the absolutely convergent series at \(1/2\) to obtain \(G(x)=\sum_{j\ge1}2x/(x^2+4\pi^2 j^2)\). Separating the odd frequencies using \(\tanh(x/2)=2\coth x-\coth(x/2)\) gives \(F(x)=\sum_{j\ge0}8/(x^2+a_j^2)\). Integration of each exponential gives \eqref{eq:6.16}. At zero time the difference in the second integral is \(O(t)\) because \(\|[K,B]\|\le C\|B\|\).

Here is a locality proof. For an exterior unitary \(V\) let \(C_X(t)=\sup_{\|A\|=1,\,{\rm supp}A\subset X}\|[\alpha_t A,V]\|\). Differentiating the commutator and using Jacobi gives a homogeneous commutator with \(\sum_{e:e\cap X\ne\varnothing}\alpha_t K_e\), which generates isometries, and source terms bounded by \(2\sum_{e:e\cap X\ne\varnothing}\|K_e\|C_e(t)\). Integration and iteration from a bond yield a sum over chains of overlapping bonds ending at \({\rm supp}\,V\). The bound at time zero is twice the intersection indicator. A chain of length \(j\) has at most \((2\Delta)^j\) choices and contributes at most \(2(2\sup_e\|K_e\||t|)^j/j!\) per choice. The remainder tends to zero by the same factorial bound. For \(V\) outside the \(m\)-neighborhood, \(j\ge1\) and \(jR\ge m\). Multiplying by \(e^{\mu(jR-m)}\) gives \(C e^{-\mu m}(e^{v|t|}-1)\) for fixed \(\mu>0\) and some \(v\). Average over exterior unitaries to approximate the evolution by its normalized partial trace onto the neighborhood. Use this error up to \(t=\mu m/(2v)\) and the trivial bound thereafter in \eqref{eq:6.16}. The factor \(e^{v t}-1\) cancels the singularity of the second kernel at zero. Both errors are exponentially small in \(m\), with a reduced exponent if needed. Taking successive differences of the partial traces gives the required decomposition. Partial traces commute with global rotations, as does the evolution.
\end{proof}

\subsection{A local annulus estimate}\label{subsec:local-annulus}

Center the annulus at the origin by a change of coordinates. Choose a smooth real cutoff \(g(x)=g_0(x/L)\), equal to one on the unit box after rescaling and zero outside the box of radius two. Let
\begin{equation}\label{eq:6.17}
\mathcal A_L=\{L/2<|x|_\infty<3L\},\qquad
 \mathcal B_L=\{L/4<|x|_\infty<4L\},\qquad m_L=\lfloor L/100\rfloor .
\end{equation}
For free boundaries one may add isolated sites. On tori we use embedded boxes with room for all indicated enlargements. A superscript \(<\) means retention of shells \(m\le m_L\) in Lemma~\ref{lem:6.5}. Choose \(0<b<\alpha/1000\), reducing \(\alpha\) if necessary. Call a state \(\phi\) admissible at this annulus if it is invariant under the chosen triple and both identities \eqref{eq:6.14} with \(\omega\) replaced by \(\phi\) and \(T,Z\) replaced by \(T^<,Z^<\) hold to absolute error at most
\begin{equation}\label{eq:6.18}
e^{-bL}\|A\|
\end{equation}
for each axis, \(\|u\|_\infty\le L\) in place of \(g\), with \(u\) zero outside the radius \(3L\) box and both endpoints of every edge where \(du\ne0\) in \(\mathcal A_L\), and every test \(A\) supported there. Classical tests are smooth. The states are taken on the whole finite system. The Gibbs state satisfies these requirements for large \(L\) by the shell bound. Classical states are probability measures on the finite product of spheres.

Write \((B,C)=\phi(B\circ C)\) for self-adjoint arguments and \(|A|_2^2=\phi(A^*A)\). In the estimates below a finite list of ratios of lengths to \(L\) is fixed before \(L\to\infty\). The notation \(o(1)\) is uniform in admissible states, volumes and locations for that list. Main constants are independent of the ratios. In applying \eqref{eq:6.18} all tests will be supported inside \(\mathcal A_L\), with space for the indicated short truncations. Fixed products have at most polynomial operator norm in \(L\), so these errors are \(o(1)\). Equivalently one may use full filters in estimates and truncate before testing. Shortening a filter to any fixed positive fraction of a scale comparable to \(L\) costs an exponentially small error times a polynomial, even after a fixed number of local derivatives, by summability of the shell bounds with polynomial weights.

\begin{lemma}[Local moments]\label{lem:6.6}
On a box of radius \(O(r)\), let \(u\) have bounded amplitude, Lipschitz constant \(C/r\) and differences supported in the box. For \(G=Y_u^a\) or \(T_u^a\), one has \(\phi(G^2)+\phi(G^4)\le C+o(1)\). For two such gradients \(G,G'\), possibly at different scales, \(|GG'|_2\le C+o(1)\). If \(d_e=\pi u_e-\pi v_e,\ x_e=\pi u_e\) for the oriented edge \(e=(u_e,v_e)\), then
\begin{equation}\label{eq:6.19}
f_e=d_e\cdot F(x_e)+\eta_e,\quad
 \|F\|_\infty\le a/r,\quad {\rm Lip}(F)\le a/r^2,\quad
 |\eta_e|\le a/r^2
 \quad\Longrightarrow\quad |J^j(f)|_2\le (C+o(1))a .
\end{equation}
The field and errors are supported in the box, with fixed enlargements allowed for the auxiliary cutoffs. All statements require the tests and their enlargements to fit as above. The gradient assertion also applies to \(g\) itself, with differences supported in the transition annulus.

\end{lemma}
\begin{proof}
We record the counting behind the norm estimates. In any fixed nested commutator of sums of local terms, a nonzero summand needs each successive support to meet the union already selected. For shell radii \(m_i\), the anchor of each subsequent term has at most \(C(1+\sum m_i)^2\) choices. The polynomial losses sum against \(\prod_i e^{-\alpha m_i}\). Thus one can count the first anchor in an area \(O(r^2)\) and multiply by the coefficient bounds for the sums. For distinct radii of support start the count at any specified member of the connected family, using a spanning tree. For example, gradients at \(r\le s\) have commutator bounded by \(Cr^2/(rs)\) and an additional bracket with either gradient costs a further factor at most \(C/r\). In particular two sums with coefficients \(O(1/r)\) have bounded commutator and three have double commutator \(O(1/r)\). In a same-axis derivative of a filtered bond one can subtract the value of the rotation function at the anchor, since each shell is invariant under constant rotations about that axis. This supplies another \(O(1/r)\) with at most polynomial shell losses.

For \(G=T_u^a\) put \(\mathcal D=\delta_u^a\), and for \(G=Y_u^a\) put \(\mathcal D=\delta_u^a+i[Z_u^a,\cdot]\). Both are derivations and
\begin{equation}\label{eq:6.20}
\phi(G^{2j})=\phi(\mathcal D(G^{2j-1}))+o(1),\qquad j=1,2 .
\end{equation}
Here \(\|\mathcal DG\|\le C\) by the same-axis subtraction, \eqref{eq:6.13} and the two-sum count. Also \(\|[G,\mathcal DG]\|\le C\) by the same count, with the derivative terms having coefficients of order \(r^{-2}\). The case \(j=1\) bounds \(\phi(G^2)\). In the case \(j=2\), move \(\mathcal DG\) to the middle in each term. Each resulting \(\phi(G(\mathcal DG)G)\) is bounded by \(C\phi(G^2)\), and each commutator error by \(C|G|_2\). For the mixed bound expand \(\phi(G'G^2G')\), moving the left \(G'\) through \(G^2\). The main term is bounded by \(|G^2|_2 |(G')^2|_2\). The errors contain \([G',G]GG'\) or \(G[G',G]G'\). Move the first commutator past \(G\) once and use the bounded double commutator and the second moments. This proves the assertion without a tracial assumption on \(\phi\).

For \eqref{eq:6.19} rescale to \(a=1\). Let \(M\) be the supremum of the left side over the three axes and unit tests on the fixed box. It is finite by the crude \(O(r)\) norm bound. On the support and its bond neighborhood take \(p_i(x)=(x_i-x_i^0)/r\), cut off smoothly to zero in a larger box, and \(l_i=r F_i\). Then
\begin{equation}\label{eq:6.21}
f_e=\sum_{i=1}^2\bar l_{i,e}\,dp_{i,e}+O(r^{-2}),\qquad
 X=J^3(f)=\sum_i\delta_{l_i}^1Y_{p_i}^2+E,\quad \|E\|\le C .
\end{equation}
The error uses \eqref{eq:6.13} and \(O(r^2)\) bonds. Moreover \(|\delta_{l_i}^1 X|_2\le C(1+M)\), since multiplication by \(\bar l_i\) replaces \(F\) by \(l_i F\) with an \(O(r^{-2})\) remainder on the same support. Apply \eqref{eq:6.14} to \(Y_{p_i}^2\circ X\). In moving the Jordan parentheses use
\begin{equation}\label{eq:6.22}
(A\circ B)\circ C-A\circ(B\circ C)=\tfrac14[B,[A,C]] .
\end{equation}
The double commutator is \(O(1/r)\). Thus \(|X|_2^2\le C|X|_2+C(1+M)+o(1)\) by the mixed gradient bound and Cauchy--Schwarz. Cyclically permute the axes and take the supremum to obtain \(M^2\le C(1+M)+o(1)\). This proves \eqref{eq:6.19}. In the classical case the same argument uses ordinary products throughout.
\end{proof}

\begin{lemma}[Non-Abelian annulus orthogonality]\label{lem:6.7}
Given \(\varepsilon>0\), for all sufficiently large \(L\) there is a self-adjoint \(U\) supported in \(\mathcal A_L\), with \(\|U\|\le C_\varepsilon L^2\), such that
\begin{equation}\label{eq:6.23}
\phi(U^2)\le\varepsilon^2
 \quad\text{for every admissible }\phi .
\end{equation}
For a test \(A\) supported in the complement of \(\mathcal B_L\), including its inner box, the replacement of \(\omega(\delta_g^3 A)\) by \(\omega(UA)\) is exact classically. In the quantum case the difference is a sum over \(m>m_L\) of expectations of words containing \(A\) once and extra factors supported within radius \(4L+m+2R\) of the center. At each \(m\) the sum of absolute coefficients times the products of the extra norms is at most \(C_\varepsilon L^C e^{-\alpha m}\). Integrals of words are understood with total variation in this bound.

\end{lemma}
\begin{proof}
Choose a smooth bump \(\chi\) supported in the unit box with \(\int_{\mathbb R^2}\chi=1\), and a smooth \(\psi\) equal to one on the box of radius \(3/2\) and zero outside radius two. For \(r\le L/1000\), \(r>8R\), write
\begin{equation}\label{eq:6.24}
\begin{split}
 h_z(x)&=\chi((x-z)/r),\qquad
 p_z(x)=(g(x)-g(z))\psi((x-z)/r),\qquad
 \int_r=\int_{\mathbb R^2}\frac{d^2z}{r^2},\\
 B_z&=Y_{p_z}^2,\qquad X=Y_g^3,\qquad
 U_r=\int_r T_{h_z}^{1,<}\circ B_z .
 \end{split}
\end{equation}
Use continuous centers even on the lattice. All relevant centers lie within \(2r+R\) of the transition annulus. The tests for Lemma~\ref{lem:6.6} can use boxes of radius at most \(20r\) there. For each edge where \(h_z\) is nonzero at either endpoint, \(dp_z=dg\) on that edge. Since \(\int_r \bar h_z=1\) and \(\int_r dh_z=0\) edge by edge, \eqref{eq:6.13} gives the exact identity
\begin{equation}\label{eq:6.25}
\int_r\delta_{h_z}^1 B_z=X .
\end{equation}
This normalization is exact at finite lattice spacing. In the equivalent single-bump identity one normalizes \(\int_r h_z(x)^2=1\), puts \(d_{r,e}=\int_r\bar h_{z,e}^2=1-\frac14\int_r(dh_z)_e^2\), and uses \(J^2((\bar h_z/d_r)\,dg)\) in place of \(B_z\). Indeed \(\int_r\bar h_{z,e}\,dh_{z,e}=0\) and \(\int_r\bar h_{z,e}^2/d_{r,e}=1\). The factor \(d_{r,e}=1-O(r^{-2})\) must be retained in that identity. The nested cutoffs in \eqref{eq:6.24} make \(B_z\) itself a gradient and permit the cancellation in \eqref{eq:6.27}.

For \(A\) as in the statement, apply the second identity of \eqref{eq:6.14} with source \(g\), current \(X\) and test \(A\), then the first to \(B_z A\) in \eqref{eq:6.25}. The short \(Z_g^3\) commutes with \(A\), \(\delta_{h_z}^1 A=0\), and the short \(T_{h_z}^1\) commutes with \(A\). This gives the asserted replacement with \(U_r\). The discarded words are precisely the long shells of \(-i[Z_g^3,A]\) and \(\int_r T_{h_z}^1\circ(B_z A)\). Counting \(O(L^2)\) bonds, \(\|B_z\|\le Cr^2/L\), \(\|T_{h_z}^{1,<}\|\le Cr\), and center measure \(O((L/r)^2)\) proves the stated bounds for fixed ratios. They persist for convex combinations.

We now prove smallness. In estimates suppress the short superscript with the convention following \eqref{eq:6.18}. Applying \eqref{eq:6.22} and the first Ward identity to \(B_z\circ A\) gives
\begin{equation}\label{eq:6.26}
(U_r,A)=(X,A)+\int_r(B_z,\delta_{h_z}^1 A)
       +\tfrac14\int_r\phi([B_z,[T_{h_z}^1,A]])+o(1)
\end{equation}
for the local self-adjoint tests used below. First let \(A=X\). The double commutator is \(o(1)\) by the connected count. The \(Q^{13}\) term is orthogonal to \(B_z\). The remaining integral has a minus sign since \(\epsilon_{132}=-1\). In fact
\begin{equation}\label{eq:6.27}
\int_r (B_z,J^2(\bar h_z\,dg))=(X,X)+o(1),
 \qquad (U_r,X)=o(1).
\end{equation}
To check the first equality, use the second Ward identity on \(B_z\). The derivative of \(J^2(\bar h_z\,dg)\) about axis 2 is \(\sum_e dp_{z,e}\bar h_{z,e}dg_e\,Q_e^{22}\). Integration gives \(\sum_e(dg_e)^2 Q_e^{22}\). In the commutator with \(Z_{p_z}^2\), the coefficient of \(J_e^2\) from the test is \(\bar h_{z,e}dg_e\). For every bond \(e'\) within distance \(r/4\) of \(e\) we have \(dp_{z,e'}=dg_{e'}\) when \(\bar h_{z,e}\ne0\), for large \(r\). More distant bonds contribute at most a polynomial in \(L\) times \(e^{-\alpha r/8}\) by locality. Thus the integrated commutator is \(\phi(i[Z_g^2,Y_g^2])+o(1)\). The two contributions sum to \(\phi((Y_g^2)^2)+o(1)\) by \eqref{eq:6.14}. Invariance identifies this with \((X,X)+o(1)\).

Take \(r\le s\) and use \(k_w,p'_w,B'_w\) for the functions and current at scale \(s\), writing \(h=h_z,\ k=k_w\) locally. Set \(a=r/L,\ a'=s/L,\ \rho=r/s\). In integrals with overlapping supports we may restrict to \(|z-w|_\infty\le 10s\), up to \(o(1)\) by the shell bound. The double center measure on this region is \(O(a^{-2})\). The normalized gradients \(B_z/a,B'_w/a',T_h^1,T_k^1\) satisfy Lemma~\ref{lem:6.6} since \(|dp_z|\le C/L\) and \(\|p_z\|_\infty\le Ca\), and likewise at scale \(s\).

In \eqref{eq:6.26} with \(A=U_s\) the integrated double commutator is \(O(\rho)+o(1)\). Indeed the terms with both brackets on one factor have three connected sums and tend to zero for fixed ratios, with the other factor bounded in second moment. The products with one bracket on each factor are bounded by
\begin{equation}\label{eq:6.28}
\|[T_h^1,T_k^1]\|\|[B_z,B'_w]\|
 +\|[T_h^1,B'_w]\|\|[B_z,T_k^1]\|
 \le C\{\rho a^2+a(a\rho)\}.
\end{equation}
Here the smaller area is \(O(r^2)\), and the four coefficient bounds are \(C/r,C/s,C/L,C/L\). Multiplication by the center measure gives the claim.

For the derivative of \(B'_w\) put \(E=\delta_h^1 B'_w\). We need the following four bounds, where \(D=\delta_{k-k(z)}^1\) and the constant is subtracted on the whole lattice,
\begin{equation}\label{eq:6.29}
|B_z|_2+|E|_2\le Ca+o(1),\qquad
 |D B_z|_2+|D E|_2\le Ca\rho+o(1).
\end{equation}
Indeed, \(E=J^3(\bar h\,dp'_w)+\sum dh\,dp'_w Q^{12}\). The tensor sum has norm \(O(r^2/(rL))\). The current test is of type \eqref{eq:6.19} since \(\|\nabla p'_w\|_\infty\le C/L,\ \|\nabla^2 p'_w\|_\infty\le C/(sL)\), and replacing the edge average of \(h\) by its anchored value costs \(C/(rL)\) in the test. On this smaller box \(k-k(z)=O(\rho)\) with differences \(O(1/s)\). Applying \eqref{eq:6.13} again gives the extra \(\rho\) in both current and tensor terms, including derivatives of \(Q\) by boundedness of the single-bond derivatives. The same computation applies to \(B_z\).

Move \(T_k^1\) to the outside in \((B_z,T_k^1\circ E)\) by \eqref{eq:6.22}, with a connected double commutator \(o(1)\) after integration. Ward differentiation now gives \(\phi(\delta_k^1(B_z\circ E))\). Its constant-rotation part has zero expectation. By \eqref{eq:6.29} what remains is bounded by \(Ca^2\rho+o(1)\) per pair. Thus this part contributes \(O(\rho)+o(1)\). This use of the full constant rotation on a product does not require any translation symmetry of \(\phi\).

It remains to estimate \(\delta_h^1 T_k^1\). Denote the coefficient of \(dk_e\) in \(T_k^1\) by \(\widehat J_e^1\), with the same shells for every scale. Define the bounded fields
\begin{equation}\label{eq:6.30}
\begin{split}
 D_{ij}(x)&=\sum_{e:x_e=x}(d_e)_i
    \sum_v(\pi v-x)_j\,\partial_v^1\widehat J_e^1,\\
 A_{r,ij}(z)&=r^{-2}\sum_x(\partial_j\chi)((x-z)/r)\,D_{ij}(x),
                    \qquad i,j=1,2 .
 \end{split}
\end{equation}
Use local lifts for positions on a torus, with the common cutoff \(m_L\). The classical sum uses just the two endpoints. In \eqref{eq:6.30} the derivatives of \(\chi\) are ordinary spatial derivatives. Boundedness and exponential localization follow from the shell bounds with polynomial losses. Same-axis invariance gives \(\sum_v\partial_v^1\widehat J_e^1=0\). Subtract \(h(x_e)\) before Taylor expanding \(h(\pi v)\). In the smaller box expand \(s\,dk_e=d_e\cdot s\nabla k(z)+O(\rho+1/s)\). Consequently
\begin{equation}\label{eq:6.31}
\rho^{-1}\delta_h^1T_k^1
   =\sum_{ij}s\,\partial_i k(z) A_{r,ij}(z)
       +O_{\|\cdot\|}(\rho+1/r).
\end{equation}
For detail, a shell of radius \(m\le r\) has \(O((r+m+R)^2)\) possible anchors, and the error in the linear expansion of \(h\) is \(O((m+R)^2/r^2)\). The expansion of \(s\,dk_e\) there has error \(O((r+m+R)/s)\). Multiply by the coefficient \(1/r\) from the rescaled derivative, sum with the exponential shell weights and the polynomial count of sites in a shell, and use the exponential tail for \(m>r\). This gives \eqref{eq:6.31} with uniform constants.

Write \(\mathcal Z_L\) for the box of radius \(4L\) of centers and set
\begin{equation}\label{eq:6.32}
b_r^2=L^{-2}\int_{\mathcal Z_L}\sum_{ij}|A_{r,ij}(z)|_2^2\,d^2z.
 \qquad
 \sum_{r\in\mathcal R} b_r^2\le C
 \quad\text{if successive lengths in }\mathcal R\text{ differ by factors at least two}.
\end{equation}
To prove this, regard \(D_{ij}(x)\) as vectors with inner product \(\phi(B^*C)\) modulo zero vectors. Set them to zero outside the box of radius \(6L\), which changes no sampled sum. Spread each vector constantly over its unit cell. The resulting vector-valued function has squared \(L^2\) norm at most \(CL^2\). Replacing the sampled kernel by its cell integral changes the convolution by \(O(1/r)\) in vector norm, by the derivative bound and the \(O(r^2)\) cells. These squared errors are summable for \(r\ge1\). The Fourier multiplier of the continuous convolution has magnitude bounded by \(C\min(r|\xi|,(r|\xi|)^{-2})\), by zero integral and smooth compact support. Its squares sum to a uniform bound by two geometric series, with value zero at \(\xi=0\). Plancherel applied in an orthonormal basis gives \eqref{eq:6.32}.

In \((B_z,(\delta_h^1T_k^1)\circ B'_w)\) the error from \eqref{eq:6.31} costs at most \(Caa'\rho(\rho+1/r)+o(1)\) per pair. Indeed, an error operator \(V\) between the two gradients gives \(|\phi(B_z V B'_w)|\le\|V\||B_z|_2|B'_w|_2\). At either end of the word use \(\|V\|\) times the mixed second moment norm of the ordered gradient product. For the main term move \(A_{r,ij}\) to an outside position in each word. Its commutator with \(B_z/a\) or \(B'_w/a'\) is \(O(1/r)\) by the connected count with coefficients \(O(r^{-2})\) and \(O(1/r)\) or \(O(1/s)\). Cauchy--Schwarz and the mixed moment then bound the main term by
\begin{equation}\label{eq:6.33}
Caa'\rho\left(\sum_{ij}|A_{r,ij}(z)|_2+1/r\right)+o(1).
\end{equation}
Since \(aa'\rho=a^2\), integrating first over \(w\) and then over \(z\) gives \(C b_r+o(1)\) by \eqref{eq:6.32}. Combining \eqref{eq:6.26}--\eqref{eq:6.33} yields
\begin{equation}\label{eq:6.34}
|(U_r,U_s)|\le C(r/s+b_r)+o(1),\qquad
 |U_r|_2^2\le C+o(1).
\end{equation}
The diagonal follows by taking \(s=r\). In particular no pointwise orthogonality at adjacent radii has been assumed.

Take \(r_j=2^{-j}L/1000\), \(1\le j\le M\), and \(U=M^{-1}\sum_j U_{r_j}\). The geometric terms sum to \(O(M)\) over pairs and \(\sum b_{r_j}\le C\sqrt M\). Thus \(\phi(U^2)\le C(M^{-1}+M^{-1/2})+o(1)\) uniformly. Choose \(M\) first and then \(L\). This proves \eqref{eq:6.23} for one and the same \(U\) for all admissible states, as well as the replacement claim.
\end{proof}

\subsection{Separated insertions and the geometry of a crossing}

\begin{lemma}[Many charged insertions]\label{lem:6.8}
Let \(n\) centers \(x_i\) be at mutual distance at least \(20D\), and suppose that every box of radius \(m\) contains at most \(C_0(1+m/D)\) centers. At each center use a bounded insertion \(O_i\) supported in a box of fixed radius about that center, a sum of a uniformly bounded number of uniformly bounded eigenvectors of rotations with nonzero weights, possibly for different axes or triples. On tori assume the required annulus charts are embedded and use the periodic box count. The local types are fixed, and classical entries are smooth. For any \(p>0\), for all \(D\ge D_0(p,C_0)\),
\begin{equation}\label{eq:6.35}
\left|\omega\left(P_0\prod_{i=1}^n O_i\right)\right|\le D^{-pn}.
\end{equation}
Here \(P_0\) is any exterior factor of norm at most one supported outside the radius \(5D\) boxes. Classically it may be bounded measurable, since integration by parts for each replacement uses only coordinates inside these boxes with the exterior fixed. The bound is uniform in \(n\). A constant number of eigenvectors per site with bounded coefficients and norms, and a common positive lower bound on absolute weights, suffice.

\end{lemma}
\begin{proof}
By multilinearity first take \(\|O_i\|\le1\) and \(\delta^3 O_i=i\lambda_i O_i\) for the constant rotation of its chosen triple, \(|\lambda_i|\ge\lambda_*>0\). Each center receives the same list of radii \(L=\sqrt D\,32^j\le D\), \(j\ge0\) integral. The number \(k\) satisfies \(c_1\log D\le k\le c_2\log D\) for large \(D\). Denote a center and a radius by \(\nu\). All \(\mathcal B_\nu\) are disjoint. Write \(U_\nu\) for Lemma~\ref{lem:6.7} at that position and scale. We first show that for any fixed \(0<q<1\), by choosing \(\varepsilon\) small and \(D\) large,
\begin{equation}\label{eq:6.36}
\omega\left(\prod_{\nu\in I}U_\nu^2\right)\le q^{2|I|}
 \quad\text{for every subset }I .
\end{equation}

Maximize the ratio of the two sides over all subsets, including the empty one. If a nonempty maximizer exists, choose \(\nu\) of smallest radius \(L\) in it, and set \(W=\prod_{\mu\in I\setminus\{\nu\}}U_\mu^2\). The factors commute and are positive. Maximality gives
\begin{equation}\label{eq:6.37}
q^2\le\frac{\omega(WU_\nu^2)}{\omega(W)},\qquad
 \frac{\omega(W_{\rm far})}{\omega(W)}
 \le q^{-2(1+j)}\|U_\nu\|^2
\end{equation}
whenever \(j\) factors are removed from \(W\) to get \(W_{\rm far}\). Indeed compare the maximizing numerator first with \(W\), then with \(W_{\rm far}\), and bound that numerator by \(\|U_\nu\|^2\omega(W)\). All denominators are positive. On the full algebra use the state
\(\phi_W(A)=\omega(W^{1/2} A W^{1/2})/\omega(W)\). For local tests commuting with \(W\) the numerator is \(\omega(WA)\).

The smallest-radius choice places all of \(W\) outside the radius \(4L\) box about the chosen center. In particular \(\delta_u W=0\) for every test function in \eqref{eq:6.18}, including functions constant on the inner plateau. Apply \eqref{eq:6.14} to \(AW\). Short shells commute with \(W\). For example, \(\delta_u^a(AW)=(\delta_u^a A)W\) and \(T_u^{a,<}\circ(AW)=(T_u^{a,<}\circ A)W\), so division by \(\omega(W)\) gives precisely the two terms in the first local identity. For the second identity use \([Z_u^{a,<},AW]=[Z_u^{a,<},A]W\). For each long shell of radius \(m>m_L\), remove all factors of \(W\) whose supports meet the box of radius \(4L+m+2R\), calling their product \(W_{\rm near}\). The remaining \(W_{\rm far}\) commutes with the shell, the test and the removed factors. For any word \(B\) in these objects,
\begin{equation}\label{eq:6.38}
|\omega(W_{\rm far}B)|\le\omega(W_{\rm far})\|B\|,
 \qquad j\le C(1+m/D)\log D,\qquad
 \|W_{\rm near}\|\le (C_\varepsilon D^4)^j .
\end{equation}
The first bound uses positivity after sandwiching by \(W_{\rm far}^{1/2}\). The count follows from the box hypothesis applied with an extra \(3D\) for the radii of removed factors. By \eqref{eq:6.37}, the errors in both normalized identities are bounded by
\begin{equation}\label{eq:6.39}
\|A\|\sum_{m>m_L} C L^C
   \exp\{-\alpha m+C_{q,\varepsilon}(1+m/D)\log^2 D\}
 \le \|A\| e^{-bL}
\end{equation}
for all sufficiently large \(D\). Indeed \(m\ge\sqrt D/100\) and \(\log^2 D/D\to0\). Classically the error is zero. The estimates hold also after a common rotation of all factors of \(W\), since the Gibbs state is invariant and all the ratios for rotated subproducts are unchanged. The Haar average \(\bar\phi_W\) is therefore admissible.

The orbit of \(U_\nu\) uses only products of two vector matrix coefficients, of spins \(0,1,2\). For a function in their coefficient space, evaluation at the identity has squared norm at most \(1^2+3^2+5^2=35\) in Haar \(L^2\). Indeed the sum of squared moduli of an orthonormal basis is constant by translation invariance and integrates to the dimension. Apply this also to vectors with seminorm \(|B|^2=\phi_W(B^*B)\), by expanding in the finite orbit span modulo null vectors. It follows that
\begin{equation}\label{eq:6.40}
\phi_W(U_\nu^2)\le35\,\bar\phi_W(U_\nu^2)
       \le35\varepsilon^2<q^2
\end{equation}
on choosing \(\varepsilon<q/\sqrt{35}\). This contradicts \eqref{eq:6.37} and proves \eqref{eq:6.36}.

Process the \(kn\) annuli in decreasing radius at each center, using a fixed total order respecting this rule. At an active annulus the word \(A\) still contains its central \(O_i\), with every other factor outside the radius \(4L\) box. Thus \(\delta_g^3 A=i\lambda_i A\). The central factor lies inside the radius \(L/4\) box for large \(D\), so the whole word is supported outside \(\mathcal B_L\) as required in Lemma~\ref{lem:6.7}. After division by \(i\lambda_i\), the main term inserts \(U_\nu\), with scalar cost at most \(B_*=\max(1,\lambda_*^{-1})\). At a tail of radius \(m\) retain the error word, declare inactive every center within \(4L+m+2R+5D\) of this center, and skip all their future annuli. This includes the center of the error itself. Future active centers have every error factor outside their radius \(5D\) boxes. This proves the claimed support condition inductively, since earlier insertions at an active center are on strictly larger annuli.

For a completed word, call a center good if it was never declared inactive. All \(k\) factors there commute with the rest of the word, including its central insertion. By Cauchy--Schwarz and \eqref{eq:6.36} their joint cost, including the divisors, is at most \((B_* q)^k\) per good center. Bound every earlier insertion at a discarded center by its operator norm. An error of radius \(m\) discards at most \(C(1+m/D)\) new centers. Relative to the baseline \((B_*q)^{kn}\), payment for these centers, their missing factors, the divisors and the integrated error is bounded by
\begin{equation}\label{eq:6.41}
C D^C\exp\{-\alpha m+C_{q,\varepsilon}(1+m/D)\log^2D\}.
\end{equation}
Indeed at each such center there are at most \(k\) earlier insertions, each of norm at most \(C_\varepsilon D^2\). The remaining original factors have norm at most one. Products of error words need no commutation among themselves. Summing \eqref{eq:6.41} over \(m>\lfloor\sqrt D/100\rfloor\) costs at most \(e^{-c\sqrt D}\). Summing over all possible sets of error positions, even counting skipped positions as available, gives
\begin{equation}\label{eq:6.42}
|\omega(P_0\prod_i O_i)|\le (B_* q)^{kn}
                     (1+e^{-c\sqrt D})^{kn}.
\end{equation}
Choose \(q\) so small that \(c_1\log(1/(B_* q))>p+2\), then take \(D\) sufficiently large. The spare power absorbs the bounded sum of coefficients and norms at each site. This proves \eqref{eq:6.35}.
\end{proof}

For clarity about the charge hypothesis, the coordinate Pauli triples generate \(\mathfrak{su}(N)\), and the coordinate three-space triples generate \(\mathfrak{so}(N)\). In a fixed finite-dimensional operator space each axis derivative is skew-adjoint for the Hilbert--Schmidt product. The orthogonal complement of the span of their nonzero weight spaces is the intersection of their kernels, hence exactly the invariant space by connectedness. Thus a zero-Haar operator has the required decomposition, uniformly on bounded sets of fixed local types by taking a linear right inverse of the summation map onto this span. Only one triple is used in any one annulus. In particular no commutation relations between two different bond currents are presumed.

\begin{lemma}[Crossing squares]\label{lem:6.9}
Suppose a projected nearest-neighbor walk, with stays allowed, starts at a fixed column and reaches distance \(d_0\ge D\). Take \(n\) a power of two with \(nD\le d_0<2nD\), where \(D\) is a positive integer. One can select at least \(\gamma n\) squares of side \(D\), each containing a subwalk crossing between opposite sides, at mutual distances at least \(20D\). Any choice of a point in each selected square has the box count in Lemma~\ref{lem:6.8}. The number of possible square families is at most \((2D)^{C n}\), independently of walk length.

\end{lemma}
\begin{proof}
Stop when either coordinate first has range \(nD\). The initial segment fits an integer square of that side and contains a crossing, by taking the segment between visits to the extreme sides. Fix a deterministic rule for all choices. In a square of side \(2b\) crossed horizontally, use the part from the starting side to the first midline hit and the part from the last midline hit to the finishing side, reversing coordinates if needed. Each lies in its own half and has horizontal range \(b\). Stop each when either range first reaches \(b\). Fit a square of side \(b\) inside its half around the stopped segment and keep a crossing of this square. A vertical range may have reached \(b\) first. Interchange coordinates for vertical crossings. These choices have integer corners and the two child interiors are disjoint. Induction gives \(n\) leaves and disjoint interiors at each generation.

At side \(2^jD\) there are \(n/2^j\) nodes. The root contains the starting column, and each child lies inside its parent. Including directions, there are at most \((C\,2^jD)^C\) choices per parent for its children and the same polynomial bound at the root. Summing logarithms uses \(\sum_{j\ge0}2^{-j}(1+j)<\infty\), proving the count. Greedily keep a leaf and discard all leaves closer than \(20D\) to it. Each step discards at most a fixed number by disjoint interiors and area comparison. Finally for \(D\le m\le nD\) use the smallest ancestral side \(2^jD\ge m\). A box of radius \(m\) meets only a bounded number of these squares by area, each with \(2^j\le 2m/D\) descendants at leaf level. For \(m<D\) use the leaves and for \(m>nD\) use their total number. This gives the asserted box count.
\end{proof}

\subsection{Positive quantum expansions}

\begin{proposition}[A loop criterion]\label{prop:6.10}
Suppose a finite spin system is realized on at most \(k_*\) strands per site with \(q_c\ge2\) colors. Suppose \(-H\), up to a scalar on the extended space, is a sum of swaps \(P\) and double bars \(Q\) on pairs of strands with nonnegative coefficients of total rate at most \(\rho_0\) per edge. Allow one time seam with local symmetrizers given by permutation averages, commuting with the Hamiltonian. Suppose the physical observable
\begin{equation}\label{eq:6.43}
A_u=\sum_{\alpha=1}^{k_u}D_{u\alpha},\qquad
 D=\operatorname{diag}(1,-1,0,\ldots,0)
\end{equation}
up to a known site sign, preserves the physical space and satisfies Lemma~\ref{lem:6.8}. Then in the positive loop measure
\begin{equation}\label{eq:6.44}
\mathbb P\{\text{some loop visits column }x
      \text{ at some time and has projected diameter at least }d\}
       \le C_\beta e^{-c_\beta d}.
\end{equation}
The estimate holds in free volumes and for each fixed \(d\) on all sufficiently large compatible tori.

\end{proposition}
\begin{proof}
Expand the exponential in ordered times on the circle of length \(\beta\). Equivalently put independent Poisson marks at the stated rates, since their exponential normalization is a common scalar. Sum the seam permutations with their uniform weights. At a swap the two incoming colors pass to opposite outgoing strands. At \(Q\) the two incoming colors agree and the two outgoing colors agree, with independent choices across that time. This follows from \(Q_{ij,kl}=\delta_{ij}\delta_{kl}\). Each pairing graph consists of closed loops and the color sum is \(q_c^{\#\ell}\). Weight the reference law by this factor and normalize. Conditionally the loops have independent uniform colors. A new mark reconnects two segments and changes the number of loops by at most one, even at a bar. If \(N_e(I)\) counts marks on edge \(e\) in a time arc \(I\), then for distinct edges
\begin{equation}\label{eq:6.45}
\mathbb E\prod_e N_e(I_e)\le\prod_e(q_c\rho_0|I_e|).
\end{equation}
Indeed, distinguish one counted mark on each edge and delete it. The choice cancels the corresponding factorial in the Poisson weight, leaving its integrated rate and at most a factor \(q_c\) in loop weight per deletion. The arcs may differ and may cross the seam.

Fix an ordinary time away from the seam. For an even number \(l>0\) of distinct sites expand \(\prod_i A_{u_i}\) into strand choices, removing the known signs. A loop chosen \(j>0\) times contributes \(q_c^{-1}\operatorname{Tr}D^j\), zero for odd \(j\) and \(2/q_c\) for even \(j\). All contributions are nonnegative. If a loop visits every specified site at that time some choice gives \(2/q_c\). Consequently
\begin{equation}\label{eq:6.46}
\mathbb P\{\text{one loop visits all }u_i\text{ at the fixed time}\}
    \le(q_c/2)\left|\omega\left(\prod_i A_{u_i}\right)\right|.
\end{equation}
The physical trace is the same at every such time by cyclicity and commutation of the strand sums with the seam. This does not require time invariance of an individual strand at the seam.

A loop in \eqref{eq:6.44} reaches distance at least \(d_0=d/2\) from \(x\). Follow it from a visit to \(x\), filling projected jumps by coordinate steps in the endpoint rectangle at the original time. Layer changes within a column do not move the projection. Time varies continuously on the circle along the parametrized path, including reversals at double bars. Lemma~\ref{lem:6.9} supplies \(n_0\ge\gamma n\) separated crossing squares with \(nD\le d_0<2nD\), treating \(d_0<D\) by a final constant. Use \(M\) equally spaced times missing the seam. Almost surely no spatial mark occurs at those times.

If the crossing segment in a square misses every grid time, it lies in one arc of length \(\beta/M\). Restore the first and last possibly partial jumps to full edges. The actual vertex path lies within distance \(R\) of the square and connects projected points at least \(D-2R\) apart. Erasing cycles leaves a simple path with at least \(s_D=\lfloor D/(2R)\rfloor\) distinct edges when \(D\ge4R\). The enlarged squares are disjoint. For \(l\) specified such squares, enumerate the arc, starting vertex and first \(s_D\) edges in each and apply \eqref{eq:6.45}. The bound is
\begin{equation}\label{eq:6.47}
[M h(D+2R+1)^2\lambda^{s_D}]^l,\qquad
 \lambda=\Delta q_c\rho_0\beta/M .
\end{equation}
Repeated visits to a mark cause no problem since only the existence of a mark on each simple-path edge was used.

Otherwise a crossing hits the time grid at an actual strand, since all artificial steps occur at mark times. If at least half the selected squares hit the grid, some one time is hit by this same loop in at least \(n_0/(2M)\) squares. For \(n_0\ge8M\) take the largest even \(l\le n_0/(2M)\), so \(l\ge n_0/(4M)\). Enumerate the time, a subset of squares, and a site per square. By \eqref{eq:6.46}, Lemma~\ref{lem:6.9} and \eqref{eq:6.35}, the probability for a fixed square family is at most
\begin{equation}\label{eq:6.48}
(q_c/2) M\,2^{n_0}\,[h(D+1)^2D^{-p}]^l .
\end{equation}
These are unconditional union bounds. Neither the tree nor its times are conditioned upon.

Choose \(M\) so \(\lambda<1/4\), then \(p\) so \(\gamma(p-3)/(4M)>2C+4\) with \(C\) from the tree count. Finally choose \(D\) sufficiently large. When at least half miss the grid use \(2^{n_0}\) times the bracket in \eqref{eq:6.47} to the power \(n_0/2\). Its logarithm has a negative term of order \(Dn\). In \eqref{eq:6.48} the negative coefficient of \(n\log D\) beats the tree count by the choice of \(p\). After multiplication by \((2D)^{Cn}\) both bounds are \(O(e^{-c n})\). Small \(n_0\) is absorbed into the prefactor since \(D,M\) are now fixed. Use \(n>d/(4D)\) to prove \eqref{eq:6.44}. On a torus the path up to first reaching the required range and the local boxes can be lifted for sufficiently large periods. The linear count in Lemma~\ref{lem:6.8} also holds for periodic distances there, by using a bounded number of lifts for small boxes and the total count for larger boxes.
\end{proof}

\begin{proposition}[Realizations of the criterion]\label{prop:6.11}
The systems in Theorem~\ref{thm:6.3} admit the preceding construction, using two spin systems for \(SO(4)\) and conditioning on local representation labels for direct sums.

\end{proposition}
\begin{proof}
In the fundamental of \(SU(N)\), the matrices \(\sqrt2\,t^a\) together with \(I/\sqrt N\) form a Hilbert--Schmidt orthonormal basis. Completeness gives \(\sum_a t^a_{ij}t^a_{kl}=(\delta_{il}\delta_{jk}-\delta_{ij}\delta_{kl}/N)/2\). On the dual the Hermitian generators are \(-\overline{t^a}\). Thus
\begin{equation}\label{eq:6.49}
\sum_a t^a\otimes t^a=\tfrac12(P-I/N),\qquad
 \sum_a t^a\otimes(-\overline{t^a})=-\tfrac12(Q-I/N).
\end{equation}
Complex conjugating both factors gives the dual--dual case. The two signs in Theorem~\ref{thm:6.3} give the required nonnegative rates in \(-H\). On symmetric powers extend the total generator as the sum on the full tensor power. Each physical bond is then a sum over strand pairs, of total rate \(|b_e| k_u k_v/2\) for bilinear coefficient \(b_e\). The total generators commute with every local permutation. With \(\mathfrak S_k\) the symmetric group, the orthogonal projection at a site is
\begin{equation}\label{eq:6.50}
\mathsf S_k=(k!)^{-1}\sum_{\sigma\in\mathfrak S_k}P_\sigma .
\end{equation}
It suffices to insert the product of these projections once in the extended trace. The diagonal generator given by the first two colors has precisely the strand sum \eqref{eq:6.43} on a fundamental site and its negative on a dual site. Its Haar average vanishes by tracelessness in the fundamental and equivariance of the sum. The coordinate \(SU(2)\) acting on these two colors already suffices. A site with \(k_u=0\) has no strands.

For \(SU(2)\) the symmetric power with \(k=2S\) realizes spin \(S\). Conjugating one sign class by rotation through \(\pi\) about axis 2 sends the three fundamental generators to \(-\overline{t^a}\), as is seen on the Pauli matrices. In this basis the observable with positive strand signs is \(2\sigma_u S_u^3\) in physical coordinates. For spin \(1/2\) conditional color averaging gives exactly
\begin{equation}\label{eq:6.51}
\omega(S_u^3 S_v^3)=\tfrac14\sigma_u\sigma_v
       \mathbb P\{u,v\text{ on the same loop at the specified time}\}.
\end{equation}
For general spins, summing over \(k_u k_v\) strand choices and using rotational invariance bounds the absolute dot product correlation by \(3 k_u k_v/4\) times the probability of a common loop. This proves the assertion used in Proposition~\ref{prop:6.2}.

The sign and duality requirements for higher rank are substantive: neither the positive bilinear antiferromagnetic bond on two copies of the defining representation of \(SU(N)\) (\(N\ge 3\)) nor either sign of the vector bilinear on \(SO(N)\) (\(N\ge 5\)) admits an independent product orthonormal basis with nonnegative off-diagonal weights; see Theorems~\ref{thm:7.7} and~\ref{thm:7.8} in Appendix~\ref{app:obstructions}.

For \(SO(N)\) set \(L^{ab}=-i(E_{ab}-E_{ba})\), \(a<b\). The two kinds of matrix units in the expansion give
\begin{equation}\label{eq:6.52}
\sum_{a<b}L^{ab}\otimes L^{ab}
  =\sum_{a,b}E_{ab}\otimes E_{ba}
     -\sum_{a,b}E_{ab}\otimes E_{ab}=P-Q .
\end{equation}
The diagonal terms cancel. Positive swap and double-bar coefficients have total rate \(a_e+c_e\) and one strand. The real symmetric traceless \(D\) in \eqref{eq:6.43} has zero \(SO(N)\) average and is a sum of weights \(2,-2\) under rotation of coordinates 1 and 2, as conjugation rotates the diagonal difference into the symmetric off-diagonal matrix by twice the angle. A third coordinate completes the triple. This test need not be a Lie generator. By \eqref{eq:6.52} either nonzero pure bilinear sign has one negative coefficient in this realization. Also the rank-two traceless symmetric projector is \((I+P)/2-Q/N\), so the permutation seam alone would include the trace. The vector result does not assert positivity for such higher tensors.

For the two low ranks, identify the unit quaternions with \(SU(2)\). Conjugation on imaginary quaternions covers \(SO(3)\) with kernel \(\{\pm1\}\). Left and inverse right multiplication, \(x\mapsto p x q^{-1}\), act orthogonally on the four real coordinates. The kernel consists of \(p=q=\pm1\), since setting \(x=1\) forces equality and then \(p\) is central. In both cases the differential is injective and dimensions agree, so the image contains a neighborhood of the identity and equals the connected target. The finite-dimensional spin classification follows from \(S^\pm=S^1\pm iS^2\). In an irreducible module take a unit highest vector \(v\) for \(S^3\) of eigenvalue \(j\). The relations \([S^3,S^\pm]=\pm S^\pm\) and \([S^+,S^-]=2S^3\) give \(S^+(S^-)^m v=m(2j-m+1)(S^-)^{m-1}v\) by induction. The first zero in the lowering chain occurs at \(m=2j+1\), and its span up to that point is invariant. This identifies the module with the symmetric power of degree \(2j\), whose highest pure tensor generates all symmetric weight vectors. The central element \(-1\) acts by \((-1)^{2j}\), so the spins descending to \(SO(3)\) are integral. For the product, decompose under the first factor. The commuting second factor acts on the multiplicity spaces, so irreducibility requires one first-factor type with irreducible multiplicity space. Under
\begin{equation}\label{eq:6.53}
{\rm Spin}(4)=SU(2)_+\times SU(2)_-,\qquad
 V=V_{j_+}\otimes V_{j_-},\qquad j_++j_-\in\mathbb Z
\end{equation}
the last condition expresses trivial action of \((-1,-1)\). The two simple ideals are orthogonal for any invariant metric, since either is spanned by brackets and commutes with the other. On each simple ideal an invariant positive form is a positive multiple of the standard one, by irreducibility of the adjoint action. The bilinear Hamiltonian therefore splits as \(H_+\otimes I+I\otimes H_-\) with positive rescalings of the two spin couplings. The normalized Gibbs operator factors exactly. Each system satisfies \eqref{eq:6.44}, and a union bound uses the smaller rate.

For reducible spins decompose each site into irreducible spaces tensored with multiplicity spaces. The Hamiltonian preserves the local labels and is identity on multiplicities. The Gibbs trace without insertions is a positive mixture of the fixed-label traces weighted by multiplicities and partition functions. For equal-time block insertions on disjoint supports one takes their diagonal blocks before averaging. For general time strings a label can change at an insertion and change back at another time. We treat this point below.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:6.3}]
First fix the representations. Embed each physical block isometrically in its tensor power, and extend each insertion by zero on the orthogonal complement on its own support. This preserves norms and covariance and makes the insertion commute with the total symmetrizer. Place the seam at a time distinct from all insertions. Expand as in Proposition~\ref{prop:6.10}. For an uninserted graph \(\xi\), cut the strands at the prescribed positions and contract the resulting endpoints with the inserted matrices in their given time order. Divide by the uninserted color factor. Denote the resulting multilinear functional by \(F_\xi\). Untouched loops cancel. There are at most \(2K\) free endpoint indices, each matrix element is bounded by the operator norm, and division by the remaining color factor only decreases the bound. Thus
\begin{equation}\label{eq:6.54}
\omega_{\rm E}(\mathcal T A_X B_Y)=\mathbb E F_\xi(A_X,B_Y),
 \qquad |F_\xi|\le q_c^{2K}\prod_i\|A_i\|.
\end{equation}
No positivity of this functional with insertions is needed.

If no uncut loop meets both groups, rotate the entire first group independently. Along each segment the two endpoint matrices cancel by unitarity. A swap transports identical representations. The two pairings of a bar are separately invariant by \((U\otimes\bar U)\Omega_N=\Omega_N\), or by \((U\otimes U)\Omega_N=\Omega_N\) for real orthogonal \(U\). Seam permutations transport identical strands. This reasoning applies even if the two pairings at a single mark belong to different loops. In the spin antiferromagnet the physical rotations in the changed basis act by the conjugate representation on the transformed sublattice. For the product group the cancellation is performed separately in the two systems. Therefore the functional is unchanged by the simultaneous Haar average of the first tensor and vanishes if that average is zero. For a linear combination \(C=\sum_j C_j\) whose total Haar average vanishes while summands may have distinct supports, the physical identity embeds as the symmetrizer rather than the strand-space identity; accordingly, one either embeds every summand on the common union support of each slot (so \(F_\xi\) is strictly linear on the common physical block algebra before cutting strands) or equivalently rewrites \(C=\sum_j(C_j-\mathcal P_G C_j)\) in the physical algebra first, so each summand retains its own support and strand count \(K_j\), vanishes individually on every unlinked graph by invariance of \(F_\xi(\alpha_g(C_j),\cdot)\), and incurs at most a factor \(2\) in \eqref{eq:6.54} (absorbed into \(C_\beta\)).

A contributing graph consequently has a loop from a column of \(X\) to a column of \(Y\), of projected diameter at least \(d(X,Y)\). Apply \eqref{eq:6.44} and a union bound over \(\pi X\), and over the two factors when necessary. This proves \eqref{eq:6.11}. For bounded separations use \eqref{eq:6.3} and enlarge \(C_\beta\). In particular \(\omega(S_u^a S_v^b)=\delta_{ab}\,\omega(\mathbf S_u\cdot\mathbf S_v)/3\) in the spin systems, and the argument treats every nonzero total-spin component of a local block.

For fixed finite direct sums, label-preserving strings follow by taking diagonal blocks and averaging. To retain the norm bound in \eqref{eq:6.54}, for each fixed set of strand indices take the corresponding matrix elements as operators on the multiplicity spaces. Compression bounds their norms by the original norms. Their ordered product has normalized multiplicity trace bounded by the product of these norms, and rotations act trivially on the multiplicity spaces. To see that the same rate applies even to label-changing strings, assume \(d(X,Y)>2R\). Remove all bonds meeting \(X\cup Y\), writing \(H=H_0+V_X+V_Y\), with \(H_0\) acting on the complement. Expand the heat intervals in the removed bonds. The free normalized traces on \(X,Y\) can now be taken on their entire spaces. On the complement the labels are fixed throughout and may be averaged with their unperturbed Gibbs weights. Each added bond is a sum of a bounded number of simple tensors of bounded norm, with at most one exterior endpoint. The sum of products of norms in such a decomposition is uniformly bounded per bond. For a fixed ordered list of bonds and times, the operation taking the original \(X\) tensor to the tensor of exterior entries after tracing \(X\) intertwines rotations. This follows by conjugating every matrix on \(X\) in the trace and using invariance of each full bond, with its component sum still intact. Projection to fixed exterior labels also intertwines rotations. Hence the exterior \(X\) tensor still has zero Haar average. If it has no entries it is a scalar and must vanish. Otherwise its distance from the exterior \(Y\) group is at least \(d(X,Y)-2R\), and there are at most \(C|\pi X|\) possible first-group columns. If the second exterior group is empty use invariance of the complement.

Apply \eqref{eq:6.54} and its cancellation to this summed tensor. At order \(j\) the norm and strand costs of the extra entries are bounded by \(C^j\) times the original product of norms, for each list of bonds. There are at most \(C(|X|+|Y|)\) removed bonds. The ordered time integrals, summed over their interleavings with the fixed times, have volume \(\beta^j/j!\). Also \(Z_0/Z\le e^{\beta\|V_X+V_Y\|}\), by differentiating the log partition function along the perturbation. The resulting extra prefactor is at most \(\exp(C_\beta(|X|+|Y|))\), with no change in the rate. For equal-time groups on disjoint supports, a label change within a single block has zero trace and the direct diagonal-block argument suffices. All these finite-volume bounds pass to the indicated limits by testing fixed strings first.

Finally, we record the remaining assertions of Theorem~\ref{thm:B-main}, namely the conclusions of Theorem~\ref{thm:A}(i) and (iv) (with color factor \(q_c^{2K}\) replacing \(2^{2K}\) in \eqref{eq:1.9}, where \(q_c=N\) for \(SU(N)\) and \(SO(N)\) vector models and \(q_c=2\) for \(SO(3)/SO(4)\)) for the three quantum classes. For Theorem~\ref{thm:A}(i), the distinct-atom deletion bound \(|\Delta L|\le 1\) behind \eqref{eq:6.45} supplies the same factorial moment estimates \eqref{eq:5.17} as in Lemma~\ref{lem:5.5}, so Proposition~\ref{prop:5.8} applies verbatim with \eqref{eq:6.44} to give local diagram tightness, pass \eqref{eq:6.44} to every local weak limit of the marked diagrams, and prove almost-sure absence of infinite loop components. For \(SO(4)\) this applies jointly to the two independent loop families with a union bound over the two factors; for fixed finite direct sums, including the site-label configuration (in the compact product topology of the finite discrete site-label sets) as an additional local coordinate yields joint local tightness and passes \eqref{eq:6.44} and finiteness of all loops to every local diagram limit by averaging over site labels. For the several-group forest bound \eqref{eq:1.9} (with \(q_c^{2K}\) in place of \(2^{2K}\)), in the single-loop-family models (\(SU(N)\), \(SO(N)\), and irreducible \(SO(3)\)) Proposition~\ref{prop:5.10} applies verbatim using \eqref{eq:6.44} and \eqref{eq:6.54} (with its general color weight \(q_c^{2K}\) and embedding general linear combinations on common slot supports as above so \(F_\xi\) is multilinear on the common physical tensor algebra). For irreducible \(SO(4)\), define the group-adjacency graph by joining two groups whenever either an uncut \(+\)-loop or an uncut \(-\)-loop meets both; on each connected component \(C\), rotating all insertions in \(C\) simultaneously by an independent \((g_C^+,g_C^-)\in SU(2)_+\times SU(2)_-\) leaves every uncut pairing invariant in both families separately, so Haar averaging enforces an \(SO(4)\)-admissible component partition, and when \(r_*>0\) the longest spanning-forest edge is witnessed by an actual \(+\)- or \(-\)-loop of projected diameter at least \(r_*\), giving \eqref{eq:1.9} via \eqref{eq:6.44} and \eqref{eq:6.54} with \(q_c=2\) and a union-bound factor \(2\) absorbed into \(C_\beta\). For fixed finite direct sums with label-preserving insertions, conditioning on each global irreducible site-label assignment \(\boldsymbol\alpha\) commutes with the physical \(G\)-action and hence with every block projection \(\mathcal P_G^B\); thus every \(\boldsymbol\alpha\)-admissible partition is globally admissible (forcing the correlation to vanish if none exists globally, and giving \(r_*(\boldsymbol\alpha)\ge r_*\) otherwise), and averaging the fixed-label forest bound via the normalized multiplicity-space compression bound above establishes the \(q_c^{2K}\) forest bound \eqref{eq:1.9}, which passes to limits along fixed local strings. This completes the proof of Theorem~\ref{thm:6.3}, the quantum part of Theorem~\ref{thm:B-main}, and hence the input to Theorem~\ref{thm:6.1}.
\end{proof}

\section{Structural obstructions and sharpness boundaries}\label{app:obstructions}

This appendix establishes four exact mathematical boundaries governing the mechanisms of the paper: (i) exact infinite-range heat-kernel couplings in the spin-$\tfrac12$ coherent-state POVM classicalization of the ferromagnetic Heisenberg model on every finite connected simple graph (for distinct vertices $x\ne y$ at the all-north-pole configuration, blocking direct reduction to finite-range classical theorems); (ii) complete product-basis sign-problem obstructions for $SU(N\ge 3)$ same-fundamental antiferromagnets and $SO(N\ge 5)$ vector bilinears (explaining the sharp representation scope of Appendix~\ref{app:higher-rank}); (iii) nonvanishing fixed-center half-plane dimer wavelet limits (for all $b\ne 0$) and optimality of the $\ell^2$ scale exponent in Section~\ref{sec:wavelet}; and (iv) a four-spin boundary-bond obstruction to general KMS loop positivity.

\subsection{Exact coherent-state measurements and infinite-range interactions}

\begin{proposition}[Exact coherent-state moments]\label{prop:7.3}
For \(n\) on the unit sphere let \(|n\rangle\) be the normalized eigenvector of \(n\cdot\mathbf S\) of eigenvalue \(S\), defined up to phase. With surface area measure \(d\Omega\), the positive operator-valued measure
\begin{equation}\label{eq:7.8}
E(dn)=(2S+1)|n\rangle\langle n|\,\frac{d\Omega(n)}{4\pi}
\end{equation}
satisfies
\begin{equation}\label{eq:7.9}
\int E(dn)=I,\qquad \int n^a E(dn)=\frac{S^a}{S+1}.
\end{equation}
Consequently \(d\mu(\mathbf n)=\operatorname{Tr}(\rho\bigotimes_x E(dn_x))\) is a probability measure and, for \(x\ne y\),
\begin{equation}\label{eq:7.10}
\omega(S_x^a S_y^b)=(S+1)^2\mathbb E_\mu[n_x^a n_y^b].
\end{equation}

\end{proposition}
\begin{proof}
Realize spin \(S\) as the symmetric power of \(2S\) spin halves. For \(p=(1+n^3)/2\), the one-spin up probability is \(p\), and expansion of the tensor power gives
\[
|\langle S,m\mid n\rangle|^2
   =\binom{2S}{S+m}p^{S+m}(1-p)^{S-m}.
\]
The azimuthal integral eliminates matrix elements between distinct \(m\)'s for both \(1\) and \(n^3\). The remaining uniform spherical measure is \(dp\) on \([0,1]\). The beta integral of the displayed expression is \(1/(2S+1)\). After normalization its mean of \(p\) is \((S+m+1)/(2S+2)\), giving mean \(m/(S+1)\) for \(2p-1\). Rotation gives the other components. Tensor integration proves \eqref{eq:7.10}. A rotation-invariant state gives a rotation-invariant measure. For the zero-field bilinear Gibbs state, simultaneous time reversal preserves the Hamiltonian and sends each projector to the one at \(-n\). The real probability weights are therefore invariant under inversion as well.

For disjoint blocks one can first measure the total-spin label \(j\) in the decomposition into spin spaces \(V_j\) tensored with multiplicity spaces. Apply \eqref{eq:7.8} on \(V_j\) and the identity on its multiplicity space. Output \((j+1)n\) for \(j>0\) and zero for \(j=0\). Its first moment operator is exactly the block total by \eqref{eq:7.9} on each summand. Products on distinct blocks thus reproduce all cross-block second moments.
\end{proof}

\begin{theorem}[Three-site dependence and arbitrary interaction distance]\label{thm:7.4}
For spin \(1/2\) on a finite connected simple graph \(G=(V,E_G)\) take \(H=-J K\), \(J>0\), and set
\begin{equation}\label{eq:7.11}
K=\sum_{uv\in E_G}h_{uv},\qquad t=\beta J,\qquad
 \Phi(\mathbf n)=\log\langle\mathbf n|e^{tK}|\mathbf n\rangle,\qquad
 |\mathbf n\rangle=\bigotimes_{x\in V}|n_x\rangle .
\end{equation}
This is the log density of the measurement up to a constant. On the three-site chain it has irreducible three-site dependence for every \(t>0\). On general graphs it has a nonzero mixed angular derivative for every pair of distinct vertices and every \(t>0\).

\end{theorem}
\begin{proof}
First replace \(tK\) on the chain by \(s h_{12}+w h_{23}\). At zero the mixed derivative of the exponential is the symmetrized product of the two bonds. Write \(\langle\cdot\rangle_{\mathbf n}\) for the product vector expectation. Using \(\{S^a,S^b\}=\delta_{ab}I/2\) and \(\langle S_x^a\rangle_{\mathbf n}=n_x^a/2\) gives
\begin{equation}\label{eq:7.12}
\left.\partial_s\partial_w\Phi\right|_{s=w=0}
 =\tfrac12\langle\{h_{12},h_{23}\}\rangle_{\mathbf n}
     -\langle h_{12}\rangle_{\mathbf n}\langle h_{23}\rangle_{\mathbf n}
 =\frac{n_1\cdot n_3-(n_1\cdot n_2)(n_2\cdot n_3)}{16}.
\end{equation}
To test irreducibility at fixed \(s=w=t>0\), write \(P_{ij}\) for interchange of the two factors. The triplet and singlet eigenvalues give \(h_{ij}=P_{ij}/2-I/4\). Already for a single edge, \(P_{ij}^2=I\) and \(\langle P_{ij}\rangle_{\mathbf n}=|\langle n_i|n_j\rangle|^2=(1+n_i\cdot n_j)/2\) give weight
\[
e^{-t/4}\left(\cosh(t/2)+\frac{1+n_i\cdot n_j}{2}\sinh(t/2)\right).
\]
Its logarithm is strictly concave in \(n_i\cdot n_j\) for \(t>0\). On the chain, after removal of \(e^{-t/2}\) the exponential is a sum of permutations with nonnegative weights, obtained by expanding \(e^{t(P_{12}+P_{23})/2}\). The weights of \(P_{12},P_{23}\) are equal by reflection and strictly positive by the linear term. The two three-cycles have equal weights by reversing words. Since \(\bigwedge^3\mathbb C^2=0\), the alternating sum of the six permutations vanishes. Thus the sum of the two cycles equals \(P_{12}+P_{23}+P_{13}-I\). Using the single-edge overlap and absorbing the scalar factor gives
\begin{equation}\label{eq:7.13}
e^\Phi=a+b(n_1\cdot n_2+n_2\cdot n_3)+c\,n_1\cdot n_3,
 \qquad b>0.
\end{equation}
Let \(\Delta_1,\Delta_3\) take the value at \(e_3\) minus the value at \(-e_3\) in the indicated slot. Let \(\Delta_2\) take the value at \(e_3\) minus the value at \(e_1\), where \(e_j\) are coordinate unit vectors. In \(\Delta_1\Delta_3\Phi\), the opposite endpoint choices give weight \(a-c\) for either middle direction. The equal endpoint choices give \(a+c\pm2b\) for the first middle direction and \(a+c\) for the second. All these weights are strictly positive. Hence
\begin{equation}\label{eq:7.14}
\Delta_1\Delta_2\Delta_3\Phi
     =\log\left(1-\frac{4b^2}{(a+c)^2}\right)<0 .
\end{equation}
Every sum of terms depending on at most two sites has zero such difference.

For the distance assertion, put all spins at the north pole. Rotate \(x\ne y\) independently about the second axis by \(\theta_x,\theta_y\), using the spinor \(\cos(\theta/2)|\uparrow\rangle+\sin(\theta/2)|\downarrow\rangle\). Let \(|F\rangle\) be the all-up vector and \(|x\rangle\) the vector with only \(x\) down. Write \(\lambda=|E_G|/4\). Each incident exchange moves the single down spin to its neighbor, while nonincident exchanges fix it. Thus
\begin{equation}\label{eq:7.15}
K|F\rangle=\lambda|F\rangle,\qquad
 (K-\lambda I)|x\rangle=\tfrac12\sum_{z\sim x}(|z\rangle-|x\rangle)
                         =-\tfrac12\Delta_G|x\rangle ,
\end{equation}
where \(\Delta_G\) is degree minus adjacency. The first derivatives of the ket at zero are \(|x\rangle/2,|y\rangle/2\), and the mixed derivative is a double flip divided by four. Conservation of total \(S^3\) kills all matrix elements between the vacuum and either flip sector. Thus the weight has zero first derivatives, and only the two terms with one derivative on each side survive in its mixed derivative. The one-flip matrix is real symmetric. Dividing by the vacuum weight \(e^{t\lambda}\) gives
\begin{equation}\label{eq:7.16}
\left.\partial_{\theta_x}\partial_{\theta_y}\Phi\right|_0
       =\tfrac12\langle x|e^{-t\Delta_G/2}|y\rangle>0 .
\end{equation}
Indeed, for maximum degree \(D\) the matrix \(U=I-\Delta_G/D\) is stochastic, and the heat kernel is \(e^{-tD/2}\sum_{k\ge0}(tD/2)^k U^k/k!\). If the graph distance is \(d\), the terms before \(d\) vanish and any shortest path contributes \(D^{-d}\) to \(U^d_{xy}\). The derivative is at least \(e^{-tD/2}(t/2)^d/(2d!)\) and at most \(\tfrac12\mathbb P\{\operatorname{Pois}(tD/2)\ge d\}\).

A sum of potentials of diameter at most \(R\) has zero mixed difference at two sites farther apart than \(R\), even for nonsmooth individual potentials. Such a difference cannot vanish identically near a point with derivative \eqref{eq:7.16}. Hence there is no volume-independent finite interaction radius for this exact log density on graphs of unbounded diameter. The heat-kernel bounds evaluate the derivative at the aligned configuration only. Summability of the full family of effective interactions and finite-range realizations with auxiliary variables are separate issues.
\end{proof}

\subsection{Product-basis obstructions for non-Abelian bonds}

Use the standard real structure on \(\mathbb C^N\), complex conjugation \(v\mapsto\bar v\), and an inner product linear in the second variable. With \(e_i\) the standard basis and \(E_{ij}=|e_i\rangle\langle e_j|\), set
\begin{equation}\label{eq:7.25}
P(\xi\otimes\zeta)=\zeta\otimes\xi,\qquad
 \Omega=\sum_{i=1}^N e_i\otimes e_i,\qquad Q=|\Omega\rangle\langle\Omega|.
\end{equation}
In particular \(Q^2=NQ\). For a bond Hamiltonian \(H_e\) the generator tested for nonnegative off-diagonal entries is \(-H_e\). Adding a scalar matrix and multiplying by a positive constant do not affect this test. The bases at the endpoints may be chosen independently and may be complex.

\begin{theorem}[Two fundamental representations of \(SU(N)\)]\label{thm:7.7}
For \(N\ge3\) a positive bilinear antiferromagnetic bond between two copies of the fundamental representation admits no product basis in which every off-diagonal entry of its negative is nonnegative real.

\end{theorem}
\begin{proof}
Take traceless Hermitian generators \(t^a\) normalized by \(\operatorname{Tr}(t^a t^b)=\delta_{ab}/2\). The matrices \(I/\sqrt N,\sqrt2\,t^a\) are an orthonormal basis for the complex matrix space with the Hilbert-Schmidt inner product. Expanding matrix units in this basis and using Hermiticity gives
\begin{equation}\label{eq:7.26}
2\sum_a (t^a)_{ik}(t^a)_{jl}
   =\delta_{il}\delta_{jk}-\delta_{ik}\delta_{jl}/N,\qquad
 \sum_a t^a\otimes t^a=\tfrac12(P-I/N).
\end{equation}
Thus the required test is that for \(-P\). For endpoint bases \(u_i,v_j\) put \(U_{ij}=\langle u_i,v_j\rangle\). The matrix \(U\) is unitary and
\begin{equation}\label{eq:7.27}
P_{ij,kl}=\langle u_i\otimes v_j,P(u_k\otimes v_l)\rangle
            =U_{il}\overline{U_{kj}} .
\end{equation}
Some permutation \(\pi\) has \(z_i=U_{i,\pi(i)}\ne0\) for all \(i\), since the determinant expansion has nonzero sum. For \(i\ne k\), take \(l=\pi(i)\), \(j=\pi(k)\). Both indices change. Nonnegativity for \(-P\) forces \(z_i\overline{z_k}\) to be a strictly negative real number for every distinct pair. The product of these numbers around any three distinct indices would be negative, whereas it equals the positive squared modulus of the product of the three \(z\)'s. This contradiction proves the assertion.
\end{proof}

A matrix element changing both endpoints receives zero contribution from every other edge of a simple graph, since at least one changed factor is untouched. Also, changing one representation to the dual changes the bond itself. Partial transposition of \eqref{eq:7.26} and the minus sign in the dual generators give \(\sum_a t^a\otimes(-\overline{t^a})=-(Q-I/N)/2\). This explains the different sign test for that bond.

\begin{theorem}[Vector bilinear of \(SO(N)\), both signs]\label{thm:7.8}
For \(N\ge5\) and \(\epsilon\in\{1,-1\}\), no independent orthonormal bases on the two endpoints make all off-diagonal entries of \(K=\epsilon(P-Q)\) nonnegative real. This is the vector bilinear up to its overall signed scale. Indeed, for \(L^{ab}=-i(E_{ab}-E_{ba})\),
\begin{equation}\label{eq:7.28}
\sum_{a<b} L^{ab}\otimes L^{ab}
   =\sum_{a\ne b}(E_{ab}\otimes E_{ba}-E_{ab}\otimes E_{ab})=P-Q .
\end{equation}

\end{theorem}
\begin{proof}
Suppose such bases \(u_i,v_j\) exist. We first determine their possible lines, then their phases.

\textbf{Step 1. Diagonal compressions.} Both partial traces of \(P\) and of \(Q\) are \(I\), so both partial traces of \(K\) vanish. For \(i\ne k\), all the numbers \(K_{ij,kj}\) are nonnegative real and sum to zero over \(j\). Each vanishes. The same argument gives \(K_{ij,il}=0\) for \(j\ne l\). Compressing \(P\) and \(Q\) at the second factor against \(v_j\) yields respectively \(|v_j\rangle\langle v_j|\) and \(|\bar v_j\rangle\langle\bar v_j|\). Thus, writing
\begin{equation}\label{eq:7.29}
D(v)=|v\rangle\langle v|-|\bar v\rangle\langle\bar v|,
 \qquad
 D(v_j)\ \text{is diagonal in }(u_i),\qquad
 D(u_i)\ \text{is diagonal in }(v_j),
\end{equation}
we have two simultaneous families of constraints.

\textbf{Step 2. Common conjugate pairs.} A unit vector \(v\) is proportional to a real vector exactly when \(v\) and \(\bar v\) are collinear. Otherwise \(D(v)\) vanishes off \(\operatorname{span}\{v,\bar v\}\), has trace zero and has squared Hilbert-Schmidt norm
\[
\operatorname{Tr}(D(v)^2)=2(1-|\langle v,\bar v\rangle|^2)>0 .
\]
Its two nonzero eigenvalues are simple and opposite. Since \(\overline{D(v)}=-D(v)\), conjugation interchanges the two eigenlines, which are orthogonal by Hermiticity. If some \(v_j\) is of this type, \eqref{eq:7.29} forces two of the \(u_i\) lines to be the lines of an orthonormal pair \(a,\bar a\). The operator \(D(a)\) is unchanged by rephasing \(a\), and has \(a,\bar a\) as eigenvectors with simple eigenvalues \(1,-1\). By the second constraint the \(v_j\) basis contains those same two lines. The argument also starts with a nonreal line of the first basis by interchanging the endpoints.

The common plane is invariant under conjugation, as is its orthogonal complement. Removing its two lines from each basis leaves \eqref{eq:7.29} on this complement, since \(D(v)\) for a remaining vector is supported there. Repetition terminates with common, mutually orthogonal conjugate pairs and a residual space in which every line of both bases is real up to phase. After rephasing, the remaining bases are real orthonormal bases of the same real space. They need not coincide.

\textbf{Step 3. Relative phases.} Relabel the two bases to use identical labels and identical unphased vectors on every common pair. Write \(u_i=e^{i\alpha_i}u_i^0\), \(v_j=e^{i\theta_j}v_j^0\), taking all residual vectors real. Then
\begin{equation}\label{eq:7.30}
\begin{aligned}
 K_{ij,kl}&=\epsilon e^{i(\alpha_k-\alpha_i+\theta_l-\theta_j)}B_{ij,kl},\\
 B_{ij,kl}&=\langle u_i^0,v_l^0\rangle\langle v_j^0,u_k^0\rangle
   -\langle u_i^0,\overline{v_j^0}\rangle
                     \langle\overline{v_l^0},u_k^0\rangle .
 \end{aligned}
\end{equation}
For the second term use \(\langle u\otimes v,\Omega\rangle=\langle u,\bar v\rangle\). Whenever two off-diagonal \(B\)'s below are nonzero and opposite, the corresponding \(K\)'s must both be positive real with the same modulus. The ratio of their phase factors must therefore equal \(-1\) for either sign of \(\epsilon\). The first-factor phases cancel in every comparison.

\begin{itemize}
\item For distinct common pairs \(a,\bar a\) and \(b,\bar b\), orthogonality in \eqref{eq:7.30} gives \(B_{ab,ba}=1\) and \(B_{a\bar a,b\bar b}=-1\). The second-factor exponents are \(\theta_a-\theta_b\) and \(\theta_{\bar b}-\theta_{\bar a}\). Hence
\begin{equation}\label{eq:7.31}
e^{i(\theta_a+\theta_{\bar a})}=-e^{i(\theta_b+\theta_{\bar b})}.
\end{equation}

\item Write \(r_{kj}=\langle u_k^0,v_j^0\rangle\) on the real remainder. For a residual column \(j\), choose a row \(k\) with \(r_{kj}\ne0\), possible because the column has norm one. For any common pair \(a,\bar a\), equation \eqref{eq:7.30} gives \(B_{aj,ka}=r_{kj}\) and \(B_{a\bar a,kj}=-r_{kj}\). The second-factor exponents are \(\theta_a-\theta_j\) and \(\theta_j-\theta_{\bar a}\). Thus
\begin{equation}\label{eq:7.32}
e^{i(\theta_a+\theta_{\bar a})}=-e^{2i\theta_j}.
\end{equation}

\item Two different real columns \(j,l\) are linearly independent. Hence some rows \(i,k\) have \(r_{il}r_{kj}-r_{ij}r_{kl}\ne0\). This is \(B_{ij,kl}\), and \(B_{il,kj}\) is its negative. The exponents are \(\theta_l-\theta_j\) and \(\theta_j-\theta_l\), so
\begin{equation}\label{eq:7.33}
e^{2i\theta_j}=-e^{2i\theta_l}.
\end{equation}
\end{itemize}

Assign one unit complex number \(e^{i(\theta_a+\theta_{\bar a})}\) to each common pair and one \(e^{2i\theta_j}\) to each real column. Equations \eqref{eq:7.31}-\eqref{eq:7.33} say that any two of these numbers are opposite. Three are impossible since the last two would both be the negative of the first. There are at most two items, each accounting for at most two complex dimensions. This forces \(N\le4\), a contradiction.
\end{proof}

\begin{corollary}[The six-dimensional representation of \(SU(4)\)]\label{cor:7.9}
Both signs of the bilinear on two copies of \(\bigwedge^2\mathbb C^4\) have the obstruction of Theorem~\ref{thm:7.8}.

\end{corollary}
\begin{proof}
Give the exterior square its induced Hermitian form and fix the standard unit volume form \(\mathrm{vol}\). Define the antilinear star by \(\xi\wedge *\zeta=\langle\zeta,\xi\rangle\,\mathrm{vol}\). On the orthonormal basis of two-fold wedges it sends each wedge to its complementary wedge with the orientation sign. The two complementary signs agree since \(2\cdot2\) is even, so \(*^2=I\) and the map is antiunitary. Both forms in the definition are preserved by \(SU(4)\), hence the action commutes with star. The fixed real space has dimension six since any vector \(w\) splits as \((w+*w)/2+i(w-*w)/(2i)\) with both real components fixed. The group acts there orthogonally, with determinant one by connectedness.

The derivative is nonzero, as seen from the action of \(\operatorname{diag}(i,-i,0,0)\) on \(e_1\wedge e_3\). Its kernel is an ideal of the simple Lie algebra \(\mathfrak{su}(4)\), so the derivative is injective. Both real Lie algebras have dimension fifteen, giving an isomorphism onto \(\mathfrak{so}(6)\). Positive invariant inner products are proportional here. Indeed the positive self-adjoint operator relating any two commutes with the adjoint action, so each eigenspace is an ideal. Thus, in an orthonormal basis of the fixed real space, contraction of Hermitian generators is a positive multiple of \eqref{eq:7.28} with \(N=6\). Theorem~\ref{thm:7.8} applies.
\end{proof}

For any fixed product basis, entrywise nonnegativity of \(e^{-sH_e}\) for all sufficiently small \(s>0\) implies the off-diagonal sign test by taking the right derivative at zero. Theorems~\ref{thm:7.7} and~\ref{thm:7.8} therefore exclude such a positive physical product-basis expansion. They decide neither the existence of representations with auxiliary variables nor the decay of correlations in these models.

\subsection{Lattice cancellation and sharpness of the scale square sum}

Let \(\chi\in C_c^\infty(\mathbb R^2)\) be real and \(F_j=\partial_j\chi\). Use \(\widehat f(\xi)=\int_{\mathbb R^2} e^{-2\pi i\xi\cdot u}f(u)\,du\). For a field \(D_{ij}(x)\) on the lattice, define the continuous-center averages
\begin{equation}\label{eq:7.34}
A_{r,z,ij}=r^{-2}\sum_{x\in\mathbb Z^2}
                 F_j((x-z)/r)D_{ij}(x),\qquad z\in\mathbb R^2,\quad r\ge1.
\end{equation}
The indices \(i,j\) range over the two coordinate directions. The same field is used at every scale. For operators and a state \(\nu\), we use the Hilbert seminorm \(\|B\|_2^2=\nu(B^*B)\), passing to the Hilbert space after quotienting the null vectors. In particular \(|\nu(B)|\le\|B\|_2\).

\begin{proposition}[Exact sampling error]\label{prop:7.10}
For a constant coefficient the relevant lattice sum is
\begin{equation}\label{eq:7.35}
r^{-2}\sum_{x\in\mathbb Z^2}\partial_j\chi((x-z)/r)
     =\sum_{n\in\mathbb Z^2\setminus\{0\}}
           e^{-2\pi i n\cdot z}\,2\pi i r n_j\widehat\chi(rn).
\end{equation}
It is \(O_M(r^{-M})\) uniformly in \(z\) for every \(M>0\), but it need not vanish.

\end{proposition}
\begin{proof}
Periodize \(f(u)=r^{-2}F_j((u-z)/r)\) with period one in each coordinate. Integration over one period gives the Fourier coefficient \(\widehat f(n)=e^{-2\pi i n\cdot z}\widehat F_j(rn)\). The smooth periodization has an absolutely convergent Fourier series, whose value at zero gives \eqref{eq:7.35} since \(\widehat F_j(\xi)=2\pi i\xi_j\widehat\chi(\xi)\). The zero coefficient vanishes. For any \(P>2\) the other coefficients are bounded by \(C_P r^{-P}|n|^{-P}\) by integration by parts. Take \(P\ge M\) and sum.

Choose the normalized radial bump
\begin{equation}\label{eq:7.36}
\chi(u)=a\exp\left(-\frac{4|u|^2}{1-4|u|^2}\right)
                \mathbf 1_{\{|u|<1/2\}},\qquad \int\chi=1,
\end{equation}
with value zero outside the open disk and \(a>0\). All derivatives vanish at the boundary by exponential decay in \(1/(1-4|u|^2)\) (shrinking the disk radius slightly inside \((-1/2,1/2)^2\) and rescaling by~\eqref{eq:3.23} preserves the positive small-frequency cosine integral below and the identical \(\ell^p\) divergence in Theorem~\ref{thm:7.12}). For \(r=1\), \(z=(1/4,0)\), only the origin contributes. Inside the disk \(F_1(u)=-8u_1\chi(u)/(1-4|u|^2)^2\). Consequently
\begin{equation}\label{eq:7.37}
\sum_x \partial_1\chi(x-z)=\frac{32a}{9}e^{-1/3}>0 .
\end{equation}
\end{proof}

\begin{example}[A nonvanishing mean at a fixed center]\label{ex:7.11}
Keep \eqref{eq:7.36}. On \(\mathbb Z^2\) take spin \(1/2\) and put the same antiferromagnetic coupling \(b>0\) on
\begin{equation}\label{eq:7.38}
(2n,y)\longleftrightarrow(2n+1,y),\qquad n=0,1,\ldots,\quad y\in\mathbb Z .
\end{equation}
Every other coupling is zero. This is a bounded nearest-neighbor interaction. The state \(\nu\) is the product of the two-site Gibbs states and the normalized traces of the remaining isolated spins, with no exterior insertion. Every local calculation stabilizes in finite boxes containing the relevant complete dimers.

Here is the filtered current and its angular derivative explicitly. For a bond \(uv\) oriented to the right let \(t=\beta b\) and \(J^1_{uv}=-t(S_u^2 S_v^3-S_u^3 S_v^2)\). For a finite Gibbs density define \(\widehat J\) by the unique solution of
\begin{equation}\label{eq:7.39}
\tfrac12(\rho\widehat J+\widehat J\rho)
   =\int_0^1 \rho^{1-s}J\rho^s\,ds,\qquad
 \widehat J_{mn}=\mathcal F\big(\beta(E_m-E_n)/2\big)J_{mn},\qquad
 \mathcal F(q)=\frac{\tanh q}{q},\quad \mathcal F(0)=1 .
\end{equation}
Indeed in the energy basis the integral multiplies \(J_{mn}\) by \((p_m-p_n)/(\log p_m-\log p_n)\), with \(p_m=e^{-\beta E_m}/\operatorname{Tr}e^{-\beta H}\) and the continuous value \(p_m\) at equality. Division by \((p_m+p_n)/2>0\) gives the formula. A current on one isolated dimer leaves every spectator factor unchanged. Interchange of its endpoints negates \(J^1_{uv}\), so it has matrix elements only between singlet and triplet. The energy difference has modulus \(b\). Hence \(\widehat J^1_{uv}=\mathcal F(t/2)J^1_{uv}\).

For a horizontal bond anchored at \(x=u\), the first spatial moment of the same-axis derivative multiplied by \((d_e)_1=-1\) as in \eqref{eq:3.44} is
\begin{equation}\label{eq:7.40}
\begin{aligned}
 D_{11}(u)
 &= i\sum_z(z_1-u_1)[S_z^1,\widehat J^1_{uv}]
   =i[S_v^1,\widehat J^1_{uv}]\\
 &=-t\mathcal F(t/2)(S_u^2 S_v^2+S_u^3 S_v^3).
 \end{aligned}
\end{equation}
The reduction uses \(v=u+e_1\) and support on the dimer. The last equality uses \([S^1,S^3]=-iS^2\) and \([S^1,S^2]=iS^3\). The derivative against a constant angle vanishes since \(S_u^1+S_v^1\) commutes with the current. At all other anchors set \(D_{11}=0\), as their rightward current vanishes. On an isolated spin-\(1/2\) antiferromagnetic dimer with singlet energy \(-3b/4\) and triplet energy \(b/4\), rotational invariance gives \(\omega(S_u^2 S_v^2)=\omega(S_u^3 S_v^3)=(1-e^t)/(4(e^t+3))\); thus the expectation on each occupied anchor is
\begin{equation}\label{eq:7.41}
d_t=\nu(D_{11}(u))=\tanh(t/2)\frac{e^t-1}{e^t+3}>0 .
\end{equation}
At the interface the mesh sizes of the two sums in \eqref{eq:7.34} are \(2/r\) and \(1/r\). Riemann convergence for the compactly supported derivative and then the fundamental theorem of calculus give
\begin{equation}\label{eq:7.42}
\begin{aligned}
 \lim_{r\to\infty}\nu(A_{r,0,11})
  &=\lim_{r\to\infty}\frac{d_t}{r^2}
       \sum_{n\ge0,\,y\in\mathbb Z}F_1(2n/r,y/r)\\
  &=\frac{d_t}{2}\int_0^\infty\!\!\int_{\mathbb R}\partial_1\chi(s,y)\,dy\,ds\\
  &=-\frac{d_t}{2}\int_{\mathbb R}\chi(0,y)\,dy<0 .
 \end{aligned}
\end{equation}
Thus even the limiting pointwise mean cancellation fails. In particular the dyadic square sum of the means at this single center is infinite. The issue persists after the constant-coefficient sampling error has become arbitrarily small. The same calculation applies verbatim to every nonzero dimer coupling \(b\ne 0\) (both antiferromagnetic and ferromagnetic) and every smooth bump \(\chi\in C_c^\infty((-1/2,1/2)^2)\) positive at the origin: by~\eqref{eq:1.16}, the anchor expectation equals \(\mu_b=\omega((\widehat J_e^1)^2)=\frac{e^{\beta b}+1}{e^{\beta b}+3}\tanh^2(\beta b/2)=\tanh(\beta b/2)\frac{e^{\beta b}-1}{e^{\beta b}+3}>0\), giving the nonzero limit \(-\frac{\mu_b}{2}\int_{\mathbb R}\chi(0,y)\,dy\ne 0\).

\end{example}
\begin{theorem}[Spatially averaged square sum and optimal exponent]\label{thm:7.12}
Let \(D_{ij}\) be finitely supported Hilbert-space valued fields and let \(\mathcal R=\{2^k:k=0,1,\ldots\}\). For \(L\ge1\), define \(b_r\ge0\) by the first formula below. The second gives a uniform bound on the sum over scales.
\begin{equation}\label{eq:7.43}
b_r^2=L^{-2}\sum_{i,j}\int_{\mathbb R^2}\|A_{r,z,ij}\|_2^2\,dz ,
 \qquad
 \sum_{r\in\mathcal R} b_r^2
 \le C_\chi L^{-2}\sum_{i,j,x}\|D_{ij}(x)\|_2^2 .
\end{equation}
In particular the sum is bounded uniformly for bounded fields on \(O(L^2)\) sites, including zero extensions of fields cut off at a boundary. For the bump \eqref{eq:7.36}, no uniform bound on \(\sum_r b_r^p\) holds in this class for \(0<p<2\), even for the scalar expectations of currents differentiated as in \eqref{eq:7.40}.

\end{theorem}
\begin{proof}[Proof of the upper bound]
Fix \(i,j\) and let \(\mathcal D(\theta)=\sum_x D_{ij}(x)e^{-2\pi i x\cdot\theta}\). Fourier transformation in \(z\) sends the summand in \eqref{eq:7.34} to \(e^{-2\pi i x\cdot\xi}\widehat F_j(-r\xi)D_{ij}(x)\) by the substitution \(z=x-ru\). The values lie in a finite-dimensional span, so scalar Plancherel in each component and periodicity of \(\mathcal D\) give exactly
\begin{equation}\label{eq:7.44}
\int_{\mathbb R^2}\|A_{r,z,ij}\|_2^2\,dz
 =\int_{[-1/2,1/2)^2}\|\mathcal D(\theta)\|_2^2
       \sum_{n\in\mathbb Z^2}|\widehat F_j(-r(\theta+n))|^2\,d\theta .
\end{equation}
At low frequency the derivative gives a zero, and at high frequency smoothness gives \(|\widehat F_j(\xi)|\le C\min(|\xi|,|\xi|^{-2})\) for \(\xi\ne0\). On the \(n=0\) branch the sum over \(r\) is zero at \(\theta=0\). Else split at \(r|\theta|=1\). The bounds on the two sums are geometric, with summands \(C(r|\theta|)^2\) below and \(C(r|\theta|)^{-4}\) above, uniformly summable in \(\theta\). For \(n\ne0\), each nonzero coordinate satisfies \(|n_k+\theta_k|\ge |n_k|/2\), so \(|n+\theta|\ge|n|/2\). Thus the remaining double sum is bounded by
\begin{equation}\label{eq:7.45}
C\sum_{r\in\mathcal R} r^{-4}\sum_{n\ne0}|n|^{-4}<\infty .
\end{equation}
Integrate the resulting uniform bound against \(\|\mathcal D\|_2^2\). Orthogonality of the lattice characters gives \(\int_{[-1/2,1/2)^2}\|\mathcal D\|_2^2=\sum_x\|D_{ij}(x)\|_2^2\), which proves \eqref{eq:7.43} after summation. The same bound holds if one integrates over a smaller region of centers. No subtraction of site-dependent means is involved.

\end{proof}
\begin{proof}[Proof of optimality]
Fix \(t>0\) and use the dimer construction with an arbitrary subset of the horizontal bonds with even left coordinate. Take \(m\ge1\), \(r_k=2^k\) for \(1\le k\le m\), and an even integer \(L\ge4r_m\). The set \(B\) of possible anchors in \(\{0,\ldots,L-1\}^2\) has \(L^2/2\) sites. All these dimers are disjoint. Choose \(\delta>0\) so small that
\begin{equation}\label{eq:7.46}
c_{\chi,\delta}=2\pi\delta\int\chi(u)\cos(2\pi\delta u_1)\,du>0 ,
\end{equation}
which is possible by \(\int\chi=1\). For phases \(\phi_1,\ldots,\phi_m\) define \(\psi_k(x)=2\pi\delta x_1/r_k+\phi_k\) and \(X(x)=\sum_{k=1}^m\cos\psi_k(x)\). Occupy just the anchors \(B_+=\{x\in B:X(x)>0\}\). Then \(D(x)=\nu(D_{11}(x))=d_t\mathbf1_{B_+}(x)\). Denote its scalar average by \(a_{r,z}=\nu(A_{r,z,11})\) and put \(\widetilde b_r=L^{-1}\|a_{r,\cdot}\|_{L^2(dz)}\le b_r\).

For each \(k\), substitute \(z=x-r_k u\) and integrate \(\partial_1\chi\) by parts against \(\sin(\psi_k(x)-2\pi\delta u_1)\). Evenness of \(\chi\) in \(u_1\) removes the sine term in the resulting cosine. This yields
\begin{equation}\label{eq:7.47}
I_k=L^{-2}\int a_{r_k,z}\sin\psi_k(z)\,dz
     =c_{\chi,\delta} d_t L^{-2}\sum_{x\in B_+}\cos\psi_k(x).
\end{equation}
The support in \(z\) lies in a square of side at most \(2L\), so \(|I_k|\le2\widetilde b_{r_k}\) by Cauchy-Schwarz. Summing before taking an absolute value gives
\begin{equation}\label{eq:7.48}
2\sum_{k=1}^m\widetilde b_{r_k}\ \ge\
 \left|\sum_k I_k\right|=c_{\chi,\delta} |d_t|L^{-2}\sum_{x\in B} X(x)_+ ,
 \qquad s_+=\max(s,0).
\end{equation}
To choose phases, start with independent uniform angles. At each \(x\), \(X(x)\) has the symmetric law of a sum of \(m\) independent cosines. Its second moment is \(m/2\) and its fourth moment is \(3m/8+6\binom m2/4\le 3m^2/4\), by expansion and independence. Applying the moment inequality \(\mathbb E X^2\le(\mathbb E|X|)^{2/3}(\mathbb E X^4)^{1/3}\), obtained by splitting \(|X|^2=|X|^{2/3}|X|^{4/3}\) and using conjugate exponents \(3/2,3\), gives
\begin{equation}\label{eq:7.49}
\mathbb E X(x)_+=\tfrac12\mathbb E|X(x)|
 \ \ge\ \frac{(\mathbb E X(x)^2)^{3/2}}{2(\mathbb E X(x)^4)^{1/2}}
 \ \ge\ c\sqrt m .
\end{equation}
Some deterministic choice has spatial sum at least its average over the phases. Since \(|B|=L^2/2\), \eqref{eq:7.48} then gives \(\sum_k\widetilde b_{r_k}\ge c'\sqrt m\), with \(c'>0\) independent of \(m,L\). For \(1\le p<2\), convexity gives \(\sum_k\widetilde b_{r_k}^p\ge (c')^p m^{1-p/2}\). For \(0<p<1\), use \(\sum_k\widetilde b_{r_k}^p\ge(\sum_k\widetilde b_{r_k})^p\). Both diverge with \(m\), while the right side of \eqref{eq:7.43} stays bounded since \eqref{eq:7.40} is uniformly bounded at fixed \(t\). This proves optimality already for scalar means.
\end{proof}

Formula \eqref{eq:7.40} also explains the anchor buffer. If small boxes were allowed entirely beyond \(B_{3L}\), one could put disjoint horizontal dimers only in a subbox there where \(\partial_1h\) has one sign and magnitude at least \(c/r\). Such a subbox of side \(cr\) exists by choosing a patch where \(\partial_1\chi\ne0\). Choose the large center so that \(\partial_1 k\) has the same sign and magnitude at least \(c/s\) throughout this subbox and its edge collar, possible for \(r/s\) sufficiently small. On the product vector polarized along axis 3, each spin sum in \eqref{eq:7.40} has expectation \(1/4\). Taking at least \(c r^2\) such edges gives \(\|(s/r)M\|\ge c'>0\), whereas the field cut at \(B_{3L}\) vanishes. Taking \(r\) large and \(r/s\) arbitrarily small rules out an unbuffered pointwise expansion with the stated uniform error.

\subsection{Boundary signs and the positive loop representation}

For spin \(1/2\) a ferromagnetic bond has \(-H_e=bP/2-bI/4\), \(b>0\). An antiferromagnetic bond has \(-H_e=b\Pi_{\mathrm s}-bI/4\), where \(\Pi_{\mathrm s}\) projects onto \((|\uparrow\downarrow\rangle-|\downarrow\uparrow\rangle)/\sqrt2\). In a bipartite antiferromagnet rotate the second sublattice by \(\pi\) about the second axis. Its action is \(|\uparrow\rangle\mapsto|\downarrow\rangle\), \(|\downarrow\rangle\mapsto-|\uparrow\rangle\), up to a common phase. Thus \(\Pi_{\mathrm s}\) becomes \(Q/2\) from \eqref{eq:7.25} with \(N=2\). The generator in either construction, up to a scalar, is \(bM_e/2\), with \(M_e=P\) or \(Q\).

To specify the graph measure, assign independent Poisson processes of rate \(b/2\) to the edges on a time circle of length \(\beta\). Insert \(M_e\) at every mark in time order. For any finite family of rate-operator pairs \((\lambda_e,M_e)\), integration over ordered times gives
\begin{equation}\label{eq:7.50}
\mathbb E_{\mathrm{Pois}}[M_{e_n}\cdots M_{e_1}]
   =e^{-\beta\sum_e\lambda_e}
       \sum_{n\ge0}\frac{\beta^n}{n!}\left(\sum_e\lambda_e M_e\right)^n .
\end{equation}
On the left \(n\) is the random total number of marks, with the empty product equal to \(I\). Each specified time-ordered word has density \(e^{-\beta\sum_e\lambda_e}\prod_i\lambda_{e_i}\) on a simplex of volume \(\beta^n/n!\). Summing all words proves the formula without a commutation assumption.

Taking a trace joins the ends of each vertical time line. The entries \(P_{ij,kl}=\delta_{il}\delta_{jk}\) pair opposite legs across a mark. The entries \(Q_{ij,kl}=\delta_{ij}\delta_{kl}\) pair the two upper legs to each other and the two lower legs to each other. Each resulting closed loop carries one unconstrained two-valued color. Consequently the normalized graph law is proportional to \(2^{\ell}\) times the Poisson law, where \(\ell\) counts loops, and conditional on the diagram the colors are independent and uniform. In the ferromagnetic construction \(S^3\) on a time slice reads the color as \(+1/2\) or \(-1/2\) at every site. In particular the unmodified ferromagnetic color rule implies
\begin{equation}\label{eq:7.51}
\omega(S_a^3 S_b^3)
 =\tfrac14\,\mathbb P\big((a,0),(b,0)\text{ lie on the same loop}\big)\ge0 .
\end{equation}
Indeed different loops give zero conditional expectation and a common loop gives \(1/4\). A sublattice rotation can change the sign of an insertion, so the specified rule matters.

\begin{example}[One antiferromagnetic boundary bond]\label{ex:7.13}
Let \(a,p,q,b\) be four sites along a path, with \(p,q\) adjacent boundary sites and \(a,b\) their respective inward neighbors. At \(\beta=1\) take
\begin{equation}\label{eq:7.52}
H_\varepsilon=-\varepsilon h_{ap}+\varepsilon h_{pq}-\varepsilon h_{qb}.
\end{equation}
All three terms commute with simultaneous \(SU(2)\) rotations. Nevertheless the Gibbs state satisfies
\begin{equation}\label{eq:7.53}
\omega_\varepsilon(S_a^3 S_b^3)
     =-\frac{\varepsilon^3}{256}+O(\varepsilon^4)<0
 \quad\text{for all sufficiently small }\varepsilon>0 .
\end{equation}

\end{example}
\begin{proof}
Expand the numerator using normalized trace at infinite temperature. Every word missing a path edge has zero trace with \(S_a^3 S_b^3\). In fact the used edges separate \(a\) from \(b\), and rotation by \(\pi\) about the first axis on the component of \(a\) preserves every bond in the word and negates precisely one insertion. The first possible contribution is cubic. It uses each edge once and has negative sign from the middle edge of \(-H_\varepsilon\). In any of the six orders each site has exactly two spin factors. With \(\operatorname{tr}\) the normalized one-site trace, \(\operatorname{tr}(S^i S^j)=\delta_{ij}/4\). The trace at \(a\) fixes the first bond index to \(3\), the traces at \(p,q\) propagate that index, and the trace at \(b\) supplies the last \(1/4\). Each order contributes \(4^{-4}\) before the sign and coupling. The six orders cancel \(3!\). The denominator has normalized trace \(1+O(\varepsilon^2)\), since every single bond is traceless. Finite-dimensional analyticity gives \eqref{eq:7.53}.
\end{proof}

More generally, the same missing-edge argument on an isolated path of \(n\) edges with couplings \(b_e=O(\varepsilon)\) gives the leading term \(4^{-(n+1)}\prod_e(-\beta b_e)\) with remainder \(O(\varepsilon^{n+1})\) at fixed \(n,\beta\). For fixed small positive \(\varepsilon\) in \eqref{eq:7.53}, continuity allows sufficiently weak additional ferromagnetic edges in a fixed box.

Equation \eqref{eq:7.53} rules out \eqref{eq:7.51} for an exactly invariant thermal state. In finite volume, invariance says that the density matrix commutes with simultaneous rotations. Averaging this example over those rotations leaves its negative correlation unchanged. A restriction of an infinite-volume equilibrium state to a box need not have the free-box trace closure used in \eqref{eq:7.50}-\eqref{eq:7.51}. This finite example tests the implication from symmetry to that closure. The behavior of limits with the boundary sent to infinity requires a separate argument.

\section{Loop-contact percolation and critical scalar coexistence}\label{app:scalar}

This appendix delineates the sharp boundary between individual loop-diameter exponential decay (Theorem~\ref{thm:A}) and rotation-invariant scalar behavior: Proposition~\ref{prop:7.14} shows that loop-contact clusters in the homogeneous nearest-neighbor spin-$\tfrac12$ square-lattice Heisenberg ferromagnet or bipartite antiferromagnet percolate whenever $\beta b>4\log 2$ even while every individual loop remains exponentially localized, and Theorems~\ref{thm:7.15} and~\ref{thm:7.17} (together with Proposition~\ref{prop:7.16}) construct an explicit reflection-positive, translation-invariant, $SU(2)$-invariant multi-body model with identically zero planar loop diameter whose scalar sector maps to the two-dimensional Ising model---at $K=K_c$ the unique critical Ising law lifts to the periodic critical quantum limit with $n^{-1/4}$ scalar decay and zero scalar spatial mass gap, whereas for $K_c<K\le(\log 63)/8$ distinct $SU(2)$-invariant $\beta$-KMS states coexist.

\subsection{Percolation of loop contacts}

\begin{proposition}[Open edges dominate independent bond percolation]\label{prop:7.14}
Consider the homogeneous nearest-neighbor spin-\(1/2\) ferromagnet or bipartite antiferromagnet on the square lattice with coupling magnitude \(b>0\). Use the positive diagrams above in finite boxes or even periodic boxes. Declare an edge open if it has at least one mark. Join the four legs at every mark to form loop-contact clusters. Their spatial components contain a coupled independent bond percolation of parameter
\begin{equation}\label{eq:7.54}
p=1-e^{-\beta b/4}.
\end{equation}
The domination holds in every local limit of the open-edge laws. In particular if \(\beta b>4\log 2\), the origin belongs to an infinite contact component with positive probability.

\end{proposition}
\begin{proof}
Condition on the complete marked configuration off a fixed edge \(e\). Let \(\ell_0\) count loops with that edge empty. Inserting a mark cuts two arcs and pairs the four ends again. Two distinct loops can merge into one, while one loop can stay connected or split into two. The count can decrease by at most one. For any \(n\) inserted marks at distinct times, the resulting count \(\ell_n\) therefore satisfies \(\ell_n\ge\ell_0-n\). Simultaneous marks have probability zero. Divide the conditional partition function on \(e\) by its empty-edge contribution. The Poisson exponential cancels, leaving the ratio
\begin{equation}\label{eq:7.55}
\sum_{n\ge0}(b/2)^n
 \int_{0<s_1<\cdots<s_n<\beta}
       2^{\ell_n-\ell_0}\,ds_1\cdots ds_n
 \ \ge\ \sum_{n\ge0}\frac{(\beta b/2)^n}{n!}\,2^{-n}
 =e^{\beta b/4}.
\end{equation}
The reciprocal of the ratio is the conditional empty-edge probability, so
\begin{equation}\label{eq:7.56}
\mathbb P(e\text{ open}\mid\text{all marks off }e)
             \ \ge\ 1-e^{-\beta b/4}.
\end{equation}
Conditional expectation preserves the lower bound when only some other edge indicators are revealed. Order the edges and use independent uniforms \(U_e\) on \([0,1]\). At each step open \(e\) when \(U_e\) is below its conditional probability given the preceding indicators. The chain rule gives the correct joint law, and all edges with \(U_e<p\) are open. This proves stochastic domination, meaning that every increasing event has probability at least that under the independent law. In a local limit, for every finite preceding pattern the joint inequality \(\mathbb P(e\text{ open},\text{pattern})\ge p\,\mathbb P(\text{pattern})\) passes to the limit. Enumerating the countably many edges gives the same coupling there.

With one line per site, joining all four legs reconnects each vertical time circle at every interruption. It connects the circles at the endpoints exactly along open edges. Thus the spatial contact components are precisely the open-edge components. The Harris--Kesten theorem~\cite{Kesten1980} gives critical probability \(1/2\) for independent bond percolation on \(\mathbb Z^2\), with positive origin percolation probability above it. The condition \(p>1/2\) is equivalent to \(\beta b>4\log2\). The coupling proves the claim, and in boxes containing a radius-\(R\) square it gives the same positive lower bound on reaching that square's boundary from the origin.
\end{proof}

The change from paired legs to four connected legs changes the event. Percolation precludes a proof of scalar mixing based on small contact components throughout this regime. It implies neither scalar long-range order nor phase coexistence for the bilinear model.

\subsection{Critical scalars and coexistence with zero planar loop diameter}

\begin{theorem}[Three singlet pairs per column]\label{thm:7.15}
There is a finite-range, translation-invariant, \(SU(2)\)-invariant quantum spin model on \(\mathbb Z^2\) with spatial reflection positivity, a positive loop representation with independent uniform colors, and identically zero planar diameter for every loop. At a prescribed inverse temperature \(\beta_0>0\) its scalar variables have exactly the zero-field square-lattice Ising law for any prescribed \(0<K\le(\log63)/8\), by the choice of couplings below. This interval contains the critical coupling and a nonempty interval above it.

\end{theorem}
\begin{proof}
At each planar site \(x\) place a column of six spin halves grouped into three disjoint pairs. Denote by \(P_x\) the product of the three singlet projectors, acting within the column. Here \(P_x\) is a rank-one projector, distinct from the two-factor swap \(P\) in \eqref{eq:7.25}. Its range is the product of three singlets and the complementary dimension is \(2^6-1=63\). Set
\begin{equation}\label{eq:7.57}
P_x=\bigotimes_{j=1}^3\Pi_{\mathrm s,x,j},\qquad
 H_*=-J\sum_{\langle x,y\rangle} P_xP_y-u\sum_x P_x,\qquad J>0 .
\end{equation}
The first sum runs over unordered planar nearest-neighbor pairs. Each singlet is fixed by simultaneous \(SU(2)\) since the antisymmetric square is the determinant representation. All terms are therefore invariant and commute. They are many-spin interactions with planar range one.

\textbf{Reflection positivity.} Work first on an even square torus of side at least four. Reflect through a plane between columns perpendicular to a coordinate direction, dividing the torus into reflected halves. Let \(\Theta\) reflect the sites and complex conjugate matrix entries in the product \(S^3\) basis. It is an antilinear multiplicative map between the two half algebras. The singlet projectors are real. Write \(H_+\) for the terms inside the positive half, including its site terms. The negative half contributes \(\Theta H_+\). Each crossing edge has endpoints \(x,\theta x\) with \(x\) in the positive half and \(\theta\) the spatial reflection. Thus \(-H_{\mathrm{cross}}=J\sum_x(\Theta P_x)P_x\), summing the crossing endpoints. Since each such product is a projector, the exponential on a crossing edge is \(I+(e^{\beta J}-1)(\Theta P_x)P_x\). Expanding all crossing factors, with \(C_A=e^{-\beta H_+}\prod_{x\in A}P_x\) for a subset \(A\) of the crossing endpoints, yields for every positive-half operator \(F\)
\begin{equation}\label{eq:7.58}
\operatorname{Tr}\big(e^{-\beta H_*}(\Theta F)F\big)
   =\sum_A(e^{\beta J}-1)^{|A|}
            \left|\operatorname{Tr}_+(C_A F)\right|^2\ge0 .
\end{equation}
Indeed the two traces factor and are conjugate to one another. This works for arbitrary \(F\), including operators that change a column sector. Division by the partition function and local limits preserve the inequality. Both coordinate directions are covered. Spin time reversal composed with reflection, as in \eqref{eq:1.28}, gives the same argument since the projectors are also fixed by time reversal. For ordered insertions one uses the crossing expansion \eqref{eq:6.6} with \(C_\lambda=P_x\).

\textbf{Loop geometry.} Rotate the second spin in each pair as in Appendix~\ref{app:obstructions}. After rotation \(P_x\) is \(2^{-3}\) times the product of three \(Q\)'s in that column. For \(u\ge0\), equation \eqref{eq:7.50} gives independent Poisson processes with the following rates and insertions, where \(Q_{x,j}\) acts on pair \(j\) in column \(x\),
\begin{equation}\label{eq:7.59}
\begin{array}{c|c|c}
 \text{location}&\text{rate}&\text{insertion}\\ \hline
 x&u/8&\displaystyle\prod_{j=1}^3 Q_{x,j}\\
 \langle x,y\rangle&J/64&
             \displaystyle\prod_{j=1}^3 Q_{x,j}Q_{y,j}.
 \end{array}
\end{equation}
At a bond mark the six pairings occur simultaneously. Every pairing stays within one column. The trace again gives \(2^\ell\) and independent uniform colors conditional on the marks. Along a loop the planar coordinate is constant, so the diameter of its projection on \(\mathbb Z^2\) is exactly zero. The simultaneous markings still correlate the two columns.

\textbf{Scalar law.} In the common eigenbasis write \(n_x\in\{0,1\}\) for the eigenvalue of \(P_x\), \(\sigma_x=2n_x-1\). A label zero has multiplicity 63 and a label one multiplicity one. The joint trace weight in a periodic box \(\Lambda\) of even side lengths at least \(4\) is
\begin{equation}\label{eq:7.60}
63^{\sum_x(1-n_x)}
 \exp\left(\beta J\sum_{\langle x,y\rangle}n_x n_y+\beta u\sum_x n_x\right)
 \ \propto\
 \exp\left(K\sum_{\langle x,y\rangle}\sigma_x\sigma_y
                         +H_{\mathrm I}\sum_x\sigma_x\right).
\end{equation}
Inserting \(n_x=(1+\sigma_x)/2\) gives
\begin{equation}\label{eq:7.61}
K=\frac{\beta J}{4},\qquad
 H_{\mathrm I}=\beta J+\frac{\beta u}{2}-\frac12\log63 .
\end{equation}
Indeed \(\sum_{\langle x,y\rangle}(\sigma_x+\sigma_y)=4\sum_x\sigma_x\). For finite conditional distributions on the infinite lattice include every edge touching the specified region once and hold exterior spins fixed. Each interior spin still has four incident edges, and terms involving only fixed labels are constants. Hence the same computation gives the Ising conditional distributions.

At \(\beta=\beta_0\) choose
\begin{equation}\label{eq:7.62}
\beta_0J=4K,\qquad \beta_0u=\log63-8K,\qquad H_{\mathrm I}=0 .
\end{equation}
The nonnegative rates in \eqref{eq:7.59} require \(K\le(\log63)/8\) for this tuning. The strict inequalities \(K_c=\tfrac12\log(1+\sqrt2)<1/2<(\log63)/8\) follow from \(1+\sqrt2<e\) and \(e^4<63\), for instance using \(5/2<e<11/4\). Thus both \(K=K_c\) and \(K=1/2\) give strictly positive \(J,u\).
\end{proof}

\begin{proposition}[Equilibrium on the full quantum algebra]\label{prop:7.16}
Every infinite-volume Ising Gibbs measure for the parameters in \eqref{eq:7.61} lifts to an \(SU(2)\)-invariant quantum equilibrium state satisfying the Kubo-Martin-Schwinger (KMS) condition for \eqref{eq:7.57} at inverse temperature \(\beta\). Different Ising laws give different states.

\end{proposition}
\begin{proof}
Let \(\mu\) be the classical measure expressed in \(n\)-labels. Its Gibbs property means that conditional on the exterior of a finite set, the interior law is the normalized weight in \eqref{eq:7.60} with the crossing interactions included. Write \(R_{x,1}=P_x\), \(R_{x,0}=I-P_x\), \(d_1=1\), \(d_0=63\). For an operator \(A\) supported on a finite set \(\Lambda\), put
\begin{equation}\label{eq:7.63}
\omega_\mu(A)=\int
   \operatorname{Tr}_\Lambda\left[
     \left(\bigotimes_{x\in\Lambda}\frac{R_{x,n_x}}{d_{n_x}}\right) A
   \right]\,d\mu(n).
\end{equation}
Each factor has trace one, so the formula is consistent under enlarging \(\Lambda\), positive and normalized. It defines a state by continuity on the norm closure of the local matrix algebras. Every factor is rotation invariant. Joint expectations of products of \(R_{x,n_x}\) recover all cylinder probabilities, proving injectivity.

Write \(\alpha_s\) for the infinite-volume dynamics with the convention \(A\mapsto e^{isH}Ae^{-isH}\). For a local \(A\) of support \(X\), let \(H(X)\) be the sum of all terms of \eqref{eq:7.57} meeting \(X\). Terms disjoint from \(X\) commute with \(A\) and with \(H(X)\). In every large enough box they cancel in the conjugation, giving the entire function
\begin{equation}\label{eq:7.64}
\alpha_z(A)=e^{izH(X)}A e^{-izH(X)},\qquad z\in\mathbb C .
\end{equation}
For real \(z\) these consistent isometries extend to a strongly continuous automorphism group by density. The support of \eqref{eq:7.64} stays inside \(X\) and its nearest neighbors.

Fix local \(A,B\) and choose \(\Lambda\) containing their supports and all their nearest neighbors. Hold the exterior label configuration \(\eta\) fixed. Let \(H_\Lambda^\eta\) include the terms within \(\Lambda\) and every crossing term \(-J P_x\eta_y\) for \(x\) inside and \(y\) outside. On each interior sector this operator is a scalar energy \(E(n_\Lambda\mid\eta)\). By the conditional law, the probability of that sector is proportional to \(e^{-\beta E(n_\Lambda\mid\eta)}\prod_{x\in\Lambda}d_{n_x}\). Its product of multiplicities cancels the denominators in \eqref{eq:7.63}. Summing the orthogonal sector projections gives exactly the conditional density \(e^{-\beta H_\Lambda^\eta}/\operatorname{Tr}_\Lambda(e^{-\beta H_\Lambda^\eta})\) on the whole matrix algebra of the box. The dynamics of \(A,B\) agrees with \eqref{eq:7.64} since all terms meeting either support are internal.

For real \(s\), cyclicity of the finite-dimensional trace gives the KMS identity conditional on \(\eta\). Integrating over \(\eta\) yields
\begin{equation}\label{eq:7.65}
\omega_\mu\big(A\alpha_{s+i\beta}(B)\big)
       =\omega_\mu\big(\alpha_s(B)A\big).
\end{equation}
In fact \(\alpha_{s+i\beta}(B)=e^{-\beta H_\Lambda^\eta}\alpha_s(B)e^{\beta H_\Lambda^\eta}\), and the last exponential cancels the Gibbs factor upon cyclic permutation. The function \(\omega_\mu(A\alpha_z(B))\) is analytic inside the strip \(0<\operatorname{Im}z<\beta\), continuous and bounded on its closure by \eqref{eq:7.64} and real-time isometry. On both boundary lines it has modulus at most \(\|A\|\|B\|\) by \eqref{eq:7.65}. The three-lines theorem gives this bound throughout the strip. Approximating arbitrary observables in norm by local ones, bilinearity and that bound give uniform convergence on the closed strip, preserving analyticity and both boundary values. These are precisely the KMS conditions.
\end{proof}

\textbf{Infinite-volume diagrams.} When \(u\ge0\) the lifted states have a direct marked construction. First draw the labels from \(\mu\). Given the labels, draw independent Poisson marks on the time circle at rates
\[
\lambda_x(n)=u n_x,\qquad \lambda_{\langle x,y\rangle}(n)=J n_xn_y .
\]
These are rates conditional on labels. The rates in \eqref{eq:7.59} are the reference rates before the loop weight. To check equivalence in finite volume, let \(m_1,m_2\) count site and bond marks and let \(U\) be the set of untouched columns. The conditional Poisson exponential cancels the energy exponential in \eqref{eq:7.60}. Every touched column must have label one. Summing over all labels leaves density proportional to \(u^{m_1}J^{m_2}64^{|U|}\) on the ordered mark times. In \eqref{eq:7.59} the product of insertions is \(8^{m_1}64^{m_2}\) times the product of the rotated projectors on touched columns, since repeated projectors are idempotent. Its trace is \(8^{m_1}64^{m_2}64^{|U|}=2^\ell\), giving exactly the same density after the reference rates are included.

For an infinite lattice the conditional construction is locally finite, and each loop is determined by the finitely many marks incident to its column. The same cancellation holds conditional on the labels outside any finite set and the marks, using all marks touching that set. At an untouched column the resulting label distribution is \(d_j/64\) for \(j=0,1\), independently at all such columns, since the mark factors impose no constraint there. At a touched column the label is forced to one. Thus \eqref{eq:7.63}, conditional on the diagram, uses \(I/64\) on untouched columns and \(P_x\) on touched columns. This is exactly the normalized time-cut product of the insertions after undoing the pair rotations. In the rotated basis the closed pairings admit independent uniform colors on all loops, with every loop confined to its own column.

\begin{theorem}[Zero spatial mass and distinct invariant phases]\label{thm:7.17}
For \eqref{eq:7.57} tuned by \eqref{eq:7.62}, the critical state has a local invariant scalar with covariance asymptotic to \(c\,n^{-1/4}/4\), \(c>0\), along a row. The spatial transfer operator has spectrum arbitrarily close to \(1\) from below even after its whole unit-modulus spectral subspace is removed. For \(K_c<K\le(\log63)/8\), in particular \(K=1/2\), the model admits distinct \(SU(2)\)-invariant KMS states while retaining the positive diagram construction with zero planar loop diameter.

\end{theorem}
\begin{proof}
We use the following classical square-lattice Ising results, in the convention of weight \(\exp(K\sum_{\langle x,y\rangle}\sigma_x\sigma_y)\) at zero field with \(\sigma_x=\pm1\).

\begin{itemize}
\item The critical coupling is \(K_c=\tfrac12\log(1+\sqrt2)\) (equivalently, the self-dual random-cluster threshold $1-e^{-2K_c}=\sqrt2/(1+\sqrt2)$~\cite{BeffaraDuminilCopin2012}). The plus and minus boundary states have magnetizations \(\pm m(K)\), where the Onsager--Yang spontaneous magnetization formula \cite{Yang1952} gives \(m(K)=0\) for \(K\le K_c\) and \(m(K)=(1-\sinh^{-4}(2K))^{1/8}>0\) for \(K>K_c\).
\item At \(K_c\), T. T. Wu's critical row-correlation theorem \cite{Wu1966} gives \(\langle\sigma_0\sigma_{(n,0)}\rangle\sim c\,n^{-1/4}\) with \(c>0\) as \(n\to\infty\).
\end{itemize}

To justify zero critical magnetization in the plus state one may also use the free-state criterion of \cite{ADCS2015}. Free correlations on a row are bounded above by the zero-field infinite-lattice correlations of \cite{Wu1966} by ferromagnetic monotonicity. Thus the variance of the mean over a row of length \(n\) in the free state is \(O(n^{-1/4})\). Averaging the rows and using Cauchy--Schwarz gives the same upper bound for the square mean, sufficient for \cite{ADCS2015}. Zero critical magnetization selects a unique Ising law here. Conditional resampling at one site assigns probability \((1+\exp(-2K\sum_{y\sim x}\sigma_y))^{-1}\) to \(+1\), increasing in each neighbor. With ordered boundary conditions one may resample the same random site using the same uniform variable in both boxes, preserving the order. In a finite box this chain converges to the Gibbs law since it is irreducible, aperiodic and preserves that law. Thus minus and plus boundaries bound every conditional law in stochastic order. Enlarging boxes and conditioning on the added region gives monotone limits for these extremal boundaries. Ordered couplings pass to a subsequential limit by compactness of the spin product space. At \(K_c\) the probability of a discrepancy at any fixed site in an ordered coupling equals half the magnetization difference, hence is zero. A countable union shows equality of the configurations almost surely. All Gibbs laws lie between the two limits, so they coincide. Periodic local limits satisfy the Gibbs conditional identities because for each fixed finite region the conditional kernel depends on only finitely many neighbors. This proves that the critical periodic limit is the unique law, invariant under spin flip.

By \eqref{eq:7.60} and \eqref{eq:7.63} its lift \(\omega_c\) is the local limit of the periodic quantum states and inherits \eqref{eq:7.58}. Set \(B_x=P_x-I/2\), a local \(SU(2)\)-invariant operator. The Ising spin flip gives \(\omega_c(B_x)=0\), and \(B_x\) has sector value \(\sigma_x/2\). Wu's result yields
\begin{equation}\label{eq:7.66}
\operatorname{Cov}_{\omega_c}(P_0,P_{(n,0)})
 =\omega_c(B_0 B_{(n,0)})
 =\tfrac14\langle\sigma_0\sigma_{(n,0)}\rangle
 \ \sim\ \tfrac c4 n^{-1/4}.
\end{equation}

\textbf{Spatial spectrum.} Reflect across \(x_1=1/2\), so the positive half is \(x_1\ge1\). On local operators there take the form \((F,G)_\Theta=\omega_c((\Theta F)G)\). It is sesquilinear and positive by \eqref{eq:7.58}, hence Hermitian by polarization. Quotient its null space and complete to a Hilbert space, writing \([F]\) for a class. Let \(\tau\) translate by one step in the positive first direction. Translation invariance and \(\Theta\tau=\tau^{-1}\Theta\) imply
\begin{equation}\label{eq:7.67}
(\tau F,G)_\Theta=(F,\tau G)_\Theta,\qquad
 \|\tau F\|_\Theta^2=(F,\tau^2 F)_\Theta
       \le \|F\|_\Theta\|\tau^2 F\|_\Theta .
\end{equation}
Null vectors therefore map to null vectors. Applying the same calculation to shifts by \(2^j\) and iterating gives
\begin{equation}\label{eq:7.68}
\|\tau F\|_\Theta
 \le \|F\|_\Theta^{1-2^{-k}}\,
        \|\tau^{2^k}F\|_\Theta^{2^{-k}}
 \le \|F\|_\Theta^{1-2^{-k}}\|F\|^{2^{-k}} .
\end{equation}
The last bound uses the state norm and the isometry of reflection and translation in operator norm. Taking \(k\) to infinity shows that \(T[F]=[\tau F]\) extends to a self-adjoint contraction. A positive full-space spatial mass bound \(m>0\) would put the spectrum on the orthogonal complement of the spectral subspace for \(\{-1,1\}\) in \([-e^{-m},e^{-m}]\).

Take \(v=[B_{(1,0)}]\). The projector is real, so its reflection is the projector at \(0\). By the spectral theorem there is a finite positive measure \(\lambda_v\) on \([-1,1]\) with
\begin{equation}\label{eq:7.69}
\int s^k\,d\lambda_v(s)
 =\langle v,T^k v\rangle
 =\omega_c(B_0 B_{(k+1,0)})
 \ \sim\ \tfrac c4(k+1)^{-1/4}.
\end{equation}
For even \(k\) dominated convergence makes the limit \(\lambda_v(\{-1,1\})\), which is therefore zero. For odd \(k\) the negative part of the spectrum contributes a nonpositive number. If \(\lambda_v((q,1))=0\) for any \(0<q<1\), these odd moments would be at most \(q^k\|v\|^2\), contradicting \eqref{eq:7.69}. Thus every interval \((q,1)\) has positive spectral weight in this scalar vector. The full-space spatial mass gap vanishes.

\textbf{Coexistence.} For \(K>K_c\), let \(\mu^\pm\) be the two Ising boundary limits above. Proposition~\ref{prop:7.16} gives rotation-invariant KMS states for the same interaction and inverse temperature with
\begin{equation}\label{eq:7.70}
\omega_{\mu^\pm}(P_x)=\frac{1\pm m(K)}2 .
\end{equation}
They are distinct because \(m(K)>0\). The reduction and the KMS assertion hold for all \(K>K_c\) under \eqref{eq:7.62}. For \(K>(\log63)/8\) that formula makes \(u<0\), outside the positive rates of \eqref{eq:7.59}. Within the stated positive range, both phases can themselves be obtained using positive diagrams. Fixing exterior labels to \(1\) or \(0\) adds \(J\) or zero to the coefficient of \(-P_x\) for each exterior neighbor of \(x\). These nonnegative boundary rates preserve the column geometry and give the respective Ising boundary laws.
\end{proof}

The invariant projector detects fluctuations of the diagram law even though color never travels between columns. The counterexample uses the simultaneous many-spin interactions in \eqref{eq:7.57}. It disproves the implication from short individual loops, independent colors and spatial reflection positivity to scalar exponential clustering or KMS uniqueness. Scalar mixing and uniqueness for the purely bilinear model, and the extension of the ferromagnetic color identity to general equilibrium limits, are separate questions left open by these obstructions.

\section*{Acknowledgments}
During the preparation of this work, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used extensively for proof exploration, drafting and revising the LaTeX manuscript, multi-instance mathematical auditing, and writing the auxiliary deterministic Python verification script. The human authors formulated the problem and objectives and have reviewed the statements of the main theorems, the overall proof architecture, the literature comparison, and the outputs of the auxiliary verification script; however, not every line-by-line technical derivation in the full manuscript has yet been independently verified by a human reader. The authors share this manuscript transparently to invite community scrutiny and independent verification.

\end{document}